\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs}
\usepackage[only,Mapsto]{stmaryrd}
\usepackage{accsupp}
\usepackage[margin=0.9in]{geometry}
\usepackage{microtype,xurl,needspace,etoolbox,booktabs,array,longtable}
\usepackage[most]{tcolorbox}
\usepackage[hidelinks]{hyperref}
\hypersetup{bookmarksdepth=2}
\newlength{\aocmblocksep}
\ExplSyntaxOn
\NewDocumentCommand{\aocmheadingtitle}{m}
 {
  \group_begin:
  \tl_set:Nn \l_tmpa_tl {#1}
  \tl_replace_all:Nnn \l_tmpa_tl {(} {\textnormal{(}}
  \tl_replace_all:Nnn \l_tmpa_tl {)} {\textnormal{)}}
  \textit{\tl_use:N \l_tmpa_tl}
  \group_end:
 }
\ExplSyntaxOff
\newtheoremstyle{formal}{\aocmblocksep}{\aocmblocksep}{\normalfont}{}{\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ {\normalfont\textbf{(}\aocmheadingtitle{#3}\textbf{)}}}}
\theoremstyle{formal}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{formal}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{example}{Example}
\newtheorem*{remark}{Remark}
\newtheorem*{notation}{Notation}
\newtheorem*{remark*}{Remark}
\tcbset{aocmblock/.style={enhanced,geometry nodes=false,breakable=false,sharp corners,
 colback=white,colframe=black!40,boxrule=0.35pt,
 left=8pt,right=8pt,top=1pt,bottom=1pt,
 before skip=\aocmblocksep,after skip=\aocmblocksep},
 aocmproof/.style={enhanced,breakable,sharp corners,
 colback=white,boxrule=0pt,frame hidden,
 borderline west={0.35pt}{0pt}{black!40},
 left=8pt,right=8pt,top=0pt,bottom=0pt,
 before skip=\aocmblocksep,after skip=\aocmblocksep}}
\tcolorboxenvironment{definition}{aocmblock,breakable=false}
\tcolorboxenvironment{theorem}{aocmblock}
\tcolorboxenvironment{proposition}{aocmblock,breakable=false}
\tcolorboxenvironment{lemma}{aocmblock}
\tcolorboxenvironment{example}{aocmblock}
\tcolorboxenvironment{remark}{aocmblock,breakable=false}
\tcolorboxenvironment{notation}{aocmblock,breakable=false}
\tcolorboxenvironment{proof}{aocmproof,breakable=false}
\newenvironment{statementproof}
 {\par\addvspace{\aocmblocksep}\nointerlineskip
  \noindent\begin{minipage}{\linewidth}%
  \tcbset{aocmblock/.append style={before skip=0pt,after skip=\aocmblocksep},
   aocmproof/.append style={after skip=0pt}}}
 {\end{minipage}\par\addvspace{\aocmblocksep}}

\pretocmd{\section}{\Needspace{12\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsubsection}{\Needspace{8\baselineskip}}{}{}
\newcommand{\R}{\mathbb R}
\newcommand{\realizes}{%
  \mathrel{\BeginAccSupp{method=hex,unicode,ActualText=2907}%
    \Mapsto\EndAccSupp{}}}

\title{Hilbert's Sixth Problem:\\
Axiomatization of Classical Mechanics}
\hypersetup{pdftitle={Hilbert's Sixth Problem: Axiomatization of Classical Mechanics},
pdfauthor={Louis (Yiyang) Liu}}
\author{Louis (Yiyang) Liu\\[3pt]
  {\small Department of Mathematical Sciences, Carnegie Mellon University}\\[1pt]
  {\small\href{mailto:louisliu@andrew.cmu.edu}{\texttt{louisliu@andrew.cmu.edu}}}}
\date{Working manuscript --- 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Comparing formulations of classical mechanics requires distinguishing
their assumptions, the motions they permit, and the quantities those
motions determine. We develop the Axiomatization of Classical Mechanics
(AOCM) framework for finite-dimensional mechanics. Supplied mechanical data define
models; mechanical principles select their motions; evolution
realizations represent exactly those motions by differential equations
on specified state spaces and domains. Under the stated hypotheses,
Newtonian,
regular Lagrangian, cotangent Hamiltonian, and fixed ideal holonomic
Newtonian models admit unique realizations through prescribed history
maps, with local existence and uniqueness of motion. Correspondence
theorems specify when these formulations agree.

The complete family of local time-parametrized motions determines the
evolution field on a fixed state space, domain, and clock, but need not
identify the underlying mechanical data. We describe freedoms in mass,
force, and reference structure, and establish identification criteria
under additional assumptions. Balance laws, constraint reactions,
Hamiltonian preservation results, and equilibrium criteria provide
further consequences. Applications range from pendula and gravitation
to driven and damped constrained particle systems. The accompanying
Lean~4 library formalizes the definitions and results, with a
manuscript-to-library map specifying the verification coverage.
\end{abstract}

\clearpage
{\small\tableofcontents}
\clearpage
\section*{Introduction}
\phantomsection\label{sec:introduction}
\addcontentsline{toc}{section}{Introduction}

Classical mechanics describes motion, equilibrium, and balance laws
through several formulations. An axiomatization must make clear which
mechanical structures and principles are assumed, what follows from
them, and under what hypotheses their motions correspond. The
Axiomatization of Classical Mechanics (AOCM) project develops an
axiomatic formal framework for these questions, with formalization in
Lean~4. Its aim is to state mechanical concepts and laws precisely,
derive their consequences, and clarify ambiguities caused by unstated
assumptions or changes in the role of quantities.

Hilbert's Sixth Problem motivates the project through its call for a
mathematical treatment of physical axioms \cite[Problem~6]{hilbert1902}.
Earlier axiomatizations and geometric mechanics already provide
rigorous accounts of many constructions used here. AOCM's contribution
is their organization into explicit model classes and mechanical
principles, the realization and correspondence theorems relating their
motions, and the development of mechanical consequences and
applications within a connected Lean library. The
\hyperref[sec:historical-background]{historical discussion} identifies
the relevant precedents and distinguishes established constructions
from their role in this framework.

\subsection*{Framework and method}

A formulation specifies eligible mechanical data, admissible histories,
and a principle. A model supplies particular data; its motions are
exactly the admissible histories satisfying that principle. The
Newtonian, Lagrangian, and Hamiltonian formulations use, respectively,
the covariant force--acceleration equation, Hamilton's stationary-action
principle, and Hamilton's equations. Fixed ideal holonomic mechanics
includes constraint reactions with zero virtual work.

A configuration manifold \(Q\) describes admissible configurations, including
those restricted by constraints. A tangent state pairs a configuration
with an allowed velocity; a cotangent state pairs it with momentum.
Forces act on virtual displacements through covectors. These structures
permit mechanical statements independent of a particular coordinate
chart \cite[Sections~18--19]{arnold1989mathematical}
\cite[Sections~7.2--7.4]{marsden1999introduction}.

The common evolution model is \(\mathscr E=(S,D,\Gamma)\): a
finite-dimensional smooth state manifold, an open nonempty domain
\(D\subseteq\mathbb R\times S\), and a field with time component one and local existence and
uniqueness of motion. Second-order mechanics uses \(S=TQ\); cotangent
Hamiltonian mechanics uses \(S=T^*Q\). A realization theorem proves
that the prescribed history lift gives a bijection between the motions
selected by a mechanical principle and the evolution motions. The
associated field is thereby justified by the mechanical law and an
exact correspondence of solutions.

\subsection*{Results and scope}
\leavevmode\phantomsection\label{intro:contribution}%
The formal development connects three groups of results.

\begin{enumerate}
\item \emph{Models, realizations, and correspondences.}
Newtonian, regular Lagrangian, cotangent Hamiltonian, and fixed ideal
holonomic Newtonian models have unique evolution realizations on their
prescribed state spaces and domains, through their prescribed history lifts
(Theorems~\ref{cor:force-evolution-motion},
\ref{cor:lagrangian-evolution-motion},
\ref{prop:hamiltonian-evolution-motion},
and~\ref{cor:holonomic-evolution-motion}).
Natural Lagrangians recover Newtonian equations for the mass metric's
Levi--Civita connection and potential force
(Theorem~\ref{thm:newton-lagrange}); the Legendre map relates Lagrangian
and Hamiltonian motions on inverse branches
(Theorem~\ref{thm:legendre-correspondence}); and ideal holonomic equations
with ambient reactions correspond to intrinsic equations on the
constraint manifold (Theorem~\ref{thm:holonomic-correspondence}).

\item \emph{Mechanical consequences and applications.}
The development proves energy and momentum balances, Noether's first
theorem for fixed-time configuration symmetries
(Theorem~\ref{thm:noether}), Hamiltonian preservation laws,
reconstruction of ideal reactions, and equilibrium criteria.
Section~\ref{sec:applications} applies the common
constructions to pendula, gravitation, and driven and damped particle
systems joined by rods and supported on rails. The last family shows
how supplied geometry, masses, and interactions yield equations of
motion, reactions, balance laws, and alternative descriptions within
the same framework.

\item \emph{Identification of evolution and mechanical data.}
Determining motion from supplied data differs from recovering data
from motion. The complete family of local time-parametrized motions
determines the field on a fixed state space, domain, and clock
(Proposition~\ref{prop:motion-family}). Section~\ref{sec:inertia}
separates this result from recovery of mass, force, and reference
connection: compensating changes preserve dynamics, while restrictions
on the supplied forces can remove some ambiguities.
Section~\ref{sec:particle-identification} gives identification criteria
for mass ratios, spring parameters, and central pair forces under
specified balance and interaction hypotheses.
\end{enumerate}

\noindent\textbf{Formal verification.}
\phantomsection\label{sec:formalization}\label{foundations:verification}
The mathematical definitions and results of the formal development
are formalized in Lean~4 using mathlib
\cite{demouraullrich2021,mathlib2020}.
The proofs are kernel-checked \cite[Sections~8.4--8.5]{leanreference2026}
and contain no admissions. The exported library declarations have also
passed \href{https://github.com/leanprover/comparator}{Comparator}'s
Lean-kernel replay.
The Lean sources and paper-to-library map are available in the
\href{https://github.com/Deep0Thinking/Axiomatization-of-Classical-Mechanics}{project repository}.\footnote{\url{https://github.com/Deep0Thinking/Axiomatization-of-Classical-Mechanics}}
The \href{https://deep0thinking.github.io/Axiomatization-of-Classical-Mechanics/paper.html}{project website}
provides the manuscript and its generated verification records.

\section*{Historical context and related work}
\phantomsection\label{sec:historical-background}
\addcontentsline{toc}{section}{Historical context and related work}

AOCM's models and constructions have antecedents in analytical
mechanics, explicit axiomatization, and geometric mechanics. The
comparisons below concern both the results used here and alternative
choices of mechanical primitives.

\subsection*{Mechanical principles and reformulations}
\phantomsection\label{intro:methods}

\leavevmode\phantomsection\label{intro:newton}%
Newton's \emph{Principia} (1687) combined general laws of motion with
specified interactions and inferences from motions. Book~I
relates central forces to the equal-area law and derives inverse-square
attraction from an ellipse with force directed toward a fixed focus
\cite[Author's Preface; Laws~I--III; Book~I,
Propositions~I--II and~XI]{newton1846}.
The distinction between supplying a force and inferring it from motion
remains central to AOCM's identification questions.

\leavevmode\phantomsection\label{intro:bernoulli}%
Johann Bernoulli's letter to Varignon (1715) expressed equilibrium
by cancellation of signed force--displacement products, now called virtual work
\cite[ff.~354v--355r]{bernoulli1715}.
D'Alembert's principle (1743) extended equilibrium methods to dynamics
\cite[p.~198, note~19]{pulte2012}
\cite[English translation, p.~89]{gauss1829}.

\leavevmode\phantomsection\label{intro:euler}%
Euler's \emph{Methodus inveniendi} (1744) developed differential
conditions for variational extrema and applied variational methods
to mechanical trajectories \cite[Chapter~II; Additamentum~II]{euler1744}.
\leavevmode\phantomsection\label{intro:lagrange}%
Lagrange's \emph{M\'ecanique analytique} (1788) sought systematic methods
for forming equations and relating mechanical principles
\cite[Preface to the First Edition, p.~7]{lagrange1997}.
For fixed ideal holonomic constraints, the modern construction eliminates
reactions by using compatible virtual displacements; potential forces
then yield the Euler--Lagrange equations in independent configuration
coordinates \cite[Sections~19 and~21]{arnold1989mathematical}.

\leavevmode\phantomsection\label{intro:gauss}%
Gauss (1829) characterized acceleration under ideal constraints by an
instantaneous minimum of the mass-weighted deviation from unconstrained
acceleration under the same applied forces. He argued that equivalent principles can make different
features of a problem accessible
\cite[English translation, pp.~89--91]{gauss1829}.
\leavevmode\phantomsection\label{intro:hamilton}%
Hamilton (1834, 1835) encoded conservative motions through functions
of endpoint configurations and energy or time, and obtained first-order
equations for positions and conjugate momenta
\cite[Introductory Remarks]{hamilton1834}
\cite[Introductory Remarks; Section~3]{hamilton1835}.
These developments motivate AOCM's separate statements of mechanical
principles and correspondence theorems: eliminating reactions or
changing state variables requires hypotheses that must remain visible.

\subsection*{Primitive quantities and axiomatization}
\phantomsection\label{intro:quantities}

\leavevmode\phantomsection\label{intro:kirchhoff}%
Kirchhoff (1876) criticized defining force through an obscure notion of
cause and instead emphasized complete, simple descriptions of motion
\cite[Preface; Lecture~I, \S1]{kirchhoff1876}.
\leavevmode\phantomsection\label{intro:mach}%
Mach (1883) challenged the rotating-bucket argument for absolute rotation
\cite[Chapter~II, Section~VI]{mach1907}.
\leavevmode\phantomsection\label{intro:hertz}%
Hertz (1894) reconstructed mechanics using observable and concealed
masses and their connections, rather than primitive forces; his
fundamental law prescribed constant-speed, straightest admissible motion
\cite[Introduction, Part~III]{hertz1899}.
These alternatives make the choice of primitives and reference
structure a substantive part of an axiomatization.

\leavevmode\phantomsection\label{intro:poincare}%
Poincar\'e (1902) examined how definitions of force and judgments about
isolated systems affect the empirical role of mechanical principles
\cite[Chapter~VI, pp.~110--119; Chapter~VIII, pp.~152--155]{poincare1905}.
\leavevmode\phantomsection\label{intro:axiomatization}\label{intro:hilbert}%
Hilbert's Sixth Problem (1900) called for mathematical treatment of
physical axioms, including their compatibility and the comparison of
alternative systems \cite[Problem~6]{hilbert1902}.
\leavevmode\phantomsection\label{intro:hamel}%
Hamel (1927) distinguished motion regularity, constancy of mass,
determination of forces, and the force--acceleration relation
\cite[II.a, paragraphs~2--3, conditions~I.a, I.c, I.e--f]{hamel1927}.
AOCM makes this separation for its geometric model classes.

\leavevmode\phantomsection\label{intro:mckinsey-suppes}%
McKinsey and Suppes (1953) described axiomatization by defining
classes of mathematical tuples satisfying stated conditions; the
resulting theorems are then proved within the background mathematics
\cite[pp.~49--51]{mckinseysuppes1953}.
AOCM likewise defines mechanical model classes within existing
mathematics, with their mechanical principles stated explicitly.

\leavevmode\phantomsection\label{intro:mss}%
McKinsey, Sugar, and Suppes (1953) take particles, time, masses,
position histories, and individual force histories as primitives,
restricted by explicit axioms \cite[Sections~2--3]{mckinsey1953}.
Their nondefinability arguments compare structures that agree on
specified primitives but differ in another. They also distinguish the
resultant force from its individual contributions
\cite[Section~6, pp.~268--271]{mckinsey1953}.
AOCM's Newtonian models instead supply force laws on time--velocity
domains; the principle selects a family of compatible histories.

\leavevmode\phantomsection\label{intro:invariance}%
McKinsey and Suppes (1955) subsequently defined transformations of
whole mechanical systems and distinguished invariance of a model
class from invariance of its quantities
\cite[Sections~2--3, pp.~295--298]{mckinseysuppes1955}.
Section~\ref{sec:inertia} addresses related questions by specifying
reference structure, transformations preserving free histories, and
changes of mechanical data that preserve evolution. These are
different comparisons, and need not preserve the same observables.

\leavevmode\phantomsection\label{intro:simon}%
Simon (1947) studied when particle histories determine constant mass
coefficients through momentum and angular-momentum balances. Their
common scale remains free, and positivity is a separate hypothesis
\cite[Section~II, Definition~3, Theorems~I and~I\,a;
Physical Hypothesis~II]{simon1947}.
His later comparison distinguishes definitions, mathematical
consequences, and physical hypotheses, with existence and uniqueness
obligations for reconstructed quantities \cite[Sections~1--4]{simon1954}.
AOCM's identification results pursue these questions for its stated
model classes: they exhibit changes preserving all motions and give
conditions removing particular ambiguities
(Sections~\ref{sec:inertia} and~\ref{sec:particle-identification}).

The scope of an axiomatization also matters. Noll and Seguin's
coordinate-free thermomechanics begins with physical systems, their
parts, interactions, and balance laws
\cite[Introduction; Sections~1--3]{nollseguin2010}.
That continuum framework addresses objects and constitutive questions
beyond AOCM's present finite-dimensional mechanical models.

\subsection*{Geometric mechanics}
\phantomsection\label{intro:geometry}

\leavevmode\phantomsection\label{intro:cartan}%
Cartan's \emph{Le\c{c}ons sur les invariants int\'egraux} (1922)
developed Poincar\'e's integral invariants through differential forms,
relating Hamiltonian motion to the form
\(\sum_i p_i\,dq^i-H\,dt\)
\cite[Introduction; Chapter~I]{cartan1922}.
Integral invariants connect variational equations with geometric
preservation laws. AOCM uses the symplectic form in its Hamiltonian
preservation results.

\leavevmode\phantomsection\label{intro:klein}%
Klein (1962) developed intrinsic descriptions of nonconservative
systems on tangent and direction bundles, with generalized forces
depending on position and velocity
\cite[Introduction; Sections~29--34]{klein1962}.
Abraham and Marsden's \emph{Foundations of Mechanics} (second edition,
1978) organizes Hamiltonian dynamics, momentum maps, Lagrangian
mechanics, and reduction in a common geometric setting
\cite[Chapters~3--4]{abrahammarsden1978}.
Arnold's treatment of configuration manifolds and ideal constraints
provides another source for the constructions used here
\cite[Sections~18--19]{arnold1989mathematical}.
Holm, Schmah, and Stoica develop mechanics together with symmetry and
reduction; their constrained-particle treatment distinguishes allowed
configurations from the ideal-reaction assumption
\cite[Preface; Section~1.3]{holm2009geometric}.

\leavevmode\phantomsection\label{intro:souriau}%
Souriau's \emph{Structure des syst\`emes dynamiques} (1970) gives
an explicitly axiomatic alternative. His principles take the space
of motions to be a connected symplectic manifold, prescribe its product
for independently evolving systems, and require isolated systems to
admit the Galilei group as a dynamical group
\cite[Section~13, (13.0)--(13.1)]{souriau1997}.
AOCM instead retains a specified clock, state domain, and evolution
field, and compares the histories selected by mechanical principles.
It does not construct Souriau's symplectic space of motions.

\leavevmode\phantomsection\label{intro:geometric-antecedents}%
Mu\~noz D\'iaz (2008) establishes the correspondence between second-order
fields and force forms for a fixed nondegenerate metric
\cite[Theorems~1.3 and~1.7]{munozdiaz2008}; Alonso-Blanco and
Mu\~noz-D\'iaz use it in a field-theoretic extension
\cite[Section~2, Theorem~2.1]{alonsomunoz2018}.
Lewis relates force--work descriptions of interconnected bodies to
forced Euler--Lagrange equations
\cite[Sections~8.3 and~8.6]{lewis2017foundations}.
Mu\~noz-Lecanda treats covariant Newtonian motion, ideal holonomic
projection, and reaction reconstruction along trajectories
\cite[Sections~2--3 and~5]{munozlecanda2021}.
AOCM uses these established geometric constructions on open
time--state domains. Its Newtonian model supplies a reference connection
independently of the mass metric, and organizes the resulting motion
correspondences through evolution realizations.

The relation between Lagrangian and Hamiltonian descriptions requires
separate hypotheses. Marsden and Ratiu distinguish the local Legendre
correspondence provided by regularity from the global diffeomorphism
supplied by hyperregularity
\cite[Sections~7.2--7.4 and~8.3--8.4]{marsden1999introduction}.
AOCM retains this distinction in its correspondence theorems.
\leavevmode\phantomsection\label{intro:formulation-equivalence}%
Barrett (2019) shows that comparisons of Lagrangian and Hamiltonian
mechanics depend on the model classes and structure-preserving maps
being compared \cite[Section~4]{barrett2019}.
AOCM states motion correspondences for specified data and maps;
these do not assert an unqualified equivalence of entire theories.

\leavevmode\phantomsection\label{intro:variational}%
Finding a Lagrangian for given dynamics is a different question.
Bucataru and Constantinescu give Helmholtz conditions for local regular
Lagrangian representations of time-dependent second-order dynamics
\cite[Sections~2.1, 4--5]{bucataruconstantinescu2010}.
AOCM compares motions for specified Lagrangians; it does not solve
this general inverse problem.

\leavevmode\phantomsection\label{intro:singular}%
Dirac (1950) developed Hamiltonian dynamics when the
momentum--velocity relation is not locally invertible
\cite[Sections~1--2]{dirac1950}.
Gotay and Nester (1979) treat degenerate Lagrangians through a
presymplectic constraint algorithm and establish a Lagrangian--Hamiltonian
equivalence theorem under almost-regularity and consistency hypotheses
\cite[Sections~II--IV]{gotaynester1979}.
These results concern a genuine extension of AOCM's current realization
theorems. Admitting a singular Lagrangian as model data does not make
the regular realization theorem applicable to it.

\leavevmode\phantomsection\label{intro:noether}%
Symmetry connects variational principles with conservation and reduction.
Noether's first theorem (1918) relates finite-parameter continuous
symmetries of the action to conservation laws along Euler--Lagrange
motions \cite[Theorem~I]{noether1918}.
AOCM proves the fixed-time configuration-symmetry case
(Theorem~\ref{thm:noether}) from its stationary-action principle.
Time transformations, boundary-term symmetries, and general momentum
maps remain further extensions.
\leavevmode\phantomsection\label{intro:smale}%
Smale's \emph{Topology and Mechanics} (1970) studies the joint role
of energy and momentum. At regular momentum values, relative
equilibria---motions generated by a one-parameter symmetry group---are
characterized by critical points of the energy--momentum map \cite{smale1970}
\cite[Section~6, Theorem~5]{marsdenweinstein1974}.
\leavevmode\phantomsection\label{intro:reduction}%
Marsden and Weinstein (1974) construct reduced symplectic spaces by
fixing momentum and identifying states related by the corresponding
symmetries. Under their regularity and group-action hypotheses,
invariant Hamiltonian dynamics descends to the quotient
\cite[Sections~2--3 and~5]{marsdenweinstein1974}.
This symmetry reduction differs from AOCM's restriction to a fixed
holonomic configuration manifold. General momentum maps, symplectic
reduction, and relative-equilibrium theory remain extensions of the
present development.

\subsection*{Formalizations of mechanics}
\phantomsection\label{intro:formalization}

\leavevmode\phantomsection\label{intro:executable-mechanics}%
Sussman and Wisdom express mechanical calculations as executable
procedures and distinguish state functions from their evaluation along
paths \cite[Preface; Sections~1.3--1.5]{sussmanwisdom2015}.
This computational account clarifies mechanical notation and constructions;
proof-assistant developments additionally check deductions in a formal logic.

\leavevmode\phantomsection\label{intro:fleuriot-paulson}%
Fleuriot and Paulson (1998) mechanize geometric and infinitesimal
arguments from Newton's \emph{Principia} in Isabelle, combining
geometry theorem proving with nonstandard analysis
\cite[Sections~3--5]{fleuriotpaulson1998}.
\leavevmode\phantomsection\label{intro:guan}%
Guan et al. (2021) formalize variational calculus in HOL Light, including
the fundamental lemma and Euler--Lagrange equations \cite{guan2021}.
\leavevmode\phantomsection\label{intro:werne}%
Werne (2022) axiomatizes Newtonian particle mechanics in Isabelle using
Euclidean vector spaces and derives force relations, energy results,
and the simple harmonic oscillator equation \cite[Chapter~5]{werne2022}.
\leavevmode\phantomsection\label{intro:silkenat}%
Silkenat's Isabelle/HOL development (2022) takes the Euler--Lagrange
equations as starting assumptions and derives example equations and
conservation results, including a version of Noether's theorem
\cite[Sections~3.1 and~3.4; Chapters~4--5]{silkenat2022}.

\leavevmode\phantomsection\label{intro:physlib}%
The cited Physlib revision defines Lagrangian systems on configuration
manifolds and proves an equivalence between stationarity of the action
and the Euler--Lagrange equations in a normed-space setting. It also
relates Newtonian, Lagrangian, and Hamiltonian equations for the harmonic
oscillator
\cite[Lagrangian/Basic, Lagrangian/CriticalPoint, and
HarmonicOscillator/Basic modules]{physlib2026}.

AOCM's \hyperref[sec:formalization]{Lean development} connects
independently defined mechanical principles to a common evolution
interface. It proves the stationary-action criterion on configuration
manifolds (Theorem~\ref{thm:euler-lagrange}), constructs evolution
realizations, and relates their motions through specified maps. Its
identification results, balance laws, and reusable constrained
applications are developed through these common constructions.

\clearpage
\setcounter{section}{0}
\section{States, Configurations, and Histories}
\label{sec:data}

\subsection{State manifolds and evolution domains}

\begin{definition}[State manifold]
\label{def:state-manifold}
A smooth manifold \(S\) is called a \emph{state manifold} if and only if
it is finite-dimensional, Hausdorff, second countable, and without boundary.
\end{definition}

\begin{definition}[Evolution domain]
\label{def:state-domain}\label{def:domain}
Let \(S\) be a state manifold. A subset \(D\subseteq\R\times S\)
is called an \emph{evolution domain over \(S\)} if and only if
\(D\) is nonempty and open in \(\R\times S\).
\end{definition}

\begin{remark}
\phantomsection\label{rem:evolution-domain-scope}
The domain records where the chosen law applies. Excluding collision
states, for example, does not specify what happens at a collision.
\end{remark}

\begin{remark}
\phantomsection\label{rem:evolution-domain-openness}
The topological hypotheses delimit the local evolution theory.
Openness lets \(D\) inherit the ambient smooth structure and gives
each admitted state a neighborhood in which to evolve. On a nonopen
set, existence of an ambient solution does not ensure that it remains
in the set. Connectedness is unnecessary: each motion remains in one
connected component of \(D\).
\end{remark}

\begin{definition}[Time projection]
\label{def:state-time-projection}\label{def:time-projection}
Let \(S\) be a state manifold and \(D\subseteq\R\times S\)
an evolution domain. Its \emph{time projection} is the smooth map
\[
\tau_D:D\to\R,\qquad \tau_D\bigl((t,s)\bigr):=t.
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:state-manifold-interpretation}
The state manifold specifies the variables retained by a model.
It need not be a tangent bundle and supplies no distinguished
configuration projection or position--velocity interpretation. Tangent states and cotangent states
will give different mechanical instances of this common construction.
\end{remark}

\subsection{Configurations and tangent states}

\begin{definition}[Configuration manifold]
\label{def:configuration}
A smooth manifold \(Q\) is called a \emph{configuration manifold}
if and only if it is nonempty, finite-dimensional, Hausdorff,
second countable, and without boundary \cite{lee2013smooth}.
\end{definition}

\begin{remark}
Configuration manifolds and their tangent bundles are standard in
geometric mechanics \cite[Chapter~4]{arnold1989mathematical}.
Finite dimension restricts the present theory to finitely many
configuration variables. A time-independent position constraint can
be incorporated into \(Q\) when its allowed configurations form a
smooth manifold: a fixed-length planar pendulum uses a circle.
This choice describes the allowed arrangements
\cite[Sections~1.1--1.2]{sussmanwisdom2015}; it does not specify
reaction forces or a rule for impacts. A boundary representing
possible rigid contact requires a separate treatment.
\end{remark}

\begin{definition}[Configuration]
For a configuration manifold \(Q\), an element \(q\in Q\) is called
a \emph{configuration}.
\end{definition}

\begin{notation}[Tangent and cotangent elements]
\phantomsection\label{sec:tangent-types}
\label{prereq:tangent-spaces}\label{prereq:tangent-bundle}
For a finite-dimensional smooth manifold \(M\), write
\[
\begin{aligned}
TM&=\{(x,w_x):x\in M,\ w_x\in T_xM\},\\
T^*M&=\{(x,\alpha_x):x\in M,\ \alpha_x\in(T_xM)^*\}.
\end{aligned}
\]
Thus \(w_x\in T_xM\) and \((x,w_x)\in TM\) have different types;
write \(T_x^*M:=(T_xM)^*\)
\cite[Chapters~3 and~10--11]{lee2013smooth}.
\end{notation}

\begin{definition}[Velocity]
\label{def:velocity}
For a configuration manifold \(Q\) and \(q\in Q\), an element
\(v_q\in T_qQ\) is called a
\emph{velocity at \(q\)}.
\end{definition}

\begin{definition}[Kinematic state]
\label{def:state}
For a configuration manifold \(Q\), an element \((q,v_q)\in TQ\) is
called a \emph{kinematic state}.
\end{definition}

\begin{remark}
\phantomsection\label{rem:tangent-state-interpretation}
The configuration records the system's arrangement; a chart assigns
numbers to that arrangement \cite[Sections~1.1--1.2]{sussmanwisdom2015}.
The tangent vector records its instantaneous change. Opposite velocities
at the same pendulum position give different states.
Membership in \(TQ\) specifies kinematic possibilities;
it does not assert that these variables suffice to determine evolution.
\end{remark}

\begin{remark}
\phantomsection\label{rem:tangent-state-constraints}
The tangent bundle
captures the velocity conditions imposed by membership in \(Q\).
A further restriction to a proper linear subspace of each \(T_qQ\),
as in rolling constraints, cannot be encoded by an open velocity
domain. Such restrictions require additional data
\cite[Section~5.5]{lewis2017foundations}.
\end{remark}

\begin{notation}[Tangent maps and coordinate differentials]
\phantomsection\label{prereq:tangent-map}\label{sec:differentiation}
For finite-dimensional smooth manifolds \(M,N\) and
\(f\in C^1(M,N)\), write, for \(x\in M\),
\[
\begin{aligned}
T_xf&:T_xM\to T_{f(x)}N,\\
Tf&:TM\to TN,\qquad Tf((x,w_x)):=(f(x),T_xf[w_x]).
\end{aligned}
\]
For \(x\in O\), an open inclusion \(j:O\hookrightarrow M\) identifies \(T_xO\)
with \(T_xM\) through \(T_xj\). Let \(V,V'\) be finite-dimensional
real vector spaces and \(O\subseteq V\), \(O'\subseteq V'\) open.
For \(y\in O\), the canonical map
\(\iota_y:V\to T_yO\) sends \(v\) to the tangent of
\(s\mapsto y+sv\), defined near \(0\), at \(s=0\). Its dual identifies \(T_y^*O\)
with \(V^*\). For \(f\in C^1(M,O)\) and
\(g\in C^1(O,O')\), put
\[
df_x:=\iota_{f(x)}^{-1}\circ T_xf:T_xM\to V,\qquad
Dg_y:=dg_y\circ\iota_y:V\to V'.
\]
Here \(D^2g_y:V\times V\to V'\), when it exists, is the ordinary
second derivative \cite[Chapter~3]{lee2013smooth}.
\end{notation}

\begin{example}[Velocities on a circle]
\phantomsection\label{atlas:1.ex1}
Let \(Q=S^1:=\{q\in\R^2:q\cdot q=1\}\), with inclusion
\(j:S^1\hookrightarrow\R^2\). Identify \(T_qS^1\) with its image under
\(dj_q:T_qS^1\to\R^2\). The \emph{velocities on the circle} at \(q\) are
\[
T_qS^1=\{v_q\in\R^2:q\cdot v_q=0\}.
\]
The derivative of \(q\mapsto q\cdot q\) is
\(v_q\mapsto2q\cdot v_q\); its kernel is the tangent space of this
regular level set \cite[Chapter~5]{lee2013smooth}.
\end{example}

\begin{example}[States on a circle]
\phantomsection\label{atlas:1.ex2}
\label{ex:circle-states}
Let \(S^1:=\{q\in\R^2:q\cdot q=1\}\). Under the tangent-space
identification induced by \(S^1\hookrightarrow\R^2\), the
\emph{states on the circle} form
\[
TS^1=\{(q,v_q)\in\R^2\times\R^2:q\cdot q=1,\ q\cdot v_q=0\}.
\]
For \(q=(0,1)\), these states are \(((0,1),(u,0))\), \(u\in\R\),
by the tangent-space calculation in the
\hyperref[atlas:1.ex1]{velocity example}.
\end{example}

\subsection{Kinematic evolution states}

\begin{definition}[Kinematic evolution space]
\label{def:evolution}
For a configuration manifold \(Q\), its \emph{kinematic evolution space} is
\(\mathcal E_Q:=\R\times TQ\).
\end{definition}

\begin{definition}[Kinematic evolution state]
\label{def:kinematic-evolution-state}
For a configuration manifold \(Q\), an element
\(z=(t,(q,v_q))\in\mathcal E_Q\) is called an
\emph{kinematic evolution state}.
\end{definition}

\begin{definition}[Configuration projection]
\label{def:configuration-projection}
Let \(Q\) be a configuration manifold and \(D\subseteq\mathcal E_Q\)
an evolution domain. The \emph{configuration projection} is the smooth map
\[
\pi_D:D\to Q,\qquad \pi_D\bigl((t,(q,v_q))\bigr):=q.
\]
\end{definition}

\subsection{Configuration histories and state lifts}

\begin{definition}[Configuration history]
\label{def:configuration-history}
Let \(Q\) be a configuration manifold and \(I\subseteq\R\)
a nonempty open interval. A \emph{configuration history on \(I\)}
is a curve \(\gamma\in C^2(I,Q)\).
\end{definition}

\begin{notation}[Curve derivatives]
\phantomsection\label{not:curve-derivatives}
Unless stated otherwise, \(I,J\subseteq\R\) denote nonempty open
intervals. Write \(\mathbf1_t:=\iota_t(1)\in T_t\R\), also regarded
as an element of \(T_tI\) when \(t\in I\). For a smooth manifold
\(M\) and \(\beta\in C^1(I,M)\), write
\(\dot\beta(t):=T_t\beta[\mathbf1_t]\).
For vector-valued curves this agrees with the ordinary derivative
under the canonical identification.
\end{notation}

\begin{definition}[Velocity along a history]
\label{def:history-velocity}
Let \(Q\) be a configuration manifold, \(I\subseteq\R\) a nonempty
open interval, and \(\gamma\in C^2(I,Q)\) a configuration history.
Its \emph{velocity along the history} is the family
\[
\dot\gamma(t):=T_t\gamma[\mathbf 1_t]\in T_{\gamma(t)}Q,
\qquad t\in I,
\]
where \(\mathbf 1_t\in T_tI\) is the unit time vector.
\end{definition}

\begin{definition}[Time--state history]
\label{def:state-history}
Let \(Q\) be a configuration manifold, \(I\subseteq\R\) a nonempty
open interval, and \(\gamma\in C^2(I,Q)\) a configuration history.
Its \emph{time--state history} is the curve
\[
\ell_\gamma:I\to\mathcal E_Q,\qquad
\ell_\gamma(t):=\bigl(t,(\gamma(t),\dot\gamma(t))\bigr).
\]
\end{definition}

\begin{definition}[Admissible history]
\label{def:history}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(I\subseteq\R\) a nonempty open interval.
The \emph{admissible histories in \(D\) on \(I\)} form
\[
\operatorname{Adm}_D(I)
:=\{\gamma\in C^2(I,Q):\ell_\gamma(I)\subseteq D\}.
\]
For \(\gamma\in\operatorname{Adm}_D(I)\), the same symbol
\(\ell_\gamma\) denotes its corestriction \(I\to D\).
\end{definition}

\section{Evolution Models and Configuration Motions}
\label{sec:dynamics}

\subsection{Evolution with a normalized clock}

\begin{notation}[Vector fields]
\phantomsection\label{prereq:vector-fields}
A vector field on a smooth manifold \(M\) is written as a family
\(X(x)\in T_xM\). The notation \(X\in\mathfrak X^r(M)\), for
\(r\in\mathbb N\cup\{\infty\}\), means that the associated section
\(x\mapsto(x,X(x))\) is \(C^r\)
\cite[Chapters~8--9]{lee2013smooth}.
\end{notation}

\begin{definition}[Evolution field]
\label{def:evolution-field}
Let \(S\) be a state manifold and \(D\subseteq\R\times S\)
an evolution domain. A family \(\Gamma=(\Gamma(z))_{z\in D}\),
with \(\Gamma(z)\in T_zD\) for every \(z\in D\), is called an
\emph{evolution field on \(D\)} if and only if
\[
\forall z=(t,s)\in D,\qquad
T_z\tau_D[\Gamma(z)]=\mathbf 1_t.
\]
Here \(T_z\tau_D:T_zD\to T_t\R\), and
\(\mathbf 1_t\in T_t\R\) is the unit time vector.
\end{definition}

\begin{definition}[Evolution equation]
\label{def:evolution-equation}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\) an evolution
domain, \(\Gamma\) an evolution field on \(D\), and \(J\subseteq\R\)
a nonempty open interval. A curve \(c\in C^1(J,D)\) satisfies the
\emph{evolution equation of \(\Gamma\)} if and only if
\[
\forall r\in J,\qquad T_rc[\mathbf 1_r]=\Gamma(c(r)).
\]
The equality is in \(T_{c(r)}D\).
\end{definition}

\begin{definition}[Local existence]
\label{def:local-existence}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\) an evolution
domain, and \(\Gamma\) an evolution field on \(D\).
The field \(\Gamma\) has \emph{local existence} if and only if
\[
\forall z_0\in D,\quad
\exists J\ni0,\quad\exists c\in C^1(J,D),\quad
c(0)=z_0,\quad
\forall r\in J,\quad \dot c(r)=\Gamma(c(r)),
\]
where \(J\subseteq\R\) is a nonempty open interval.
\end{definition}

\begin{definition}[Local uniqueness]
\label{def:local-uniqueness}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\) an evolution
domain, and \(\Gamma\) an evolution field on \(D\).
The field \(\Gamma\) has \emph{local uniqueness} if and only if,
for all nonempty open intervals \(J,K\subseteq\R\), integral curves
\(c\in C^1(J,D)\), \(d\in C^1(K,D)\) of \(\Gamma\), and
\(r_0\in J\cap K\),
\[
c(r_0)=d(r_0)
\quad\Longrightarrow\quad
\exists V\ni r_0,\quad V\subseteq J\cap K,\quad c|_V=d|_V,
\]
where \(V\) is a nonempty open interval.
\end{definition}

\begin{definition}[Evolution model]
\label{def:evolution-model}
A tuple \(\mathscr E=(S,D,\Gamma)\) is called an
\emph{evolution model} if and only if
\[
\begin{aligned}
&S\text{ is a state manifold},\\
&D\subseteq\R\times S\text{ is an evolution domain},\\
&\Gamma\text{ is an evolution field on }D,\\
&\Gamma\text{ has local existence and local uniqueness}.
\end{aligned}
\]
\end{definition}

\begin{definition}[Evolution motion]
\label{def:evolution-motion}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model and
\(I\subseteq\R\) a nonempty open interval.
The \emph{evolution motions of \(\mathscr E\) on \(I\)} form
\[
\operatorname{Mot}_{\mathscr E}(I):=
\left\{\eta\in C^1(I,D):
\forall t\in I,\quad
\tau_D(\eta(t))=t,\quad
T_t\eta[\mathbf 1_t]=\Gamma(\eta(t))
\right\}.
\]
The tangent equality is in \(T_{\eta(t)}D\).
\end{definition}

\begin{remark}
\phantomsection\label{rem:evolution-model-local-conditions}
The two local conditions require a classical motion through every
admitted state and require motions with the same initial state to
agree near that state. They are conditions on the displayed differential equation;
no independently chosen solution family is part of the tuple.
\end{remark}

\begin{remark}
\phantomsection\label{rem:evolution-model-field-continuity}
The field is not required to be continuous on \(D\). Motions remain
\(C^1\), so its restriction to each motion is that motion's
continuous tangent field. This does not assert continuity between
different motions.
\end{remark}

\begin{remark}
\phantomsection\label{rem:evolution-model-physical-adequacy}
Applying the structure to a physical system requires identifying its
state variables and clock and justifying both its law and its local
solvability and uniqueness. The mathematical definition does not
establish those physical claims \cite{simon1954}
\cite[pp.~110--111]{sneed1971}.
\end{remark}

\begin{statementproof}
\begin{proposition}[Clock identity]
\label{prop:evolution-clock}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\)
an evolution domain, \(\Gamma\) an evolution field on \(D\), and
\(J\subseteq\R\) a nonempty open interval. Let
\(c\in C^1(J,D)\) satisfy \(\dot c(r)=\Gamma(c(r))\) for all \(r\in J\).
Then
\[
\forall r,r_0\in J,\qquad
\tau_D(c(r))=\tau_D(c(r_0))+(r-r_0).
\]
\end{proposition}
\begin{proof}
The chain rule and the unit time component give
\((\tau_D\circ c)'(r)=1\). The function
\(r\mapsto\tau_D(c(r))-r\) therefore has zero derivative on the
interval \(J\) and is constant there.
\end{proof}
\end{statementproof}

\begin{definition}[Local Lipschitz regularity (time--state charts)]
\label{def:local-lipschitz-field}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\)
an evolution domain, and \(\Gamma\) an evolution field on \(D\).
For each \(z_0\in D\), let
\(\varphi_{z_0}:V_{z_0}\to W_{z_0}\subseteq\R^{1+\dim S}\)
be a smooth chart of \(D\) with \(z_0\in V_{z_0}\). For
\(x\in W_{z_0}\), put
\[
\begin{aligned}
\Gamma_{z_0}&:W_{z_0}\to\R^{1+\dim S},\\
\Gamma_{z_0}(x)&:=
d(\varphi_{z_0})_{\varphi_{z_0}^{-1}(x)}
 [\Gamma(\varphi_{z_0}^{-1}(x))].
\end{aligned}
\]
The field \(\Gamma\) is \emph{locally Lipschitz in these charts}
if and only if, for every \(z_0\in D\), there are an open
\(B\subseteq W_{z_0}\) containing \(\varphi_{z_0}(z_0)\)
and \(K\geq0\) such that
\[
\|\Gamma_{z_0}(x)-\Gamma_{z_0}(y)\|
\leq K\|x-y\|\qquad(x,y\in B).
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Picard--Lindel\"of: local existence and uniqueness]
\label{thm:lipschitz-evolution-local}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\)
an evolution domain, and \(\Gamma\) an evolution field on \(D\).
Suppose \(\Gamma\) is locally Lipschitz in smooth charts
\(\varphi_z:V_z\to W_z\subseteq\R^{1+\dim S}\) of \(D\),
with \(z\in V_z\) for every \(z\in D\).
Then \(\mathscr E=(S,D,\Gamma)\) is an evolution model.
\end{theorem}
\begin{proof}
Fix \(z_0=(t_0,s_0)\in D\). In a chart around \(z_0\), apply
the Picard--Lindel\"of theorem to the autonomous coordinate equation
\(\dot x=\Gamma_{z_0}(x)\). A small closed ball lies within
the Lipschitz neighborhood, and the coordinate field is bounded on
that ball. The theorem supplies a local integral curve
\(c:J\to D\) with \(0\in J\) and \(c(0)=z_0\), unique near
its initial parameter. Coordinate uniqueness gives local agreement
of any two integral curves meeting at the same parameter and state
\(z_0\). Since \(z_0\) was arbitrary, the field has local existence
and local uniqueness.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Local existence and uniqueness (\(C^1\) fields)]
\label{thm:evolution-local}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\)
an evolution domain, and \(\Gamma\in\mathfrak X^1(D)\)
an evolution field on \(D\).
Then \(\mathscr E=(S,D,\Gamma)\) is an evolution model.
\end{theorem}
\begin{proof}
The derivative of a \(C^1\) coordinate field is bounded on a
sufficiently small closed ball. The mean-value inequality gives
a Lipschitz bound there. Apply
Theorem~\ref{thm:lipschitz-evolution-local}.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:evolution-model-mechanical-data}
An evolution model supplies one instantaneous change for each admitted
time--state pair. It does not by itself specify mass, force, action,
or a symplectic form. Those belong to the mechanical models
introduced below.
\end{remark}

\begin{remark}
\phantomsection\label{rem:evolution-regularity-criteria}
Theorem~\ref{thm:evolution-local} gives a sufficient
regularity condition for constructing a model.
In finite dimensions, the Peano theorem gives local existence for
continuous fields \cite[Theorem~2.19]{teschl2012ode}.
Definition~\ref{def:local-lipschitz-field} bounds all coordinate
variables of \(D\), including time. It is a sufficient condition
stronger than the usual time-dependent criterion:
continuity together with local Lipschitz continuity in the state
variables, locally uniformly in time, also gives local uniqueness
\cite[Section~2.2]{teschl2012ode}. Continuity alone does not give
uniqueness. These regularity criteria are sufficient ways to verify
the model conditions; they are not additional defining assumptions.
\end{remark}

\subsection{Second-order fields and coordinates}

\begin{definition}[Second-order vector field]
\label{def:law}
Let \(Q\) be a configuration manifold and
\(D\subseteq\mathcal E_Q\) an evolution domain.
The \emph{\(C^1\) second-order vector fields on \(D\)} form
\[
\operatorname{SODE}^1(D):=
\left\{\Gamma\in\mathfrak X^1(D):
\begin{array}{l}
\forall z=(t,(q,v_q))\in D,\\
T_z\tau_D[\Gamma(z)]=\mathbf1_t,\quad
T_z\pi_D[\Gamma(z)]=v_q
\end{array}
\right\}.
\]
Here \(T_z\tau_D:T_zD\to T_t\R\) and
\(T_z\pi_D:T_zD\to T_qQ\).
\end{definition}

\begin{remark}
\phantomsection\label{rem:second-order-meaning}
For an evolution model \(\mathscr E=(TQ,D,\Gamma)\), the clock
condition already holds. The second-order condition is
\(T_z\pi_D[\Gamma(z)]=v_q\): the recorded velocity must equal the
rate of change of configuration. The remaining components specify how
velocity changes. This is a property relative to the chosen configuration
manifold \(Q\), not a separate kind of model data.
The term \emph{second-order} refers to the resulting configuration
equation; Proposition~\ref{prop:coordinate-law} gives its coordinate form.
\end{remark}

\begin{remark}
\phantomsection\label{rem:second-order-regularity}
The class \(\operatorname{SODE}^1(D)\) also requires \(C^1\)
regularity; the mechanical constructors below take values in this class.
For the \(C^1\) second-order fields used here,
Theorem~\ref{thm:evolution-local} verifies the model conditions.
\end{remark}

\begin{remark}
\phantomsection\label{rem:state-sufficiency-scope}
The restriction to time, configuration, and velocity enters through
\(D\subseteq\R\times TQ\) together with the choice of a single-valued
field \(\Gamma\) on \(D\). For a fixed model, the state
\((t,(q,v_q))\) prescribes one instantaneous change; no independent
acceleration, internal variable, or past history is an additional
argument. A prescribed external drive may be encoded in the time
dependence, so state sufficiency does not imply isolation.
An unresolved influence requires a richer description unless its
effect is already fixed by these data. Eliminating environmental
variables can produce memory terms \cite{zwanzig1973}.
Here state sufficiency is a restriction on the model class.
\end{remark}

\begin{remark}
\phantomsection\label{rem:state-sufficiency-antecedents}
Kirchhoff already prescribes acceleration as a function of position,
velocity, and time, with initial position and velocity supplied
\cite[Lecture~I, \S4, p.~5]{kirchhoff1876}.
Landau and Lifshitz take positions and velocities to specify the
mechanical state and motivate a Lagrangian depending on these variables
and time \cite[\S\S1--2]{landau1976mechanics}.
\end{remark}

\begin{definition}[Induced state coordinates]
\label{def:state-chart}
Let \(Q\) be a configuration manifold of dimension \(n\),
\(D\subseteq\mathcal E_Q\) an evolution domain, and
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\) a chart of \(Q\),
with \(D_{\mathcal U}:=\pi_D^{-1}(\mathcal U)\neq\varnothing\).
Set
\[
\widehat D_\varphi:=
\left\{\bigl(t,(\varphi(q),d\varphi_q(v_q))\bigr):
(t,(q,v_q))\in D_{\mathcal U}\right\}.
\]
The \emph{induced state coordinates} are the chart
\(\widehat\varphi:D_{\mathcal U}\to\widehat D_\varphi\) defined by
\[
\widehat\varphi\bigl((t,(q,v_q))\bigr)
 :=\bigl(t,(\varphi(q),d\varphi_q[v_q])\bigr).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Coordinate characterization of second-order fields]
\label{prop:coordinate-law}
Let \(Q\) be a configuration manifold of dimension \(n\),
\(D\subseteq\mathcal E_Q\) an evolution domain, and
\(\Gamma\in\mathfrak X^1(D)\).
Then \(\Gamma\in\operatorname{SODE}^1(D)\) if and only if, for every
chart \(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\) with
\(D_{\mathcal U}\neq\varnothing\), there is a unique
\(a_\varphi\in C^1(\widehat D_\varphi,\R^n)\) such that
\[
\forall z\in D_{\mathcal U},\qquad
 d\widehat\varphi_z[\Gamma(z)]
 =\bigl(1,(u,a_\varphi(\widehat z))\bigr),
 \qquad \widehat z:=\widehat\varphi(z)=(t,(x,u)).
\]
\end{proposition}
\begin{proof}
Suppose \(\Gamma\in\operatorname{SODE}^1(D)\).
Fix a chart \(\varphi\) as in the statement and
\(z=(t,(q,v_q))\in D_{\mathcal U}\). Write
\(d\widehat\varphi_z[\Gamma(z)]=(b,(c,a))\).
The defining conditions and the chain rule give
\[
b=d(\tau_D)_z[\Gamma(z)]=1,\qquad
c=d\varphi_q[T_z\pi_D(\Gamma(z))]=d\varphi_q(v_q)=u.
\]
The remaining components determine exactly the \(C^1\) map
\(a_\varphi\).
Conversely, the displayed coordinate form gives
\[
d(\tau_D)_z[\Gamma(z)]=1,\qquad
d\varphi_q[T_z\pi_D(\Gamma(z))]=d\varphi_q(v_q).
\]
The canonical map \(\iota_t:\R\to T_t\R\) sends \(1\) to
\(\mathbf 1_t\), and \(d\varphi_q\) is invertible. Hence
\(T_z\tau_D[\Gamma(z)]=\mathbf 1_t\) and
\(T_z\pi_D[\Gamma(z)]=v_q\). Charts cover \(Q\), so these
identities hold throughout \(D\).
\end{proof}
\end{statementproof}

\begin{remark}
The coordinate form \((1,(u,a_\varphi))\) is the usual
\emph{time-dependent semispray} form. Bucataru and Constantinescu
\cite[Section~2.1]{bucataruconstantinescu2010} use a first jet bundle;
for the product bundle \(\R\times Q\to\R\), it identifies with
\(\R\times TQ\). Their coefficients \(-2G^i\) are our
\(a_\varphi^i\). We use the same second-order condition on an open
domain and require only \(C^1\) regularity.
\end{remark}

\subsection{Configuration motions}

\begin{definition}[Configuration motion]
\label{def:motion}
Let \(Q\) be a configuration manifold and \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\).
Let \(I\subseteq\R\) be a nonempty open interval.
The \emph{configuration motions of \(\mathscr E\) relative to \(Q\)
on \(I\)} form
\[
\operatorname{Mot}_{\mathscr E,Q}(I):=
\{\gamma\in\operatorname{Adm}_D(I):
\ell_\gamma\in\operatorname{Mot}_{\mathscr E}(I)\}.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Configuration--evolution motion correspondence]
\label{prop:mechanical-evolution-motion}
Let \(Q\) be a configuration manifold and \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\).
For every nonempty open interval \(I\subseteq\R\), the time--state lift
is a bijection
\[
\operatorname{Mot}_{\mathscr E,Q}(I)
\longrightarrow\operatorname{Mot}_{\mathscr E}(I),
\qquad \gamma\longmapsto\ell_\gamma.
\]
Its inverse sends \(\eta\) to \(\pi_D\circ\eta\).
\end{proposition}
\begin{proof}
A configuration motion satisfies the normalized state equation by
definition, and its configuration projection recovers the history.
Conversely, let \(\eta\) be an evolution motion of
\(\mathscr E\), and put \(\gamma:=\pi_D\circ\eta\).
The second-order condition and the chain rule identify
\(\dot\gamma(t)\) with the velocity recorded by \(\eta(t)\).
That recorded velocity has \(C^1\) coordinate components, since
\(\eta\) is \(C^1\); hence \(\gamma\) is \(C^2\).
Time normalization then gives \(\ell_\gamma=\eta\).
Thus \(\gamma\) is an admissible configuration motion, and the two
constructions are inverse.
\end{proof}
\end{statementproof}

\begin{remark}
The framework uses one definition of evolution model.
For configuration questions, the manifold
\(Q\), the identification \(S=TQ\), and the second-order condition
are additional data and hypotheses. They determine the projection
\(\pi_D\) and allow an evolution motion to be recovered from a
configuration history. The notation \(\operatorname{Mot}_{\mathscr E,Q}(I)\)
retains this choice of configuration space.
\end{remark}

\begin{statementproof}
\begin{proposition}[Equation of motion (coordinate form)]
\label{prop:coordinate-motion}
Let \(Q\) be a configuration manifold and \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\).
Let \(I\subseteq\R\) be a nonempty open interval,
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^{\dim Q}\) a chart of \(Q\),
and \(\gamma\in\operatorname{Adm}_D(I)\) with
\(\gamma(I)\subseteq\mathcal U\). Let
\(a_\varphi\in C^1(\widehat D_\varphi,\R^{\dim Q})\) be the
coordinate acceleration of \(\Gamma\) characterized by
Proposition~\ref{prop:coordinate-law}, and put
\(\xi:=\varphi\circ \gamma\). Then
\[
\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)
\quad\Longleftrightarrow\quad
\forall t\in I,\quad
\ddot \xi(t)=a_\varphi\bigl((t,(\xi(t),\dot \xi(t)))\bigr).
\]
\end{proposition}
\begin{proof}
In the induced state chart \(\widehat\varphi\), the tangent vectors
\(\dot\ell_\gamma(t)\) and \(\Gamma(\ell_\gamma(t))\) have respective
coordinate components
\[
\begin{aligned}
d\widehat\varphi_{\ell_\gamma(t)}[\dot\ell_\gamma(t)]
 &=\bigl(1,(\dot\xi(t),\ddot\xi(t))\bigr),\\
d\widehat\varphi_{\ell_\gamma(t)}[\Gamma(\ell_\gamma(t))]
 &=\bigl(1,(\dot\xi(t),a_\varphi\bigl((t,(\xi(t),\dot\xi(t)))\bigr))\bigr).
\end{aligned}
\]
The first expression is the derivative of
\(\widehat\varphi(\ell_\gamma(t))=(t,(\xi(t),\dot\xi(t)))\);
the second follows from Proposition~\ref{prop:coordinate-law}.
Their time and configuration components agree. Equality of their velocity
components is exactly the displayed second-order equation in the statement.
Since a chart identifies tangent vectors uniquely, this condition for all
\(t\in I\) is equivalent to the motion equation.
\end{proof}
\end{statementproof}

\begin{remark}
The equation in Proposition~\ref{prop:coordinate-motion} is the usual second-order ODE.
The geometric formulation adds the requirement that different charts
describe the same evolution. A nonlinear change of position coordinates
also changes the acceleration by a term involving velocity
(Proposition~\ref{prop:chart-change}). Thus unequal coordinate
accelerations need not describe different physical motions.
\end{remark}

\begin{example}[Coordinate covariance: one motion in two coordinates]
\phantomsection\label{atlas:2.ex1}
On \(Q=\R\) and \(D=\R\times TQ\), use the global charts
\(\varphi(q)=q\) and \(\psi(q)=e^q\), with images \(\R\) and
\((0,\infty)\), respectively.
For a nonempty open interval \(I\subseteq\R\) and a configuration
history \(\gamma:I\to Q\), put \(\xi:=\varphi\circ\gamma\) and
\(\zeta:=\psi\circ\gamma=e^\xi\). Then
\[
\dot\zeta=\zeta\dot\xi,\qquad
\ddot\zeta=\zeta(\dot\xi)^2+\zeta\ddot\xi.
\]
The law \(\ddot\xi=0\) therefore becomes
\(\ddot\zeta=(\dot\zeta)^2/\zeta\).
The history \(\gamma(t)=t\) on \(\R\) has
\(\xi(t)=t\) and \(\zeta(t)=e^t\),
giving \emph{one motion in two coordinates}. The different coordinate
accelerations describe the same history.
\end{example}

\subsection{Evolution realizations}

\begin{definition}[Evolution realization]
\label{def:evolution-realization}
Let \(S\) be a state manifold, \(D\subseteq\R\times S\) an evolution
domain, and \(\mathscr E=(S,D,\Gamma)\) an evolution model.
For each nonempty open interval \(I\subseteq\R\), let \(M_I\) be a set
and let \(\ell_I:M_I\to C^1(I,D)\) be injective, with
\(\tau_D(\ell_I(h)(t))=t\) for all \(h\in M_I\) and \(t\in I\).
Put \(M:=(M_I)_I\) and \(\ell:=(\ell_I)_I\).
The model \(\mathscr E\) is an \emph{evolution realization of \(M\)
through \(\ell\)}, written \(\mathscr E\realizes_{\ell}M\), if and only if
\[
\forall I\subseteq\R\text{ nonempty open interval},\qquad
\ell_I(M_I)=\operatorname{Mot}_{\mathscr E}(I).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Evolution realization: exact motion correspondence]
\label{prop:realization-correspondence}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model.
For each nonempty open interval \(I\subseteq\R\), let \(M_I\) be a set
and \(\ell_I:M_I\to C^1(I,D)\) an injective map satisfying
\[
\forall h\in M_I\ \forall t\in I,\qquad
\tau_D(\ell_I(h)(t))=t.
\]
Put \(M:=(M_I)_I\) and \(\ell:=(\ell_I)_I\).
Then \(\mathscr E\realizes_\ell M\) if and only if, for every nonempty
open interval \(I\subseteq\R\), the corestriction
\[
\ell_I:M_I\longrightarrow\operatorname{Mot}_{\mathscr E}(I)
\]
is a well-defined bijection.
\end{proposition}
\begin{proof}
For every \(I\), the equality
\(\ell_I(M_I)=\operatorname{Mot}_{\mathscr E}(I)\) states that
\(\ell_I\) takes values in the displayed codomain and is surjective
onto it. Injectivity is assumed.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Evolution realization: motion criterion]
\label{cor:realization-motion-criterion}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model.
For each nonempty open interval \(J\subseteq\R\), let \(M_J\) be a set
and \(\ell_J:M_J\to C^1(J,D)\) an injective map satisfying
\(\tau_D(\ell_J(h)(t))=t\) for \(h\in M_J\), \(t\in J\).
Assume \(\mathscr E\realizes_\ell M\), where
\(M:=(M_J)_J\) and \(\ell:=(\ell_J)_J\).
Let \(I\subseteq\R\) be a nonempty open interval,
\(H_I\supseteq M_I\) a set, and
\(\widetilde\ell_I:H_I\to C^1(I,D)\) an injective map with
\(\widetilde\ell_I|_{M_I}=\ell_I\). Then
\[
\forall h\in H_I,\qquad
h\in M_I\quad\Longleftrightarrow\quad
\widetilde\ell_I(h)\in\operatorname{Mot}_{\mathscr E}(I).
\]
\end{proposition}
\begin{proof}
The forward implication follows from
\(\widetilde\ell_I(M_I)=\ell_I(M_I)=\operatorname{Mot}_{\mathscr E}(I)\).
For the reverse implication, choose \(m\in M_I\) with
\(\ell_I(m)=\widetilde\ell_I(h)\). Then
\(\widetilde\ell_I(m)=\widetilde\ell_I(h)\), so injectivity gives \(m=h\).
\end{proof}
\end{statementproof}

\begin{remark}
Realization compares native motions with evolution motions through
the prescribed lift. Every native motion must satisfy the evolution
equation, and every evolution motion must be the prescribed lift of a native motion.
An arbitrary bijection between the two sets does not establish this
correspondence.
\end{remark}

\begin{statementproof}
\begin{proposition}[All local motions determine the law]
\label{prop:motion-family}
Let \(\mathscr E_i=(S,D,\Gamma_i)\), \(i=1,2\), be evolution models
on the same state manifold and evolution domain. Then
\[
\Gamma_1=\Gamma_2
\quad\Longleftrightarrow\quad
\forall I\subseteq\R\text{ nonempty open interval},\quad
\operatorname{Mot}_{\mathscr E_1}(I)=\operatorname{Mot}_{\mathscr E_2}(I).
\]
\end{proposition}
\begin{proof}
Equality of fields gives equality of the defining motion equations.
Conversely, fix \(z=(t_0,s_0)\in D\). By local existence and the clock identity,
there is an evolution motion
\(\eta\) of \(\mathscr E_1\) through \(z\).
By hypothesis it is also a motion of \(\mathscr E_2\). Thus
\(\Gamma_1(z)=\dot\eta(t_0)=\Gamma_2(z)\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Evolution realization: uniqueness of the field]
\label{prop:realization-unique}
Let \(\mathscr E_i=(S,D,\Gamma_i)\), \(i=1,2\), be evolution models.
For each nonempty open interval \(I\subseteq\R\), let \(M_I\) be a set
and \(\ell_I:M_I\to C^1(I,D)\) an injective map satisfying
\(\tau_D(\ell_I(h)(t))=t\) for \(h\in M_I\), \(t\in I\).
Put \(M:=(M_I)_I\) and \(\ell:=(\ell_I)_I\). Then
\[
\mathscr E_1\realizes_\ell M\ \land\ \mathscr E_2\realizes_\ell M
\quad\Longrightarrow\quad \Gamma_1=\Gamma_2.
\]
\end{proposition}
\begin{proof}
For every interval, Proposition~\ref{prop:realization-correspondence}
identifies both evolution-motion families with the same lifted native
family. Proposition~\ref{prop:motion-family} gives equality of fields.
\end{proof}
\end{statementproof}

\section{Initial States and Determinism}
\label{sec:determinism}

\subsection{Initial data and maximal motion}

\begin{definition}[Initial state of a motion]
\label{def:initial-state}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(I\subseteq\R\) a nonempty open interval,
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\), and
\(z_0=(t_0,s_0)\in D\).
The state \(z_0\) is called an \emph{initial state of \(\eta\)}
if and only if
\[
t_0\in I,\qquad \eta(t_0)=z_0.
\]
\end{definition}

\begin{definition}[Maximal motion]
\label{def:maximal}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(I\subseteq\R\) a nonempty open interval, and
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\).
The motion \(\eta\) is \emph{maximal for \(\mathscr E\)} if and only if
\[
\begin{gathered}
\forall J\supseteq I\text{ nonempty open interval},\quad
\forall\widetilde\eta\in\operatorname{Mot}_{\mathscr E}(J),\\
\widetilde\eta|_I=\eta\quad\Longrightarrow\quad J=I.
\end{gathered}
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Local determinism: unique maximal motion]
\label{thm:local}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model.
For every \(z_0=(t_0,s_0)\in D\), there is a
\emph{unique maximal motion}
\(\eta_{z_0}\in\operatorname{Mot}_{\mathscr E}(I_{z_0})\)
having initial state \(z_0\), where \(I_{z_0}\subseteq\R\)
is a nonempty open interval containing \(t_0\).
For every nonempty open interval \(I\subseteq\R\) and every
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\)
having initial state \(z_0\),
\[
 I\subseteq I_{z_0},\qquad \eta=\eta_{z_0}|_I.
\]
\end{theorem}
\begin{proof}
Local existence and the clock identity
(Proposition~\ref{prop:evolution-clock}) give a normalized motion
through \(z_0\) by shifting an integral curve's parameter.
Take the union \(I_{z_0}\) of the domains of all motions
through \(z_0\). This family is nonempty.
Every domain contains \(t_0\), so its union is an open interval.
For two motions through \(z_0\), the set of times in their common
interval where they agree is nonempty, closed by continuity and the
Hausdorff property, and open by local uniqueness. Connectedness of
the interval makes it the entire overlap.
They therefore define a single curve \(\eta_{z_0}\) on the union.
The curve is locally one of these \(C^1\) motions, hence is a motion.
It extends every motion through \(z_0\). Any extension also belongs
to the defining family, so cannot enlarge the union. This proves
maximality and uniqueness.
This is the maximal-extension construction of
\cite[Theorem~2.13]{teschl2012ode}.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:maximal-motion-hypotheses}
The theorem uses only local existence, local uniqueness, and the
clock condition. No configuration interpretation or regularity of the
field is required beyond those assumptions.
\end{remark}

\begin{definition}[Initial state of a configuration motion]
\label{def:configuration-initial-state}
Let \(Q\) be a configuration manifold, \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\),
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)\).
A state \(z_0=(t_0,(q_0,v_{q_0}))\in D\) is an
\emph{initial state of \(\gamma\)} if and only if
\[
t_0\in I,\qquad \gamma(t_0)=q_0,\qquad
\dot\gamma(t_0)=v_{q_0}.
\]
\end{definition}

\begin{definition}[Maximal configuration motion]
\label{def:maximal-configuration-motion}
Let \(Q\) be a configuration manifold, \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\),
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)\).
The configuration motion \(\gamma\) is \emph{maximal for
\(\mathscr E\) relative to \(Q\)} if and only if its time--state
lift \(\ell_\gamma\) is maximal for \(\mathscr E\).
\end{definition}

\begin{statementproof}
\begin{theorem}[Unique maximal configuration motion]
\label{cor:maximal-configuration-motion}
\label{rem:maximal-configuration-motion}
Let \(Q\) be a configuration manifold and \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\).
For every \(z_0=(t_0,(q_0,v_{q_0}))\in D\), there is a unique maximal
configuration motion
\(\gamma_{z_0}\in\operatorname{Mot}_{\mathscr E,Q}(I_{z_0})\)
having initial state \(z_0\), where \(I_{z_0}\subseteq\R\) is a
nonempty open interval containing \(t_0\). For every nonempty open
interval \(I\subseteq\R\) and \(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)\)
having initial state \(z_0\),
\[
I\subseteq I_{z_0},\qquad \gamma=\gamma_{z_0}|_I.
\]
\end{theorem}
\begin{proof}
Let \(\eta_{z_0}\) be the unique maximal evolution motion from
Theorem~\ref{thm:local}. Proposition~\ref{prop:mechanical-evolution-motion}
gives \(\gamma_{z_0}:=\pi_D\circ\eta_{z_0}\) and
\(\ell_{\gamma_{z_0}}=\eta_{z_0}\).
Thus \(\gamma_{z_0}\) has the stated initial state and is maximal.
The lift and its inverse commute with restriction. Every configuration
motion through \(z_0\) is therefore a restriction of this one, and any other
maximal configuration motion through \(z_0\) must coincide with it.
\end{proof}
\end{statementproof}

\begin{remark}
Uniqueness concerns exact initial data. The model definition alone
does not imply continuous dependence on those data.
Under suitable regularity, continuous dependence controls
perturbations over suitable finite intervals
\cite[Section~2.4]{teschl2012ode}; it does not ensure uniformly
accurate long-term prediction. Nor does uniqueness imply stability,
integrability, or invariance under reversal of a motion's time
orientation. These are separate properties, not additional conclusions
of Theorem~\ref{thm:local}. For the broader distinction between a
specified initial-value problem and determinism in physics, see
\cite[Sections~2.1 and~3.1]{earman2007}.
\end{remark}

\subsection{Regularity and uniqueness}

\begin{statementproof}
\begin{proposition}[Norton's dome (scalar extension): nonunique solutions]
\label{prop:norton}
Let \(I\subseteq\R\) be an open interval with \(0\in I\).
The \emph{scalar initial-value problem}
\[
\ddot r(t)=\sqrt{|r(t)|}\quad(t\in I),\qquad
r(0)=\dot r(0)=0
\]
has at least two distinct solutions \(r\in C^2(I,\R)\).
\end{proposition}
\begin{proof}
For each \(T\geq0\), define \(r_T:\R\to\R\) by
\[
r_T(t):=
\begin{cases}
0,&t\leq T,\\[2pt]
(t-T)^4/144,&t>T.
\end{cases}
\]
For \(t>T\), \(\ddot r_T(t)=(t-T)^2/12=\sqrt{r_T(t)}\).
For \(t<T\), both sides vanish. The value and first two derivatives
match at \(T\), where the equation also holds. Thus \(r_T\in C^2(\R,\R)\)
and \(r_T(0)=\dot r_T(0)=0\).
The restrictions \(r_0|_I\) and \(r_1|_I\) solve the initial-value problem.
Since \(I\) is open and contains \(0\), it meets \((0,1)\), where
\[
r_0(t)=t^4/144>0=r_1(t).
\]
These restrictions are therefore distinct.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:norton-evolution-failure}
The clock-normalized state equation associated with
Proposition~\ref{prop:norton} has two solution lifts through the same
initial state that disagree on every neighborhood of time zero.
It therefore fails local uniqueness and cannot define an evolution model.
Failure of local Lipschitz continuity alone would not establish this
conclusion; the two solutions do.
\end{remark}

\begin{remark}
\phantomsection\label{rem:norton-physical-idealization}
Norton's dome is an ideal surface shaped so that a frictionless point
particle under gravity satisfies the normalized radial equation
\(\ddot r=\sqrt r\) near its apex,
where \(r\geq0\) measures distance along the surface
\cite[Section~3]{norton2003causation}\cite[Section~2.1]{norton2008dome}.
The scalar extension to \(\R\) agrees with that equation for
nonnegative solutions and avoids a boundary; it does not describe
an entire physical dome. The dome's curvature diverges at its apex
\cite[Section~3.3, p.~794]{norton2008dome}, so its surface there
also fails the smooth embedded-constraint hypothesis of
Section~\ref{sec:holonomic}. These exclusions do not settle the
physical admissibility of the idealization.
\end{remark}

\begin{example}[Unique evolution without local Lipschitz continuity]
\phantomsection\label{atlas:3.ex1}
\label{ex:non-lipschitz-unique}
Let \(S=\R^2\), \(D=\R\times S\), and use Cartesian tangent
components to define
\[
\Gamma\bigl((t,(x,y))\bigr):=(1,(0,\sqrt{|x|})).
\]
For every initial state, its unique clock-normalized solution
through \((t_0,(x_0,y_0))\), restricted to any interval containing
\(t_0\), is
\[
\eta(t)=\bigl(t,(x_0,y_0+(t-t_0)\sqrt{|x_0|})\bigr).
\]
Indeed, the first state equation forces \(x\) to be constant, and
the second then has constant right-hand side. The formula is defined
for all \(t\in\R\), so the field has local existence and local
uniqueness and \((S,D,\Gamma)\) is an evolution model.
Nevertheless, its coordinate field is not locally Lipschitz
at any \((t_0,(0,y_0))\in D\), since the quotient along the
\(x\)-direction is
\(1/\sqrt{|x|}\), which is unbounded as \(x\to0\).
\end{example}

\begin{example}[Discontinuous field with unique classical motions]
\phantomsection\label{atlas:3.ex2}
\label{ex:discontinuous-deterministic}
Let \(S=\R^2\), \(D=\R\times S\), and define, in Cartesian
tangent components,
\[
a:\R\to\R,\qquad
a(x):=\begin{cases}0,&x=0,\\1,&x\ne0,\end{cases}
\qquad
\Gamma\bigl((t,(x,y))\bigr):=(1,(0,a(x))).
\]
For each \((t_0,(x_0,y_0))\), the unique clock-normalized solution through that state is
\[
\eta(t)=\bigl(t,(x_0,y_0+(t-t_0)a(x_0))\bigr),\qquad t\in\R,
\]
or its restriction to any interval containing \(t_0\).
Indeed, the first state coordinate is constant and the second has
the constant derivative \(a(x_0)\). These solutions are smooth;
therefore \((S,D,\Gamma)\) is an evolution model although
\(\Gamma\) is discontinuous at every state with \(x=0\).
\end{example}

\begin{example}[Failure of continuous dependence]
\phantomsection\label{atlas:3.ex3}
\label{ex:discontinuous-dependence}
Let \(\mathscr E=(\R^2,\R\times\R^2,\Gamma)\) be the model in the
\hyperref[ex:discontinuous-deterministic]{discontinuous-field example}.
For \(n\in\mathbb N_{>0}\), put
\[
z_n:=(0,(1/n,0)),\qquad z_*:=(0,(0,0)).
\]
Its maximal motions satisfy
\[
\begin{aligned}
z_n&\longrightarrow z_*,\\
\eta_{z_n}(1)&=(1,(1/n,1))\longrightarrow(1,(0,1)),\\
\eta_{z_*}(1)&=(1,(0,0))\ne(1,(0,1)).
\end{aligned}
\]
Thus evaluation of a motion at time \(1\) is discontinuous at the
initial state \(z_*\).
\end{example}

\subsection{Completeness and finite-time blow-up}

\begin{definition}[Completeness]
\label{def:completeness}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model. For \(z_0\in D\),
let \(I_{z_0}\) be the domain of its unique maximal motion from
Theorem~\ref{thm:local}. The model \(\mathscr E\) is \emph{complete}
if and only if
\[
\forall z_0\in D,\qquad I_{z_0}=\R.
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:completeness-meaning}
Completeness concerns every initial state and both time directions.
For a second-order field, the lift correspondence makes it equivalent
to existence of every maximal configuration motion on all of \(\R\).
Global existence does not follow from the evolution-model definition.
\end{remark}

\begin{remark}
\phantomsection\label{rem:finite-maximal-time}
A finite maximal time may reflect a collision excluded from \(D\),
unbounded behavior, or merely the end of the selected time domain.
Under uniform local existence, Proposition~\ref{prop:continuation}
gives the relevant test: a finite endpoint is impossible while the
evolution state remains in a compact subset of \(D\).
\end{remark}

\begin{remark}
\phantomsection\label{rem:newtonian-noncollision-incompleteness}
Xia's Newtonian five-body construction in three dimensions has a
finite-time singularity without a limiting collision configuration
\cite[Introduction]{xia1992noncollision}. Thus smooth gravitational
dynamics can be locally unique without being complete. The elementary
example below isolates this distinction without the celestial-mechanical
construction.
\end{remark}

\begin{example}[Finite-time blow-up: smooth incomplete dynamics]
\phantomsection\label{atlas:3.ex4}
Let \(Q=\R\), \(D=\mathcal E_Q\), and define the smooth second-order
field in Cartesian tangent components by
\[
\Gamma\bigl((t,(q,v_q))\bigr):=(1,(v_q,2q^3)).
\]
The tuple \(\mathscr E=(TQ,D,\Gamma)\) is an evolution model by
Theorem~\ref{thm:evolution-local}. Its configuration equation is
\(\ddot\gamma=2\gamma^3\), and the initial state \((0,(1,1))\)
has the configuration motion
\[
\gamma(t)=\frac{1}{1-t},\qquad t\in(-\infty,1).
\]
Differentiation verifies the equation and initial data. Moreover,
\[
\lim_{t\to1^-}\gamma(t)=+\infty.
\]
Thus no continuous extension through \(t=1\) exists. Its time--state
lift is maximal, with \(I_{(0,(1,1))}=(-\infty,1)\ne\R\).
\end{example}

\Needspace{16\baselineskip}
\section{Newtonian Mechanics}
\label{sec:forces}

\subsection{Mass metrics and reference connections}

\begin{definition}[Mass metric]
\label{def:mass-metric}
Let \(Q\) be a configuration manifold.
A \emph{mass metric on \(Q\)} is a smooth Riemannian metric on \(Q\).
\end{definition}

\begin{remark}
The mass metric measures velocity with the system's inertial weights.
For a Cartesian particle, its quadratic form is the squared speed
multiplied by mass; for several particles these contributions add
(\hyperref[ex:particles]{particle model}). Half of this quantity
is kinetic energy. The metric plays the same role on other configuration
spaces. Lewis constructs such kinetic metrics from rigid-body mass data
\cite[Sections~5.4 and~7.5]{lewis2017foundations}.
Here a positive-definite, time-independent metric is supplied as data.
Its dependence on configuration can encode geometry even when all
particle masses are constant. Time-dependent or degenerate kinetic
forms, and kinetic energies not quadratic in velocity, require a
different model.
\end{remark}

\begin{notation}[Metric maps]
\phantomsection\label{prereq:metric-operations}
For a Riemannian metric \(g\) on a smooth manifold \(Q\), write
\[
g_q^\flat:T_qQ\to T_q^*Q,\qquad
 g_q^\flat(v_q):=g_q(v_q,\cdot),\qquad
 g_q^\sharp:=(g_q^\flat)^{-1}.
\]
Its Levi--Civita connection is denoted by \(\nabla^g\)
\cite[Chapter~5]{lee2018riemannian}.
\end{notation}

\begin{definition}[Reference connection]
\label{def:connection}
For a configuration manifold \(Q\), a smooth torsion-free affine
connection \(\nabla\) on \(TQ\) is called a
\emph{reference connection on \(Q\)}
\cite[Chapters~4 and~5]{lee2018riemannian}.
\end{definition}

\begin{notation}[Covariant differentiation along curves]
\phantomsection\label{sec:connection-operations}\label{sec:euclidean-notation}
Let \(Q\) be a smooth manifold and \(\nabla\) a smooth affine
connection on \(Q\).
For a chart \(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\), write
\(\partial_{x^i}|_q:=(d\varphi_q)^{-1}(e_i)\), with
\(e_1,\ldots,e_n\) the standard basis, and define its coefficients by
\[
\nabla_{\partial_{x^i}}\partial_{x^j}|_q
 =\sum_k C^k_{ij}(\varphi(q))\partial_{x^k}|_q.
\]
For \(\beta\in C^1(I,Q)\), a \(C^1\) field \(W\) along \(\beta\)
is a family \(W(t)\in T_{\beta(t)}Q\) whose associated map
\(t\mapsto(\beta(t),W(t))\) is \(C^1\).
Write \(\mathcal D^\nabla_\beta W:=\nabla_{\dot\beta}W\) for its
covariant derivative along \(\beta\)
\cite[Chapter~4]{lee2018riemannian}.
\end{notation}

\begin{definition}[Covariant acceleration of a history]
\label{def:covariant-acceleration}
Let \(Q\) be a configuration manifold, \(\nabla\) a reference
connection on \(Q\), \(I\subseteq\R\) a nonempty open interval,
and \(\gamma\in C^2(I,Q)\).
The \emph{covariant acceleration of \(\gamma\) relative to \(\nabla\)} is
\[
A_{\nabla,\gamma}(t):=(\mathcal D^\nabla_\gamma\dot\gamma)(t)
\in T_{\gamma(t)}Q,\qquad t\in I,
\]
where \(\mathcal D^\nabla_\gamma\) is the covariant derivative along
\(\gamma\).
\end{definition}

\begin{remark}
Velocities at different configurations belong to different tangent
spaces. A connection provides a rule for comparing them along a history.
Covariant acceleration measures the resulting change in velocity;
zero covariant acceleration specifies the reference free motion.
The choice of this rule is part of the mechanical description, rather
than something supplied by \(Q\) alone. A connection on a configuration
manifold is not itself an inertial observer in physical space: it may
describe the reference motion of an entire constrained system.
The usual Riemannian formulation
uses the Levi--Civita connection \(\nabla^g\) of the mass metric
\cite[Section~2.1]{munozlecanda2021}.
We keep \(\nabla\) independent of \(g\) so that the role of metric
compatibility can be stated explicitly in Section~\ref{sec:energy}.
\end{remark}

\begin{statementproof}
\begin{proposition}[Coordinate acceleration relative to a connection]
\label{prop:history-acceleration}
Let \(Q\) be a configuration manifold, \(\nabla\) a reference
connection on \(Q\), \(I\subseteq\R\) a nonempty open interval,
and \(\gamma\in C^2(I,Q)\). Let
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^{\dim Q}\) be a chart
with \(\gamma(I)\subseteq\mathcal U\), and let \(C^k_{ij}\) be the
connection coefficients in that chart. Put \(\xi:=\varphi\circ\gamma\).
Then
\[
\bigl(d\varphi_{\gamma(t)}[A_{\nabla,\gamma}(t)]\bigr)^k
 =\ddot\xi^k(t)+\sum_{i,j}C^k_{ij}(\xi(t))\dot\xi^i(t)\dot\xi^j(t),
\qquad t\in I,\quad k=1,\ldots,\dim Q.
\]
\end{proposition}
\begin{proof}
Expand \(\dot\gamma=\sum_i\dot\xi^i\partial_{x^i}|_\gamma\)
and use the connection product rule in
\(A_{\nabla,\gamma}=\mathcal D^\nabla_\gamma\dot\gamma\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Continuity of covariant acceleration]
\label{cor:history-acceleration-continuity}
Let \(Q\) be a configuration manifold, \(\nabla\) a reference
connection on \(Q\), \(I\subseteq\R\) a nonempty open interval,
and \(\gamma\in C^2(I,Q)\). Then
\[
\bigl[t\mapsto(\gamma(t),A_{\nabla,\gamma}(t))\bigr]
\in C^0(I,TQ).
\]
\end{proposition}
\begin{proof}
In each chart, Proposition~\ref{prop:history-acceleration} expresses
the components through the continuous functions
\(\xi,\dot\xi,\ddot\xi\) and the smooth coefficients \(C^k_{ij}\).
\end{proof}
\end{statementproof}

\subsection{Force laws and force histories}

\begin{definition}[Generalized force law]
\label{def:force}
Let \(Q\) be a configuration manifold and
\(D\subseteq\mathcal E_Q\) an evolution domain.
The \emph{generalized force laws on \(D\)} form
\[
\operatorname{Force}^1(D):=
\left\{(F(z))_{z\in D}:
\begin{array}{l}
F(z)\in T_{\pi_D(z)}^*Q\quad(z\in D),\\
\bigl[z\mapsto(\pi_D(z),F(z))\bigr]\in C^1(D,T^*Q)
\end{array}
\right\}.
\]
\end{definition}

\begin{remark}
At \(z=(t,(q,v_q))\in D\), the value \(F(z)[w_q]\) describes the virtual
work on a displacement \(w_q\in T_qQ\); linearity in \(w_q\) gives
the covector type. Evaluation on \(v_q\) gives power. Lewis develops
this pairing and uses time- and velocity-dependent force covectors
\cite[Sections~6.4--6.5 and~8.3]{lewis2017foundations}.
A Euclidean inner product represents a force covector by the familiar
force vector. The mass metric gives a different conversion:
\(g_q^\sharp F(z)\) is the acceleration prescribed relative to
\(\nabla\) by Proposition~\ref{prop:force-motion}.
\end{remark}

\begin{remark}
As a family on \(D\), \(F\) takes only time, configuration, and velocity
as state arguments. An equation containing acceleration on both sides
can still be second-order: the relevant question is whether it can
be resolved into one \(C^1\) acceleration map on the chosen domain.
If the relation instead leaves several accelerations or only a
constraint, it does not yet specify such a law. A genuinely
higher-order equation or a dependence on unresolved history requires
additional data or a justified reduction.
Classical electromagnetic self-force expansions contain higher
derivatives \cite[Section~28--4]{feynman1964lectures}; treating them requires
additional analysis, not a universal prohibition on their occurrence.
\end{remark}

\begin{definition}[Force history]
\label{def:force-history}
Let \(Q\) be a configuration manifold, \(I\subseteq\R\) a nonempty
open interval, \(\gamma\in C^2(I,Q)\), and \(G=(G(t))_{t\in I}\) a family
with \(G(t)\in T_{\gamma(t)}^*Q\).
The family \(G\) is called a \emph{force history along \(\gamma\)}
if and only if
\[
\bigl[t\mapsto(\gamma(t),G(t))\bigr]\in C^0(I,T^*Q).
\]
\end{definition}

\subsection{Newtonian formulation}

\begin{definition}[Newtonian principle: Newton's second law (covariant form)]
\label{def:newtonian-principle}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an
evolution domain, \(g\) a mass metric on \(Q\), \(\nabla\) a reference
connection on \(Q\), \(F\in\operatorname{Force}^1(D)\), and
\(I\subseteq\R\) a nonempty open interval.
An admissible history \(\gamma\in\operatorname{Adm}_D(I)\) satisfies
the \emph{Newtonian principle for \((g,\nabla,F)\)} if and only if
\[
\forall t\in I,\qquad
 g_{\gamma(t)}^\flat[A_{\nabla,\gamma}(t)]=F(\ell_\gamma(t)).
\]
\end{definition}

\begin{definition}[Newtonian model]
\label{def:force-presentation}
A \emph{Newtonian model} is a tuple \(\mathcal M_F=(Q,D,g,\nabla,F)\)
with
\[
\begin{aligned}
&Q\text{ a configuration manifold},\\
&D\subseteq\mathcal E_Q\text{ an evolution domain},\\
&g\text{ a mass metric on }Q,\\
&\nabla\text{ a reference connection on }Q,\\
&F\in\operatorname{Force}^1(D).
\end{aligned}
\]
Its principle is the Newtonian principle.
\end{definition}

\begin{remark}
\phantomsection\label{rem:newtonian-name-scope}
The name ``Newtonian'' refers to the covariant force--acceleration
equation. The definition supplies no preferred Cartesian inertial
frame and imposes no action--reaction condition.
\end{remark}

\begin{remark}
\phantomsection\label{rem:newtonian-supplied-data}
The entries \(g,\nabla,F\) are supplied data. The definition does not
measure them or derive an interaction law from observed acceleration.
Theorem~\ref{thm:force-correspondence} will show that these entries
determine a unique evolution law. Whether the supplied force describes
the intended interaction is a separate physical question \cite{simon1954}.
Hamel separates the determination of forces from the force--acceleration
relation \cite[Section~II.a, axioms~I.e--I.f]{hamel1927};
Feynman emphasizes the need for independent information about forces
\cite[Section~12--1]{feynman1963force}. Wilczek's discussion of the
information needed to use \(F=ma\) emphasizes this same need to
specify more than the force--acceleration relation \cite{wilczek2004}.
\end{remark}

\begin{definition}[Newtonian motion]
\label{def:newtonian-motion}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model and
\(I\subseteq\R\) a nonempty open interval.
The \emph{Newtonian motions of \(\mathcal M_F\) on \(I\)} form
\[
\operatorname{Mot}_{\mathcal M_F}(I):=
\left\{\gamma\in\operatorname{Adm}_D(I):
\forall t\in I,\quad
 g_{\gamma(t)}^\flat[A_{\nabla,\gamma}(t)]=F(\ell_\gamma(t))
\right\}.
\]
\end{definition}

\begin{remark}
The Newtonian principle selects motions from admissible histories;
it is not asserted for every admissible history. Adopting this
principle for a physical system is a physical hypothesis.
The realization theorem establishes its mathematical representation.
\end{remark}

\begin{notation}[Newtonian realization]
\phantomsection\label{not:newtonian-realization}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model and
\(\mathscr E=(TQ,D,\Gamma)\) an evolution model.
For every nonempty open interval \(I\subseteq\R\), put
\[
\ell_I:\operatorname{Mot}_{\mathcal M_F}(I)\to C^1(I,D),\qquad
\ell_I(\gamma):=\ell_\gamma.
\]
Write
\[
\mathscr E\realizes\mathcal M_F
\quad\Longleftrightarrow\quad
\mathscr E\realizes_{\ell}(\operatorname{Mot}_{\mathcal M_F}(I))_I,
\qquad \ell:=(\ell_I)_I.
\]
\end{notation}

\subsection{Force--dynamics correspondence}

\begin{statementproof}
\begin{definition}[Covariant acceleration of a second-order field]
\label{def:law-acceleration}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(\nabla\) a reference connection on \(Q\), and
\(\Gamma\in\operatorname{SODE}^1(D)\). Put
\(\mathscr E:=(TQ,D,\Gamma)\). For \(z\in D\), let
\(\gamma_z\in\operatorname{Mot}_{\mathscr E,Q}(I_z)\) be its unique
maximal configuration motion with initial state \(z\).
The \emph{covariant acceleration of the second-order field \(\Gamma\)
relative to \(\nabla\)} is
\[
A_\nabla^\Gamma(z):=A_{\nabla,\gamma_z}(\tau_D(z))\in T_{\pi_D(z)}Q.
\]
\end{definition}
\begin{proof}
\phantomsection\label{proof:field-acceleration-defined}
The \(C^1\) criterion in Theorem~\ref{thm:evolution-local} makes
\((TQ,D,\Gamma)\) an evolution model.
Theorem~\ref{cor:maximal-configuration-motion} supplies the unique
maximal configuration motion through each \(z\in D\).
\end{proof}
\end{statementproof}

\begin{definition}[Force associated with a second-order field]
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(g\) a mass metric on \(Q\),
\(\nabla\) a reference connection on \(Q\), and
\(\Gamma\in\operatorname{SODE}^1(D)\). The
\emph{force family associated with the second-order field \(\Gamma\)
relative to \(g,\nabla\)} is
\[
F_{g,\nabla}^\Gamma(z):=g_{\pi_D(z)}^\flat(A_\nabla^\Gamma(z))
\in T_{\pi_D(z)}^*Q,\qquad z\in D.
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Force--dynamics correspondence]
\label{thm:force-correspondence}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain,
\(g\) a mass metric on \(Q\), and \(\nabla\) a reference connection on \(Q\).
For these fixed data, the \emph{force--dynamics correspondence}
\[
\operatorname{SODE}^1(D)\longrightarrow\operatorname{Force}^1(D),
\qquad \Gamma\longmapsto F_{g,\nabla}^\Gamma
\]
is a bijection.
\end{theorem}
\begin{proof}
Proposition~\ref{cor:covariant-law-regularity} and smoothness of \(g\) show that
the displayed map takes values in \(\operatorname{Force}^1(D)\).
Fix a chart \(\varphi\) and a prescribed \(F\in\operatorname{Force}^1(D)\).
For \(\widehat z=(t,(x,u))\in\widehat D_\varphi\), set
\(z:=\widehat\varphi^{-1}(\widehat z)\) and \(q:=\pi_D(z)\).
Define the components by
\[
g_{ij}(x):=g_q(\partial_{x^i}|_q,\partial_{x^j}|_q),\qquad
F_j(z):=F(z)[\partial_{x^j}|_q],\qquad
(g^{ij}(x)):=(g_{ij}(x))^{-1}.
\]
The required local acceleration is
\[
a_\varphi^k(\widehat z)
=\sum_j g^{kj}(x)F_j(z)-\sum_{i,j}C^k_{ij}(x)u^iu^j.
\]
Write \(C_x[u,u]\) for the vector with components
\(\sum_{i,j}C^k_{ij}(x)u^iu^j\).
For an overlapping chart \(\psi\), put \(f:=\psi\circ\varphi^{-1}\)
on the overlap. The connection-coefficient transformation is
\[
\widetilde C_{f(x)}[Df_xu,Df_xu]
 =Df_x C_x[u,u]-D^2f_x[u,u].
\]
Since \(g^\sharp F\) transforms as a tangent vector,
these local acceleration coefficients satisfy the transformation rule
in Proposition~\ref{prop:chart-change}.
Proposition~\ref{prop:gluing-laws} gives a unique global second-order field.
Proposition~\ref{prop:covariant-law} shows that its associated force is
\(F\), and that every preimage must have the displayed local coefficients.
\end{proof}
\end{statementproof}

\begin{remark}
The force--dynamics correspondence has an established geometric
antecedent. Mu\~noz D\'iaz relates second-order fields to horizontal
one-forms and to covariant acceleration
\cite[Theorems~1.3 and~1.7]{munozdiaz2008}.
Alonso-Blanco and Mu\~noz-D\'iaz state the correspondence with the
force sign used here \cite[Theorem~2.1]{alonsomunoz2018}.
Their autonomous construction uses the metric's geodesic field as
reference. Mu\~noz D\'iaz also describes the classical addition of an
external time variable with \(\dot t=1\)
\cite[Introduction, p.~2]{munozdiaz2008}.
Theorem~\ref{thm:force-correspondence} writes the
correspondence for \(C^1\) laws on an open domain in \(\R\times TQ\)
and an independently specified \(\nabla\). These choices make the
assumptions explicit; they do not establish a new correspondence principle.
\end{remark}

\begin{remark}
\phantomsection\label{rem:inverse-variational-problem}
The variational construction starts with a Lagrangian on the tangent
bundle and obtains Euler--Lagrange equations from Hamilton's principle
\cite[Section~7.1]{marsden1999introduction}.
The correspondence represents a law by a force; it does not construct
a regular Lagrangian whose Euler--Lagrange equations reproduce that law
without an additional force term. Even for smooth laws, this inverse
problem requires a compatible, nonsingular velocity Hessian, not
necessarily the supplied mass metric
\cite[Sections~4.1 and~5.2]{bucataruconstantinescu2010}.
Local and global existence of such a Lagrangian are
separate questions.
\end{remark}

\begin{remark}
\phantomsection\label{rem:damping-variational-representation}
Damping alone does not exclude a variational representation. Kanai's explicitly time-dependent Hamiltonian
represents a linearly damped oscillator \cite[pp.~440--441]{kanai1948}.
The \hyperref[ex:caldirola-kanai]{Caldirola--Kanai Lagrangian example}
and its \hyperref[ex:kanai-hamiltonian]{Hamiltonian counterpart}
verify these descriptions and distinguish their energies from
mechanical energy.
\end{remark}

\begin{definition}[Newtonian evolution field]
\label{def:newtonian-field}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(g\) a mass metric on \(Q\),
\(\nabla\) a reference connection on \(Q\), and
\(F\in\operatorname{Force}^1(D)\).
The \emph{Newtonian evolution field determined by \(F\) relative to
\(g,\nabla\)} is the unique field
\(\Gamma_{g,\nabla,F}\in\operatorname{SODE}^1(D)\) supplied by
Theorem~\ref{thm:force-correspondence}, satisfying
\[
F_{g,\nabla}^{\Gamma_{g,\nabla,F}}=F.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Newton's equation (covariant form)]
\label{prop:force-motion}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model,
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Adm}_D(I)\). Then
\[
\bigl[\forall t\in I,\quad
\dot\ell_\gamma(t)=\Gamma_{g,\nabla,F}(\ell_\gamma(t))\bigr]
\quad\Longleftrightarrow\quad
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I).
\]
\end{proposition}
\begin{proof}
Work on any subinterval whose history lies in a chart, and put
\(\xi:=\varphi\circ\gamma\). The acceleration formula in the proof of
Theorem~\ref{thm:force-correspondence} makes the lifted equation equivalent to
\[
\ddot\xi^k(t)+\sum_{i,j}C^k_{ij}(\xi(t))\dot\xi^i(t)\dot\xi^j(t)
=\sum_j g^{kj}(\xi(t))F_j(\ell_\gamma(t)).
\]
Here \(F_j\) denotes the \(j\)-th force component in the chosen chart.
By Proposition~\ref{prop:history-acceleration}, this is precisely
\(g_{\gamma(t)}^\flat[A_{\nabla,\gamma}(t)]=F(\ell_\gamma(t))\).
Charts cover the history, so it is equivalent to the Newtonian principle.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Newtonian realization]
\label{cor:force-evolution-motion}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model.
The field \(\Gamma_{g,\nabla,F}\) is the unique evolution field
\(\Gamma\) on \(D\) satisfying
\[
\mathscr E=(TQ,D,\Gamma)\text{ is an evolution model},
\qquad \mathscr E\realizes\mathcal M_F.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:force-correspondence} gives
\(\Gamma_{g,\nabla,F}\in\operatorname{SODE}^1(D)\).
By Theorem~\ref{thm:evolution-local},
\(\mathscr E=(TQ,D,\Gamma_{g,\nabla,F})\) is an evolution model.
Proposition~\ref{prop:force-motion} identifies its configuration
motions with \(\operatorname{Mot}_{\mathcal M_F}(I)\) for every
nonempty open interval \(I\subseteq\R\).
Proposition~\ref{prop:mechanical-evolution-motion} therefore gives
\[
\{\ell_\gamma:\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\}
=\operatorname{Mot}_{\mathscr E}(I).
\]
Thus \(\mathscr E\realizes\mathcal M_F\).
Proposition~\ref{prop:realization-unique} proves uniqueness of the field.
\end{proof}
\end{statementproof}

\begin{definition}[Associated evolution model (Newtonian)]
\label{def:force-evolution-model}\label{def:force-model}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model.
Its \emph{associated evolution model} is
\[
\mathscr E_{\mathcal M_F}:=(TQ,D,\Gamma_{g,\nabla,F}).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Newtonian--evolution motion correspondence]
\label{prop:newtonian-motion-correspondence}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model and
\(I\subseteq\R\) a nonempty open interval. The map
\[
\operatorname{Mot}_{\mathcal M_F}(I)
\longrightarrow\operatorname{Mot}_{\mathscr E_{\mathcal M_F}}(I),
\qquad\gamma\longmapsto\ell_\gamma
\]
is a bijection with inverse \(\eta\mapsto\pi_D\circ\eta\).
\end{proposition}
\begin{proof}
Theorem~\ref{cor:force-evolution-motion} and
Proposition~\ref{prop:realization-correspondence} give the bijection.
Projection gives \(\pi_D\circ\ell_\gamma=\gamma\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Maximality under Newtonian realization]
\label{cor:newtonian-motion-extensions}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model,
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\).
The lift \(\ell_\gamma\) is maximal for \(\mathscr E_{\mathcal M_F}\)
if and only if
\[
\begin{gathered}
\forall J\supseteq I\text{ nonempty open interval},\quad
\forall\widetilde\gamma\in\operatorname{Mot}_{\mathcal M_F}(J),\\
\widetilde\gamma|_I=\gamma\quad\Longrightarrow\quad J=I.
\end{gathered}
\]
\end{proposition}
\begin{proof}
The lift and the inverse in
Proposition~\ref{prop:newtonian-motion-correspondence} commute with
restriction. Hence an extension of either motion determines an
extension of the other on the same interval.
\end{proof}
\end{statementproof}

\subsection{Force reconstruction along a history}

\begin{definition}[Reconstructed force history]
\label{def:reconstructed-force}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(\nabla\) a reference connection on \(Q\), \(I\subseteq\R\) a nonempty
open interval, and \(\gamma\in C^2(I,Q)\).
The \emph{reconstructed force history along \(\gamma\) relative to
\(g,\nabla\)} is
\[
G_{g,\nabla,\gamma}(t)
 :=g_{\gamma(t)}^\flat[A_{\nabla,\gamma}(t)]
 \in T_{\gamma(t)}^*Q,\qquad t\in I.
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:force-history-reconstruction-scope}
Reconstructing a force history separately for each \(C^2\) curve \(\gamma\)
imposes no restriction on the curves. It does not specify a \(C^1\)
force law on \(D\). A prescribed law \(F\) selects motions by requiring
that reconstructed history to equal \(F\circ\ell_\gamma\)
\cite{simon1954,feynman1963force}.
Even when a compatible law exists, agreement along one history
constrains its values only on the visited states.
\end{remark}

\section{Reference Structure and Identifiability}
\label{sec:inertia}

\subsection{Identifying the evolution law}

\begin{remark}
With the state space, domain, and clock fixed,
Proposition~\ref{prop:motion-family} determines the field from all
local motions. This is identification of a law from a motion family;
uniqueness of motion from one initial state is a different assertion.
\end{remark}

\begin{example}[One history does not determine the law]
\phantomsection\label{atlas:5.ex1}
Let \(I\subseteq\R\) be a nonempty open interval. On \(Q=\R\),
\(D=\mathcal E_Q\), the distinct smooth laws
\(\ddot\gamma=0\) and \(\ddot\gamma=\gamma\) both admit
\(\gamma(t)\equiv0\), using Cartesian representatives.
Thus \emph{one history does not determine the law}: the acceleration
at other states remains undetermined.
\end{example}

\begin{definition}[Dynamical equivalence (fixed state space and clock)]
\label{def:dynamical-equivalence}
Let \(S\) be a state manifold and \(D\subseteq\R\times S\) an evolution
domain. For \(j=1,2\) and each nonempty open interval \(I\subseteq\R\),
let \(M_{j,I}\) be a set and \(\ell_{j,I}:M_{j,I}\to C^1(I,D)\)
an injective map satisfying
\[
\forall h\in M_{j,I}\ \forall t\in I,\qquad
\tau_D(\ell_{j,I}(h)(t))=t.
\]
The families \(M_1=(M_{1,I})_I\) and \(M_2=(M_{2,I})_I\) are
\emph{dynamically equivalent through their prescribed lifts} if and only if
\[
\forall I\subseteq\R\text{ nonempty open interval},\qquad
\ell_{1,I}(M_{1,I})=\ell_{2,I}(M_{2,I}).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Dynamical equivalence: common evolution]
\label{prop:dynamical-equivalence}
Let \(\mathscr E_j=(S,D,\Gamma_j)\), \(j\in\{1,2\}\), be evolution models.
For each nonempty open interval \(I\subseteq\R\), let \(M_{j,I}\)
be a set and \(\ell_{j,I}:M_{j,I}\to C^1(I,D)\) an injective map with
\(\tau_D(\ell_{j,I}(h)(t))=t\) for \(h\in M_{j,I}\), \(t\in I\).
Put \(M_j:=(M_{j,I})_I\), \(\ell_j:=(\ell_{j,I})_I\), and assume
\(\mathscr E_j\realizes_{\ell_j}M_j\). Then
\[
\Gamma_1=\Gamma_2
\quad\Longleftrightarrow\quad
\forall I\subseteq\R\text{ nonempty open interval},\quad
\ell_{1,I}(M_{1,I})=\ell_{2,I}(M_{2,I}).
\]
\end{proposition}
\begin{proof}
Realization gives
\(\ell_{j,I}(M_{j,I})=\operatorname{Mot}_{\mathscr E_j}(I)\).
Apply Proposition~\ref{prop:motion-family}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Dynamical equivalence: native-motion correspondence]
\label{cor:dynamical-motion-bijection}
Let \(\mathscr E_j=(S,D,\Gamma_j)\), \(j\in\{1,2\}\), be evolution models
with \(\Gamma_1=\Gamma_2\). For each nonempty open interval \(I\subseteq\R\),
let \(M_{j,I}\) be a set and \(\ell_{j,I}:M_{j,I}\to C^1(I,D)\)
an injective map with \(\tau_D(\ell_{j,I}(h)(t))=t\) for
\(h\in M_{j,I}\), \(t\in I\).
Assume \(\mathscr E_j\realizes_{\ell_j}M_j\), where
\(M_j:=(M_{j,I})_I\), \(\ell_j:=(\ell_{j,I})_I\).
For every such \(I\), there is a unique bijection
\[
\Phi_I:M_{1,I}\longrightarrow M_{2,I},\qquad
\ell_{2,I}\circ\Phi_I=\ell_{1,I}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:dynamical-equivalence}, the two lifts have the
same image. Composing the first with the inverse of the second onto
this image gives \(\Phi_I\). Injectivity of \(\ell_{2,I}\) gives uniqueness.
\end{proof}
\end{statementproof}

\begin{remark}
This equivalence preserves the specified time--state histories.
It does not identify masses, forces, actions, or distinguished
observables. A claim about an observable must additionally specify
how its values correspond. Comparisons on different state spaces
require an explicit state transformation, as in the Legendre
correspondence below; a bare bijection of solution sets is insufficient.
\end{remark}

\subsection{Freedom in Newtonian models}

\begin{statementproof}
\begin{proposition}[Change of reference connection]
\label{prop:reference-change}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model, and let
\(\widetilde\nabla\) be
another reference connection on \(Q\). Write
\(S:=\widetilde\nabla-\nabla\).
Define \(\widetilde F\in\operatorname{Force}^1(D)\) by
\[
 \widetilde F(z):=F(z)+g_q^\flat(S_q(v_q,v_q)),
 \qquad z=(t,(q,v_q))\in D.
\]
Then
\[
 \Gamma_{g,\widetilde\nabla,\widetilde F}
 =\Gamma_{g,\nabla,F}.
\]
\end{proposition}
\begin{proof}
The difference of connections is tensorial. Since both connections
have zero torsion, \(S(X,Y)-S(Y,X)=0\) for all vector fields \(X,Y\).
Thus \(S\) is symmetric.
For any \(C^2\) history \(\gamma\),
\[
 A_{\widetilde\nabla,\gamma}(t)
 =A_{\nabla,\gamma}(t)+S_{\gamma(t)}(\dot\gamma(t),\dot\gamma(t)).
\]
Hence the force equations of Proposition~\ref{prop:force-motion} for the two models are equivalent. The
new force is \(C^1\) by its displayed formula. Equality of the laws follows
from Propositions~\ref{prop:mechanical-evolution-motion}
and~\ref{prop:motion-family}.
\end{proof}
\end{statementproof}

\begin{remark}
The configurations, clock, and histories remain fixed; the reference
connection and assigned force change together. This is a freedom in
the model of one law, not a change of coordinates or a criterion
for identifying a physical inertial observer. An independently
specified interaction need not permit this compensating force.
\end{remark}

\begin{statementproof}
\begin{proposition}[Common mass--force scaling]
\label{prop:mass-scale}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model.
For every \(\lambda>0\),
\[
\Gamma_{\lambda g,\nabla,\lambda F}=\Gamma_{g,\nabla,F}.
\]
\end{proposition}
\begin{proof}
The equation \((\lambda g)^\flat A=\lambda F\) is equivalent to
\(g^\flat A=F\). Apply Propositions~\ref{prop:force-motion},
\ref{prop:mechanical-evolution-motion}, and~\ref{prop:motion-family}.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:newtonian-data-identifiability}
Fix \(Q\), \(D\subseteq\mathcal E_Q\), and
\(\Gamma\in\operatorname{SODE}^1(D)\).
Theorem~\ref{thm:force-correspondence} allows every mass metric and
reference connection when the force may vary accordingly. Motions alone
therefore do not identify the Newtonian data. Prescribed interactions
or independent calibrations restrict this freedom; compare the
identifiability analyses in \cite{simon1954,mckinsey1953}.
\end{remark}

\begin{remark}
\phantomsection\label{rem:common-scaling-interaction-scope}
Common mass--force scaling changes both supplied quantities; Landau
and Lifshitz discuss its free-particle Lagrangian counterpart
\cite[\S4]{landau1976mechanics}. In mutual gravitation with fixed \(G\),
scaling every mass by \(\lambda\) scales pair forces by \(\lambda^2\),
so Proposition~\ref{prop:mass-scale} does not imply unchanged dynamics.
For the resulting mass-identification question, see \cite{martens2018}.
\end{remark}

\subsection{Free reference motion}

\begin{definition}[Geodesic motion (affinely parametrized)]
Let \(Q\) be a configuration manifold, \(\nabla\) a reference connection
on \(Q\), and \(I\subseteq\R\) a nonempty open interval.
The set of \emph{affinely parametrized geodesic motions of \(\nabla\)},
also called \emph{free reference histories}, is
\[
\mathscr F_\nabla(I):=
\{\gamma\in C^2(I,Q):\forall t\in I,\ A_{\nabla,\gamma}(t)=0\}.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Unforced motions]
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model,
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\). Then
\[
\gamma\in\mathscr F_\nabla(I)
\quad\Longleftrightarrow\quad
\forall t\in I,\ F(\ell_\gamma(t))=0.
\]
\end{proposition}
\begin{proof}
By Definition~\ref{def:newtonian-motion}, \(\gamma\) satisfies the
Newtonian principle of Definition~\ref{def:newtonian-principle}.
Invertibility of \(g^\flat\) makes zero force equivalent to
zero covariant acceleration.
\end{proof}
\end{statementproof}

\subsection{Inertial Cartesian descriptions}

\begin{notation}[Cartesian connection]
On an open subset of \(\R^n\), \(\nabla^0\) denotes the flat
connection with zero coefficients in Cartesian coordinates.
\end{notation}

\begin{statementproof}
\begin{proposition}[Newton's first law (Cartesian form)]
\label{prop:cartesian-free}
Let \(I\subseteq\R\) be a nonempty open interval and
\(\gamma\in C^2(I,\R^3)\). Then
\[
\gamma\in\mathscr F_{\nabla^0}(I)
\quad\Longleftrightarrow\quad
\exists q_0,u_0\in\R^3\ \forall t\in I,\quad
\gamma(t)=q_0+tu_0.
\]
\end{proposition}
\begin{proof}
The free equation is \(\ddot\gamma=0\); integrating twice on \(I\) gives
exactly the displayed histories.
\end{proof}
\end{statementproof}

\begin{definition}[Cartesian change of description]
Let \(I\subseteq\R\) be a nonempty open interval. A pair
\[
(R,b)\in C^2(I,O(3))\times C^2(I,\R^3)
\]
is a \emph{Cartesian change of description on \(I\)}, acting on
\(\gamma\in C^2(I,\R^3)\) by
\[
\widetilde\gamma(t):=R(t)\gamma(t)+b(t),\qquad t\in I.
\]
\end{definition}

\begin{definition}[Inertial Cartesian change]
Let \(I\subseteq\R\) be a nonempty open interval and
\((R,b)\in C^2(I,O(3))\times C^2(I,\R^3)\).
The Cartesian change \((R,b)\) is \emph{inertial relative to \(\nabla^0\)}
if and only if
\[
\forall \gamma\in\mathscr F_{\nabla^0}(I),\qquad
\bigl(t\mapsto R(t)\gamma(t)+b(t)\bigr)\in\mathscr F_{\nabla^0}(I).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Galilean transformations (fixed clock)]
\label{prop:inertial-criterion}
Let \(I\subseteq\R\) be a nonempty open interval and
\((R,b)\in C^2(I,O(3))\times C^2(I,\R^3)\).
The Cartesian change \((R,b)\) is inertial relative to \(\nabla^0\)
if and only if
\[
\exists R_0\in O(3),\ b_0,u_0\in\R^3,\quad
\forall t\in I,\qquad R(t)=R_0,\quad b(t)=b_0+tu_0.
\]
\end{proposition}
\begin{proof}
For a free reference history \(\gamma\),
\[
\ddot{\widetilde\gamma}=\ddot R\gamma+2\dot R\dot\gamma+\ddot b.
\]
At any fixed \(t\), free histories realize arbitrary independent values
of \(\gamma(t)\) and \(\dot\gamma(t)\). Subtracting two choices with the same
position gives \(\dot R=0\), and then \(\ddot b=0\).
Integration on \(I\) gives the displayed form. Conversely that form
maps every affine history to an affine history.
\end{proof}
\end{statementproof}

\begin{remark}
The criterion preserves free reference motion within the stated
fixed-clock Cartesian class. It does not assert a symmetry of every
prescribed interaction: translating a fixed spring centre, for example,
changes the force problem. Coordinate covariance instead requires
consistent descriptions of the same law. Temporal, spatial, and inertial
structures are explicit additional data in spacetime treatments
\cite[Section~4.1]{malament2012}; they are not inferred here from
coordinate consistency.
\end{remark}

\begin{example}[Fictitious force (uniformly accelerating frame)]
\phantomsection\label{atlas:5.ex2}
Fix \(m>0\), \(0\neq a_*\in\R^3\), and a nonempty open
interval \(I\subseteq\R\). For every free reference
history \(\gamma\in\mathscr F_{\nabla^0}(I)\), let
\(\widetilde\gamma(t)=\gamma(t)-\tfrac12a_*t^2\).
Then \(\ddot{\widetilde\gamma}=-a_*\); the change fails
Proposition~\ref{prop:inertial-criterion}.
Using the zero-coefficient reference connection in the transformed description
and the mass metric \(m\langle\,\cdot\,,\,\cdot\,\rangle\) assigns the
\emph{effective force} covector
\(w\mapsto-m\langle a_*,w\rangle\), \(w\in\R^3\).
It fits every transformed free history although the original
interaction force is zero.
\end{example}

\subsection{Identification with velocity-independent forces}

\begin{definition}[Velocity-independent force law]
\label{def:velocity-independent-force}
Let \(Q\) be a configuration manifold and \(D\subseteq\mathcal E_Q\)
an evolution domain. An element \(F\in\operatorname{Force}^1(D)\) is called a
\emph{velocity-independent force law on \(D\)} if and only if
\[
\begin{gathered}
\forall t\in\R,\quad\forall q\in Q,\quad
\forall v_q,w_q\in T_qQ,\\
(t,(q,v_q)),\ (t,(q,w_q))\in D
\quad\Longrightarrow\quad
F\bigl((t,(q,v_q))\bigr)=F\bigl((t,(q,w_q))\bigr).
\end{gathered}
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Identification with velocity-independent forces]
\label{prop:restricted-identification}
Let \(\mathcal M_{F,i}=(Q,D,g,\nabla_i,F_i)\), \(i=1,2\), be Newtonian
models whose force laws are velocity-independent on \(D\).
Set \(O:=\pi_D(D)\) and
\(\Gamma_i:=\Gamma_{g,\nabla_i,F_i}\). Then
\[
\Gamma_1=\Gamma_2
\quad\Longleftrightarrow\quad
\left(\nabla_1|_O=\nabla_2|_O\ \text{ and }\ F_1=F_2\right).
\]
\end{proposition}
\begin{proof}
The projection \(\pi_D\) is open, so \(O\) is open in \(Q\).
Suppose \(\Gamma_1=\Gamma_2\), and put \(S:=\nabla_2-\nabla_1\).
Proposition~\ref{prop:reference-change} and
Theorem~\ref{thm:force-correspondence} give, for every
\(z=(t,(q,v_q))\in D\),
\[
F_2(z)-F_1(z)=g_q^\flat\bigl(S_q(v_q,v_q)\bigr).
\]
Fix \(q\in O\). Choose \(t\) such that
\(V:=\{v_q\in T_qQ:(t,(q,v_q))\in D\}\) is nonempty.
It is open in \(T_qQ\). Velocity independence and invertibility of
\(g_q^\flat\) make \(P:V\to T_qQ\),
\(P(v_q):=S_q(v_q,v_q)\), constant.
For \(b_q\in V\) and any \(u_q\in T_qQ\), choose \(\epsilon>0\)
small enough that \(b_q\pm\epsilon u_q\in V\). Bilinearity gives
\[
\begin{aligned}
0&=P(b_q+\epsilon u_q)+P(b_q-\epsilon u_q)-2P(b_q)\\
 &=2\epsilon^2S_q(u_q,u_q).
\end{aligned}
\]
The tensor \(S\) is symmetric, so polarization gives \(S_q=0\).
Thus \(S|_O=0\), and the displayed force identity gives \(F_1=F_2\).
Conversely, equal connections on \(O\) and equal forces on \(D\)
give the same coordinate acceleration at every state of \(D\),
by Theorem~\ref{thm:force-correspondence}.
\end{proof}
\end{statementproof}

\begin{remark}
A change of connection contributes a quadratic velocity term.
A velocity-independent force cannot absorb that term on an open
velocity set. The conclusion identifies the connection only on
\(O=\pi_D(D)\), with metric, clock, and configurations fixed.
The unforced antecedent is the connection--geodesic-spray
correspondence of Ambrose, Palais, and Singer (1960), cited through
Bunge's account \cite[Introduction, p.~127]{bunge1987sprays}.
\end{remark}

\begin{example}[Rest histories do not identify the connection]
\phantomsection\label{atlas:5.ex3}
\label{ex:rest-identification}
Let \(Q=\R\) with Cartesian coordinate \(x\),
\(D=\R\times T\R\), \(g=dx\otimes dx\), and \(F_0=F_1=0\).
The reference connections specified by
\[
(\nabla_0)_{\partial_x}\partial_x=0,\qquad
(\nabla_1)_{\partial_x}\partial_x=\partial_x
\]
give, for a history \(\gamma\in C^2(I,Q)\) on a nonempty open
interval \(I\subseteq\R\), the respective coordinate equations
\[
\ddot\xi(t)=0,\qquad
\ddot\xi(t)+\dot\xi(t)^2=0,\qquad \xi:=x\circ\gamma.
\]
Every constant history is a motion of both models, although
their accelerations differ at every state with nonzero velocity.
Thus \emph{rest histories do not identify the connection}, even when
every configuration is observed. The observed velocities form
\(\{0_q\}\) at each \(q\), not an open subset of \(T_q\R\).
\end{example}

\section{Energy}
\label{sec:energy}

\subsection{First integrals and dissipation}

\begin{notation}[Differentiation along a field]
\phantomsection\label{not:field-derivative}
For a vector field \(X\) on a smooth manifold \(M\) and
\(H\in C^1(M,\R)\), write
\[
(XH)(x):=dH_x[X(x)]\qquad(x\in M).
\]
\end{notation}

\begin{definition}[First integral]
\label{def:first-integral}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model.
A function \(H\in C^1(D,\R)\) is called a \emph{first integral of \(\mathscr E\)}
if and only if
\[
\forall z\in D,\qquad (\Gamma H)(z)=0.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Characterization of first integrals]
\label{prop:first-integral}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model and
\(H\in C^1(D,\R)\). Then
\[
\begin{aligned}
\Gamma H=0\quad\Longleftrightarrow\quad
&\forall I\subseteq\R\text{ nonempty open interval},\\
&\forall\eta\in\operatorname{Mot}_{\mathscr E}(I),\quad
H\circ\eta\text{ is constant}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Along an evolution motion \(\eta\), the chain rule gives
\((H\circ\eta)'=(\Gamma H)\circ\eta\).
The forward implication follows on each interval of motion.
For the converse, local existence supplies a motion through each
\(z\in D\); evaluate the identity at its initial time.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Dissipation: energy-return obstruction]
\label{prop:energy-return-dissipation}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(H\in C^1(D,\R)\), and \(\delta\in C^0(D,\R)\). Suppose that
\[
\forall z\in D,\qquad
(\Gamma H)(z)=-\delta(z),\qquad \delta(z)\geq0.
\]
For every nonempty open interval \(I\subseteq\R\),
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
H(\eta(a))=H(\eta(b))
\quad\Longrightarrow\quad
\forall u\in[a,b],\qquad \delta(\eta(u))=0.
\]
\end{proposition}
\begin{proof}
Set \(h:=H\circ\eta\). The chain rule gives
\(h'=-\delta\circ\eta\leq0\), so \(h\) is nonincreasing.
Equal endpoint values force \(h\) to be constant on \([a,b]\).
Thus \(\delta\circ\eta=0\) on \((a,b)\), and continuity extends
this equality to the endpoints.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:scalar-observable-results-scope}
The first-integral criterion and the energy-return obstruction concern
an evolution model and scalar observables. They apply to tangent,
cotangent, and other state manifolds.
\end{remark}

\begin{remark}
\phantomsection\label{rem:zero-loss-and-rest}
In Proposition~\ref{prop:energy-return-dissipation}, when \(H\) represents energy,
\(\delta\) is its loss per unit time. Zero loss does not imply a
constant state: a conservative oscillator has zero loss while it
moves. A conclusion about rest requires a further hypothesis relating
loss to the recorded velocity, as in
Theorem~\ref{thm:strict-dissipation}.
\end{remark}

\subsection{Power and kinetic energy}

\begin{notation}[Covariant derivative of a metric]
\phantomsection\label{conv:metric-differentiation}
For a smooth covariant \(2\)-tensor \(g\) and an affine connection
\(\nabla\) on a smooth manifold \(Q\), write
\[
(\nabla_Xg)(Y,Z)
 :=X(g(Y,Z))-g(\nabla_XY,Z)-g(Y,\nabla_XZ)
\]
for smooth vector fields \(X,Y,Z\). Its value at a point depends
only on the three tangent vectors there
\cite[Chapter~4]{lee2018riemannian}.
\end{notation}

\begin{definition}[Metric compatibility]
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
and \(\nabla\) a reference connection on \(Q\).
The connection \(\nabla\) is \emph{metrically compatible with \(g\)}
if and only if
\(\nabla g=0\).
\end{definition}

\begin{remark}
Compatibility means that the connection's parallel transport preserves
the metric pairing. Since reference connections are torsion-free,
this condition selects the Levi--Civita connection of \(g\)
\cite[Chapter~5]{lee2018riemannian}. It is an additional restriction
on the model, used in the work--kinetic-energy balance below.
\end{remark}

\begin{definition}[Kinetic energy]
\label{def:kinetic}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(g\) a mass metric on \(Q\).
The \emph{kinetic energy of \(g\) on \(D\)} is the function
\[
K_g:D\to\R,\qquad K_g\bigl((t,(q,v_q))\bigr):=\tfrac12g_q(v_q,v_q).
\]
\end{definition}

\begin{definition}[Power]
\label{def:power}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(F\in\operatorname{Force}^1(D)\).
The \emph{power of \(F\) on \(D\)} is the function
\[
P_F:D\to\R,\qquad P_F\bigl((t,(q,v_q))\bigr):=F\bigl((t,(q,v_q))\bigr)[v_q].
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Work--energy theorem (differential form)]
\label{thm:kinetic-balance}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model, and set
\(\Gamma:=\Gamma_{g,\nabla,F}\). If \(\nabla g=0\), then
\[
\Gamma K_g=P_F.
\]
Equivalently, for every nonempty open interval \(I\subseteq\R\), every
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and every
\(t\in I\),
\[
\frac{d}{dt}(K_g\circ\ell_\gamma)(t)
 =F(\ell_\gamma(t))[\dot\gamma(t)].
\]
\end{theorem}
\begin{proof}
Let \(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\).
Metric compatibility and the physical law give
\[
\frac{d}{dt}\frac12g_{\gamma(t)}(\dot\gamma(t),\dot\gamma(t))
 =g_{\gamma(t)}(A_{\nabla,\gamma}(t),\dot\gamma(t))
 =F(\ell_\gamma(t))[\dot\gamma(t)].
\]
Every admitted state lies on some local configuration motion by
Theorem~\ref{thm:evolution-local} and the native-motion correspondence
in Proposition~\ref{prop:newtonian-motion-correspondence}, so this identity
also holds pointwise on \(D\).
\end{proof}
\end{statementproof}

\begin{remark}
The left side measures the change in kinetic energy; the right side
is the rate at which the force does work. The Cartesian identity is
derived in \cite[\S13--1]{feynman1963force}; an autonomous geometric
form appears in \cite[Section~2, equation~(24)]{munozdiaz2008}, after
reversing his force-form sign. Metric compatibility ensures
that the reference comparison of velocities preserves their
mass-weighted inner products. Without it, an additional term appears;
Proposition~\ref{prop:general-kinetic-balance} records that term.
\end{remark}

\subsection{Potentials and mechanical energy}

\begin{notation}[Derivatives on time slices]
\phantomsection\label{conv:time-slice-derivatives}
Let \(M\) be a smooth manifold, \(B\subseteq\R\times M\) open,
and \(U\in C^2(B,\R)\). Put
\(B_t:=\{q\in M:(t,q)\in B\}\) and \(U_t(q):=U((t,q))\). Write
\[
d_MU((t,q)):=d(U_t)_q\in T_q^*M,\qquad
\partial_tU((t,q)):=\left.\frac{d}{ds}\right|_{s=t}U((s,q)).
\]
Both derivatives use the respective open slices of \(B\).
For \(M=Q\), the spatial differential is \(d_QU\).
\end{notation}

\begin{definition}[Potential decomposition]
\label{def:potential-decomposition}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(F\in\operatorname{Force}^1(D)\).
Let \(B\subseteq\R\times Q\) be open, with \((t,q)\in B\) for every
\((t,(q,v_q))\in D\).
A pair \((U,F_{\mathrm r})\in
C^2(B,\R)\times\operatorname{Force}^1(D)\)
is called a \emph{potential decomposition of \(F\) on \(B\)} if and only if
\[
\forall(t,(q,v_q))\in D,\qquad
F\bigl((t,(q,v_q))\bigr)=-d_QU\bigl((t,q)\bigr)+F_{\mathrm r}\bigl((t,(q,v_q))\bigr).
\]
\end{definition}

\begin{remark}
The residual force records what remains after a chosen potential force
is separated out. The choice \(U=0,\ F_{\mathrm r}=F\) always gives a
decomposition. Requiring \(F_{\mathrm r}=0\) instead asks whether one
potential accounts for the entire force. These choices specify the
decomposition; their energy consequences are given below.
\end{remark}

\begin{remark}
\phantomsection\label{rem:potential-admitted-domain}
The potential need only be defined on the admitted time--configuration
domain \(B\). A collision singularity outside \(B\) imposes no extension
requirement. Taking \(B=\R\times Q\) recovers a potential defined at every
time and configuration.
\end{remark}

\begin{remark}
\phantomsection\label{rem:global-potential-obstruction}
For a potential decomposition, one function on \(B\) is required;
potentials on separate coordinate neighborhoods need not combine into it.
Representing an entire smooth force on \(D=\R\times TQ\)
that depends only on \(q\) by a global scalar potential requires
zero work around every closed configuration path; local differential
conditions alone do not ensure this
\cite[Section~13.2, Lemma~13.15]{wendl2022}.
For example, a constant tangential drive of strength \(c\neq0\) on the
unit circle does work \(2\pi c\) over one revolution. Its local angle
potentials \(-c\theta\) do not define a single-valued potential on the circle.
This is an obstruction to a global scalar potential, distinct from
the inverse Lagrangian problem discussed after
Theorem~\ref{thm:force-correspondence}.
\end{remark}

\begin{definition}[Mechanical energy]
\label{def:energy}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model,
\(B\subseteq\R\times Q\) an open set, and \((U,F_{\mathrm r})\) a potential
decomposition of \(F\) on \(B\).
The \emph{mechanical energy of \(\mathcal M_F\) relative to \(U\)} is
the function
\[
E:D\to\R,\qquad E\bigl((t,(q,v_q))\bigr):=K_g\bigl((t,(q,v_q))\bigr)+U\bigl((t,q)\bigr).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Mechanical-energy balance]
\label{prop:mechanical-energy}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model, and set
\(\Gamma:=\Gamma_{g,\nabla,F}\).
Let \(B\subseteq\R\times Q\) be open, \((U,F_{\mathrm r})\) a potential
decomposition of \(F\) on \(B\), and let \(E:D\to\R\) be the mechanical
energy of \(\mathcal M_F\) relative to \(U\).
If \(\nabla g=0\), then
for every \(z=(t,(q,v_q))\in D\),
\[
(\Gamma E)(z)
 =\partial_t U\bigl((t,q)\bigr)+F_{\mathrm r}(z)[v_q].
\]
\end{proposition}
\begin{proof}
Let \(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\). Along this motion,
\[
\frac{d}{dt}U\bigl((t,\gamma(t))\bigr)
 =\partial_tU\bigl((t,\gamma(t))\bigr)+d_QU\bigl((t,\gamma(t))\bigr)[\dot\gamma(t)].
\]
Add this identity to Theorem~\ref{thm:kinetic-balance}; the
potential-force terms cancel. Every admitted state lies on some local motion,
proving the displayed identity on \(D\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Conservation of mechanical energy]
\label{cor:energy-conservation}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model, and set
\(\Gamma:=\Gamma_{g,\nabla,F}\).
Let \(B\subseteq\R\times Q\) be open, \((U,F_{\mathrm r})\) a potential
decomposition of \(F\) on \(B\), and let \(E:D\to\R\) be the mechanical
energy of \(\mathcal M_F\) relative to \(U\). Then
\[
\nabla g=0,\qquad \partial_tU=0,\qquad F_{\mathrm r}=0
\quad\Longrightarrow\quad E\text{ is a first integral of }\mathscr E_{\mathcal M_F}.
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:mechanical-energy} gives \(\Gamma E=0\).
\end{proof}
\end{statementproof}

\begin{remark}
For smooth time-independent potential forces and the Levi--Civita
connection, this is the conservation theorem presented by
Mu\~noz-Lecanda \cite[Section~2.3, Theorem~2]{munozlecanda2021}.
The stated hypotheses are sufficient. With \(\partial_tU=0\), a
nonzero residual force also preserves energy if its power vanishes.
In general, conservation requires the two terms in the preceding
balance to sum to zero.
\end{remark}

\subsection{Strict dissipation and periodic motion}

\begin{statementproof}
\begin{theorem}[Strict dissipation: energy-return obstruction]
\label{thm:strict-dissipation}
Let \(Q\) be a configuration manifold and \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\),
\(E\in C^1(D,\R)\), and \(\delta\in C^0(D,\R)\).
Suppose that, for every
\(z=(t,(q,v_q))\in D\),
\[
(\Gamma E)(z)=-\delta(z),\qquad
\delta(z)\geq0,\qquad
\delta(z)=0\ \Longrightarrow\ v_q=0.
\]
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
E(\ell_\gamma(a))=E(\ell_\gamma(b))
\quad\Longrightarrow\quad
\forall u\in[a,b],\qquad \gamma(u)=\gamma(a).
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:mechanical-evolution-motion} makes
\(\ell_\gamma\) an evolution motion. Apply
Proposition~\ref{prop:energy-return-dissipation} with \(H=E\) to obtain
\(\delta\circ\ell_\gamma=0\) on \([a,b]\).
The strictness hypothesis gives \(\dot\gamma=0\) there.
A differentiable manifold-valued curve with zero velocity is constant
on an interval, as follows in charts and then by connectedness.
\end{proof}
\end{statementproof}

\begin{remark}
The function \(\delta\) is the rate of energy loss. Strictness here
means positive loss whenever the configuration is moving; it allows
zero instantaneous loss at a turning point. For mechanical energy with metric compatibility,
Proposition~\ref{prop:mechanical-energy} supplies the balance when
\(\partial_tU=0\) and the residual force has power \(-\delta\).
No lower energy bound or long-time existence assumption is used.
The conclusion concerns the specified finite segment.
\end{remark}

\begin{statementproof}
\begin{theorem}[No nonconstant periodic motion under strict dissipation]
\label{cor:no-periodic-dissipation}
Let \(Q\) be a configuration manifold, \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\),
\(E\in C^1(D,\R)\), and \(\delta\in C^0(D,\R)\). Assume
\[
\forall z=(t,(q,v_q))\in D,\qquad
(\Gamma E)(z)=-\delta(z),\quad
\delta(z)\geq0,\quad
\delta(z)=0\Longrightarrow v_q=0.
\]
Let \(\overline E:TQ\to\R\) satisfy
\[
\forall(t,(q,v_q))\in D,\qquad
E\bigl((t,(q,v_q))\bigr)=\overline E\bigl((q,v_q)\bigr).
\]
For every \(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(\R)\),
\[
\left[\exists T>0\ \forall t\in\R,\quad
\bigl(\gamma(t+T),\dot\gamma(t+T)\bigr)
 =\bigl(\gamma(t),\dot\gamma(t)\bigr)\right]
\quad\Longrightarrow\quad \gamma\text{ is constant}.
\]
\end{theorem}
\begin{proof}
Fix such a period \(T\). The assumed factorization of \(E\) gives
equal energies at \(t\) and \(t+T\), for every \(t\in\R\).
Theorem~\ref{thm:strict-dissipation} makes \(\gamma\) constant on
each \([t,t+T]\). These segments imply local constancy on \(\R\),
hence constancy.
\end{proof}
\end{statementproof}

\begin{remark}
The theorem concerns recurrence of \((q,v_q)\); the clock component
of \((t,(q,v_q))\) cannot recur. Its strict-loss hypothesis excludes
undamped directions and need not hold for a driven oscillator, whose
drive can replace the lost energy \cite[\S23--2]{feynman1963force}.
\end{remark}

\subsection{Finite-interval work}

\begin{definition}[Work of a power observable]
\label{def:work}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(P\in C^0(D,\R)\), \(I\subseteq\R\) a nonempty open interval,
and \(\eta\in\operatorname{Mot}_{\mathscr E}(I)\).
For \(a,b\in I\) with \(a<b\), the \emph{work of \(P\) along
\(\eta\) on \([a,b]\)} is
\[
\mathcal W_P[\eta;a,b]:=\int_a^b P(\eta(t))\,dt.
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Work--energy balance (integral form)]
\label{thm:integrated-work-balance}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(H\in C^1(D,\R)\), and
\(P_{\mathrm{in}},P_{\mathrm{out}},\delta\in C^0(D,\R)\). Assume
\[
\Gamma H=P_{\mathrm{in}}-P_{\mathrm{out}}-\delta.
\]
For every nonempty open interval \(I\subseteq\R\),
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
\mathcal W_{P_{\mathrm{out}}}[\eta;a,b]
 =\mathcal W_{P_{\mathrm{in}}}[\eta;a,b]
  +H(\eta(a))-H(\eta(b))-\mathcal W_\delta[\eta;a,b].
\]
\end{theorem}
\begin{proof}
The chain rule gives
\((H\circ\eta)'=(P_{\mathrm{in}}-P_{\mathrm{out}}-\delta)\circ\eta\).
Integrate on \([a,b]\), apply the fundamental theorem of calculus,
and rearrange.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Passive cyclic work bound]
\label{prop:passive-cyclic-work}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model,
\(H\in C^1(D,\R)\), and
\(P_{\mathrm{in}},P_{\mathrm{out}},\delta\in C^0(D,\R)\) satisfy
\[
\Gamma H=P_{\mathrm{in}}-P_{\mathrm{out}}-\delta,
\qquad \delta\geq0.
\]
For every nonempty open interval \(I\subseteq\R\),
\(\eta\in\operatorname{Mot}_{\mathscr E}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
H(\eta(a))=H(\eta(b))
\quad\Longrightarrow\quad
\mathcal W_{P_{\mathrm{out}}}[\eta;a,b]
 \leq\mathcal W_{P_{\mathrm{in}}}[\eta;a,b].
\]
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:integrated-work-balance} and
\(\int_a^b\delta(\eta(t))\,dt\geq0\).
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:passive-work-accounting}
Input and output are signed power contributions to the displayed balance.
The cycle condition restores the specified stored energy; return of position
alone need not restore kinetic energy. Omitting a drive, a varying potential,
or another energy store may invalidate the balance. The bound requires
neither an energy lower bound nor motion for all time, and is not a
thermodynamic second-law statement.
\end{remark}

\begin{statementproof}
\begin{proposition}[Mechanical work balance]
\label{prop:mechanical-work-balance}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model with
\(\nabla g=0\), and let \((U,F_{\mathrm r})\) be a potential
decomposition of \(F\) on an open \(B\subseteq\R\times Q\).
Let \(E:D\to\R\) be its mechanical energy and
\(F_{\mathrm{in}},F_{\mathrm{out}},F_{\mathrm d}
\in\operatorname{Force}^1(D)\) satisfy
\[
F_{\mathrm r}=F_{\mathrm{in}}-F_{\mathrm{out}}+F_{\mathrm d}.
\]
For \(z=(t,(q,v_q))\in D\), put
\[
\begin{aligned}
P_{\mathrm{in}}(z)&:=F_{\mathrm{in}}(z)[v_q],&
P_{\mathrm{out}}(z)&:=F_{\mathrm{out}}(z)[v_q],\\
P_U(z)&:=\partial_tU((t,q)),&
\delta(z)&:=-F_{\mathrm d}(z)[v_q].
\end{aligned}
\]
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
\begin{aligned}
\mathcal W_{P_{\mathrm{out}}}[\ell_\gamma;a,b]
={}&\mathcal W_{P_{\mathrm{in}}}[\ell_\gamma;a,b]
   +\mathcal W_{P_U}[\ell_\gamma;a,b]\\
 &+E(\ell_\gamma(a))-E(\ell_\gamma(b))
   -\mathcal W_\delta[\ell_\gamma;a,b].
\end{aligned}
\]
\end{proposition}
\begin{proof}
The potential and force regularity make the four power functions continuous.
Proposition~\ref{prop:mechanical-energy} and the force decomposition give
\(\Gamma_{g,\nabla,F}E=P_U+P_{\mathrm{in}}-P_{\mathrm{out}}-\delta\).
Proposition~\ref{prop:newtonian-motion-correspondence} makes
\(\ell_\gamma\) an evolution motion. Apply
Theorem~\ref{thm:integrated-work-balance} and linearity of the integral.
\end{proof}
\end{statementproof}

\begin{remark}
The actual output force is \(-F_{\mathrm{out}}\). Thus positive
\(P_{\mathrm{out}}\) removes energy from the modeled system.
If \(F_{\mathrm d}(z)[v_q]\leq0\), the preceding proposition supplies
the passive bound with total input power \(P_U+P_{\mathrm{in}}\).
The term \(P_U\) accounts for the explicit time variation of the chosen potential.
\end{remark}

\section{Newtonian Particle Systems}
\label{sec:particles}

\subsection{Particle models and interactions}

\begin{statementproof}
\begin{definition}[Newtonian particle model]
\label{def:particles}
\label{ex:particles}
Let \(N,d\) be positive integers, \(Q=(\R^d)^N\), and \(D\subseteq\R\times TQ\)
be a nonempty open set. Use the flat connection \(\nabla^0\) and Cartesian
representatives \(q=(q_i)_{i=1}^N\), \(v_q\leftrightarrow(v_i)_{i=1}^N\),
\(w_q\leftrightarrow(w_i)_{i=1}^N\), with \(q_i,v_i,w_i\in\R^d\).
Given masses \(m=(m_i)_{i=1}^N\in(0,\infty)^N\) and resultant
force laws \(f=(f_i)_{i=1}^N\in C^1(D,\R^d)^N\), the Newtonian model
\(\mathcal M_F=(Q,D,g,\nabla^0,F)\) specified by
\[
\begin{aligned}
g_q(v_q,w_q)&:=\sum_{i=1}^N m_i\langle v_i,w_i\rangle,\\
F(z)[w_q]&:=\sum_{i=1}^N\langle f_i(z),w_i\rangle,
\qquad z=(t,(q,v_q))\in D,
\end{aligned}
\]
is called a \emph{Newtonian particle model}.
\end{definition}
\begin{proof}
The stated \(Q,D\) satisfy the configuration-manifold and evolution-domain
conditions. The constant metric \(g\) is smooth and positive definite
because every \(m_i>0\), and \(\nabla^0\) is smooth and torsion-free.
The displayed force coefficients are \(C^1\), so
\(F\in\operatorname{Force}^1(D)\). Hence the tuple satisfies
Definition~\ref{def:force-presentation}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Newton's second law (constant-mass form)]
\label{prop:particle-equations}
Let \(\mathcal M_F\) be a Newtonian particle model on \(D\),
with masses \(m_i\) and resultant force laws \(f_i\), \(1\leq i\leq N\).
For every nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Adm}_D(I)\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\) if and only if
\[
m_i\ddot\gamma_i(t)=f_i\bigl((t,(\gamma(t),\dot\gamma(t)))\bigr),
\qquad t\in I,\quad i=1,\ldots,N.
\]
\end{proposition}
\begin{proof}
In Cartesian coordinates, \(\nabla^0_{\dot\gamma}\dot\gamma=\ddot\gamma\).
The Newtonian principle in Definition~\ref{def:newtonian-principle},
tested on vectors with only their \(i\)-th component nonzero, gives
these equations.
\end{proof}
\end{statementproof}

\begin{definition}[Force decomposition: external and pair contributions]
\label{def:interaction}
Let \(\mathcal M_F\) be a Newtonian particle model with
\(N\) particles in \(\R^d\), domain \(D\), and resultant laws \(f_i\). Let
\[
\begin{aligned}
f_i^{\mathrm{ext}}&\in C^1(D,\R^d) &&(1\leq i\leq N),\\
f_{ij}&\in C^1(D,\R^d) &&(1\leq i,j\leq N,\ i\neq j).
\end{aligned}
\]
These families form an \emph{interaction decomposition}, or
\emph{force decomposition into external and pair contributions}, if and only if
\[
\forall z\in D,\quad\forall i\in\{1,\ldots,N\},\qquad
f_i(z)=f_i^{\mathrm{ext}}(z)+\sum_{j\neq i}f_{ij}(z).
\]
\end{definition}

\begin{remark}
The component \(f_{ij}\) represents force on particle \(i\) due to
particle \(j\). An interaction decomposition specifies which contributions
to the net force are attributed to other particles and which to the
environment. Simon distinguishes these component forces from their
resultant \cite[Section~V, Definitions~10--11]{simon1947}.
The motion equation alone neither selects a decomposition nor imposes
action--reaction on its terms.
\end{remark}

\begin{definition}[Newton's third law (reciprocal form)]
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), and an interaction decomposition
\[
f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij},\qquad 1\le i\le N.
\]
The decomposition satisfies
\emph{Newton's third law in reciprocal form},
also called the \emph{action--reaction condition}, if and only if
\[
\begin{gathered}
\forall z\in D,\quad\forall i,j\in\{1,\ldots,N\},\\
 i\neq j\quad\Longrightarrow\quad f_{ij}(z)=-f_{ji}(z).
\end{gathered}
\]
\end{definition}

\begin{remark}
\label{rem:reciprocity-hypothesis}
Reciprocity is an additional restriction on the interaction terms,
distinct from the net-force equation of Newton's second law
\cite[Laws~II--III]{newton1846}. Noll and Seguin instead derive reciprocity
from additive interactions and force balance for every part, including
inertial forces \cite[Sections~2 and~8]{nollseguin2010}.
That subsystem-balance framework is not assumed here.
\end{remark}

\begin{definition}[Central pair forces]
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), and an interaction decomposition
\[
f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij},\qquad 1\le i\le N.
\]
The decomposition consists of
\emph{central pair forces},
or satisfies the \emph{centrality condition}, if and only if
\[
\begin{gathered}
\forall z=(t,(q,v_q))\in D,\quad
\forall i,j\in\{1,\ldots,N\},\\
 i\neq j\quad\Longrightarrow\quad(q_i-q_j)\wedge f_{ij}(z)=0.
\end{gathered}
\]
\end{definition}

\begin{remark}
At distinct particle positions, centrality requires the pair force
to lie along their separation. Equal-and-opposite forces can have a
different direction: they then cancel in the net force but can form
a couple. The separate conditions identify what is used in the
linear- and angular-momentum balances
\cite[Sections~10--2 and~18--4]{feynman1963force}.
At coincident positions the displayed centrality condition imposes
no direction; singular interactions may exclude those states through \(D\).
\end{remark}

\subsection{Linear momentum and center of mass}

\begin{definition}[Total linear momentum]
\label{def:linear-momentum}
For a Newtonian particle model \(\mathcal M_F\) on \(D\),
with masses \(m_1,\ldots,m_N\) and positions in \(\R^d\), the
\emph{total linear momentum} is
\[
p_{\mathrm{tot}}:D\to\R^d,\qquad
p_{\mathrm{tot}}\bigl((t,(q,v_q))\bigr):=\sum_{i=1}^N m_i v_i.
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Linear-momentum balance]
\label{thm:momentum-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\). For every
nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and \(t\in I\),
\[
\frac{d}{dt}(p_{\mathrm{tot}}\circ\ell_\gamma)(t)
=\sum_{i=1}^N f_i^{\mathrm{ext}}(\ell_\gamma(t)).
\]
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:particle-equations}, at every \(t\in I\),
\[
\begin{aligned}
\frac{d}{dt}\sum_i m_i\dot\gamma_i(t)
 &=\sum_i f_i(\ell_\gamma(t))\\
 &=\sum_i f_i^{\mathrm{ext}}(\ell_\gamma(t))
   +\sum_{i<j}(f_{ij}+f_{ji})(\ell_\gamma(t)).
\end{aligned}
\]
Every term in the last sum vanishes.
\end{proof}
\end{statementproof}

\begin{remark}
Constant particle masses and cancellation of internal forces give
this balance; a vanishing external resultant gives conservation.
Action--reaction is a sufficient cancellation hypothesis for this
particle model. In electrodynamics, particles exchange momentum with
the field, so their pair forces need not satisfy it
\cite[\S27--6]{feynman1964lectures}. A balance for matter and fields
requires the field contribution as well.
\end{remark}

\begin{statementproof}
\begin{theorem}[Conservation of total linear momentum]
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
Assume \(\sum_{i=1}^N f_i^{\mathrm{ext}}=0\) on \(D\). For every nonempty open
interval \(I\subseteq\R\) and \(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\),
the function
\(p_{\mathrm{tot}}\circ\ell_\gamma\) is constant on \(I\).
\end{theorem}
\begin{proof}
Theorem~\ref{thm:momentum-balance} gives zero derivative on the interval
of motion.
\end{proof}
\end{statementproof}

\begin{definition}[Center of mass]
\label{def:center-mass}
For a Newtonian particle model \(\mathcal M_F\) with
configuration manifold \(Q=(\R^d)^N\) and masses \(m_1,\ldots,m_N\), the
\emph{center-of-mass map} is
\[
c:Q\to\R^d,\qquad
c(q):=\frac{\sum_i m_iq_i}{\sum_i m_i}.
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Center-of-mass theorem]
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\). For every
nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and \(t\in I\),
\[
\left(\sum_i m_i\right)\frac{d^2}{dt^2}(c\circ\gamma)(t)
 =\sum_i f_i^{\mathrm{ext}}(\ell_\gamma(t)).
\]
\end{theorem}
\begin{proof}
Differentiate
\(\left(\sum_i m_i\right)(c\circ\gamma)'=p_{\mathrm{tot}}\circ\ell_\gamma\)
and apply Theorem~\ref{thm:momentum-balance}.
\end{proof}
\end{statementproof}

\begin{remark}
Newton's Corollaries~III--IV to the laws of motion give the historical
antecedents of conserved total momentum and uniform center-of-mass
motion for an isolated system \cite{newton1846}.
Here the balance retains the external resultant; setting it to zero
recovers uniform center-of-mass motion. The derivation uses constant
masses and cancellation of internal forces, without centrality
\cite[\S18--1]{feynman1963force}.
\end{remark}

\subsection{Angular momentum about a fixed point}

\begin{definition}[Total angular momentum]
\label{def:angular-momentum}
For a Newtonian particle model \(\mathcal M_F\) on \(D\),
with masses \(m_1,\ldots,m_N\) and positions in \(\R^d\), the
\emph{total angular momentum about the fixed Cartesian origin} is
\[
L_{\mathrm{tot}}:D\to\Lambda^2(\R^d),\qquad
L_{\mathrm{tot}}\bigl((t,(q,v_q))\bigr):=\sum_i q_i\wedge(m_i v_i).
\]
\end{definition}

\begin{remark}
\label{rem:angular-bivector}
In oriented Euclidean three-space, identifying bivectors with axial
vectors gives the familiar cross-product expression for angular
momentum. The exterior product also applies in other finite dimensions.
\end{remark}

\begin{statementproof}
\begin{theorem}[Angular-momentum balance]
\label{thm:angular-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal, central interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and \(t\in I\),
\[
\frac{d}{dt}(L_{\mathrm{tot}}\circ\ell_\gamma)(t)
 =\sum_i\gamma_i(t)\wedge f_i^{\mathrm{ext}}(\ell_\gamma(t)).
\]
\end{theorem}
\begin{proof}
At each \(t\in I\), the terms
\(\dot\gamma_i(t)\wedge(m_i\dot\gamma_i(t))\) vanish. Differentiating
angular momentum therefore gives
\(\sum_i\gamma_i(t)\wedge f_i(\ell_\gamma(t))\).
For each pair \(i<j\), action--reaction gives the internal contribution
\[
\gamma_i(t)\wedge f_{ij}(\ell_\gamma(t))
+\gamma_j(t)\wedge f_{ji}(\ell_\gamma(t))
=(\gamma_i(t)-\gamma_j(t))\wedge f_{ij}(\ell_\gamma(t))=0.
\]
The last equality is centrality. Only external terms remain.
\end{proof}
\end{statementproof}

\begin{remark}
The right side is the total external torque about the fixed origin.
The proof uses centrality to cancel pair torques, in addition to
reciprocity of pair forces; see \cite[\S18--4]{feynman1963force}.
Conservation requires the external torque to vanish as well.
\end{remark}

\begin{statementproof}
\begin{theorem}[Conservation of total angular momentum]
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal, central interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
If
\[
\forall z=(t,(q,v_q))\in D,\qquad
\sum_i q_i\wedge f_i^{\mathrm{ext}}(z)=0,
\]
then, for every nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\),
\(L_{\mathrm{tot}}\circ\ell_\gamma\) is constant on \(I\).
\end{theorem}
\begin{proof}
Theorem~\ref{thm:angular-balance} gives zero derivative on the interval
of motion.
\end{proof}
\end{statementproof}

\subsection{Angular momentum about a moving point}
\label{sec:moving-origin}

\begin{definition}[Angular momentum about a reference-point history]
\label{def:moving-angular}
Let \(I\subseteq\R\) be a nonempty open interval,
\(N,d\in\mathbb N_{\geq1}\), \(m\in(0,\infty)^N\),
\(\gamma\in C^2(I,(\R^d)^N)\), and \(b\in C^1(I,\R^d)\).
The \emph{angular momentum of \(\gamma\) with masses \(m\)
about the reference-point history \(b\)} is
\[
L_{m,\gamma;b}:I\longrightarrow\Lambda^2(\R^d),\qquad
L_{m,\gamma;b}(t):=
\sum_{i=1}^N\bigl(\gamma_i(t)-b(t)\bigr)\wedge m_i\dot\gamma_i(t).
\]
\end{definition}

\begin{remark}
Only the moment arms are referred to \(b\); the momenta retain their
original reference description. Replacing \(\dot\gamma_i\) by
\(\dot\gamma_i-\dot b\) defines a different angular observable.
Vandiver's moving-point calculation uses the former convention
\cite[Lecture~5, transcript pp.~13--16]{vandiver2011};
Tatum uses the latter \cite[Section~3.12, equation~(3.12.2)]{tatumclassical}.
A moving point supplies no rotating axes; all derivatives here use
fixed Cartesian components.
\end{remark}

\begin{statementproof}
\begin{proposition}[Angular-momentum balance (moving reference point)]
\label{prop:moving-angular-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal, central interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\). Let
\(I\subseteq\R\) be a nonempty open interval,
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\)
and \(b\in C^1(I,\R^d)\).
For every \(t\in I\), with \(z=\ell_\gamma(t)\),
\[
\frac{d}{dt}L_{m,\gamma;b}(t)
=\sum_i\bigl(\gamma_i(t)-b(t)\bigr)\wedge f_i^{\mathrm{ext}}(z)
 -\dot b(t)\wedge p_{\mathrm{tot}}(z).
\]
\end{proposition}
\begin{proof}
The definition gives, along \(\gamma\),
\[
L_{m,\gamma;b}(t)
=L_{\mathrm{tot}}(z)-b(t)\wedge p_{\mathrm{tot}}(z).
\]
Differentiate and apply Theorems~\ref{thm:momentum-balance}
and~\ref{thm:angular-balance}. The terms involving the external
forces combine as
\(\sum_i\gamma_i(t)\wedge f_i^{\mathrm{ext}}(z)
-b(t)\wedge\sum_i f_i^{\mathrm{ext}}(z)\), giving the formula.
\end{proof}
\end{statementproof}

\begin{remark}
The sum is the external torque about \(b(t)\). The correction term
comes from the changing moment arms, not from an additional
interaction. A fixed reference point makes it vanish. More generally,
the usual torque equation holds exactly when
\(\dot b(t)\wedge p_{\mathrm{tot}}(\ell_\gamma(t))=0\).
The center of mass supplies an important case of this cancellation.
\end{remark}

\begin{statementproof}
\begin{proposition}[Angular-momentum balance about the center of mass]
\label{cor:com-angular-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal, central interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\). Let
\(I\subseteq\R\) be a nonempty open interval,
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\),
and set \(b:=c\circ\gamma\), where \(c\) is the center-of-mass map determined by \(m\).
For every \(t\in I\),
\[
\frac{d}{dt}L_{m,\gamma;b}(t)
=\sum_i\bigl(\gamma_i(t)-b(t)\bigr)
\wedge f_i^{\mathrm{ext}}(\ell_\gamma(t)).
\]
\end{proposition}
\begin{proof}
Put \(M:=\sum_i m_i>0\). Differentiating the center-of-mass formula
gives \(p_{\mathrm{tot}}(\ell_\gamma(t))=M\dot b(t)\).
Thus \(\dot b(t)\wedge p_{\mathrm{tot}}(\ell_\gamma(t))=0\), and
Proposition~\ref{prop:moving-angular-balance} applies.
\end{proof}
\end{statementproof}

\begin{remark}
The center of mass may accelerate: the proposition requires no vanishing
external resultant. The same balance about the center of mass is
discussed in \cite[Lecture~5, transcript pp.~15--16]{vandiver2011}.
Its formulation uses the particle model's Cartesian moment
arms and center-of-mass map; these are not supplied by an arbitrary
configuration manifold. No rigidity assumption is needed.
\end{remark}

\begin{example}[Angular momentum (moving reference point): zero torque without conservation]
\phantomsection\label{atlas:7.ex1}
\label{ex:moving-origin-free}
Take the \hyperref[ex:particles]{Newtonian particle model} with
\(N=1\), \(d=2\), \(m_1>0\), \(D=\R\times TQ\), and
\(f_1=f_1^{\mathrm{ext}}=0\). Let \(e_1,e_2\) be the standard basis
of \(\R^2\). On \(I=\R\), let \(\gamma\) be the motion specified by
\(\gamma_1(t)=t e_1\), and set \(b(t):=t e_2\).
For \(m=(m_1)\),
\[
L_{m,\gamma;b}(t)=m_1t\,e_1\wedge e_2,\qquad
\frac{d}{dt}L_{m,\gamma;b}(t)=m_1e_1\wedge e_2\ne0.
\]
The force and its torque about \(b(t)\) vanish identically.
The derivative is exactly
\(-\dot b(t)\wedge p_{\mathrm{tot}}(\ell_\gamma(t))\).
Thus uniform motion of the reference point alone does not remove
the correction for the angular momentum defined above.
\end{example}

\subsection{Center-of-mass and relative kinetic energy}

\begin{definition}[Center-of-mass velocity]
\label{def:cm-velocity}
For a Newtonian particle model \(\mathcal M_F\) on \(D\),
with masses \(m_1,\ldots,m_N\) and positions in \(\R^d\), the
\emph{center-of-mass velocity} is the observable
\[
V_{\mathrm{cm}}:D\to\R^d,\qquad
V_{\mathrm{cm}}\bigl((t,(q,v_q))\bigr)
:=\frac{\sum_i m_i v_i}{\sum_i m_i}.
\]
\end{definition}

\begin{definition}[Center-of-mass kinetic energy]
\label{def:cm-kinetic}
For a Newtonian particle model \(\mathcal M_F\) on \(D\),
with masses \(m_1,\ldots,m_N\) and center-of-mass velocity
\(V_{\mathrm{cm}}:D\to\R^d\), the \emph{center-of-mass kinetic energy} is
\[
K_{\mathrm{cm}}:D\to\R,\qquad
K_{\mathrm{cm}}(z):=\frac12\left(\sum_i m_i\right)
\|V_{\mathrm{cm}}(z)\|^2.
\]
\end{definition}

\begin{definition}[Relative kinetic energy]
\label{def:relative-kinetic}
For a Newtonian particle model \(\mathcal M_F\) on \(D\),
with masses \(m_1,\ldots,m_N\) and center-of-mass velocity
\(V_{\mathrm{cm}}:D\to\R^d\), the \emph{relative kinetic energy} is
\[
K_{\mathrm{rel}}:D\to\R,\qquad
K_{\mathrm{rel}}(z):=\frac12\sum_i m_i
\|v_i-V_{\mathrm{cm}}(z)\|^2,
\quad z=(t,(q,v_q))\in D.
\]
\end{definition}

\begin{remark}
For an admissible history \(\gamma\in\operatorname{Adm}_D(I)\),
\(V_{\mathrm{cm}}\circ\ell_\gamma=(c\circ\gamma)'\).
Subtracting this common velocity retains motion about the center
of mass, including rotation and deformation. The axes remain
parallel to the fixed Cartesian axes. This is a translation of
the description; no rigid-body assumption is imposed.
\end{remark}

\begin{statementproof}
\begin{theorem}[König's theorem]
\label{prop:kinetic-decomposition}
Let \(\mathcal M_F=(Q,D,g,\nabla^0,F)\) be a Newtonian particle model.
Then
\[
K_g=K_{\mathrm{cm}}+K_{\mathrm{rel}}\qquad\text{on }D.
\]
\end{theorem}
\begin{proof}
At each \(z=(t,(q,v_q))\in D\),
\[
\sum_i m_i\bigl(v_i-V_{\mathrm{cm}}(z)\bigr)=0.
\]
Expand each squared norm in
\[
2K_g(z)=\sum_i m_i
\bigl\|V_{\mathrm{cm}}(z)+(v_i-V_{\mathrm{cm}}(z))\bigr\|^2.
\]
The cross terms vanish by the preceding identity; the remaining
terms are \(2K_{\mathrm{cm}}(z)+2K_{\mathrm{rel}}(z)\).
\end{proof}
\end{statementproof}

\begin{remark}
This is the classical decomposition known as K\"onig's theorem;
see \cite[Section~1.3.2, equation~(1.23)]{tongdynamics}.
It is an identity in the masses and velocities. Action--reaction,
centrality, and conservation assumptions are unnecessary.
Force hypotheses enter when these energies are differentiated
along motions.
\end{remark}

\begin{statementproof}
\begin{proposition}[Center-of-mass kinetic-energy balance]
\label{prop:cm-kinetic-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and \(t\in I\),
\[
\frac{d}{dt}(K_{\mathrm{cm}}\circ\ell_\gamma)(t)
=\left\langle\sum_i f_i^{\mathrm{ext}}(\ell_\gamma(t)),
V_{\mathrm{cm}}(\ell_\gamma(t))\right\rangle.
\]
\end{proposition}
\begin{proof}
Since \(p_{\mathrm{tot}}=(\sum_i m_i)V_{\mathrm{cm}}\),
Theorem~\ref{thm:momentum-balance} gives
\[
\left(\sum_i m_i\right)(V_{\mathrm{cm}}\circ\ell_\gamma)'(t)
=\sum_i f_i^{\mathrm{ext}}(\ell_\gamma(t)).
\]
Differentiate the defining squared norm of \(K_{\mathrm{cm}}\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Relative kinetic-energy balance]
\label{prop:relative-kinetic-balance}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\), and \(t\in I\),
with \(z=\ell_\gamma(t)\),
\[
\begin{aligned}
\frac{d}{dt}(K_{\mathrm{rel}}\circ\ell_\gamma)(t)
={}&\sum_i\left\langle f_i^{\mathrm{ext}}(z),
\dot\gamma_i(t)-V_{\mathrm{cm}}(z)\right\rangle\\
&+\sum_{i<j}\left\langle f_{ij}(z),
\dot\gamma_i(t)-\dot\gamma_j(t)\right\rangle.
\end{aligned}
\]
\end{proposition}
\begin{proof}
The terms containing \((V_{\mathrm{cm}}\circ\ell_\gamma)'(t)\)
cancel because
\(\sum_i m_i(\dot\gamma_i(t)-V_{\mathrm{cm}}(z))=0\). Thus
\[
\frac{d}{dt}(K_{\mathrm{rel}}\circ\ell_\gamma)(t)
=\sum_i\left\langle f_i(z),
\dot\gamma_i(t)-V_{\mathrm{cm}}(z)\right\rangle
\]
by Proposition~\ref{prop:particle-equations}. Substitute the interaction
decomposition. Each internal pair contributes
\(\langle f_{ij}(z),\dot\gamma_i(t)-\dot\gamma_j(t)\rangle\)
by action--reaction, giving the stated formula.
\end{proof}
\end{statementproof}

\begin{remark}
Equal-and-opposite forces cancel as vectors, but their powers are
evaluated on different velocities. The surviving pair power can
change relative kinetic energy even when the external resultant
vanishes. Centrality does not in general remove this term.
The distinction between internal force cancellation and internal work
also appears in \cite[Section~1.3.2, equation~(1.24)]{tongdynamics}.
\end{remark}

\begin{example}[Internal damping: momentum conservation with kinetic-energy loss]
\phantomsection\label{atlas:7.ex2}
\label{ex:internal-damping}
Take \(N=2\), \(d=1\), \(m_1=m_2=m>0\),
\(D=\R\times T\R^2\), and a constant \(b>0\). Prescribe
\[
f_1^{\mathrm{ext}}=f_2^{\mathrm{ext}}=0,\qquad
f_{12}\bigl((t,(q,v_q))\bigr):=-b(v_1-v_2),\qquad
f_{21}:=-f_{12}.
\]
Set \(f_1:=f_{12}\) and \(f_2:=f_{21}\). These smooth resultant
laws determine a Newtonian particle model \(\mathcal M_F\),
with the displayed reciprocal and central interaction decomposition.
For every nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\),
Theorem~\ref{thm:momentum-balance} and
Proposition~\ref{prop:relative-kinetic-balance} give
\[
\begin{aligned}
\frac{d}{dt}(p_{\mathrm{tot}}\circ\ell_\gamma)(t)&=0,\\
\frac{d}{dt}(K_{\mathrm{rel}}\circ\ell_\gamma)(t)
&=-b\bigl(\dot\gamma_1(t)-\dot\gamma_2(t)\bigr)^2.
\end{aligned}
\]
Thus momentum conservation permits relative kinetic-energy loss.
\end{example}

\subsection{Internal actuation and center-of-mass motion}

\begin{statementproof}
\begin{theorem}[No internal propulsion: uniform center-of-mass motion]
\label{cor:no-internal-propulsion}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\)
particles in \(\R^d\), domain \(D\), masses \(m=(m_i)_{i=1}^N\),
and a reciprocal interaction decomposition
\(f_i=f_i^{\mathrm{ext}}+\sum_{j\ne i}f_{ij}\).
Assume \(\sum_{i=1}^N f_i^{\mathrm{ext}}=0\) on \(D\).
For every nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\),
\[
\forall s,t\in I,\qquad
(c\circ\gamma)(t)
=(c\circ\gamma)(s)+(t-s)V_{\mathrm{cm}}(\ell_\gamma(s)).
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:momentum-balance} makes
\(p_{\mathrm{tot}}\circ\ell_\gamma\) constant.
Since \(M:=\sum_i m_i>0\) and
\[
(c\circ\gamma)'=V_{\mathrm{cm}}\circ\ell_\gamma
=\frac{p_{\mathrm{tot}}\circ\ell_\gamma}{M},
\]
integration between \(s\) and \(t\) gives the identity.
\end{proof}
\end{statementproof}

\begin{remark}
If the total momentum vanishes at one time in \(I\), the center of
mass remains fixed. Internal actuation may change the configuration, orientation,
or relative kinetic energy, but cannot change this whole-system
motion. Individual parts may still move. This is the isolated-system
consequence of Newton's Corollary~IV to the laws of motion
\cite{newton1846}; Feynman illustrates it by people moving inside a
spaceship \cite[\S18--1]{feynman1963force}.
The hypotheses concern a fixed collection of constant-mass particles
with reciprocal internal forces. A support can supply an external
reaction even when it does no work; expelled matter or an omitted
field can carry momentum. Such exchanges must be included before
applying the theorem.
\end{remark}

\section{Identification in Particle Systems}
\label{sec:particle-identification}

\subsection{Mass ratios from particle histories}

\begin{definition}[Balance operator of a particle history]
\label{def:balance-operator}
Let \(I\subseteq\R\) be a nonempty open interval,
\(N,d\in\mathbb N_{\geq1}\), and \(\gamma\in C^2(I,(\R^d)^N)\). The
\emph{balance operator of \(\gamma\)} is the linear map
\[
B_\gamma:\R^N\longrightarrow
C^0\!\left(I,\R^d\times\Lambda^2(\R^d)\right),
\]
\[
B_\gamma(\mu)(t):=
\left(\sum_{i=1}^N\mu_i\ddot\gamma_i(t),\;
\sum_{i=1}^N\mu_i\gamma_i(t)\wedge\ddot\gamma_i(t)\right).
\]
\end{definition}

\begin{remark}
The history, clock, spatial units, Cartesian description, and particle
labels are fixed. The unknowns are the positive constant masses
satisfying both balance equations.
\end{remark}

\begin{remark}
The balance kernel records the simultaneous zero-resultant and
zero-torque equations from Theorems~\ref{thm:momentum-balance}
and~\ref{thm:angular-balance}. Membership tests those equations;
it does not establish the assumed interaction conditions or recover
an interaction decomposition. The
\hyperref[ex:balanced-unrealizable]{balanced-resultants example}
illustrates this distinction.
\end{remark}

\begin{statementproof}
\begin{proposition}[Mass-ratio identification: balance-kernel criterion]
\label{prop:mass-ratios}
Let \(I\subseteq\R\) be a nonempty open interval,
\(N,d\in\mathbb N_{\geq1}\), \(\gamma\in C^2(I,(\R^d)^N)\), and
\(m\in(0,\infty)^N\) satisfy \(B_\gamma(m)=0\). Then
\[
\ker B_\gamma\cap(0,\infty)^N=\{\lambda m:\lambda>0\}
\quad\Longleftrightarrow\quad
\dim\ker B_\gamma=1
\quad\Longleftrightarrow\quad
\operatorname{rank}B_\gamma=N-1.
\]
\end{proposition}
\begin{proof}
If \(\dim\ker B_\gamma=1\), then \(\ker B_\gamma=\R m\);
its positive vectors are precisely the positive multiples of \(m\).
If \(\dim\ker B_\gamma>1\), choose
\(h\in\ker B_\gamma\setminus\R m\). For sufficiently small
nonzero \(\varepsilon\), every coordinate of \(m+\varepsilon h\)
is positive. This vector lies in \(\ker B_\gamma\) and is not
proportional to \(m\). Rank--nullity gives the last equivalence.
\end{proof}
\end{statementproof}

\begin{remark}
This is the linear-algebra form of Simon's mass-uniqueness question
\cite[Section~II, Definition~3 and Theorems~I and~I\,a]{simon1947}.
His three-dimensional formulation uses both balance equations, and
Theorem~I\,a treats positive masses. The criterion identifies mass
ratios among vectors satisfying those equations; it does not establish
compatibility with a separately prescribed interaction law.
\end{remark}

\begin{example}[A two-particle history determines a mass ratio]
\phantomsection\label{atlas:8.ex1}
\label{ex:two-particle-ratio}
Let \(N=2\), \(d=1\), and
\(\gamma:\R\to\R^2\), \(\gamma(t)=(t^2,-t^2/2)\). Then
\[
B_\gamma(\mu)(t)=(2\mu_1-\mu_2,0),\qquad
\ker B_\gamma\cap(0,\infty)^2
=\{\lambda(1,2):\lambda>0\}.
\]
Thus the balance equations determine \(m_2/m_1=2\).
For each \(\lambda>0\), the particle model on
\(D=\R\times T\R^2\) with masses \((\lambda,2\lambda)\),
\(f_{12}(z)=2\lambda\), \(f_{21}(z)=-2\lambda\), and zero
external forces realizes this history. Centrality is automatic in
one spatial dimension.
\end{example}

\begin{example}[An unaccelerated particle leaves a mass ratio free]
\phantomsection\label{atlas:8.ex2}
\label{ex:free-particle-mass}
Let \(N=3\), \(d=1\), and
\(\gamma:\R\to\R^3\), \(\gamma(t)=(t^2,-t^2,0)\). Then
\[
B_\gamma(\mu)(t)=(2\mu_1-2\mu_2,0),\qquad
\ker B_\gamma\cap(0,\infty)^3
=\{(\lambda,\lambda,\nu):\lambda,\nu>0\}.
\]
The ratio \(m_1/m_2=1\) is fixed; \(m_3/m_1\) is unrestricted.
Every displayed mass vector is realized on
\(D=\R\times T\R^3\) by zero external forces,
\(f_{12}(z)=2\lambda\), \(f_{21}(z)=-2\lambda\), and all other
pair forces zero.
\end{example}

\subsection{Spring parameters from histories}

\begin{statementproof}
\begin{definition}[Hooke's law: two-particle spring model]
\label{ex:spring-presentation}
Fix \(\ell,m_1,m_2,k>0\), and put
\[
Q=\R^2,\qquad
D:=\{(t,(q,v_q))\in\R\times TQ:q_1<q_2\}.
\]
The \emph{two-particle spring model with rest length \(\ell\)}
\(\mathcal M_{F,m_1,m_2,k}\) is the Newtonian particle model of
Definition~\ref{def:particles} with \(N=2\), \(d=1\), masses
\(m_1,m_2\), domain \(D\), and resultant forces
\[
f_1\bigl((t,(q,v_q))\bigr):=k(q_2-q_1-\ell),\qquad
f_2:=-f_1.
\]
\end{definition}
\begin{proof}
The set \(D\) is nonempty and open. Both forces are smooth, so these
data satisfy Definition~\ref{def:particles}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Mechanical-energy conservation (two-particle spring)]
\label{prop:spring-energy}
Fix \(\ell,m_1,m_2,k>0\), and let \(\mathcal M_{F,m_1,m_2,k}\) be the
\hyperref[ex:spring-presentation]{two-particle spring model} with rest length \(\ell\).
Write \(D\) for its evolution domain and define
\[
E:D\to\R,\qquad E\bigl((t,(q,v_q))\bigr)
:=\frac12\bigl(m_1v_1^2+m_2v_2^2+k(q_2-q_1-\ell)^2\bigr).
\]
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathcal M_{F,m_1,m_2,k}}(I)\),
\(E\circ\ell_\gamma\) is constant on \(I\).
\end{proposition}
\begin{proof}
Let \(F\) be the model's force law, \(Q=\R^2\), and
\[
U_k:\R\times Q\to\R,\qquad U_k((t,q)):=\frac{k}{2}(q_2-q_1-\ell)^2.
\]
For \(z=(t,(q,v_q))\in D\) and \(w\in T_qQ\), differentiation gives
\[
d_QU_k((t,q))[w]
 =k(q_2-q_1-\ell)(w_2-w_1)=-F((t,(q,v_q)))[w].
\]
Thus \((U_k,0)\) is a potential decomposition and \(E\) is its
mechanical energy. Since \(\partial_tU_k=0\) and \(\nabla^0g=0\),
Theorem~\ref{cor:energy-conservation} gives conservation.
\end{proof}
\end{statementproof}

\begin{remark}
This is an ideal massless linear spring between ordered particles:
extension pulls them together and compression pushes them apart.
The domain ends at coincidence. The spring law and its parameters
are supplied for the identification problem; they are not inferred
merely by naming \(m_i\ddot\gamma_i\) a force.
See \cite[\S\S12--1 and~21--2]{feynman1963force} for the prescribed-force
distinction and the ideal linear spring.
\end{remark}

\begin{statementproof}
\begin{proposition}[Spring-parameter identification (particle histories)]
\label{prop:spring-full-identification}
Fix \(\ell,m_1,m_2,k>0\). Let \(\mathcal M_{F,m_1,m_2,k}\) be the
two-particle spring model with rest length \(\ell\) and domain
\(D:=\{(t,(q,v_q))\in\R\times T\R^2:q_1<q_2\}\).
Let \(I\subseteq\R\) be a nonempty open interval and
\(\gamma\in\operatorname{Adm}_D(I)\).
Set \(e_\gamma:I\to\R\),
\(e_\gamma(t):=\gamma_2(t)-\gamma_1(t)-\ell\).
Choose \(t_*\in I\) with \(e_\gamma(t_*)\ne0\), and put
\[
\rho_1:=\frac{\ddot\gamma_1(t_*)}{e_\gamma(t_*)},
\qquad
\rho_2:=-\frac{\ddot\gamma_2(t_*)}{e_\gamma(t_*)}.
\]
Then
\[
\begin{gathered}
\gamma\in\operatorname{Mot}_{\mathcal M_{F,m_1,m_2,k}}(I)
\\[2pt]
\Longleftrightarrow\qquad
\left\{
\begin{aligned}
&m_1\rho_1=m_2\rho_2=k,\\
&\forall t\in I,\quad
\ddot\gamma_1(t)=\rho_1e_\gamma(t),\quad
\ddot\gamma_2(t)=-\rho_2e_\gamma(t).
\end{aligned}
\right.
\end{gathered}
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:particle-equations}, compatibility with a
parameter triple is equivalent to
\[
m_1\ddot\gamma_1=ke_\gamma,\qquad
m_2\ddot\gamma_2=-ke_\gamma\qquad\text{on }I.
\]
For a motion, evaluation at \(t_*\) gives
\(\rho_i=k/m_i\); substitution proves both conditions on the right.
Conversely, multiplying the two stated acceleration identities by
\(m_1,m_2\), respectively, and using \(m_i\rho_i=k\) gives both
particle equations on \(I\).
\end{proof}
\end{statementproof}

\begin{remark}
The criterion distinguishes fitting at one instant from satisfying the
law throughout \(I\). An independently supplied stiffness or reference
mass fixes the remaining common scale. Agreement on \(I\) concerns
only the states visited by the history.
\end{remark}

\begin{example}[An unextended spring gives no mass information]
\phantomsection\label{atlas:8.ex3}
\label{ex:unextended-spring}
Fix \(\ell>0\) and \(b,u\in\R\). The history
\[
\gamma:\R\to\R^2,\qquad
\gamma(t):=(b+ut,b+ut+\ell)
\]
is a motion of \(\mathcal M_{F,m_1,m_2,k}\) for every \(m_1,m_2,k>0\).
Its extension and both accelerations vanish identically, so both
particle equations hold. Even fixing \(k\) leaves every positive
mass pair compatible with this history.
\end{example}

\begin{statementproof}
\begin{proposition}[Mass identification (separation history)]
\label{prop:spring-separation-identification}
Fix \(\ell,k,\beta,m_1,m_2>0\). Let \(\mathcal M_{F,m_1,m_2,k}\) be the
two-particle spring model with rest length \(\ell\).
Let \(I\subseteq\R\) be a nonempty open interval.
Let \(r\in C^2(I,(0,\infty))\) satisfy
\[
\ddot r=-\beta(r-\ell),\qquad r\not\equiv\ell.
\]
Then
\[
\begin{gathered}
\exists\gamma\in\operatorname{Mot}_{\mathcal M_{F,m_1,m_2,k}}(I),
\quad\gamma_2-\gamma_1=r
\\[2pt]
\Longleftrightarrow\qquad
\frac1{m_1}+\frac1{m_2}=\frac{\beta}{k}.
\end{gathered}
\]
\end{proposition}
\begin{proof}
Subtracting the particle equations gives
\(\ddot r=-k(1/m_1+1/m_2)(r-\ell)\).
Since \(r-\ell\) is nonzero somewhere, comparison proves necessity.
Conversely, under the stated mass relation, put
\[
\gamma_1(t):=-\frac{m_2}{m_1+m_2}r(t),\qquad
\gamma_2(t):=\frac{m_1}{m_1+m_2}r(t).
\]
This history is admissible because \(r>0\), has separation \(r\),
and satisfies
\(m_1\ddot\gamma_1=k(r-\ell)\),
\(m_2\ddot\gamma_2=-k(r-\ell)\).
Proposition~\ref{prop:particle-equations} proves sufficiency.
\end{proof}
\end{statementproof}

\begin{remark}
Here the supplied observation is only separation; the individual
histories may differ between compatible models. The data fix
the combination \(m_1m_2/(m_1+m_2)=k/\beta\), not either mass
separately. This is the classical reduced-mass dependence of the
two-body problem; see \cite[Section~2.5.4, equation~(2.107)]{tongdynamics}.
\end{remark}

\subsection{Identification of central pair forces}
\label{sec:pair-identification}

\begin{remark}
Fix the particle masses, clock, Cartesian description, and external
forces. The particle equations then recover net forces from the
accelerations. Recovering individual pair contributions is a further
question: Simon distinguishes resultant forces from their components
and discusses additional restrictions needed for identification
\cite[Section~V, Definitions~10--15]{simon1947}.
The following construction fixes the allowed pairs and imposes both
centrality and action--reaction. It does not derive either condition
from the net dynamics.
\end{remark}

\begin{definition}[Equilibrium operator (central pair forces)]
\label{def:equilibrium-operator}
Let \(N,d\) be integers with \(N\ge2\), \(d\ge1\), and let
\(\mathscr G\subseteq\{\{i,j\}:1\le i<j\le N\}\) be nonempty.
Let \(q\in(\R^d)^N\) satisfy \(q_i\ne q_j\) for each
\(\{i,j\}\in\mathscr G\).
Equip \(\R^{\mathscr G}\), the space of real families indexed by
\(\mathscr G\), and \((\R^d)^N\) with their Euclidean inner products.
The \emph{equilibrium operator at \(q\) for \(\mathscr G\)} is the linear map
\[
\begin{aligned}
\mathsf A_{\mathscr G,q}:\R^{\mathscr G}&\longrightarrow(\R^d)^N,\\
\bigl(\mathsf A_{\mathscr G,q}\lambda\bigr)_i
&:=\sum_{j:\{i,j\}\in\mathscr G}
\lambda_{\{i,j\}}(q_j-q_i),\qquad 1\le i\le N.
\end{aligned}
\]
\end{definition}

\begin{remark}
One coefficient assigns opposite forces along a pair's separation;
\(\mathsf A_{\mathscr G,q}\) sums their contributions at each particle.
Structural mechanics calls a nonzero element of its kernel a
self-stress \cite[Section~2]{pellegrino1986}: the pair forces are
nonzero but their resultant at every particle vanishes.
Our sign convention gives internal resultants; the cited source uses
balancing applied loads. No elastic law or rigid-bar constraint is
part of this operator.
\end{remark}

\begin{statementproof}
\begin{proposition}[Pair-force solvability (pointwise)]
\label{prop:pointwise-pair-identification}
Let \(N,d\in\mathbb N\), \(N\geq2\), \(d\geq1\), and
\(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\).
Let \(q\in(\R^d)^N\) satisfy \(q_i\ne q_j\) on every pair in \(\mathscr G\),
and put \(\mathsf A:=\mathsf A_{\mathscr G,q}:\R^{\mathscr G}\to(\R^d)^N\).
For every \(h\in(\R^d)^N\),
\[
\{\lambda\in\R^{\mathscr G}:\mathsf A\lambda=h\}\ne\varnothing
\quad\Longleftrightarrow\quad
h\in\operatorname{im}\mathsf A
\quad\Longleftrightarrow\quad
h\perp\ker\mathsf A^{\mathsf T}.
\]
\end{proposition}
\begin{proof}
The first equivalence is the definition of image. The second is
\(\operatorname{im}\mathsf A=(\ker\mathsf A^{\mathsf T})^\perp\)
for finite-dimensional Euclidean spaces.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Pair-force solution family (pointwise)]
\label{prop:pointwise-pair-fiber}
Let \(N,d\in\mathbb N\), \(N\geq2\), \(d\geq1\), and
\(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\).
Let \(q\in(\R^d)^N\) satisfy \(q_i\ne q_j\) on every pair in \(\mathscr G\),
and put \(\mathsf A:=\mathsf A_{\mathscr G,q}:\R^{\mathscr G}\to(\R^d)^N\).
Let \(h\in(\R^d)^N\) and \(\lambda_0\in\R^{\mathscr G}\) satisfy
\(\mathsf A\lambda_0=h\). Then
\[
\{\lambda\in\R^{\mathscr G}:\mathsf A\lambda=h\}
=\lambda_0+\ker\mathsf A.
\]
\end{proposition}
\begin{proof}
Linearity gives
\(\mathsf A\lambda=h\iff\mathsf A(\lambda-\lambda_0)=0\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Pair-force uniqueness (pointwise)]
\label{cor:pointwise-pair-unique}
Let \(N,d\in\mathbb N\), \(N\geq2\), \(d\geq1\), and
\(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\).
Let \(q\in(\R^d)^N\) satisfy \(q_i\ne q_j\) on every pair in \(\mathscr G\),
and put \(\mathsf A:=\mathsf A_{\mathscr G,q}:\R^{\mathscr G}\to(\R^d)^N\).
For every \(h\in\operatorname{im}\mathsf A\),
\[
\bigl(\exists!\lambda\in\R^{\mathscr G},\ \mathsf A\lambda=h\bigr)
\quad\Longleftrightarrow\quad
\ker\mathsf A=\{0\}.
\]
\end{proposition}
\begin{proof}
Choose \(\lambda_0\) with \(\mathsf A\lambda_0=h\).
By Proposition~\ref{prop:pointwise-pair-fiber}, the solution set is
\(\lambda_0+\ker\mathsf A\), which is a singleton exactly when the kernel is zero.
\end{proof}
\end{statementproof}

\begin{example}[Balanced resultants without a central pair realization]
\phantomsection\label{atlas:8.ex4}
\label{ex:balanced-unrealizable}
Take \(N=3\), \(d=2\), and
\(\mathscr G=\{\{1,2\},\{1,3\},\{2,3\}\}\). Set
\[
\begin{aligned}
q_1&=(0,0),& q_2&=(1,0),& q_3&=(2,0),\\
h_1&=(0,1),& h_2&=(0,-2),& h_3&=(0,1).
\end{aligned}
\]
Then \(\sum_i h_i=0\) and \(\sum_i q_i\wedge h_i=0\).
Nevertheless \(h\notin\operatorname{im}\mathsf A_{\mathscr G,q}\):
every pair separation is horizontal, so every component of
\(\mathsf A_{\mathscr G,q}\lambda\) is horizontal.
Thus zero total force and torque do not suffice for such a realization.
\end{example}

\begin{definition}[Central pair-force realization]
\label{def:pair-realization}
Let \(\mathcal M_F\) be a \hyperref[ex:particles]{Newtonian particle model}
with \(N\ge2\) particles in \(\R^d\), evolution domain \(D\),
masses \(m_i>0\), and resultant force laws \(f_i\in C^1(D,\R^d)\).
Fix external force laws \(f_i^{\mathrm{ext}}\in C^1(D,\R^d)\)
for \(1\le i\le N\).
Fix \(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\),
and suppose that
\(q_i\ne q_j\) for every \(z=(t,(q,v_q))\in D\) and
\(\{i,j\}\in\mathscr G\).
A map \(\lambda\in C^1(D,\R^{\mathscr G})\) is called a
\emph{central pair-force realization of \(\mathcal M_F\) relative to
\((f_i^{\mathrm{ext}})\) and \(\mathscr G\)} if and only if
\[
\forall z=(t,(q,v_q))\in D,\qquad
\mathsf A_{\mathscr G,q}\lambda(z)
=\bigl(f_i(z)-f_i^{\mathrm{ext}}(z)\bigr)_{i=1}^N.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Central pair-force correspondence]
\label{prop:pair-coefficient-correspondence}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\geq2\)
particles in \(\R^d\), domain \(D\), and resultant laws
\(f_i\in C^1(D,\R^d)\). Fix external laws
\(f_i^{\mathrm{ext}}\in C^1(D,\R^d)\) and
\(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\).
Assume \(q_i\ne q_j\) for all \((t,(q,v_q))\in D\) and
\(\{i,j\}\in\mathscr G\).
The assignment
\[
\lambda\longmapsto(f_{ij})_{i\ne j},\qquad
f_{ij}(z):=
\begin{cases}
\lambda_{\{i,j\}}(z)(q_j-q_i),&\{i,j\}\in\mathscr G,\\
0,&\{i,j\}\notin\mathscr G,
\end{cases}
\qquad z=(t,(q,v_q))\in D,\quad i\ne j
\]
is a bijection between central pair-force realizations and \(C^1\)
interaction decompositions with the prescribed external forces that
satisfy action--reaction, centrality, and \(f_{ij}=0\) on disallowed pairs.
Its inverse assigns, for each allowed pair \(\{i,j\}\) with \(i<j\),
\[
\lambda_{\{i,j\}}(z):=
\frac{\langle f_{ij}(z),q_j-q_i\rangle}{\|q_j-q_i\|^2},
\qquad z=(t,(q,v_q))\in D.
\]
\end{proposition}
\begin{proof}
The displayed pair laws are \(C^1\), reciprocal, and central.
Their sum on each particle is the corresponding component of
\(\mathsf A_{\mathscr G,q}\lambda(z)\), hence equals
\(f_i(z)-f_i^{\mathrm{ext}}(z)\).
Conversely, the displayed inverse coefficient is \(C^1\) because its
denominator never vanishes. Centrality and reciprocity recover
both ordered pair laws from this unique coefficient.
The decomposition identity gives
\(\mathsf A_{\mathscr G,q}\lambda(z)
=(f_i(z)-f_i^{\mathrm{ext}}(z))_{i=1}^N\).
\end{proof}
\end{statementproof}

\begin{remark}
The pair labels specify which particles receive the forces;
\(\lambda(z)\) may still depend on the entire state. Pair-only
dependence and a physical superposition principle are additional
restrictions, not consequences of the sum.
\end{remark}

\begin{statementproof}
\begin{proposition}[Pair-force identification (regular laws)]
\label{prop:regular-pair-identification}
Let \(\mathcal M_F\) be a Newtonian particle model with \(N\geq2\)
particles in \(\R^d\), domain \(D\), and resultant laws
\(f_i\in C^1(D,\R^d)\). Fix external laws
\(f_i^{\mathrm{ext}}\in C^1(D,\R^d)\) and
\(\varnothing\ne\mathscr G\subseteq\{\{i,j\}:1\leq i<j\leq N\}\).
Assume \(q_i\ne q_j\) for all \((t,(q,v_q))\in D\) and
\(\{i,j\}\in\mathscr G\).
Define \(h\in C^1(D,(\R^d)^N)\) by
\(h(z):=(f_i(z)-f_i^{\mathrm{ext}}(z))_{i=1}^N\), and put
\(\mathsf A_z:=\mathsf A_{\mathscr G,\pi_D(z)}\) for \(z\in D\).
Assume \(\ker\mathsf A_z=\{0\}\) for every \(z\in D\).
Then
\[
\begin{aligned}
&\bigl(\exists!\lambda\in C^1(D,\R^{\mathscr G}),\quad\forall z\in D,\quad
\mathsf A_z\lambda(z)=h(z)\bigr)\\
&\quad\Longleftrightarrow\quad
\forall z\in D,\quad h(z)\in\operatorname{im}\mathsf A_z.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Necessity follows from Proposition~\ref{prop:pointwise-pair-identification}.
Conversely, assume the image condition and define
\[
\lambda:D\to\R^{\mathscr G},\qquad
\lambda(z):=(\mathsf A_z^{\mathsf T}\mathsf A_z)^{-1}
\mathsf A_z^{\mathsf T}h(z).
\]
Injectivity of \(\mathsf A_z\) makes
\(\mathsf A_z^{\mathsf T}\mathsf A_z\) positive definite. The image
condition gives \(\mathsf A_z\lambda(z)=h(z)\).
The entries of \(\mathsf A_z\) depend smoothly on \(\pi_D(z)\),
matrix inversion is smooth on invertible matrices, and \(h\) is \(C^1\).
Thus \(\lambda\in C^1(D,\R^{\mathscr G})\); pointwise uniqueness follows
from Proposition~\ref{cor:pointwise-pair-unique}.
\end{proof}
\end{statementproof}

\begin{remark}
The regular-law result concerns a supplied net law on all of \(D\).
A single observed history supplies force data only along its
time--state history. With fixed mass and reference data, recovery
from all local motions is addressed by
Proposition~\ref{prop:motion-family}.
\end{remark}

\begin{example}[Identical dynamics with different pair forces]
\phantomsection\label{atlas:8.ex5}
\label{ex:pair-force-ambiguity}
Take \(N=3\), \(d=1\), fixed \(m_i>0\), and
\[
Q=\R^3,\qquad
D:=\{(t,(q,v_q))\in\R\times TQ:q_1<q_2<q_3\},
\qquad f_i=f_i^{\mathrm{ext}}=0.
\]
For \(\mathscr G=\{\{1,2\},\{1,3\},\{2,3\}\}\), both the zero map
and the smooth law \(\sigma:D\to\R^{\mathscr G}\) defined by
\[
\sigma\bigl((t,(q,v_q))\bigr):=
\left(\frac1{q_2-q_1},-\frac1{q_3-q_1},\frac1{q_3-q_2}\right)
\]
are central pair-force realizations, with coordinates ordered as
\(\{1,2\},\{1,3\},\{2,3\}\). For every \(z=(t,(q,v_q))\in D\),
\[
\mathsf A_{\mathscr G,q}\sigma(z)
=(1-1,-1+1,1-1)=0.
\]
The second realization has \(f_{12}=1\), \(f_{13}=-1\), and
\(f_{23}=1\), whereas the first has zero pair forces.
Both give exactly the same net equations \(\ddot\gamma_i=0\)
and the same motions in \(D\).
\end{example}

\section{Lagrangian Mechanics and Correspondences}
\label{sec:lagrangian}

\subsection{Lagrangians and regularity}

\begin{definition}[Lagrangian]
\label{def:lagrangian}
Let \(Q\) be a configuration manifold and \(D\subseteq\mathcal E_Q\) an evolution domain.
A \emph{smooth Lagrangian on \(D\)} is a function
\(L\in C^\infty(D,\R)\).
\end{definition}

\begin{remark}
Supplying \(L\) is additional data. It neither follows from calling a
field second-order nor requires \(L\) to equal kinetic minus potential
energy \cite[Sections~7.1--7.4]{marsden1999introduction}.
\end{remark}

\begin{definition}[Canonical momentum]
\label{def:canonical-momentum}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain, and \(L\in C^\infty(D,\R)\).
Its \emph{canonical momentum} at \(z=(t,(q,v_q))\in D\) is
\(p_{L}(z)\in T_q^*Q\), defined by
\[
p_{L}(z)[w_q]:=
\left.\frac{d}{d\varepsilon}\right|_{\varepsilon=0}
 L\bigl((t,(q,v_q+\varepsilon w_q))\bigr)
 \qquad(w_q\in T_qQ).
\]
\end{definition}

\begin{definition}[Velocity Hessian]
\label{def:velocity-hessian}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain, and \(L\in C^\infty(D,\R)\).
Its \emph{velocity Hessian} at \(z=(t,(q,v_q))\in D\) is the symmetric
bilinear form \(W_{L}(z):T_qQ\times T_qQ\to\R\) given by
\[
W_{L}(z)(w_q,r_q):=
\left.\frac{\partial^2}{\partial\varepsilon\,\partial\delta}
\right|_{(\varepsilon,\delta)=(0,0)}
L\bigl((t,(q,v_q+\varepsilon w_q+\delta r_q))\bigr)
\qquad(w_q,r_q\in T_qQ).
\]
\end{definition}

\begin{definition}[Regular Lagrangian]
\label{def:regular-lagrangian}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
The Lagrangian \(L\) is \emph{regular} if and only if
\[
\forall z=(t,(q,v_q))\in D,\qquad
\bigl[w_q\mapsto W_L(z)(w_q,\cdot)\bigr]:T_qQ\to T_q^*Q
\quad\text{is an isomorphism}.
\]
\end{definition}

\begin{definition}[Singular Lagrangian]
\label{def:singular-lagrangian}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
The Lagrangian \(L\) is \emph{singular} if and only if it is not regular.
\end{definition}

\begin{remark}
Regularity asks whether the Euler--Lagrange equations determine
acceleration, not whether a kinetic energy is positive. A regular
velocity Hessian may be indefinite.
\end{remark}

\begin{remark}
A singular Lagrangian may impose constraints rather than prescribe a
second-order field on every state. Singularity alone supplies neither
a constraint algorithm nor a claim of physically nonunique motion.
\end{remark}

\subsection{Action and stationary histories}

\begin{notation}[Curves on closed intervals]
\phantomsection\label{not:closed-interval-curves}
For a smooth manifold \(M\) and \(a<b\), \(C^2([a,b],M)\)
denotes the restrictions of \(C^2\) curves on open intervals containing
\([a,b]\). Endpoint derivatives are those of an extension; their
values are independent of the extension.
\end{notation}

\begin{definition}[Action functional]
\label{def:action}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\), and \(a,b\in\R\), \(a<b\).
The \emph{action functional of \(L\) on \([a,b]\)} is
\[
\mathcal A_{L,[a,b]}:
\left\{\gamma\in C^2([a,b],Q):
\begin{array}{l}
\forall t\in[a,b],\\
(t,(\gamma(t),\dot\gamma(t)))\in D
\end{array}\right\}\longrightarrow\R,
\]
\[
\mathcal A_{L,[a,b]}[\gamma]
:=\int_a^b L\bigl((t,(\gamma(t),\dot\gamma(t)))\bigr)\,dt.
\]
\end{definition}

\begin{definition}[Admissible fixed-endpoint variation]
\label{def:admissible-variation}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(\gamma\in\operatorname{Adm}_D(I)\),
\([a,b]\subset I\), \(a<b\), and \(\varepsilon_0>0\).
A map \(V:(-\varepsilon_0,\varepsilon_0)\times[a,b]\to Q\),
with a \(C^2\) extension to an open neighborhood of its domain,
is an \emph{admissible fixed-endpoint variation of \(\gamma\)
on \([a,b]\)} if and only if
\[
\begin{aligned}
&\forall t\in[a,b],&&V((0,t))=\gamma(t),\\
&\forall |\varepsilon|<\varepsilon_0,&&
V((\varepsilon,a))=\gamma(a),\quad V((\varepsilon,b))=\gamma(b),\\
&\forall |\varepsilon|<\varepsilon_0\ \forall t\in[a,b],&&
\bigl(t,(V((\varepsilon,t)),\partial_tV((\varepsilon,t)))\bigr)\in D.
\end{aligned}
\]
Here \(\partial_tV((\varepsilon,t))\) denotes the velocity of
\(t\mapsto V((\varepsilon,t))\).
\end{definition}

\begin{definition}[Stationary-action history]
\label{def:stationary-history}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\), and
\(\gamma\in\operatorname{Adm}_D(I)\).
The history \(\gamma\) is a \emph{stationary-action history for \(L\)},
or is \emph{stationary for \(L\)}, if and only if
\[
\left.\frac{d}{d\varepsilon}\right|_{0}
\mathcal A_{L,[a,b]}[t\mapsto V((\varepsilon,t))]=0
\]
for every \([a,b]\subset I\), \(a<b\), and every admissible
fixed-endpoint variation \(V\) of \(\gamma\) on \([a,b]\).
\end{definition}

\subsection{Lagrangian formulation}

\begin{definition}[Lagrangian principle: Hamilton's principle (fixed endpoints)]
\label{def:lagrangian-principle}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\),
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Adm}_D(I)\).
The history \(\gamma\) satisfies the \emph{Lagrangian principle for \(L\)}
if and only if it is stationary for \(L\).
\end{definition}

\begin{definition}[Lagrangian model]
\label{def:lagrangian-presentation}
A \emph{Lagrangian model} is a tuple \(\mathcal M_L=(Q,D,L)\)
with
\[
\begin{aligned}
&Q\text{ a configuration manifold},\\
&D\subseteq\mathcal E_Q\text{ an evolution domain},\\
&L\in C^\infty(D,\R).
\end{aligned}
\]
Its principle is the Lagrangian principle.
\end{definition}

\begin{remark}
The stationary-action law is a condition on histories and variations,
imposed before an evolution field is constructed. Neither its
formulation nor the Euler--Lagrange criterion requires an invertible
velocity Hessian. That hypothesis enters the evolution-field
construction.
\end{remark}

\begin{definition}[Lagrangian motion]
\label{def:lagrangian-motion}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model and
\(I\subseteq\R\) a nonempty open interval.
The \emph{Lagrangian motions of \(\mathcal M_L\) on \(I\)} form
\[
\operatorname{Mot}_{\mathcal M_L}(I):=
\{\gamma\in\operatorname{Adm}_D(I):
\gamma\text{ is stationary for }L\}.
\]
\end{definition}

\begin{notation}[Lagrangian realization]
\phantomsection\label{not:lagrangian-realization}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model and
\(\mathscr E=(TQ,D,\Gamma)\) an evolution model.
For every nonempty open interval \(I\subseteq\R\), put
\[
\ell_I:\operatorname{Mot}_{\mathcal M_L}(I)\to C^1(I,D),
\qquad\ell_I(\gamma):=\ell_\gamma.
\]
Write
\[
\mathscr E\realizes \mathcal M_L
\quad\Longleftrightarrow\quad
\mathscr E\realizes_{\ell}(\operatorname{Mot}_{\mathcal M_L}(I))_I,
\qquad\ell:=(\ell_I)_I.
\]
\end{notation}

\begin{statementproof}
\begin{theorem}[Hamilton's principle: Euler--Lagrange criterion]
\label{thm:euler-lagrange}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain, \(L\in C^\infty(D,\R)\), and
\(\gamma\in\operatorname{Adm}_D(I)\).
Then \(\gamma\) is stationary for \(L\) if and only if the following holds:
for every chart \(\varphi:\mathcal U\to\mathcal V\) and every nonempty open interval
\(J\subseteq I\) with \(\gamma(J)\subseteq\mathcal U\), the coordinate history
\(\xi:=\varphi\circ(\gamma|_J)\) satisfies, with
\(L_\varphi:=L\circ\widehat\varphi^{-1}\),
\[
\frac{d}{dt}\left[
 \frac{\partial L_\varphi}{\partial u^i}
 \bigl((t,(\xi(t),\dot\xi(t)))\bigr)\right]
=
\frac{\partial L_\varphi}{\partial x^i}
 \bigl((t,(\xi(t),\dot\xi(t)))\bigr),
\qquad t\in J,\quad i=1,\ldots,\dim Q.
\]
\end{theorem}
\begin{proof}
Fix a chart \(\varphi:\mathcal U\to\mathcal V\) and an interval
\(J\subseteq I\) with \(\gamma(J)\subseteq\mathcal U\).
Put \(\xi:=\varphi\circ(\gamma|_J)\). Choose \([a,b]\subset J\),
\(a<b\), and an admissible fixed-endpoint variation \(V\) of \(\gamma\)
on \([a,b]\). After shrinking its parameter interval, its image lies
in \(\mathcal U\), by compactness of \([a,b]\). Put
\(h(t):=\partial_\varepsilon(\varphi\circ V)((0,t))\).
The first variation of the action is
\[
\delta\mathcal A
 =\left[\sum_i L_{\varphi,u^i}h^i\right]_a^b
 +\int_a^b\sum_i
 \left(L_{\varphi,x^i}-\frac{d}{dt}L_{\varphi,u^i}\right)h^i\,dt,
\]
by differentiation and integration by parts; here all derivatives of
\(L_\varphi\) are evaluated along
\((t,(\xi(t),\dot\xi(t)))\).
Compactly supported coordinate variations are admissible for small
\(\varepsilon\), since \(D\) is open. If a continuous coefficient
in the integral were nonzero, a compactly supported variation of matching
sign would give a nonzero first variation. This proves necessity.
For sufficiency, take any \([a,b]\subset I\) and any admissible
fixed-endpoint variation on \([a,b]\). Subdivide \([a,b]\) into chart
segments and apply the same integration-by-parts formula on each;
the restricted variations need not fix the interior subdivision points.
Interior boundary terms cancel because
they are the intrinsic pairing of \(p_{L}\) with the variation vector;
the endpoint terms vanish. Thus every allowed variation has zero
first variation.
\end{proof}
\end{statementproof}

\begin{remark}
The endpoint condition belongs to the variations used to test a given
history. It does not assert existence or uniqueness for a prescribed
pair of endpoints, and it does not replace initial position and velocity
\cite[Sections~2.1--2.2]{tongdynamics}.
\end{remark}

\begin{remark}
Stationary action need not be a minimum
\cite[Sections~2.1--2.2]{tongdynamics}.
\end{remark}

\subsection{Dynamics and Newtonian correspondence}

\begin{statementproof}
\begin{proposition}[Regular Lagrangian evolution field]
\label{prop:lagrangian-dynamics}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain and \(L\in C^\infty(D,\R)\) regular. There is a unique smooth
\(\Gamma_{L}\in\operatorname{SODE}^1(D)\) whose acceleration components,
in every induced state chart \(\widehat\varphi\), with
\(L_\varphi:=L\circ\widehat\varphi^{-1}\), satisfy
\[
\sum_j L_{\varphi,u^i u^j}\,a_\varphi^j
 =L_{\varphi,x^i}-L_{\varphi,t u^i}
   -\sum_j L_{\varphi,x^j u^i}\,u^j,
\qquad i=1,\ldots,\dim Q,
\]
at every \((t,(x,u))\) in the coordinate domain, with all derivatives
of \(L_\varphi\) evaluated at that state.
\end{proposition}
\begin{proof}
The velocity-Hessian matrix is invertible, so the displayed linear
system defines smooth acceleration functions. Expanding the total
derivative in Theorem~\ref{thm:euler-lagrange} gives exactly this
system. On an overlap of configuration charts \(\varphi,\psi\), put
\(f:=\psi\circ\varphi^{-1}\), restricted to that overlap.
For an admissible history \(\gamma:J\to Q\) whose image lies there,
put \(\xi:=\varphi\circ\gamma\), and let \(E_\varphi\) be the column with
components
\[
(E_\varphi)_i(t):=
\frac{d}{dt}L_{\varphi,u^i}\bigl((t,(\xi(t),\dot\xi(t)))\bigr)
-L_{\varphi,x^i}\bigl((t,(\xi(t),\dot\xi(t)))\bigr).
\]
Define \(E_\psi\) in the other chart. The chain rule gives
\[
E_\varphi(t)=(Df_{\xi(t)})^{\mathsf T}E_\psi(t).
\]
Indeed, differentiating the momentum transformation introduces
derivatives of \(Df\); they cancel the corresponding terms in the
position derivative of \(L_\varphi\).
A local solution of
\(\ddot\xi(t)=a_\varphi((t,(\xi(t),\dot\xi(t))))\)
exists through every state in the overlap and satisfies \(E_\varphi=0\).
Hence \(E_\psi=0\), and uniqueness of the acceleration in the other
chart gives, at every such state,
\[
a_\psi\bigl((t,(f(x),Df_xu))\bigr)
=Df_xa_\varphi\bigl((t,(x,u))\bigr)+D^2f_x[u,u].
\]
Proposition~\ref{prop:gluing-laws} therefore glues these local fields
into a smooth second-order field. Any other field satisfying the
stated equations has the same uniquely determined acceleration
components in every induced chart, and hence equals \(\Gamma_{L}\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Lagrangian realization (regular)]
\label{cor:lagrangian-evolution-motion}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model with \(L\) regular.
The field \(\Gamma_L\) is the unique evolution field
\(\Gamma\) on \(D\) satisfying
\[
\mathscr E=(TQ,D,\Gamma)\text{ is an evolution model},
\qquad\mathscr E\realizes\mathcal M_L.
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:lagrangian-dynamics} supplies the smooth second-order
field \(\Gamma_{L}\). Theorem~\ref{thm:evolution-local} gives local
existence and uniqueness, so \(\mathscr E=(TQ,D,\Gamma_{L})\)
is an evolution model.
For \(\gamma\in\operatorname{Adm}_D(I)\), the Euler--Lagrange equations
on each chart segment are
\[
\sum_j L_{\varphi,u^iu^j}\ddot\xi^j
=L_{\varphi,x^i}-L_{\varphi,tu^i}
 -\sum_j L_{\varphi,x^ju^i}\dot\xi^j,
\]
with derivatives evaluated at \((t,(\xi(t),\dot\xi(t)))\).
Regularity and Proposition~\ref{prop:lagrangian-dynamics} make this
precisely the configuration-motion equation of \(\Gamma_{L}\).
Theorem~\ref{thm:euler-lagrange} and
Proposition~\ref{prop:mechanical-evolution-motion} therefore give
\(\ell_I(\operatorname{Mot}_{\mathcal M_L}(I))=
\operatorname{Mot}_{\mathscr E}(I)\).
Uniqueness follows from Proposition~\ref{prop:realization-unique}.
\end{proof}
\end{statementproof}

\begin{definition}[Associated evolution model (regular Lagrangian)]
\label{def:lagrangian-evolution-model}\label{def:lagrangian-mechanical-model}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model with \(L\) regular.
Its \emph{associated evolution model} is the unique realization from
Theorem~\ref{cor:lagrangian-evolution-motion}:
\[
\mathscr E_{\mathcal M_L}:=(TQ,D,\Gamma_{L}).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Lagrangian--evolution motion correspondence]
\label{prop:lagrangian-motion-correspondence}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model with \(L\) regular.
For every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_L}(I)
\xrightarrow{\ \sim\ }\operatorname{Mot}_{\mathscr E_{\mathcal M_L}}(I),
\qquad \gamma\longmapsto\ell_\gamma,
\]
with inverse \(\eta\mapsto\pi_D\circ\eta\).

\end{proposition}
\begin{proof}
Theorem~\ref{cor:lagrangian-evolution-motion} and
Proposition~\ref{prop:realization-correspondence} give the bijection.
Projection recovers the original history, giving the stated inverse.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Maximality under Lagrangian realization]
\label{cor:lagrangian-motion-extensions}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model with \(L\) regular,
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathcal M_L}(I)\).
The lift \(\ell_\gamma\) is maximal for \(\mathscr E_{\mathcal M_L}\)
if and only if
\[
\begin{gathered}
\forall J\supseteq I\text{ nonempty open interval},\quad
\forall\widetilde\gamma\in\operatorname{Mot}_{\mathcal M_L}(J),\\
\widetilde\gamma|_I=\gamma\quad\Longrightarrow\quad J=I.
\end{gathered}
\]
\end{proposition}
\begin{proof}
The lift and inverse of Proposition~\ref{prop:lagrangian-motion-correspondence}
commute with restriction. They therefore send proper extensions to
proper extensions in both directions.
\end{proof}
\end{statementproof}

\begin{example}[Singular Lagrangian: obstruction to full-domain realization]
\phantomsection\label{atlas:9.ex1}
\label{ex:singular-constraint}
Let \(Q=\R^2\), write \(x=(x^1,x^2)\), and set
\(L((t,(x,u)))=x^1x^2\) on \(\R\times T\R^2\).
The velocity Hessian vanishes. For a history \(\gamma\in C^2(I,Q)\),
let \(\xi:I\to\R^2\) be its Cartesian coordinate history.
The Euler--Lagrange equations are \(\xi^2(t)=0\) and \(\xi^1(t)=0\);
hence the only stationary configuration
history on any interval is \(\gamma(t)=(0,0)\).
No stationary history passes through a nonzero position or velocity.
Thus singularity can remove admissible initial states rather than give
several motions through each state. The Lagrangian model \((Q,\R\times T\R^2,L)\) admits no
evolution realization on the full domain
\(\R\times T\R^2\): an alleged realization would have a local
evolution motion through a nonzero position. Reconstruction
would give a stationary history through that position, a contradiction.
This conclusion fixes the original state space and domain; it does not
exclude a description on a reduced constraint space.
\end{example}

\begin{definition}[Natural Lagrangian]
\label{def:natural-lagrangian}
Let \(Q\) be a configuration manifold and \(g\) a mass metric on \(Q\),
\(B\subseteq\R\times Q\) open, \(U\in C^\infty(B,\R)\), and
\(D\subseteq\mathcal E_Q\) an evolution domain such that \((t,q)\in B\) for every
\((t,(q,v_q))\in D\).
The \emph{natural Lagrangian determined by \((g,U)\) on \(D\)} is
\[
L_{g,U}\bigl((t,(q,v_q))\bigr)
 :=\tfrac12 g_q(v_q,v_q)-U\bigl((t,q)\bigr).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Regularity of a natural Lagrangian]
\label{prop:natural-regularity}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(B\subseteq\R\times Q\) open, and \(U\in C^\infty(B,\R)\).
Let \(D\subseteq\mathcal E_Q\) be an evolution domain with
\((t,q)\in B\) for every \((t,(q,v_q))\in D\), and put \(L:=L_{g,U}\).
Then \(L\) is regular.
\end{proposition}
\begin{proof}
For \(z=(t,(q,v_q))\in D\), fiber differentiation gives
\(W_{L}(z)=g_q\). A mass metric is positive definite,
so its associated map \(g_q^\flat:T_qQ\to T_q^*Q\) is invertible.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Newtonian--Lagrangian correspondence (natural systems)]
\label{thm:newton-lagrange}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(B\subseteq\R\times Q\) open, and \(U\in C^\infty(B,\R)\).
Let \(D\subseteq\mathcal E_Q\) be an evolution domain with
\((t,q)\in B\) for every \((t,(q,v_q))\in D\), and put \(L:=L_{g,U}\).
Set \(F((t,(q,v_q))):=-d_QU((t,q))\) and
\[
\mathcal M_F:=(Q,D,g,\nabla^g,F),\qquad
\mathcal M_L:=(Q,D,L).
\]
Then, for every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_L}(I)=\operatorname{Mot}_{\mathcal M_F}(I).
\]
\end{theorem}
\begin{proof}
Let \(\gamma\in\operatorname{Adm}_D(I)\). In an induced state chart,
write \(\xi=\varphi\circ\gamma\) and
\(L_\varphi=\tfrac12\sum_{j,k}g_{jk}u^ju^k-U\).
The Euler--Lagrange residual is
\[
\begin{aligned}
\frac{d}{dt}L_{\varphi,u^i}-L_{\varphi,x^i}
&=\sum_jg_{ij}\ddot\xi^j
 +\sum_{j,k}\left(\partial_kg_{ij}-\tfrac12\partial_ig_{jk}\right)
   \dot\xi^j\dot\xi^k+\partial_iU\\
&=\sum_jg_{ij}(A_{\nabla^g,\gamma})^j+\partial_iU.
\end{aligned}
\]
Symmetrizing the coefficient of \(\dot\xi^j\dot\xi^k\) gives the
Levi--Civita coefficients. Thus the Euler--Lagrange criterion is
exactly the Newtonian principle for \((g,\nabla^g,F)\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Natural systems: equality of evolution models]
\label{cor:natural-evolution-models}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(B\subseteq\R\times Q\) open, and \(U\in C^\infty(B,\R)\).
Let \(D\subseteq\mathcal E_Q\) be an evolution domain with
\((t,q)\in B\) for every \((t,(q,v_q))\in D\), and put \(L:=L_{g,U}\).
Set \(F((t,(q,v_q))):=-d_QU((t,q))\),
\(\mathcal M_F:=(Q,D,g,\nabla^g,F)\), and
\(\mathcal M_L:=(Q,D,L)\). Then
\[
\mathscr E_{\mathcal M_L}=\mathscr E_{\mathcal M_F}.
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:natural-regularity} supplies Lagrangian regularity.
Theorem~\ref{thm:newton-lagrange} identifies the native motions.
Both realizations use the same time--state lift, so
Proposition~\ref{prop:realization-unique} identifies their fields.
\end{proof}
\end{statementproof}

\begin{remark}
This correspondence uses the metric's Levi--Civita connection and a
potential force. An independently supplied reference connection or an
arbitrary velocity-dependent force does not satisfy these hypotheses
merely because it defines a Newtonian model. This is the natural-system
specialization of the established Lagrangian construction
\cite[Sections~7.3 and~7.5]{marsden1999introduction}.
\end{remark}

\subsection{Symmetry, momentum, and energy}

\begin{definition}[Infinitesimal Lagrangian symmetry (fixed time)]
\label{def:noether-symmetry}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\), and
\(Y\in\mathfrak X^1(Q)\).
The field \(Y\) is an \emph{infinitesimal Lagrangian symmetry of \(L\)
with fixed time} if and only if, for every chart
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\),
\[
\forall (t,(x,u))\in\widehat D_\varphi,\qquad
d(L_\varphi)_{(t,(x,u))}
 \bigl[(0,(Y_\varphi(x),DY_\varphi(x)[u]))\bigr]=0,
\]
where \(L_\varphi:=L\circ\widehat\varphi^{-1}\) and
\[
Y_\varphi(x):=T_{\varphi^{-1}(x)}\varphi
 \bigl[Y(\varphi^{-1}(x))\bigr],\qquad x\in\mathcal V.
\]
\end{definition}

\begin{definition}[Noether momentum]
\label{def:noether-momentum}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\), and
\(Y\in\mathfrak X^1(Q)\).
The \emph{Noether momentum of \(L\) associated with \(Y\)} is
\[
J_{L,Y}:D\to\R,\qquad
J_{L,Y}\bigl((t,(q,v_q))\bigr)
 :=p_L\bigl((t,(q,v_q))\bigr)[Y(q)].
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Noether's first theorem (fixed-time configuration symmetries)]
\label{thm:noether}
Let \(\mathcal M_L=(Q,D,L)\) be a Lagrangian model and
\(Y\in\mathfrak X^1(Q)\) an infinitesimal Lagrangian symmetry of \(L\)
with fixed time. For every nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Mot}_{\mathcal M_L}(I)\),
\[
\forall s,t\in I,\qquad
J_{L,Y}(\ell_\gamma(s))=J_{L,Y}(\ell_\gamma(t)).
\]
\end{theorem}
\begin{proof}
Near any time, choose a configuration chart and put
\(\xi:=\varphi\circ\gamma\),
\(\varpi_i:=L_{\varphi,u^i}\circ\widehat\varphi\circ\ell_\gamma\).
Theorem~\ref{thm:euler-lagrange} and the product rule give
\[
\begin{aligned}
\frac{d}{dt}(J_{L,Y}\circ\ell_\gamma)
 &=\sum_i L_{\varphi,x^i}Y_\varphi^i
   +\sum_{i,j}\varpi_i\,\partial_jY_\varphi^i\,\dot\xi^j\\
 &=dL_\varphi\bigl[(0,(Y_\varphi,DY_\varphi[\dot\xi]))\bigr]=0,
\end{aligned}
\]
with all terms evaluated along the coordinate history.
The derivative vanishes at every time, and \(I\) is an interval.
\end{proof}
\end{statementproof}

\begin{remark}
This is the fixed-time configuration-symmetry case of Noether's first
theorem \cite[Section~1, equation~(4) and Theorem~I]{noether1918}.
The term \(DY_\varphi(x)[u]\) is the velocity change induced by the
configuration variation. No invertibility of the velocity Hessian or global
symmetry flow is required; the conclusion holds along each admitted
stationary history. Transformations of time and invariance up to a
boundary term require additional statements.
\end{remark}

\begin{statementproof}
\begin{proposition}[Noether momentum balance (applied forces)]
\label{prop:noether-forced}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\),
\(F\in\operatorname{Force}^1(D)\), and
\(Y\in\mathfrak X^1(Q)\) an infinitesimal Lagrangian symmetry of \(L\)
with fixed time.
Let \(I\subseteq\R\) be a nonempty open interval and
\(\gamma\in\operatorname{Adm}_D(I)\). Suppose that in every configuration chart
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\), for all
\(t\in I\cap\gamma^{-1}(\mathcal U)\) and \(i\in\{1,\ldots,n\}\),
\[
\frac{d}{dt}L_{\varphi,u^i}\bigl((t,(\xi(t),\dot\xi(t)))\bigr)
 =L_{\varphi,x^i}\bigl((t,(\xi(t),\dot\xi(t)))\bigr)
  +F(\ell_\gamma(t))[\partial_{x^i}|_{\gamma(t)}],
\]
where \(\xi:=\varphi\circ\gamma\) on \(I\cap\gamma^{-1}(\mathcal U)\).
Then
\[
\forall t\in I,\qquad
\frac{d}{dt}(J_{L,Y}\circ\ell_\gamma)(t)
 =F(\ell_\gamma(t))[Y(\gamma(t))].
\]
\end{proposition}
\begin{proof}
The computation in Theorem~\ref{thm:noether} now includes
\[
\sum_i F(\ell_\gamma(t))[\partial_{x^i}|_{\gamma(t)}]
 Y_\varphi^i(\xi(t))
 =F(\ell_\gamma(t))[Y(\gamma(t))].
\]
The symmetry condition cancels the remaining terms.
\end{proof}
\end{statementproof}

\begin{definition}[Cyclic coordinate]
\label{def:cyclic-coordinate}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\),
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\) a chart of \(Q\),
and \(i\in\{1,\ldots,n\}\). Put \(L_\varphi:=L\circ\widehat\varphi^{-1}\).
The coordinate \(x^i\) is \emph{cyclic for \(L\) in \(\varphi\)}
if and only if
\[
\forall\widehat z\in\widehat D_\varphi,\qquad
\partial_{x^i}L_\varphi(\widehat z)=0.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Cyclic coordinate: conserved canonical momentum]
\label{prop:cyclic-momentum}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(L\in C^\infty(D,\R)\), and
\(\gamma\in\operatorname{Adm}_D(I)\) stationary for \(L\).
Let \(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\) be a chart,
\(J\subseteq I\) a nonempty open interval with \(\gamma(J)\subseteq\mathcal U\),
and \(i\in\{1,\ldots,n\}\). If \(x^i\) is cyclic for \(L\) in \(\varphi\), then
\[
\forall s,t\in J,\qquad
p_L(\ell_\gamma(s))[\partial_{x^i}|_{\gamma(s)}]
=p_L(\ell_\gamma(t))[\partial_{x^i}|_{\gamma(t)}].
\]
\end{proposition}
\begin{proof}
Put \(\xi:=\varphi\circ(\gamma|_J)\) and
\(L_\varphi:=L\circ\widehat\varphi^{-1}\). The displayed pairing is
\(L_{\varphi,u^i}((t,(\xi(t),\dot\xi(t))))\).
Its derivative is \(L_{\varphi,x^i}=0\) by
Theorem~\ref{thm:euler-lagrange}.
\end{proof}
\end{statementproof}

\begin{definition}[Lagrangian energy]
\label{def:lagrangian-energy}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Its \emph{Lagrangian energy} is
\[
E_L:D\to\R,\qquad
E_L\bigl((t,(q,v_q))\bigr)
:=p_L\bigl((t,(q,v_q))\bigr)[v_q]-L\bigl((t,(q,v_q))\bigr).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Lagrangian-energy balance]
\label{prop:lagrangian-energy}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain, \(L\in C^\infty(D,\R)\), and let \(\gamma\in\operatorname{Adm}_D(I)\)
be stationary for \(L\).
Then, for every \(t\in I\),
\[
\frac{d}{dt}(E_{L}\circ\ell_\gamma)(t)
 =-\partial_t L(\ell_\gamma(t)).
\]
\end{proposition}
\begin{proof}
Choose a chart \(\varphi:\mathcal U\to\mathcal V\) and an interval
\(J\subseteq I\) with \(\gamma(J)\subseteq\mathcal U\).
Put \(L_\varphi:=L\circ\widehat\varphi^{-1}\),
\(\xi:=\varphi\circ(\gamma|_J)\), and
\(\varpi_i(t):=L_{\varphi,u^i}((t,(\xi(t),\dot\xi(t))))\) for \(t\in J\).
Differentiating \(E_{L}\circ\ell_\gamma=\sum_i\varpi_i\dot\xi^i-L_\varphi\)
cancels the terms \(\varpi_i\ddot\xi^i\). Here \(L_\varphi\) and its
derivatives are evaluated along the coordinate history.
The remaining terms are
\(\sum_i(\dot\varpi_i-L_{\varphi,x^i})\dot\xi^i-L_{\varphi,t}\).
The Euler--Lagrange equations cancel the sum.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Natural Lagrangian energy: mechanical energy]
\label{prop:natural-energy}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(B\subseteq\R\times Q\) open, and \(U\in C^\infty(B,\R)\).
Let \(D\subseteq\mathcal E_Q\) be an evolution domain with
\((t,q)\in B\) for every \((t,(q,v_q))\in D\), and put \(L:=L_{g,U}\).
For every \(z=(t,(q,v_q))\in D\),
\[
E_{L}(z)=K_g(z)+U((t,q)).
\]
\end{proposition}
\begin{proof}
Fix \(z=(t,(q,v_q))\in D\). Fiber differentiation gives
\(p_{L}(z)=g_q^\flat(v_q)\), so \(p_{L}(z)[v_q]=2K_g(z)\).
Consequently,
\[
E_{L}(z)=p_{L}(z)[v_q]-L(z)
      =2K_g(z)-\bigl(K_g(z)-U((t,q))\bigr).
\]
\end{proof}
\end{statementproof}

\begin{example}[Caldirola--Kanai oscillator: energy distinctions]
\phantomsection\label{atlas:9.ex2}
\label{ex:caldirola-kanai}
Let \(Q=\R\), \(D=\R\times T\R\), and \(m,k,\beta>0\).
Under the Cartesian identification \(T\R\cong\R^2\), set
\[
L((t,(x,u)))=e^{\beta t}\left(\tfrac12mu^2-\tfrac12kx^2\right).
\]
Let \(\gamma\in\operatorname{Adm}_D(I)\) be stationary for \(L\), and
let \(\xi:I\to\R\) be its Cartesian coordinate history.
The Hessian is \(me^{\beta t}>0\), and the Euler--Lagrange equation is
\(m\ddot\xi+m\beta\dot\xi+k\xi=0\).
For the constant-mass Newtonian model with force component
\(-m\beta u-kx\), define
\(E_{\rm mech}(z):=\tfrac12mu^2+\tfrac12kx^2\) at
\(z=(t,(x,u))\in D\). Then
\[
E_{L}(z)=e^{\beta t}E_{\rm mech}(z).
\]
Indeed, \(p_{L}(z)\) has scalar component \(me^{\beta t}u\), and substitution
in Definition~\ref{def:lagrangian-energy} gives the displayed energy.
This is the Lagrangian corresponding to Kanai's
Hamiltonian \cite[pp.~440--441]{kanai1948}.
\end{example}

\subsection{Boundary terms}

\begin{statementproof}
\begin{proposition}[Lagrangian boundary-term freedom]
\label{prop:lagrangian-boundary}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain and \(L\in C^\infty(D,\R)\), let
\(\chi\in C^\infty(\R\times Q,\R)\), and define
\[
\widetilde {L}((t,(q,v_q)))
 :=L((t,(q,v_q)))+\partial_t\chi((t,q))+d_Q\chi((t,q))[v_q]
 \qquad((t,(q,v_q))\in D).
\]
Then, for every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Adm}_D(I)\),
\[
\gamma\text{ is stationary for }L
\quad\Longleftrightarrow\quad
\gamma\text{ is stationary for }\widetilde {L}.
\]
\end{proposition}
\begin{proof}
For \([a,b]\subset I\), \(a<b\), the chain rule gives
\[
\mathcal A_{\widetilde L,[a,b]}[\gamma|_{[a,b]}]
-\mathcal A_{L,[a,b]}[\gamma|_{[a,b]}]
=\chi((b,\gamma(b)))-\chi((a,\gamma(a))).
\]
The right-hand side is constant under admissible fixed-endpoint
variations. Thus the first variations agree.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Lagrangian boundary term: canonical momentum]
\label{prop:boundary-quantities}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain,
\(L\in C^\infty(D,\R)\), and \(\chi\in C^\infty(\R\times Q,\R)\).
Put
\[
\widetilde{L}((t,(q,v_q)))
:=L((t,(q,v_q)))+\partial_t\chi((t,q))+d_Q\chi((t,q))[v_q].
\]
Then, for every \(z=(t,(q,v_q))\in D\),
\[
p_{\widetilde{L}}(z)=p_{L}(z)+d_Q\chi((t,q)).
\]
\end{proposition}
\begin{proof}
Differentiate the defining formula once in the velocity variable.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Lagrangian boundary term: velocity Hessian]
\label{prop:boundary-hessian}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain,
\(L\in C^\infty(D,\R)\), and \(\chi\in C^\infty(\R\times Q,\R)\).
Put
\[
\widetilde{L}((t,(q,v_q)))
:=L((t,(q,v_q)))+\partial_t\chi((t,q))+d_Q\chi((t,q))[v_q].
\]
Then \(W_{\widetilde{L}}=W_{L}\) on \(D\).
\end{proposition}
\begin{proof}
The added term is affine in velocity; its second fiber derivative vanishes.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Lagrangian boundary term: energy]
\label{prop:boundary-energy}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\) an evolution domain,
\(L\in C^\infty(D,\R)\), and \(\chi\in C^\infty(\R\times Q,\R)\).
Put
\[
\widetilde{L}((t,(q,v_q)))
:=L((t,(q,v_q)))+\partial_t\chi((t,q))+d_Q\chi((t,q))[v_q].
\]
Then, for every \(z=(t,(q,v_q))\in D\),
\[
E_{\widetilde{L}}(z)=E_{L}(z)-\partial_t\chi((t,q)).
\]
\end{proposition}
\begin{proof}
Substitute Proposition~\ref{prop:boundary-quantities} into the energy
definition. The two terms \(d_Q\chi((t,q))[v_q]\) cancel.
\end{proof}
\end{statementproof}

\begin{remark}
Canonical momentum and Lagrangian energy depend on the chosen
Lagrangian representative, even when its stationary histories do not.
These transformations do not identify
these quantities with measured mechanical momentum or energy without
further structure.
\end{remark}

\begin{remark}
Invariance of the motion equation need not mean strict invariance of
its Lagrangian: the latter may change by a total time derivative.
L\'evy-Leblond's free-particle analysis makes this distinction explicit
\cite[pp.~64--65]{levyleblond1969}. The boundary-term freedom is standard
variational analysis \cite[Section~2.3.3]{tongdynamics}.
\end{remark}

\section{Cotangent Hamiltonian Mechanics and Correspondences}
\label{sec:hamiltonian}

\subsection{Cotangent geometry}

\begin{definition}[Cotangent phase space]
\label{def:phase-space}
For a configuration manifold \(Q\), its \emph{cotangent phase space} is
\[
\mathcal P_Q:=T^*Q=\{(q,p_q):q\in Q,\ p_q\in T_q^*Q\},
\]
with its standard smooth cotangent-bundle structure
\cite[Chapter~11]{lee2013smooth}.
\end{definition}

\begin{definition}[Cotangent projection]
\label{def:cotangent-projection}
For a configuration manifold \(Q\), the \emph{cotangent projection} is
\[
\rho_Q:\mathcal P_Q\to Q,\qquad\rho_Q((q,p_q)):=q.
\]
\end{definition}

\begin{definition}[Induced cotangent coordinates]
\label{def:cotangent-coordinates}
Let \(Q\) be a configuration manifold and
\(\varphi:U\to V\subseteq\R^n\) a configuration chart of \(Q\).
Its \emph{induced cotangent chart} is
\[
\varphi_{\mathrm{cot}}:\rho_Q^{-1}(U)\to V\times\R^n,\qquad
\varphi_{\mathrm{cot}}((q,p_q))
 :=\left(\varphi(q),\bigl(p_q[\partial_{x^i}|_q]\bigr)_{i=1}^n\right).
\]
Write \((x,p)=\varphi_{\mathrm{cot}}(\zeta)\) for the
\emph{induced cotangent coordinates} of \(\zeta\in\rho_Q^{-1}(U)\).
\end{definition}

\begin{notation}[Differential forms]
\phantomsection\label{sec:forms}
Write \(d\), \(\wedge\), and \(f^*\) for the exterior derivative,
exterior product, and pullback of forms. A two-form is symplectic
when it is closed and nondegenerate
\cite[Chapters~14--15]{lee2013smooth}.
\end{notation}

\begin{definition}[Liouville one-form]
\label{def:liouville-form}
Let \(Q\) be a configuration manifold.
The \emph{Liouville one-form} on \(\mathcal P_Q\) is the smooth
one-form \(\theta_Q\) defined by
\[
(\theta_Q)_\zeta(W_\zeta):=p_q[T_\zeta\rho_Q(W_\zeta)],
\qquad \zeta=(q,p_q)\in\mathcal P_Q,\quad
W_\zeta\in T_\zeta\mathcal P_Q.
\]
\end{definition}

\begin{definition}[Canonical two-form]
\label{def:canonical-form}
Let \(Q\) be a configuration manifold.
The \emph{canonical two-form} on \(\mathcal P_Q\) is
\[
\omega_Q:=-d\theta_Q.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Canonical two-form (cotangent coordinates)]
\label{prop:canonical-coordinate-forms}
Let \(Q\) be a configuration manifold,
\(\varphi:U\to V\subseteq\R^n\) a chart of \(Q\), and
\((x,p)\) its induced cotangent coordinates on \(\rho_Q^{-1}(U)\).
Then
\[
\omega_Q|_{\rho_Q^{-1}(U)}=\sum_{i=1}^n dx^i\wedge dp_i.
\]
\end{proposition}
\begin{proof}
A tangent vector with components \((a,b)\) projects to \(a\).
Thus the Liouville pairing is \(\sum_i p_i a^i\). Apply \(-d\)
to obtain the formula for \(\omega_Q\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Canonical symplectic structure]
\label{prop:canonical-symplectic}
For every configuration manifold \(Q\), the canonical two-form
\(\omega_Q\) is symplectic on \(\mathcal P_Q\).
\end{proposition}
\begin{proof}
Closedness follows from \(d^2=0\). By
Proposition~\ref{prop:canonical-coordinate-forms},
\(\omega_Q((a,b),(c,d))=\sum_i(a^id_i-b_ic^i)\).
If this vanishes for all \((c,d)\), testing \((c,0)\) and \((0,d)\)
gives \(b=0\) and \(a=0\). Thus the form is nondegenerate.
\end{proof}
\end{statementproof}

\begin{remark}
The cotangent bundle carries this structure without a mass metric or a
force law. The Liouville form pairs momentum with the configuration
part of a state variation. The construction and signs follow
\cite[Sections~2.1--2.3]{cannas2006symplectic}.
It supplies phase-space geometry; choosing an evolution requires a
Hamiltonian as additional data.
\end{remark}

\subsection{Hamiltonians and phase histories}

\begin{definition}[Hamiltonian]
\label{def:hamiltonian}
Let \(Q\) be a configuration manifold and
\(\Omega\subseteq\R\times\mathcal P_Q\) nonempty and open.
A \emph{smooth Hamiltonian on \(\Omega\)} is a function
\(H\in C^\infty(\Omega,\R)\).
\end{definition}

\begin{definition}[Admissible phase history]
\label{def:admissible-phase-history}
Let \(Q\) be a configuration manifold,
\(\Omega\subseteq\R\times\mathcal P_Q\) an evolution domain, and
\(I\subseteq\R\) a nonempty open interval.
The \emph{admissible phase histories in \(\Omega\) on \(I\)} form
\[
\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I):=
\{\sigma\in C^1(I,\mathcal P_Q):
\forall t\in I,\ (t,\sigma(t))\in\Omega\}.
\]
\end{definition}

\begin{definition}[Time--phase lift]
\label{def:phase-history-lift}
Let \(Q\) be a configuration manifold,
\(\Omega\subseteq\R\times\mathcal P_Q\) an evolution domain,
\(I\subseteq\R\) a nonempty open interval, and
\(\sigma\in\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I)\).
The \emph{time--phase lift of \(\sigma\)} is
\[
\eta_\sigma:I\to\Omega,\qquad\eta_\sigma(t):=(t,\sigma(t)).
\]
\end{definition}

\subsection{Cotangent Hamiltonian formulation}

\begin{definition}[Hamiltonian principle: Hamilton's equations (symplectic form)]
\label{def:hamiltonian-principle}
Let \(Q\) be a configuration manifold,
\(\Omega\subseteq\R\times\mathcal P_Q\) an evolution domain,
\(H\in C^\infty(\Omega,\R)\),
\(I\subseteq\R\) a nonempty open interval, and
\(\sigma\in\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I)\).
The history \(\sigma\) satisfies the \emph{Hamiltonian principle for \(H\)}
if and only if
\[
\forall t\in I\ \forall w\in T_{\sigma(t)}\mathcal P_Q,\qquad
(\omega_Q)_{\sigma(t)}(\dot\sigma(t),w)
=d_{\mathcal P_Q}H((t,\sigma(t)))[w].
\]
\end{definition}

\begin{definition}[Cotangent Hamiltonian model]
\label{def:cotangent-hamiltonian-presentation}
A \emph{cotangent Hamiltonian model} is a tuple
\(\mathcal M_H=(Q,\Omega,H)\) with
\[
\begin{aligned}
&Q\text{ a configuration manifold},\\
&\Omega\subseteq\R\times\mathcal P_Q\text{ an evolution domain},\\
&H\in C^\infty(\Omega,\R).
\end{aligned}
\]
Its principle is the Hamiltonian principle.
\end{definition}

\begin{definition}[Hamiltonian motion]
\label{def:hamiltonian-motion}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model and
\(I\subseteq\R\) a nonempty open interval.
The \emph{Hamiltonian motions of \(\mathcal M_H\) on \(I\)} form
\[
\operatorname{Mot}_{\mathcal M_H}(I):=
\left\{\sigma\in\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I):
\forall t\in I,\quad
(\omega_Q)_{\sigma(t)}(\dot\sigma(t),\cdot)
=d_{\mathcal P_Q}H((t,\sigma(t)))\right\}.
\]
\end{definition}

\begin{remark}
The symplectic equation is the physical law of the Hamiltonian model.
It uses the supplied Hamiltonian and canonical form without assuming
an evolution field, a Lagrangian, or a mass metric. Nondegeneracy of
\(\omega_Q\) will determine the field; it does not supply the
Hamiltonian or establish the physical applicability of this law.
\end{remark}

\begin{notation}[Hamiltonian realization]
\phantomsection\label{not:hamiltonian-realization}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model and
\(\mathscr E=(\mathcal P_Q,\Omega,\Gamma)\) an evolution model.
For every nonempty open interval \(I\subseteq\R\), put
\[
\ell_I:\operatorname{Mot}_{\mathcal M_H}(I)\to C^1(I,\Omega),
\qquad\ell_I(\sigma):=\eta_\sigma.
\]
Write
\[
\mathscr E\realizes \mathcal M_H
\quad\Longleftrightarrow\quad
\mathscr E\realizes_{\ell}(\operatorname{Mot}_{\mathcal M_H}(I))_I,
\qquad\ell:=(\ell_I)_I.
\]
\end{notation}

\subsection{Hamiltonian dynamics}

\begin{statementproof}
\begin{definition}[Hamiltonian vector field]
\label{def:hamiltonian-field}
Let \(Q\) be a configuration manifold, \(O\subseteq\mathcal P_Q\)
open, and \(h\in C^\infty(O,\R)\). For \(\zeta\in O\), put
\[
(\omega_Q|_O)_\zeta^\flat:T_\zeta O\to T_\zeta^*O,
\qquad v\mapsto(\omega_Q|_O)_\zeta(v,\cdot).
\]
The \emph{Hamiltonian vector field of \(h\)} is
\(X_h\in\mathfrak X^\infty(O)\) defined by
\[
X_h(\zeta):=\bigl((\omega_Q|_O)_\zeta^\flat\bigr)^{-1}(dh_\zeta)
\qquad(\zeta\in O).
\]
\end{definition}

\begin{proof}
By Proposition~\ref{prop:canonical-symplectic}, the canonical form
is nondegenerate, so every displayed linear map is invertible.
In cotangent coordinates its matrix and inverse are constant, while
\(dh\) has smooth components. Thus \(X_h\) is smooth.
The inverse identity gives
\[
(\omega_Q|_O)_\zeta(X_h(\zeta),W_\zeta)=dh_\zeta[W_\zeta]
\qquad(\zeta\in O,\ W_\zeta\in T_\zeta O).
\]
Nondegeneracy makes \(X_h\) the unique field satisfying this identity.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Hamiltonian motion: symplectic and vector-field equations]
\label{prop:hamiltonian-native-equation}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian
model, let \(I\subseteq\R\) be a nonempty open interval, and let
\(\sigma\in\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I)\). Then
\[
\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)
\quad\Longleftrightarrow\quad
\forall t\in I,\quad
\dot\sigma(t)=X_{H_t}(\sigma(t)).
\]
\end{proposition}
\begin{proof}
At each \((t,\sigma(t))\), the Hamiltonian vector field is the
unique vector satisfying the symplectic equation, by nondegeneracy
of the canonical form. Apply this characterization to
\(\dot\sigma(t)\).
\end{proof}
\end{statementproof}

\begin{definition}[Extended Hamiltonian field]
\label{def:extended-hamiltonian-field}
Let \(Q\) be a configuration manifold,
\(\Omega\subseteq\R\times\mathcal P_Q\) an evolution domain, and
\(H\in C^\infty(\Omega,\R)\).
Under the product-tangent identification
\(T_{(t,\zeta)}\Omega\cong T_t\R\times T_\zeta\mathcal P_Q\),
the \emph{extended Hamiltonian field of \(H\)} is
\[
\widehat X_H((t,\zeta))
:=\bigl(\mathbf1_t,X_{H_t}(\zeta)\bigr)
\in T_{(t,\zeta)}\Omega
\qquad((t,\zeta)\in\Omega).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Hamiltonian evolution field]
\label{prop:hamiltonian-evolution-field}
Let \(Q\) be a configuration manifold,
\(\Omega\subseteq\R\times\mathcal P_Q\) an evolution domain,
\(H\in C^\infty(\Omega,\R)\), and
\(\operatorname{pr}_2:\Omega\to\mathcal P_Q\) the phase projection.
The extended field \(\widehat X_{H}\) is the unique smooth
evolution field \(\Gamma\) on \(\Omega\) satisfying
\[
T_z\operatorname{pr}_2[\Gamma(z)]=X_{H_t}(\zeta)
\qquad\bigl(z=(t,\zeta)\in\Omega\bigr).
\]
\end{proposition}
\begin{proof}
In an induced cotangent chart \(\varphi_{\mathrm{cot}}\), write
\[
H_\varphi((t,(x,p)))
 :=H\bigl((t,\varphi_{\mathrm{cot}}^{-1}((x,p)))\bigr)
\]
on the corresponding coordinate domain. The extended field has components
\[
\left(1,\left(
\left(\frac{\partial H_\varphi}{\partial p_i}\right)_{i=1}^{\dim Q},
\left(-\frac{\partial H_\varphi}{\partial x^i}\right)_{i=1}^{\dim Q}
\right)\right).
\]
They are smooth jointly in time and phase coordinates because
\(H\) is smooth on \(\Omega\).
The time component is one, so
\(T_z\tau_\Omega[\widehat X_{H}(z)]=\mathbf 1_t\)
for every \(z=(t,\zeta)\in\Omega\).

The phase projection of \(\widehat X_{H}\) is
\(X_{H_t}\) by construction. Any evolution field satisfying
the displayed condition has this same phase component and the same
unit time component. The product tangent identification therefore
makes it equal to \(\widehat X_{H}\) at every state.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Hamiltonian realization]
\label{prop:hamiltonian-evolution-motion}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model.
The field \(\widehat X_H\) is the unique evolution field
\(\Gamma\) on \(\Omega\) satisfying
\[
\mathscr E=(\mathcal P_Q,\Omega,\Gamma)\text{ is an evolution model},
\qquad\mathscr E\realizes\mathcal M_H.
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:hamiltonian-evolution-field} supplies a smooth
clock-normalized field on the state manifold \(\mathcal P_Q\).
Theorem~\ref{thm:evolution-local} makes
\(\mathscr E=(\mathcal P_Q,\Omega,\widehat X_{H})\)
an evolution model. For an admissible phase history \(\sigma\),
\[
\dot\eta_\sigma(t)=\widehat X_{H}(\eta_\sigma(t))
\quad\Longleftrightarrow\quad
\dot\sigma(t)=X_{H_t}(\sigma(t)).
\]
Proposition~\ref{prop:hamiltonian-native-equation} identifies the right
side with the Hamiltonian principle. Conversely, time normalization
writes each evolution motion uniquely as \(\eta(t)=(t,\sigma(t))\),
and projection gives the same equation. Hence
\(\ell_I(\operatorname{Mot}_{\mathcal M_H}(I))=
\operatorname{Mot}_{\mathscr E}(I)\).
Proposition~\ref{prop:realization-unique} proves uniqueness.
\end{proof}
\end{statementproof}

\begin{definition}[Associated evolution model (cotangent Hamiltonian)]
\label{def:hamiltonian-evolution-model}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model.
Its \emph{associated evolution model} is the unique realization from
Theorem~\ref{prop:hamiltonian-evolution-motion}:
\[
\mathscr E_{\mathcal M_H}:=(\mathcal P_Q,\Omega,\widehat X_{H}).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Hamiltonian--evolution motion correspondence]
\label{prop:hamiltonian-motion-correspondence}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model and
\(\operatorname{pr}_2:\Omega\to\mathcal P_Q\) the phase projection.
For every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_H}(I)
\xrightarrow{\ \sim\ }\operatorname{Mot}_{\mathscr E_{\mathcal M_H}}(I),
\qquad \sigma\longmapsto\eta_\sigma,
\]
with inverse \(\eta\mapsto\operatorname{pr}_2\circ\eta\).
\end{proposition}
\begin{proof}
Theorem~\ref{prop:hamiltonian-evolution-motion} and
Proposition~\ref{prop:realization-correspondence} give the bijection.
Projection recovers the original history, giving the stated inverse.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Maximality under Hamiltonian realization]
\label{cor:hamiltonian-motion-extensions}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model,
\(I\subseteq\R\) a nonempty open interval, and
\(\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)\).
The lift \(\eta_\sigma\) is maximal for \(\mathscr E_{\mathcal M_H}\)
if and only if
\[
\begin{gathered}
\forall J\supseteq I\text{ nonempty open interval},\quad
\forall\widetilde\sigma\in\operatorname{Mot}_{\mathcal M_H}(J),\\
\widetilde\sigma|_I=\sigma\quad\Longrightarrow\quad J=I.
\end{gathered}
\]
\end{proposition}
\begin{proof}
The lift and inverse of Proposition~\ref{prop:hamiltonian-motion-correspondence}
commute with restriction. They therefore send proper extensions to
proper extensions in both directions.
\end{proof}
\end{statementproof}

\begin{remark}
The cotangent construction does not require a mass metric, a
Lagrangian, or a second-order field on \(TQ\). It uses the canonical
cotangent symplectic form and does not define a model on every
symplectic manifold.
\end{remark}

\begin{remark}
Theorem~\ref{thm:local}, the first-integral criterion, and
Proposition~\ref{prop:continuation} apply to the associated Hamiltonian
evolution model.
\end{remark}

\begin{statementproof}
\begin{proposition}[Hamilton's equations (canonical coordinates)]
\label{prop:hamilton-equations}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian
model, let \(I\subseteq\R\) be a nonempty open interval, and let
\(\sigma\in\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I)\).
Then \(\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)\) if and only if
the following holds:
for every configuration chart \(\varphi:U\to V\) and every nonempty
open interval \(J\subseteq I\) with \((\rho_Q\circ\sigma)(J)\subseteq U\),
let \((\xi,\varpi)\) be the expression of \(\sigma|_J\) in the induced
cotangent chart, and write
\(H_\varphi((t,(x,p))):=
H((t,\varphi_{\mathrm{cot}}^{-1}((x,p))))\).
For every \(t\in J\) and \(i=1,\ldots,\dim Q\),
\[
\dot\xi^i(t)=\frac{\partial H_\varphi}{\partial p_i}
 ((t,(\xi(t),\varpi(t)))),\qquad
\dot\varpi_i(t)=-\frac{\partial H_\varphi}{\partial x^i}
 ((t,(\xi(t),\varpi(t)))).
\]
\end{proposition}
\begin{proof}
Writing \(X_{H_t}\) with components \((a,b)\), its defining
identity is \(\sum_i(a^i dp_i-b_i dx^i)=d H_t\).
Thus \(a^i=H_{\varphi,p_i}\) and
\(b_i=-H_{\varphi,x^i}\).
Proposition~\ref{prop:hamiltonian-native-equation} then gives the
motion criterion.
\end{proof}
\end{statementproof}

\begin{example}[Hamiltonian evolution with singular momentum Hessian]
\phantomsection\label{atlas:10.ex1}
\label{ex:hamiltonian-degenerate-momentum}
Let \(Q=\R\), \(\Omega=\R\times T^*\R\), and, in canonical
coordinates, set \(H((t,(x,p)))=x\).
For a phase history with coordinate functions \((\xi,\varpi)\),
Hamilton's equations are \(\dot\xi=0\) and \(\dot\varpi=-1\).
For every initial state \((t_0,(x_0,p_0))\in\Omega\), the unique global
Hamiltonian motion has coordinates
\[
\xi(t)=x_0,\qquad \varpi(t)=p_0-(t-t_0),\qquad t\in\R.
\]
These formulas satisfy the equations and the initial condition, so
the associated evolution model is complete. The momentum Hessian
\(\partial_p^2H\) vanishes, and the velocity rule
\(\dot\xi=0\) cannot recover momentum. Thus this Hamiltonian
construction requires no invertibility of that rule.
\end{example}

\subsection{Legendre correspondence}

\begin{definition}[Legendre map]
\label{def:legendre-map}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Its \emph{time-preserving Legendre map} is
\[
\mathbb F L:D\to\R\times\mathcal P_Q,\qquad
\mathbb F L((t,(q,v_q))):=(t,(q,p_L((t,(q,v_q))))).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Regularity: local Legendre invertibility]
\label{prop:local-legendre}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\). Then
\[
L\text{ is regular}
\quad\Longleftrightarrow\quad
\mathbb F L\text{ is a local diffeomorphism at every }z\in D.
\]
\end{proposition}
\begin{proof}
Choose a configuration chart \(\varphi\) and write
\(L_\varphi:=L\circ\widehat\varphi^{-1}\). In its induced tangent and
cotangent coordinates, the map is
\[
(t,(x,u))\longmapsto
\bigl(t,\bigl(x,L_{\varphi,u}((t,(x,u)))\bigr)\bigr).
\]
Its derivative is block triangular, with diagonal blocks
\(1\), \(I_{\dim Q}\), and \(L_{\varphi,uu}\).
It is invertible exactly when the velocity Hessian is invertible.
The inverse function theorem proves the forward implication; the
chain rule applied to any smooth local inverse proves the converse.
\end{proof}
\end{statementproof}

\begin{definition}[Hyperregular Lagrangian]
\label{def:hyperregular}
Let \(Q\) be a configuration manifold and
\(L\in C^\infty(\R\times TQ,\R)\).
The Lagrangian \(L\) is \emph{hyperregular} if and only if
\[
\mathbb F L:\R\times TQ\longrightarrow\R\times T^*Q
\quad\text{is a diffeomorphism}.
\]
\end{definition}

\begin{example}[Regularity without global Legendre invertibility]
\phantomsection\label{atlas:10.ex2}
\label{ex:regular-not-hyperregular}
On \(Q=\R^2\), with \(D=\R\times T\R^2\), let
\(L((t,(x,u)))=e^{u^1}\cos u^2\).
The momentum components and Hessian determinant are
\[
p=(e^{u^1}\cos u^2,-e^{u^1}\sin u^2),\qquad
\det L_{uu}=-e^{2u^1}\ne0.
\]
Thus \(L\) is regular. Velocities with second components differing
by \(2\pi\) have the same momentum, and zero momentum is never attained.
The Legendre map is therefore neither injective nor surjective, so
\(L\) is not hyperregular.
\end{example}

\begin{definition}[Legendre Hamiltonian]
\label{def:legendre-hamiltonian}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Let \(V\subseteq D\) and \(\Omega\subseteq\R\times\mathcal P_Q\)
be nonempty open sets such that
\(\Phi:=\mathbb F L|_V:V\to\Omega\) is a diffeomorphism.
The \emph{Legendre Hamiltonian on the branch \(V\)} is
\[
H_{L,V}:\Omega\to\R,\qquad H_{L,V}:=(E_L|_V)\circ\Phi^{-1}.
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Lagrangian--Hamiltonian correspondence (regular branch)]
\label{thm:legendre-correspondence}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Let \(V\subseteq D\) and \(\Omega\subseteq\R\times\mathcal P_Q\)
be nonempty open sets such that
\(\Phi:=\mathbb F L|_V:V\to\Omega\) is a diffeomorphism.
Put
\[
\mathcal M_{L,V}:=(Q,V,L|_V),\qquad
\mathcal M_H:=(Q,\Omega,H_{L,V}).
\]
Let \(I\subseteq\R\) be a nonempty open interval.
For every \(\gamma\in\operatorname{Adm}_V(I)\), define
\[
\sigma_\gamma(t):=
 (\gamma(t),p_{L}(\ell_\gamma(t)))\in T^*Q.
\]
The map
\[
\operatorname{Mot}_{\mathcal M_{L,V}}(I)
\longrightarrow\operatorname{Mot}_{\mathcal M_H}(I),\qquad
\gamma\longmapsto\sigma_\gamma
\]
is a bijection with inverse \(\sigma\mapsto\rho_Q\circ\sigma\).
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:local-legendre}, the invertible branch
\(\Phi\) makes \(L|_V\) regular. The function
\(H_{L,V}=E_{L}|_V\circ\Phi^{-1}\) is smooth,
so the stated mechanical models admit their evolution realizations.

Put \(H:=H_{L,V}\), and choose a configuration chart
\(\varphi\). Write \(L_\varphi:=L\circ\widehat\varphi^{-1}\) and
\(H_\varphi((t,(x,p))):=
H((t,\varphi_{\mathrm{cot}}^{-1}((x,p))))\)
on their respective coordinate domains. Write the inverse branch as
\(\lambda((t,(x,p)))=(t,(x,b((t,(x,p)))))\).
As functions on this coordinate domain,
\(H_\varphi=\sum_i p_i b^i-L_\varphi\circ\lambda\) and
\(p_i=L_{\varphi,u^i}\circ\lambda\).
Differentiation therefore cancels every \(db^i\) term and gives
\[
\frac{\partial H_\varphi}{\partial p_i}=b^i,\qquad
\frac{\partial H_\varphi}{\partial x^i}
 =-L_{\varphi,x^i}\circ\lambda,\qquad
\partial_t H_\varphi=-(\partial_t L_\varphi)\circ\lambda.
\]
Along histories below, the derivatives of \(L_\varphi\) are evaluated
on the inverse branch.
A stationary history, with phase coordinates \((\xi,\varpi)\), satisfies
\(\dot\varpi_i=L_{\varphi,x^i}\) and
\(\dot\xi^i(t)=b^i((t,(\xi(t),\varpi(t))))\), which are Hamilton's equations.
Conversely, a Hamiltonian motion is smooth by its smooth ODE;
\(\dot\xi^i=H_{\varphi,p_i}=b^i\) makes its inverse Legendre image
the time--state history of \(\rho_Q\circ\sigma\).
The second Hamilton equation then gives the Euler--Lagrange equations.
The momentum identity and \(\rho_Q\circ\sigma_\gamma=\gamma\)
show that the two constructions are inverse.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Legendre correspondence: evolution fields]
\label{cor:legendre-evolution-fields}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Let \(V\subseteq D\) and \(\Omega\subseteq\R\times\mathcal P_Q\)
be nonempty open sets such that
\(\Phi:=\mathbb F L|_V:V\to\Omega\) is a diffeomorphism.
Then
\[
T_z\Phi[\Gamma_{L|_V}(z)]
 =\widehat X_{H_{L,V}}(\Phi(z))
\qquad(z\in V).
\]
\end{proposition}
\begin{proof}
The branch makes \(L|_V\) regular by
Proposition~\ref{prop:local-legendre}. Choose a local Lagrangian motion
through \(z\), using its evolution realization. Theorem~\ref{thm:legendre-correspondence}
sends it to a Hamiltonian motion. Their lifted histories satisfy
\(\eta_{\sigma_\gamma}=\Phi\circ\ell_\gamma\).
Differentiate this identity at \(z\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Legendre correspondence: preservation of maximality]
\label{cor:legendre-motion-extensions}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(L\in C^\infty(D,\R)\).
Let \(V\subseteq D\) and \(\Omega\subseteq\R\times\mathcal P_Q\)
be nonempty open sets such that
\(\Phi:=\mathbb F L|_V:V\to\Omega\) is a diffeomorphism.
Put \(\mathcal M_{L,V}:=(Q,V,L|_V)\),
\(\mathcal M_H:=(Q,\Omega,H_{L,V})\), and let
\(\gamma\in\operatorname{Mot}_{\mathcal M_{L,V}}(I)\).
Define \(\sigma_\gamma(t):=(\gamma(t),p_{L}(\ell_\gamma(t)))\).
Then
\[
\begin{aligned}
&\nexists\,J\supsetneq I,\ \widetilde\gamma\in\operatorname{Mot}_{\mathcal M_{L,V}}(J),
\quad\widetilde\gamma|_I=\gamma\\
&\quad\Longleftrightarrow\quad
\nexists\,J\supsetneq I,\ \widetilde\sigma\in\operatorname{Mot}_{\mathcal M_H}(J),
\quad\widetilde\sigma|_I=\sigma_\gamma,
\end{aligned}
\]
where \(J\subseteq\R\) ranges over nonempty open intervals.
\end{proposition}
\begin{proof}
The lift and inverse in Theorem~\ref{thm:legendre-correspondence}
commute with restriction, and hence preserve proper extensions.
\end{proof}
\end{statementproof}

\begin{remark}
For regular \(L\), each state has a local inverse Legendre branch;
regularity alone does not guarantee a single inverse branch on an
open neighborhood of \((\mathbb F L\circ\ell_\gamma)(I)\) for an
entire admissible history \(\gamma\in\operatorname{Adm}_D(I)\).
Hyperregularity supplies the global branch \(V=\R\times TQ\).
Hyperregularity does not imply existence of motion for all time.
The geometric correspondence and its time-dependent form are standard
\cite[Theorem~7.4.3 and Exercise~7.1-1]{marsden1999introduction}.
\end{remark}

\begin{statementproof}
\begin{theorem}[Newtonian--Lagrangian--Hamiltonian correspondence]
\label{cor:three-formulations}
Let \(Q\) be a configuration manifold and \(g\) a mass metric on \(Q\), \(B\subseteq\R\times Q\) nonempty and open,
and \(U\in C^\infty(B,\R)\). Set
\[
\begin{aligned}
D_B&:=\{(t,(q,v_q))\in\R\times TQ:(t,q)\in B\},\\
\Omega_B&:=\{(t,(q,p_q))\in\R\times T^*Q:(t,q)\in B\}.
\end{aligned}
\]
Let \(L=L_{g,U}\) on \(D_B\) and
\(F((t,(q,v_q))):=-d_QU((t,q))\).
Define \(H\in C^\infty(\Omega_B,\R)\) by
\[
H((t,(q,p_q)))
 =\tfrac12p_q[g_q^\sharp(p_q)]+U((t,q)).
\]
Let
\[
\mathcal M_F:=(Q,D_B,g,\nabla^g,F),\qquad
\mathcal M_L:=(Q,D_B,L),\qquad
\mathcal M_H:=(Q,\Omega_B,H)
\]
be the resulting Newtonian, Lagrangian, and cotangent Hamiltonian models.
For every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_F}(I)=\operatorname{Mot}_{\mathcal M_L}(I),
\qquad
\operatorname{Mot}_{\mathcal M_L}(I)\xrightarrow{\ \sim\ }
\operatorname{Mot}_{\mathcal M_H}(I),
\quad\gamma\mapsto
\bigl[t\mapsto(\gamma(t),g_{\gamma(t)}^\flat(\dot\gamma(t)))\bigr].
\]
The latter inverse is \(\sigma\mapsto\rho_Q\circ\sigma\).
\end{theorem}
\begin{proof}
Fiber differentiation gives \(p_{L}((t,(q,v_q)))=g_q^\flat(v_q)\).
The smooth inverse is
\((t,(q,p_q))\mapsto(t,(q,g_q^\sharp(p_q)))\).
Both maps preserve \((t,q)\), so they restrict to inverse maps between
the specified open domains. They give the formula for \(H\).
Apply Theorems~\ref{thm:newton-lagrange}
and~\ref{thm:legendre-correspondence}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Energy identification for natural systems]
\label{prop:natural-energy-identification}
Let \(Q\) be a configuration manifold and \(g\) a mass metric on \(Q\), \(B\subseteq\R\times Q\)
nonempty and open, and \(U\in C^\infty(B,\R)\). Set
\[
\begin{aligned}
D_B&:=\{(t,(q,v_q)):(t,q)\in B,\ v_q\in T_qQ\},\\
\Omega_B&:=\{(t,(q,p_q)):(t,q)\in B,\ p_q\in T_q^*Q\},\\
L&:=L_{g,U},\qquad
H((t,(q,p_q))):=\tfrac12p_q[g_q^\sharp(p_q)]+U((t,q)),\\
E((t,(q,v_q)))&:=\tfrac12g_q(v_q,v_q)+U((t,q)).
\end{aligned}
\]
Then, on \(D_B\),
\[
H\circ\mathbb F L=E_{L}=E.
\]
\end{proposition}
\begin{proof}
Definition~\ref{def:legendre-hamiltonian} gives
\(H\circ\mathbb F L=E_{L}\).
Proposition~\ref{prop:natural-energy} gives
\(E_{L}((t,(q,v_q)))=K_g((t,(q,v_q)))+U((t,q))=E((t,(q,v_q)))\).
\end{proof}
\end{statementproof}

\begin{example}[Caldirola--Kanai Hamiltonian]
\phantomsection\label{atlas:10.ex3}
\label{ex:kanai-hamiltonian}
Let \(m,k,\beta>0\), \(Q=\R\), and
\[
L((t,(x,u))):=e^{\beta t}
 \bigl(\tfrac12mu^2-\tfrac12kx^2\bigr).
\]
Its momentum component is \(p=me^{\beta t}u\). The inverse is
\(u=e^{-\beta t}p/m\), so on \(\Omega=\R\times T^*\R\) the Hamiltonian is
\[
H((t,(x,p)))
 =\frac{e^{-\beta t}p^2}{2m}+\frac{k e^{\beta t}x^2}{2}.
\]
Hamilton's equations are
\(\dot\xi=e^{-\beta t}\varpi/m\) and
\(\dot\varpi=-ke^{\beta t}\xi\). Differentiating the first and
substituting the second gives
\(m\ddot\xi+m\beta\dot\xi+k\xi=0\).
This is Kanai's classical Hamiltonian with \(\alpha=\beta\) and
\(\omega^2=k/m\) \cite[pp.~440--441]{kanai1948}.
\end{example}

\subsection{Poisson brackets and observables}

\begin{definition}[Poisson bracket (canonical form)]
\label{def:poisson}
Let \(Q\) be a configuration manifold, let \(O\subseteq\mathcal P_Q\)
be open, and let
\(f,h\in C^\infty(O,\R)\).
Their \emph{canonical Poisson bracket} is
\[
\{f,h\}:O\to\R,\qquad
\{f,h\}(\zeta):=df_\zeta[X_h(\zeta)].
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Poisson algebra of observables]
\label{prop:poisson-algebra}
Let \(Q\) be a configuration manifold and \(O\subseteq\mathcal P_Q\)
open. The bracket on
\(C^\infty(O,\R)\) of Definition~\ref{def:poisson} is bilinear, antisymmetric,
and satisfies the product rule and Jacobi identity:
\[
\{fg,h\}=f\{g,h\}+g\{f,h\},\qquad
\{f,\{g,h\}\}+\{g,\{h,f\}\}+\{h,\{f,g\}\}=0.
\]
Here \(f,g,h\in C^\infty(O,\R)\) are arbitrary.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:hamilton-equations} gives, in cotangent coordinates,
\[
\{f,h\}=\sum_i(f_{x^i}h_{p_i}-f_{p_i}h_{x^i}).
\]
This proves bilinearity,
antisymmetry and the product rule. To check Jacobi, write it as
\(\{f,h\}=\sum_{a,b}\mathbb J^{ab}f_a h_b\), where \(n:=\dim Q\) and
\(\mathbb J=\left(\begin{smallmatrix}0&I_n\\-I_n&0\end{smallmatrix}\right)\)
is constant. After expanding the cyclic sum, terms containing second
derivatives of each one of \(f,g,h\) cancel in pairs by
\(\mathbb J^{ab}=-\mathbb J^{ba}\) and equality of mixed partial derivatives.
No derivatives of \(\mathbb J\) occur. The identity therefore holds in every
cotangent chart, hence globally.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Hamiltonian evolution of observables]
\label{prop:hamilton-observables}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian
model, let \(A\in C^\infty(\Omega,\R)\), and let
\(\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)\).
Then, for every \(t\in I\),
\[
\frac{d}{dt}A((t,\sigma(t)))
 =\partial_tA((t,\sigma(t)))
   +\{A_t,H_t\}(\sigma(t)).
\]
\end{proposition}
\begin{proof}
At each \(t\), apply the chain rule and substitute
\(\dot\sigma(t)=X_{H_t}(\sigma(t))\).
The phase derivative is the bracket by its definition.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Hamiltonian-energy balance]
\label{cor:hamilton-energy}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian
model and \(\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)\).
Then, for every \(t\in I\),
\[
\frac{d}{dt}H((t,\sigma(t)))
 =\partial_t H((t,\sigma(t))).
\]
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:hamilton-observables} with \(A=H\).
Antisymmetry gives \(\{H_t,H_t\}=0\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Conservation of an autonomous Hamiltonian]
\label{cor:hamilton-energy-conservation}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian
model with \(\partial_t H=0\), and let
\(\sigma\in\operatorname{Mot}_{\mathcal M_H}(I)\). Then
\[
\forall s,t\in I,\qquad
H((s,\sigma(s)))=H((t,\sigma(t))).
\]
\end{theorem}
\begin{proof}
Proposition~\ref{cor:hamilton-energy} gives zero derivative on the interval \(I\).
\end{proof}
\end{statementproof}

\begin{remark}
The Poisson bracket expresses the rate of change caused by the
Hamiltonian field; the separate \(\partial_tA\) term records explicit
time dependence of the observable
\cite[Sections~4.1 and~4.3]{tongdynamics}.
\end{remark}

\begin{remark}
Conservation of the Hamiltonian and identification with mechanical
energy are different statements. Proposition~\ref{prop:natural-energy-identification}
supplies the additional energy identification; the
\hyperref[ex:caldirola-kanai]{damped example} shows its limitation.
\end{remark}

\subsection{Time-independent canonical transformations}

\begin{definition}[Canonical transformation (time-independent)]
\label{def:canonical-transformation}
Let \(Q\) be a configuration manifold and
\(O,O'\subseteq\mathcal P_Q\) nonempty and open.
A diffeomorphism \(\Psi:O\to O'\) is called a
\emph{canonical transformation} if and only if
\[
\Psi^*(\omega_Q|_{O'})=\omega_Q|_O.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Canonical covariance of Hamiltonian dynamics]
\label{prop:canonical-covariance}
Let \(Q\) be a configuration manifold, \(O,O'\subseteq\mathcal P_Q\)
nonempty and open, and \(\Psi:O\to O'\) a canonical transformation.
Let \(J\subseteq\R\) be a nonempty open interval and
\(H\in C^\infty(J\times O,\R)\). Define \(H':J\times O'\to\R\) by
\[
H'((t,\zeta')):=H((t,\Psi^{-1}(\zeta'))),
\]
and put
\[
\mathcal M_H:=(Q,J\times O,H),\quad
\mathcal M_H':=(Q,J\times O',H').
\]
For every nonempty open interval \(I\subseteq J\),
\[
\operatorname{Mot}_{\mathcal M_H}(I)
\xrightarrow{\ \sim\ }\operatorname{Mot}_{\mathcal M_H'}(I),
\qquad\sigma\longmapsto\Psi\circ\sigma,
\]
with inverse \(\sigma'\mapsto\Psi^{-1}\circ\sigma'\).
\end{proposition}
\begin{proof}
At \(\zeta\in O\), preservation of \(\omega_Q\) gives, for every
\(W\in T_\zeta O\),
\[
\begin{aligned}
(\omega_Q)_{\Psi(\zeta)}
 (T_\zeta\Psi[X_{H_t}(\zeta)],T_\zeta\Psi[W])
 &=d(H_t)_\zeta[W]\\
 &=d(H'_t)_{\Psi(\zeta)}[T_\zeta\Psi[W]].
\end{aligned}
\]
Surjectivity of \(T_\zeta\Psi\) and nondegeneracy of \(\omega_Q\)
identify the pushed-forward field with \(X_{H'_t}\).
The chain rule and the same argument for \(\Psi^{-1}\) give the
claimed inverse correspondence of histories.
\end{proof}
\end{statementproof}

\begin{example}[Canonical momentum shift]
\phantomsection\label{atlas:10.ex4}
\label{ex:canonical-shift}
Let \(Q\) be a configuration manifold, let \(\chi\in C^\infty(Q,\R)\), and define
\(\Psi((q,p_q)):=(q,p_q+d\chi_q)\).
Its inverse subtracts \(d\chi_q\), and
\[
\Psi^*\theta_Q=\theta_Q+\rho_Q^*(d\chi),\qquad
\Psi^*\omega_Q=\omega_Q.
\]
The first identity follows by evaluating both sides on a tangent
vector and using \(\rho_Q\circ\Psi=\rho_Q\); exterior differentiation
and \(d^2\chi=0\) give the second. Thus \(\Psi\) is canonical.
It realizes the momentum change in
Proposition~\ref{prop:boundary-quantities} when \(\chi\) is time independent;
see \cite[Section~6.6]{marsden1999introduction}.
\end{example}

\begin{remark}
Canonical covariance transforms the Hamiltonian along with the phase
coordinates. It is a symmetry of a fixed Hamiltonian only when that
Hamiltonian is also preserved.
Proposition~\ref{prop:canonical-covariance} fixes \(\Psi\) in time.
A time-dependent transformation adds a transport term and is not
covered by replacing \(\Psi\) with \(\Psi_t\) in its formula.
\end{remark}

\subsection{Symplecticity and phase-volume preservation}

\begin{remark}
Smooth ODE theory supplies smooth local evolutions near every admitted
initial phase state of a smooth Hamiltonian model
\cite{teschl2012ode}. The preservation results below concern these smooth local
Hamiltonian evolutions.
\end{remark}

\begin{definition}[Local Hamiltonian evolution]
\label{def:hamiltonian-evolution}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model,
\(J\subseteq\R\) a nonempty open interval, \(s\in J\), and
\(O\subseteq\Omega_s\) open. A smooth map
\(\Phi:J\times O\to\mathcal P_Q\) is a
\emph{local Hamiltonian evolution of \(\mathcal M_H\) from time \(s\)}
if and only if
\[
\forall\zeta\in O,\qquad
\Phi((s,\zeta))=\zeta,\qquad
[t\mapsto\Phi((t,\zeta))]\in\operatorname{Mot}_{\mathcal M_H}(J).
\]
Write \(\Phi_{t,s}(\zeta):=\Phi((t,\zeta))\).
\end{definition}

\begin{notation}[Contraction and Lie differentiation]
\phantomsection\label{not:form-differentiation}
For a smooth vector field \(X\), contraction inserts \(X\) in the
first slot: \((\iota_X\omega)(Y)=\omega(X,Y)\).
Write \(\mathcal L_X\) for Lie differentiation of forms.
\end{notation}

\begin{statementproof}
\begin{theorem}[Symplecticity of Hamiltonian evolution]
\label{thm:symplectic-evolution}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model,
and let \(\Phi:J\times O\to\mathcal P_Q\) be a local Hamiltonian evolution
of \(\mathcal M_H\) from time \(s\). Then
\[
\Phi_{t,s}^*\omega_Q=\omega_Q|_O\qquad(t\in J).
\]
\end{theorem}
\begin{proof}
Cartan's formula \cite[Section~6.1]{cannas2006symplectic} and the
defining Hamiltonian identity give
\[
\mathcal L_{X_{H_t}}\omega_Q
 =d(\iota_{X_{H_t}}\omega_Q)
   +\iota_{X_{H_t}}d\omega_Q
 =d(d H_t)=0.
\]
Differentiating a pullback along the evolution
\cite[Section~6.1]{cannas2006symplectic} yields
\(\frac{d}{dt}\Phi_{t,s}^*\omega_Q
 =\Phi_{t,s}^*(\mathcal L_{X_{H_t}}\omega_Q)=0\).
At \(t=s\), the map is the identity on \(O\), proving the result.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Liouville's theorem: preservation of phase volume]
\label{cor:liouville}
Let \(\mathcal M_H=(Q,\Omega,H)\) be a cotangent Hamiltonian model,
set \(n:=\dim Q\), and give \(T^*Q\) its symplectic volume form
\(\mu_Q:=\omega_Q^{\wedge n}/n!\).
For every local Hamiltonian evolution of \(\mathcal M_H\)
\(\Phi:J\times O\to\mathcal P_Q\) from time \(s\),
\[
\Phi_{t,s}^*\mu_Q=\mu_Q|_O\qquad(t\in J).
\]
For \(n=0\), the convention is \(\omega_Q^{\wedge0}=1\).
\end{theorem}
\begin{proof}
Pullback commutes with exterior products. Apply
Theorem~\ref{thm:symplectic-evolution} to each factor of
\(\omega_Q^{\wedge n}\).
\end{proof}
\end{statementproof}

\begin{remark}
Symplectic and phase-volume preservation use the fixed symplectic form;
they do not require time independence of \(H\)
\cite[Section~18.1]{cannas2006symplectic}
\cite[Section~4.2]{tongdynamics}.
These conclusions apply on intervals where the evolution exists and
do not assert completeness.
\end{remark}

\subsection{Linear damping in mechanical momentum coordinates}

\begin{statementproof}
\begin{proposition}[Linear damping: obstruction for mechanical phase coordinates]
\label{prop:damping-obstruction}
Let \(m,k,\beta>0\). On \(T^*\R\) with coordinates \((x,p)\),
identify \(p=mu\) with mechanical momentum and set
\[
X=\frac{p}{m}\,\partial_x-(kx+\beta p)\,\partial_p.
\]
There is no smooth Hamiltonian \(H\) on a nonempty open
\(\Omega\subseteq\R\times T^*\R\) such that
\(X_{H_t}=X|_{\Omega_t}\) for every \(t\), with the fixed
canonical form \(\omega_\R=dx\wedge dp\).
\end{proposition}
\begin{proof}
The field satisfies
\[
\iota_X\omega_\R=(kx+\beta p)\,dx+\frac{p}{m}\,dp,
\qquad d(\iota_X\omega_\R)=-\beta\,\omega_\R\ne0.
\]
For a Hamiltonian field the left-hand side is
\(d(d H_t)=0\) on each nonempty time slice, a contradiction.
\end{proof}
\end{statementproof}

\begin{remark}
The obstruction fixes the identification of
phase momentum with mechanical momentum. The
\hyperref[ex:kanai-hamiltonian]{Caldirola--Kanai construction} uses
\(p_{\rm can}=me^{\beta t}u\) instead. At fixed time its phase area is
\(dx\wedge dp_{\rm can}=me^{\beta t}dx\wedge du\).
Contraction in position--velocity or mechanical-momentum coordinates
therefore does not prohibit this different Hamiltonian description.
\end{remark}

\section{Ideal Holonomic Mechanics and Correspondences}
\label{sec:holonomic}

\subsection{Constraints and virtual work}

\begin{definition}[Holonomic constraint (time-independent)]
\label{def:holonomic-constraint}
Let \(M,Q\) be configuration manifolds. A smooth embedding
\(i:Q\hookrightarrow M\) is called a \emph{time-independent holonomic
constraint}.
\end{definition}

\begin{definition}[Configuration degrees of freedom]
\label{def:configuration-degrees-freedom}
For a configuration manifold \(Q\), its number of
\emph{configuration degrees of freedom} is \(\dim Q\).
\end{definition}

\begin{definition}[Induced time--state map]
\label{def:constrained-state-map}
Let \(i:Q\hookrightarrow M\) be a time-independent holonomic constraint.
Its \emph{induced time--state map} is
\[
\widehat i:\mathcal E_Q\to\mathcal E_M,\qquad
\widehat i\bigl((t,(q,v_q))\bigr)
 :=\bigl(t,(i(q),T_qi[v_q])\bigr).
\]
\end{definition}

\begin{definition}[Virtual displacement (holonomic)]
\label{def:virtual-displacement}
Let \(i:Q\hookrightarrow M\) be a time-independent holonomic constraint
and \(q\in Q\). An element \(w_q\in T_qQ\) is called an
\emph{allowed virtual displacement at \(q\)}; its ambient representative
is \(T_qi[w_q]\in T_{i(q)}M\).
\end{definition}

\begin{definition}[Virtual work]
\label{def:virtual-work}
Let \(i:Q\hookrightarrow M\) be a time-independent holonomic constraint,
let \(q\in Q\), and let
\(\alpha\in T_{i(q)}^*M\). The \emph{virtual work of \(\alpha\)} is the
linear functional
\[
\mathcal W_{i,q,\alpha}:T_qQ\to\R,\qquad
\mathcal W_{i,q,\alpha}(w_q):=\alpha[T_qi[w_q]].
\]
\end{definition}

\begin{definition}[Ideal constraint reaction]
\label{def:ideal-reaction}
Let \(i:Q\hookrightarrow M\) be a time-independent holonomic constraint
and \(q\in Q\). The \emph{ideal constraint reactions at \(q\)} form
\[
\mathcal R_{i,q}:=
\{\rho\in T_{i(q)}^*M:\forall w_q\in T_qQ,\ \rho[T_qi[w_q]]=0\}.
\]
\end{definition}

\begin{remark}
A virtual displacement compares allowed configurations at a fixed time;
it is not an extra velocity or a prescribed actual motion.
\end{remark}

\begin{remark}
Ideality is additional mechanical information: the allowed positions
alone do not imply that the reaction does no virtual work.
Holm, Schmah, and Stoica separate the constraint equations from the
normal-force assumption \cite[Section~1.3, pp.~17--18]{holm2009geometric}.
The conormal formulation agrees with the dual holonomic d'Alembert
condition in \cite[Section~3.1]{munozlecanda2021}.
This formulation assumes a fixed constraint; moving constraints
require a separate treatment.
\end{remark}

\subsection{Holonomic Newtonian formulation}

\begin{definition}[Holonomic Newtonian principle: Newton's second law with an ideal reaction]
\label{def:holonomic-principle}
Let \(M,Q\) be configuration manifolds, \(h\) a mass metric on \(M\),
\(i:Q\hookrightarrow M\) a smooth embedding, and
\(D\subseteq\mathcal E_Q\) an evolution domain. Let
\(\widetilde F=(\widetilde F(z))_{z\in D}\) be a covector family with
\[
\widetilde F(z)\in T_{i(\pi_D(z))}^*M\quad(z\in D),\qquad
\bigl[z\mapsto(i(\pi_D(z)),\widetilde F(z))\bigr]\in C^1(D,T^*M).
\]
Let \(I\subseteq\R\) be a nonempty open interval and
\(\gamma\in\operatorname{Adm}_D(I)\), and put \(\beta:=i\circ\gamma\).
The history \(\gamma\) satisfies the \emph{holonomic Newtonian principle
for \((h,i,\widetilde F)\)} if and only if there is a force history
\(\rho\) along \(\beta\) such that
\[
\forall t\in I,\qquad
\rho(t)\in\mathcal R_{i,\gamma(t)},\qquad
h_{\beta(t)}^\flat[A_{\nabla^h,\beta}(t)]
 =\widetilde F(\ell_\gamma(t))+\rho(t).
\]
\end{definition}

\begin{definition}[Holonomic Newtonian model]
\label{def:holonomic-presentation}
A \emph{holonomic Newtonian model} is a tuple
\(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) with
\[
\begin{aligned}
&M,Q\text{ configuration manifolds},\\
&h\text{ a mass metric on }M,\\
&i:Q\hookrightarrow M\text{ a smooth embedding},\\
&D\subseteq\mathcal E_Q\text{ an evolution domain},\\
&\widetilde F(z)\in T_{i(\pi_D(z))}^*M\quad(z\in D),\\
&\bigl[z\mapsto(i(\pi_D(z)),\widetilde F(z))\bigr]
 \in C^1(D,T^*M).
\end{aligned}
\]
Its principle is the holonomic Newtonian principle.
\end{definition}

\begin{definition}[Holonomic Newtonian motion]
\label{def:ideal-motion}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model and
\(I\subseteq\R\) a nonempty open interval.
The \emph{holonomic Newtonian motions of \(\mathcal M_C\) on \(I\)},
or \emph{ideal constrained motions}, form
\[
\operatorname{Mot}_{\mathcal M_C}(I):=
\left\{\gamma\in\operatorname{Adm}_D(I):
\begin{array}{l}
\exists\text{ force history }\rho\text{ along }i\circ\gamma,\quad\forall t\in I,\\
\rho(t)\in\mathcal R_{i,\gamma(t)},\\
h_{i(\gamma(t))}^\flat[A_{\nabla^h,i\circ\gamma}(t)]
=\widetilde F(\ell_\gamma(t))+\rho(t)
\end{array}\right\}.
\]
\end{definition}

\begin{remark}
The physical law combines the ambient Newton equation with
ideality of the reaction. The embedding specifies allowed
configurations, but does not imply this condition on forces.
The reaction is existential data in the native equation; its later
reconstruction and uniqueness are conclusions, not additional
laws.
\end{remark}

\begin{notation}[Holonomic Newtonian realization]
\phantomsection\label{not:holonomic-realization}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model and
\(\mathscr E=(TQ,D,\Gamma)\) an evolution model.
For every nonempty open interval \(I\subseteq\R\), put
\[
\ell_I:\operatorname{Mot}_{\mathcal M_C}(I)\to C^1(I,D),
\qquad\ell_I(\gamma):=\ell_\gamma.
\]
Write
\[
\mathscr E\realizes \mathcal M_C
\quad\Longleftrightarrow\quad
\mathscr E\realizes_{\ell}(\operatorname{Mot}_{\mathcal M_C}(I))_I,
\qquad\ell:=(\ell_I)_I.
\]
\end{notation}

\subsection{Reduction to intrinsic dynamics}

\begin{definition}[Induced force law]
\label{def:induced-force}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model.
Its \emph{induced force law} is the family
\(F_Q(z)\in T_q^*Q\), \(z=(t,(q,v_q))\in D\), defined by
\[
\forall w_q\in T_qQ,\qquad
F_Q(z)[w_q]:=\widetilde F(z)[T_qi[w_q]].
\]
\end{definition}

\begin{notation}[Induced metric]
\phantomsection\label{sec:embedded-prerequisites}
For a smooth embedding \(i:Q\hookrightarrow M\) and a Riemannian
metric \(h\) on \(M\), write
\[
(i^*h)_q(v_q,w_q):=h_{i(q)}(T_qi[v_q],T_qi[w_q])
\qquad(v_q,w_q\in T_qQ).
\]
\end{notation}

\begin{statementproof}
\begin{definition}[Induced Newtonian model]
\label{def:induced-newtonian-presentation}
For a holonomic Newtonian model
\(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\), its
\emph{induced Newtonian model} is
\[
\mathcal M_{F,\mathcal M_C}:=(Q,D,i^*h,\nabla^{i^*h},F_Q).
\]
\end{definition}
\begin{proof}
The induced metric \(i^*h\) is smooth and positive definite because
\(i\) is a smooth embedding. Its Levi--Civita connection exists and
is torsion-free \cite[Chapter~5]{lee2018riemannian}, so it is a
reference connection. The induced force \(F_Q\) is \(C^1\):
its local components are products and sums of the \(C^1\) components
of \(\widetilde F\) and the smooth components of \(Ti\).
Thus \(F_Q\in\operatorname{Force}^1(D)\),
and the displayed tuple is a Newtonian model.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Induced Levi--Civita acceleration]
\label{prop:induced-acceleration}
Let \(M,Q\) be configuration manifolds, \(h\) a mass metric on \(M\),
\(i:Q\hookrightarrow M\) a smooth embedding, and \(g:=i^*h\).
For \(\gamma\in C^2(I,Q)\), put \(\beta:=i\circ\gamma\).
For every \(t\in I\) and \(w\in T_{\gamma(t)}Q\),
\[
h_{\beta(t)}\bigl(A_{\nabla^h,\beta}(t),T_{\gamma(t)}i[w]\bigr)
 =g_{\gamma(t)}\bigl(A_{\nabla^g,\gamma}(t),w\bigr).
\]
\end{proposition}
\begin{proof}
Let \(P_q\) be the \(h\)-orthogonal projection of \(T_{i(q)}M\)
onto \(T_qi(T_qQ)\). Projecting the ambient covariant derivative
and transporting it through \(T_qi\) defines a connection on \(Q\).
It is metric compatible, since pairing with a tangent vector removes
the normal component of the ambient derivative. It is torsion free: for ambient extensions \(\widetilde X,\widetilde Y\)
of the pushed-forward fields,
\([\widetilde X,\widetilde Y](i(q))=T_qi[[X,Y](q)]\).
Uniqueness of the Levi--Civita connection identifies it with \(\nabla^g\).
Applying this identity along \(\gamma\) yields
\[
P_{\gamma(t)}[A_{\nabla^h,\beta}(t)]
 =T_{\gamma(t)}i[A_{\nabla^g,\gamma}(t)].
\]
Pair with \(T_{\gamma(t)}i[w]\) and use the definition of \(g\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[D'Alembert--Lagrange principle (holonomic): ambient--intrinsic correspondence]
\label{thm:holonomic-correspondence}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model. Put \(g:=i^*h\), and let
\(\gamma\in\operatorname{Adm}_D(I)\), with \(\beta=i\circ\gamma\).
The following conditions are equivalent:
\[
\begin{array}{ll}
\textup{(i)}&\gamma\text{ is an ideal constrained motion of }\mathcal M_C;\\[2pt]
\textup{(ii)}&
\bigl(h_{\beta(t)}^\flat[A_{\nabla^h,\beta}(t)]
 -\widetilde F(\ell_\gamma(t))\bigr)[T_{\gamma(t)}i[w]]=0\\
&\hfill(t\in I,\ w\in T_{\gamma(t)}Q);\\[2pt]
\textup{(iii)}&g_{\gamma(t)}^\flat[A_{\nabla^g,\gamma}(t)]
 =F_Q(\ell_\gamma(t))\quad(t\in I).
\end{array}
\]
\end{theorem}
\begin{proof}
The ambient equation forces
\(\rho(t)=h_{\beta(t)}^\flat[A_{\nabla^h,\beta}(t)]
-\widetilde F(\ell_\gamma(t))\).
This family is continuous, and its ideality is precisely (ii).
Hence (i)\(\Longleftrightarrow\)(ii).
By Proposition~\ref{prop:induced-acceleration}, evaluating the residual
in (ii) on \(T_{\gamma(t)}i[w]\) gives
\[
\bigl(g_{\gamma(t)}^\flat[A_{\nabla^g,\gamma}(t)]
       -F_Q(\ell_\gamma(t))\bigr)[w].
\]
Its vanishing for every \(w\) is equality of the two covectors in (iii).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Ideal reaction along a holonomic motion]
\label{cor:holonomic-reaction-unique}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian
model, \(\gamma\in\operatorname{Mot}_{\mathcal M_C}(I)\), and
\(\beta:=i\circ\gamma\). Its unique ideal reaction is
\[
\rho(t)=h_{\beta(t)}^\flat[A_{\nabla^h,\beta}(t)]
 -\widetilde F(\ell_\gamma(t))\qquad(t\in I).
\]
\end{proposition}
\begin{proof}
Rearrange the ambient equation in the holonomic Newtonian principle.
Theorem~\ref{thm:holonomic-correspondence} verifies ideality.
\end{proof}
\end{statementproof}

\begin{remark}
The intrinsic equation removes the unknown reaction from the equation
that determines motion; the ambient equation recovers it afterwards.
Mu\~noz-Lecanda gives this projection and reconstruction in
\cite[Section~3.1]{munozlecanda2021}, and also treats time- and
velocity-dependent applied forces \cite[Section~5]{munozlecanda2021}.
This conclusion uses ideal reactions and the induced metric; an
arbitrary independent reference connection need not satisfy the
projection identity.
\end{remark}

\begin{statementproof}
\begin{theorem}[Holonomic Newtonian realization]
\label{cor:holonomic-evolution-motion}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model.
The field \(\Gamma_{i^*h,\nabla^{i^*h},F_Q}\) is the unique evolution field
\(\Gamma\) on \(D\) satisfying
\[
\mathscr E=(TQ,D,\Gamma)\text{ is an evolution model},
\qquad\mathscr E\realizes\mathcal M_C.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{cor:force-evolution-motion} supplies the evolution realization
of the induced Newtonian model \(\mathcal M_{F,\mathcal M_C}\).
Theorem~\ref{thm:holonomic-correspondence} gives
\(\operatorname{Mot}_{\mathcal M_C}(I)
=\operatorname{Mot}_{\mathcal M_{F,\mathcal M_C}}(I)\)
for every nonempty open interval \(I\). Thus the same field realizes
\(\mathcal M_C\). Proposition~\ref{prop:realization-unique} gives uniqueness.
\end{proof}
\end{statementproof}

\begin{definition}[Associated evolution model (holonomic Newtonian)]
\label{def:holonomic-evolution-model}\label{def:holonomic-mechanical-model}
Let \(\mathcal M_C\) be a holonomic Newtonian model with data
\((M,h,Q,i,D,\widetilde F)\).
Its \emph{associated evolution model} is the unique realization from
Theorem~\ref{cor:holonomic-evolution-motion}:
\[
\mathscr E_{\mathcal M_C}:=(TQ,D,\Gamma_{i^*h,\nabla^{i^*h},F_Q}).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Holonomic Newtonian--evolution motion correspondence]
\label{prop:holonomic-motion-correspondence}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model.
For every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_C}(I)
\xrightarrow{\ \sim\ }\operatorname{Mot}_{\mathscr E_{\mathcal M_C}}(I),
\qquad \gamma\longmapsto\ell_\gamma,
\]
with inverse \(\eta\mapsto\pi_D\circ\eta\).

\end{proposition}
\begin{proof}
Theorem~\ref{cor:holonomic-evolution-motion} and
Proposition~\ref{prop:realization-correspondence} give the bijection.
Projection recovers the original history, giving the stated inverse.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Maximality under holonomic Newtonian realization]
\label{cor:holonomic-motion-extensions}
Let \(\mathcal M_C\) be a holonomic Newtonian model,
\(I\subseteq\R\) a nonempty open interval, and
\(\gamma\in\operatorname{Mot}_{\mathcal M_C}(I)\).
The lift \(\ell_\gamma\) is maximal for \(\mathscr E_{\mathcal M_C}\)
if and only if
\[
\begin{gathered}
\forall J\supseteq I\text{ nonempty open interval},\quad
\forall\widetilde\gamma\in\operatorname{Mot}_{\mathcal M_C}(J),\\
\widetilde\gamma|_I=\gamma\quad\Longrightarrow\quad J=I.
\end{gathered}
\]
\end{proposition}
\begin{proof}
The lift and inverse of Proposition~\ref{prop:holonomic-motion-correspondence}
commute with restriction. They therefore send proper extensions to
proper extensions in both directions.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Local determinism (ideal holonomic constraints): unique maximal motion]
\label{cor:holonomic-determinism}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model
and \(z_0=(t_0,(q_0,v_{q_0}))\in D\).
There is a unique pair \((I,\gamma)\), where \(I\subseteq\R\) is a nonempty
open interval containing \(t_0\) and
\(\gamma\in\operatorname{Mot}_{\mathcal M_C}(I)\) satisfies \(\ell_\gamma(t_0)=z_0\),
with the following property: every nonempty open interval \(J\) containing
\(t_0\) and every \(\widetilde\gamma\in\operatorname{Mot}_{\mathcal M_C}(J)\)
with \(\ell_{\widetilde\gamma}(t_0)=z_0\) satisfy
\[
J\subseteq I,\qquad \widetilde\gamma=\gamma|_J.
\]
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:local} to \(\mathscr E_{\mathcal M_C}\) and use
Proposition~\ref{prop:holonomic-motion-correspondence}. The time--state lift and
its inverse commute with restriction to subintervals, so they transfer
the maximal motion and its universal extension property.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Holonomic reduction (natural Lagrangian)]
\label{cor:holonomic-lagrangian}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic Newtonian model and
\(V\in C^\infty(\R\times M,\R)\). Suppose
\(\widetilde F((t,(q,v_q)))=-d_MV((t,i(q)))\) on \(D\).
Put \(g:=i^*h\), define \(U((t,q)):=V((t,i(q)))\), and define the
Lagrangian on \(D\) by
\[
L_Q\bigl((t,(q,v_q))\bigr)
 :=\tfrac12 g_q(v_q,v_q)-U((t,q)).
\]
Let \(\mathcal M_{L,Q}:=(Q,D,L_Q)\) be the resulting Lagrangian model.
For every nonempty open interval \(I\subseteq\R\),
\[
\operatorname{Mot}_{\mathcal M_C}(I)
 =\operatorname{Mot}_{\mathcal M_{L,Q}}(I).
\]
\end{theorem}
\begin{proof}
The chain rule gives \(F_Q((t,(q,v_q)))=-d_QU((t,q))\).
For every \(\gamma\in\operatorname{Adm}_D(I)\),
Theorems~\ref{thm:holonomic-correspondence} and~\ref{thm:newton-lagrange}
identify the holonomic Newtonian principle with the Lagrangian
principle for \(L_Q\). Thus the two motion families are equal.
\end{proof}
\end{statementproof}

\begin{remark}
This is a conditional equivalence between eliminating ideal reactions
and restricting the natural Lagrangian to \(TQ\); compare
\cite[Theorem~8.3.3 and Section~8.4]{marsden1999introduction}.
It does not identify arbitrary velocity constraints with configuration
submanifolds, or equate nonholonomic and constrained-action procedures.
\end{remark}

\subsection{Constraint equations and multipliers}

\begin{statementproof}
\begin{proposition}[Holonomic degrees of freedom: regular constraint count]
\label{prop:holonomic-count}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f\in C^\infty(M,\R^k)\), and \(Q:=f^{-1}(\{0\})\ne\varnothing\).
Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\), and let
\(i:Q\hookrightarrow M\) be the inclusion.
Then \(Q\) is an embedded configuration manifold of dimension
\[
\dim Q=\dim M-k.
\]
\end{proposition}
\begin{proof}
Apply the regular level-set theorem
\cite[Chapter~5]{lee2013smooth}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Tangent spaces of a regular constraint]
\label{prop:regular-constraint-tangent}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f\in C^\infty(M,\R^k)\), and \(Q:=f^{-1}(\{0\})\ne\varnothing\).
Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\), and let
\(i:Q\hookrightarrow M\) be the inclusion.
Then
\[
T_qi(T_qQ)=\ker df_{i(q)}\qquad(q\in Q).
\]
\end{proposition}
\begin{proof}
In a regular level-set chart, \(f\) is a coordinate projection and
\(Q\) is its zero level. The differential kernel is exactly the
coordinate tangent space of that level.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Dimension of constrained position--velocity data]
\label{cor:regular-constraint-state-dimension}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f\in C^\infty(M,\R^k)\), and \(Q:=f^{-1}(\{0\})\ne\varnothing\).
Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\), and let
\(i:Q\hookrightarrow M\) be the inclusion.
Every nonempty open subset \(O\subseteq TQ\) satisfies
\[
\dim O=2(\dim M-k).
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:holonomic-count} gives \(\dim Q=\dim M-k\).
Tangent-bundle charts give \(\dim TQ=2\dim Q\), and an open subset
has the dimension of its ambient manifold.
\end{proof}
\end{statementproof}

\begin{remark}
The regular holonomic count subtracts the number of independent
constraints, not the number of equations written down
\cite[Section~2.3.1]{tongdynamics}. It counts configurations and their
position--velocity initial data; gauge identifications, singular
constraints, and nonholonomic restrictions require further analysis.
\end{remark}

\begin{remark}
Every embedded submanifold has a regular level-set description locally.
Definition~\ref{def:holonomic-constraint} does not require one global
regular defining map.
\end{remark}

\begin{statementproof}
\begin{proposition}[Lagrange multipliers: representation of ideal reactions]
\label{prop:reaction-multipliers}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\),
\(Q:=f^{-1}(\{0\})\ne\varnothing\), and \(i:Q\hookrightarrow M\)
the inclusion. Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\).
For every \(q\in Q\) and \(\rho\in T_{i(q)}^*M\),
\[
\rho\in\mathcal R_{i,q}
\quad\Longleftrightarrow\quad
\exists!\,\lambda=(\lambda_1,\ldots,\lambda_k)\in\R^k,
\qquad \rho=\sum_{\alpha=1}^k\lambda_\alpha\,df^\alpha_{i(q)}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:regular-constraint-tangent}, allowed tangent
vectors form \(\ker df_{i(q)}\). The covectors \(df^\alpha_{i(q)}\)
are independent and annihilate this kernel. Their span has dimension \(k\), equal to the
annihilator dimension of that kernel. They therefore form a basis
of \(\mathcal R_{i,q}\), proving existence and uniqueness of coefficients.
\end{proof}
\end{statementproof}

\begin{definition}[Constraint Gram matrix]
\label{def:constraint-gram}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\),
\(Q:=f^{-1}(\{0\})\ne\varnothing\), and \(i:Q\hookrightarrow M\)
the inclusion. Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Let \(h\) be a mass metric on \(M\). The \emph{constraint Gram matrix}
is the function
\[
G:Q\to\R^{k\times k},\qquad
G_{\alpha\beta}(q):=
 df^\alpha_{i(q)}[h_{i(q)}^\sharp(df^\beta_{i(q)})].
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Positive definiteness of the constraint Gram matrix]
\label{prop:constraint-gram-positive}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\),
\(Q:=f^{-1}(\{0\})\ne\varnothing\), and \(i:Q\hookrightarrow M\)
the inclusion. Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Let \(h\) be a mass metric on \(M\). Then the constraint Gram matrix
satisfies
\[
\forall q\in Q,\ \forall c\in\R^k\setminus\{0\},\qquad
c^{\mathsf T}G(q)c>0.
\]
\end{proposition}
\begin{proof}
Since \(\nu:=\sum_\alpha c_\alpha df^\alpha_{i(q)}\ne0\),
\(c^{\mathsf T}G(q)c=h_{i(q)}(h_{i(q)}^\sharp\nu,h_{i(q)}^\sharp\nu)>0\).
\end{proof}
\end{statementproof}

\begin{notation}[Riemannian Hessian]
\phantomsection\label{not:riemannian-hessian}
For a smooth manifold \(M\), a smooth function \(f:M\to\R\),
a Riemannian metric \(h\) on \(M\), \(x\in M\), and
\(u,w\in T_xM\), write
\[
\operatorname{Hess}_h f|_x(u,w)
 :=X(Yf)(x)-df_x[(\nabla^h_XY)(x)],
\qquad X(x)=u,\quad Y(x)=w.
\]
This is independent of the smooth local extensions \(X,Y\); its
coordinate components are
\(\partial_i\partial_jf-\sum_a C^a_{ij}\partial_af\)
\cite[Chapter~5]{lee2018riemannian}.
\end{notation}

\begin{definition}[Constraint acceleration residual]
\label{def:constraint-acceleration-residual}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic
Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
The \emph{constraint acceleration residual} is the map
\(b:D\to\R^k\) with components
\[
b_\alpha((t,(q,v_q))):=
\operatorname{Hess}_h f^\alpha|_{i(q)}(T_qi[v_q],T_qi[v_q])
+df^\alpha_{i(q)}[h_{i(q)}^\sharp(\widetilde F((t,(q,v_q))))].
\]
\end{definition}

\begin{statementproof}
\begin{definition}[Constraint multiplier field]
\label{def:constraint-multiplier-field}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic
Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
The \emph{constraint multiplier field} is
\[
\lambda:D\to\R^k,\qquad
\lambda(z):=-G(\pi_D(z))^{-1}b(z),
\]
where \(G\) is the constraint Gram matrix and \(b\) the constraint
acceleration residual.
\end{definition}
\begin{proof}
Proposition~\ref{prop:constraint-gram-positive} makes \(G(\pi_D(z))\) invertible.
\end{proof}
\end{statementproof}

\begin{definition}[Reconstructed constraint reaction field]
\label{def:constraint-reaction-field}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic
Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
The \emph{reconstructed constraint reaction field} is the covector family
\[
R(z):=\sum_{\alpha=1}^k\lambda_\alpha(z)\,df^\alpha_{i(q)}
\in T_{i(q)}^*M,
\qquad z=(t,(q,v_q))\in D,
\]
where \(\lambda:D\to\R^k\) is the constraint multiplier field.
\end{definition}

\begin{statementproof}
\begin{proposition}[Regularity of the constraint reaction field]
\label{prop:constraint-reaction-regularity}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic
Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Then the reconstructed reaction field satisfies
\[
\bigl[z\mapsto(i(\pi_D(z)),R(z))\bigr]\in C^1(D,T^*M).
\]
\end{proposition}
\begin{proof}
The matrix \(G\) and its inverse are smooth. The residual \(b\) is \(C^1\)
because \(\widetilde F\) is \(C^1\); hence \(\lambda=-G^{-1}b\) is \(C^1\).
The smooth covectors \(df^\alpha\) then give the claimed regularity.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Lagrange multipliers (holonomic): reaction reconstruction]
\label{thm:constraint-multipliers}
Let \(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) be a holonomic
Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Let \(I\subseteq\R\) be a nonempty open interval,
\(\gamma\in\operatorname{Adm}_D(I)\), and \(\beta:=i\circ\gamma\).
For the reconstructed constraint reaction field \(R\),
\[
\gamma\in\operatorname{Mot}_{\mathcal M_C}(I)
\quad\Longleftrightarrow\quad
\forall t\in I,\quad
h_{\beta(t)}^\flat[A_{\nabla^h,\beta}(t)]
=\widetilde F(\ell_\gamma(t))+R(\ell_\gamma(t)).
\]
\end{theorem}
\begin{proof}
Twice differentiating \(f^\alpha\circ\beta=0\) gives
\[
0=\operatorname{Hess}_h f^\alpha|_{\beta(t)}(\dot\beta(t),\dot\beta(t))
+df^\alpha_{\beta(t)}[A_{\nabla^h,\beta}(t)].
\]
For an ideal motion, Proposition~\ref{prop:reaction-multipliers}
writes the reaction uniquely as
\(\rho(t)=\sum_\alpha\kappa_\alpha(t)df^\alpha_{\beta(t)}\).
Substitution of the ambient equation yields
\(G(\gamma(t))\kappa(t)=-b(\ell_\gamma(t))\), so
\(\kappa=\lambda\circ\ell_\gamma\) and \(\rho=R\circ\ell_\gamma\).
Conversely, \(R(z)\) annihilates allowed displacements. Its restriction
along \(\gamma\) is continuous by Proposition~\ref{prop:constraint-reaction-regularity},
so the displayed equation supplies an ideal force history.
\end{proof}
\end{statementproof}

\begin{remark}
The multiplier values depend on the defining functions; the reaction
covector does not.
\end{remark}

\begin{remark}
The position equation \(f\circ\beta=0\), its tangent velocity
condition, and the ambient Newton equation form constrained
differential-algebraic equations
\cite[Section~2.3.1]{tongdynamics}. The reconstruction formula resolves
the multipliers on the admissible state manifold without adding them
as independent initial data. It does not address arbitrary singular
differential-algebraic systems.
\end{remark}

\begin{example}[Particle on a sphere: nonzero ideal reaction]
\phantomsection\label{atlas:11.ex1}
\label{ex:sphere-reaction}
Let \(M=\R^d\), \(d\geq2\), \(m,r>0\),
\(h=m\langle\cdot,\cdot\rangle\), and
\(f(x)=\tfrac12(\|x\|^2-r^2)\). Use Cartesian tangent components,
\(Q=f^{-1}(\{0\})\) with inclusion \(i\),
\(D=\mathcal E_Q\), and \(\widetilde F=0\).
For \(z=(t,(q,v_q))\in D\), write \(x=i(q)\) and
\(u=T_qi[v_q]\) in Cartesian components; then \(u\perp x\), and
\[
R(z)[w]=-\frac{m\|u\|^2}{r^2}\langle x,w\rangle
\qquad(w\in\R^d).
\]
Indeed, \(G_{11}(q)=r^2/m\) and \(b_1(z)=\|u\|^2\) in the reconstruction formula.
For every nonzero \(u\), the displayed covector is nonzero and annihilates
\(T_qi(T_qQ)=x^\perp\). Thus an ideal reaction need not vanish.
\end{example}

\subsection{Equilibrium and second variation}

\begin{definition}[Constrained equilibrium]
\label{def:constrained-equilibrium}
Let \(\mathcal M_C=(M,h,Q,i,\mathcal E_Q,\widetilde F)\) be a holonomic
Newtonian model with \(\widetilde F\) independent of time.
A configuration \(q_0\in Q\) is a \emph{constrained equilibrium} if and only if
\[
[t\mapsto q_0]\in\operatorname{Mot}_{\mathcal M_C}(\R).
\]
\end{definition}

\begin{statementproof}
\begin{theorem}[Principle of virtual work (equilibrium)]
\label{thm:static-virtual-work}
Let \(\mathcal M_C=(M,h,Q,i,\mathcal E_Q,\widetilde F)\) be a holonomic
Newtonian model with \(\widetilde F\) independent of time, and let \(q_0\in Q\).
Then \(q_0\) is a constrained equilibrium if and only if
\[
\forall w\in T_{q_0}Q,\qquad
\widetilde F\bigl((0,(q_0,0_{q_0}))\bigr)[T_{q_0}i[w]]=0.
\]
Here \(0_{q_0}\) is the zero tangent vector at \(q_0\).
\end{theorem}
\begin{proof}
A constant history has zero velocity and covariant acceleration.
Theorem~\ref{thm:holonomic-correspondence} therefore reduces its
motion condition to \(F_Q((t,(q_0,0_{q_0})))=0\).
Time independence makes evaluation at \(t=0\) sufficient.
\end{proof}
\end{statementproof}

\begin{remark}
Equilibrium requires zero virtual work of the applied force, not zero
ambient applied force. A reaction may balance a nonzero applied force.
\end{remark}

\begin{statementproof}
\begin{proposition}[Constrained potential energy: equilibrium criterion]
\label{prop:constrained-critical}
Let
\[
\mathcal M_C=(M,h,Q,i,\mathcal E_Q,\widetilde F)
\]
be a holonomic Newtonian model and \(V\in C^\infty(M,\R)\), with
\(\widetilde F((t,(q,v_q)))=-dV_{i(q)}\).
Put \(U:=V\circ i\). Then, for every \(q_0\in Q\),
\[
q_0\text{ is a constrained equilibrium}
\quad\Longleftrightarrow\quad dU_{q_0}=0.
\]
\end{proposition}
\begin{proof}
The chain rule gives \(F_Q((t,(q,v_q)))=-dU_q\).
Apply Theorem~\ref{thm:static-virtual-work}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Constrained potential energy: equilibrium multipliers]
\label{cor:equilibrium-multipliers}
Let
\[
\mathcal M_C=(M,h,Q,i,D,\widetilde F)
\]
be a holonomic Newtonian model, \(1\leq k\leq\dim M\), and
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\), with
\(Q=f^{-1}(\{0\})\), \(i\) the inclusion, and
\(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Suppose \(D=\mathcal E_Q\) and
\(\widetilde F((t,(q,v_q)))=-dV_{i(q)}\) for some
\(V\in C^\infty(M,\R)\). Then, for every \(q_0\in Q\),
\[
q_0\text{ is a constrained equilibrium}
\quad\Longleftrightarrow\quad
\exists!\,\lambda_0\in\R^k,\quad
 dV_{i(q_0)}=\sum_{\alpha=1}^k(\lambda_0)_\alpha df^\alpha_{i(q_0)}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:constrained-critical}, equilibrium is equivalent
to \(dV_{i(q_0)}\circ T_{q_0}i=0\).
Apply Proposition~\ref{prop:reaction-multipliers}.
\end{proof}
\end{statementproof}

\begin{remark}
For potential forces, constrained equilibrium requires criticality on
\(Q\), not minimality. This is the classical Lagrange-multiplier
criterion \cite[Theorems~8.3.1--8.3.2]{marsden1999introduction}.
\end{remark}

\begin{statementproof}
\begin{proposition}[Constrained potential energy: second variation]
\label{prop:constrained-second-variation}
Let \(M\) be a configuration manifold, \(1\leq k\leq\dim M\),
\(f=(f^1,\ldots,f^k)\in C^\infty(M,\R^k)\),
\(Q:=f^{-1}(\{0\})\ne\varnothing\), and \(i:Q\hookrightarrow M\)
the inclusion. Suppose \(\operatorname{rank}df_x=k\) for every \(x\in Q\).
Let \(h\) be a mass metric on \(M\), \(V\in C^\infty(M,\R)\),
\(q_0\in Q\), and \(\lambda_0\in\R^k\), with
\[
dV_{i(q_0)}=\sum_\alpha(\lambda_0)_\alpha df^\alpha_{i(q_0)}.
\]
Put \(g:=i^*h\), \(U:=V\circ i\), and
\(W:=V-\sum_\alpha(\lambda_0)_\alpha f^\alpha\). Then
\[
\operatorname{Hess}_gU|_{q_0}(u,w)
=\operatorname{Hess}_hW|_{i(q_0)}(T_{q_0}i[u],T_{q_0}i[w])
\qquad(u,w\in T_{q_0}Q).
\]
\end{proposition}
\begin{proof}
We have \(W\circ i=U\) and \(dW_{i(q_0)}=0\).
The second-derivative chain rule at a critical point eliminates the
second derivative of \(i\), giving the identity.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Potential energy: sufficient condition for a strict minimum]
\label{cor:potential-second-derivative-test}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(U\in C^\infty(Q,\R)\), and \(q_0\in Q\). Then
\[
\left.
\begin{aligned}
&dU_{q_0}=0,\\
&\forall w\in T_{q_0}Q\setminus\{0\},\quad
\operatorname{Hess}_gU|_{q_0}(w,w)>0
\end{aligned}
\right\}
\Longrightarrow\quad q_0\text{ is a strict local minimum of }U.
\]
\end{proposition}
\begin{proof}
At a critical point the metric Hessian is the ordinary chart Hessian.
Taylor's theorem gives the strict local minimum.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Potential energy: necessary second-order condition for a minimum]
\label{prop:potential-minimum-necessary}
Let \(Q\) be a configuration manifold, \(g\) a mass metric on \(Q\),
\(U\in C^\infty(Q,\R)\), and \(q_0\in Q\) with \(dU_{q_0}=0\). Then
\[
q_0\text{ is a local minimum of }U
\quad\Longrightarrow\quad
\forall w\in T_{q_0}Q,\quad\operatorname{Hess}_gU|_{q_0}(w,w)\geq0.
\]
\end{proposition}
\begin{proof}
At the critical point \(q_0\), the Hessian on a tangent vector equals
the second derivative along a curve with that initial velocity.
A local minimum makes this derivative nonnegative.
\end{proof}
\end{statementproof}

\begin{remark}
The second-variation test classifies potential energy locally; it does
not by itself state a dynamical stability theorem.
\end{remark}

\section{Applications}
\label{sec:applications}

\begin{remark}
\phantomsection\label{rem:applications-scope}
The pendulum models exhibit conservative and dissipative motion; the
gravitational models distinguish mass parameters and compare formulations.
The planar oscillator derives angular momentum from a configuration symmetry.
Rod forests provide a family of constrained systems. The cart--pendulum
specializes that family, combining several interactions without a new
construction of the dynamics.
\end{remark}

\subsection{Simple pendulum}

\begin{statementproof}
\begin{definition}[Simple pendulum (Newtonian model)]
\label{ex:pendulum}
Let \(m,\ell,g_0>0\), let \(Q=S^1\subset\R^2\), and let \(h\)
be its induced Euclidean metric. Put \(e_2=(0,1)\) and
\(U(q):=mg_0\ell\langle q,e_2\rangle\).
The \emph{simple pendulum model} with parameters \((m,\ell,g_0)\)
is the Newtonian model
\[
\mathcal M_F:=(Q,\R\times TQ,m\ell^2h,\nabla^h,F),\qquad
F((t,(q,v_q))):=-dU_q.
\]
\end{definition}
\begin{proof}
The metric \(m\ell^2h\) is positive definite and smooth, and \(U\)
is smooth. Hence its conservative force is \(C^1\), as required
for a Newtonian model.
\end{proof}
\end{statementproof}

\begin{remark}
The bob has mass \(m\) and position \(\ell q\) relative to a fixed pivot.
An ideal massless rigid rod restricts it to a vertical circle; gravity
has acceleration \(-g_0e_2\). The metric records the physical speed
\(\ell\|v_q\|\), and the force evaluates gravity on allowed displacements.
This is the rigid-rod pendulum of \cite[Section~1.10.1]{sussmanwisdom2015};
a string that may go slack requires a different model.
\end{remark}

\begin{definition}[Tangent projection on the circle]
Using the tangent-vector representation in the
\hyperref[ex:circle-states]{circle-state example}, for \(q\in S^1\)
the \emph{tangent projection on the circle} is
\[
P_q:\R^2\to T_qS^1,\qquad P_qw:=w-\langle q,w\rangle q.
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Simple pendulum equation (intrinsic form)]
\label{prop:pendulum}
Let \(\mathcal M_F\) be a \hyperref[ex:pendulum]{simple pendulum model}
with parameters \((m,\ell,g_0)\), and let \(I\subseteq\R\) be a nonempty open interval.
For every \(\gamma\in C^2(I,S^1)\),
\[
\begin{gathered}
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)
\\[2pt]
\Longleftrightarrow\quad
A_{\nabla^h,\gamma}(t)=-\frac{g_0}{\ell}P_{\gamma(t)}e_2
\quad(t\in I).
\end{gathered}
\]
\end{proposition}
\begin{proof}
For \(w_q\in T_qS^1\),
\(F\bigl((t,(q,v_q))\bigr)[w_q]=-mg_0\ell\langle e_2,w_q\rangle\).
Raising the index with \(g=m\ell^2h\) gives
\(g_q^\sharp(F\bigl((t,(q,v_q))\bigr))=-(g_0/\ell)P_qe_2\).
Apply the force equation in Proposition~\ref{prop:force-motion}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Simple pendulum equation (ambient form)]
Let \(\mathcal M_F\) be a \hyperref[ex:pendulum]{simple pendulum model}
with parameters \((m,\ell,g_0)\), and let \(I\subseteq\R\) be a nonempty open interval.
Let \(\eta\in C^1(I,\R\times TS^1)\) have the form
\(\eta(t)=(t,(\gamma(t),w(t)))\), with \(w(t)\in T_{\gamma(t)}S^1\).
Represent \(\gamma,w\) in \(\R^2\); overdots below denote their ordinary
derivatives in \(\R^2\). Then
\(\eta\in\operatorname{Mot}_{\mathscr E_{\mathcal M_F}}(I)\) if and only if,
for every \(t\in I\),
\[
\begin{aligned}
\dot\gamma(t)&=w(t),\\
\dot w(t)&=-\lVert w(t)\rVert^2\gamma(t)
 -\frac{g_0}{\ell}\bigl(e_2-\langle\gamma(t),e_2\rangle\gamma(t)\bigr).
\end{aligned}
\]
\end{proposition}
\begin{proof}
For a \(C^2\) history,
\(A_{\nabla^h,\gamma}(t)=P_{\gamma(t)}\ddot\gamma(t)\).
Differentiating \(\langle\gamma(t),\gamma(t)\rangle=1\) twice gives
\(\langle\gamma(t),\ddot\gamma(t)\rangle=-\lVert\dot\gamma(t)\rVert^2\).
Together with Proposition~\ref{prop:pendulum}, these identities give
the displayed equations. Conversely, the first equation makes \(\gamma\)
a \(C^2\) history; projecting the second gives the intrinsic equation.
Proposition~\ref{prop:mechanical-evolution-motion} identifies its
kinematic lift with the evolution motion.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Simple pendulum equation (angular coordinates)]
Let \(\mathcal M_F\) be a \hyperref[ex:pendulum]{simple pendulum model}
with parameters \((m,\ell,g_0)\), let \(I\subseteq\R\) be a nonempty open interval,
and let
\(\vartheta:\mathcal U\to V\subseteq\R\) be an angle chart, with \(V\)
open, so that
\(q=(\sin\vartheta(q),-\cos\vartheta(q))\) for \(q\in\mathcal U\).
For \(\gamma\in C^2(I,\mathcal U)\), put
\(\theta:=\vartheta\circ\gamma\). Then
\[
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)
\quad\Longleftrightarrow\quad
\ddot\theta=-\frac{g_0}{\ell}\sin\theta.
\]
\end{proposition}
\begin{proof}
In this chart, \(h=d\vartheta\otimes d\vartheta\) and \(U=-mg_0\ell\cos\vartheta\).
The force equation in Proposition~\ref{prop:force-motion} becomes
\(m\ell^2\ddot\theta=-mg_0\ell\sin\theta\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Mechanical-energy conservation (simple pendulum)]
\label{prop:pendulum-energy}
Let
\[
\mathcal M_F=(Q,D,g,\nabla,F)
\]
be a \hyperref[ex:pendulum]{simple pendulum model} with parameters
\((m,\ell,g_0)\). Its mechanical energy \(E:D\to\R\),
\[
E\bigl((t,(q,v_q))\bigr)=\frac12m\ell^2\lVert v_q\rVert^2
                 +mg_0\ell\langle q,e_2\rangle
\]
is a first integral of \(\mathscr E_{\mathcal M_F}\).
\end{proposition}
\begin{proof}
Since \(m\ell^2\) is constant,
\(\nabla^h(m\ell^2h)=m\ell^2\nabla^h h=0\). Apply
Theorem~\ref{cor:energy-conservation} to the time-independent
potential \((t,q)\mapsto U(q)\) and zero residual force.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Completeness (simple pendulum)]
For every \hyperref[ex:pendulum]{simple pendulum model} \(\mathcal M_F\),
the model \(\mathscr E_{\mathcal M_F}\) is complete.
\end{proposition}
\begin{proof}
Choose parameters \((m,\ell,g_0)\) defining \(\mathcal M_F\).
The associated field is \(C^1\), hence has uniform local existence.
By Proposition~\ref{prop:mechanical-evolution-motion}, every maximal
evolution motion is \(\ell_\gamma\) for a maximal configuration motion
\(\gamma\). Along \(\gamma\), with conserved energy \(E_0\),
\[
\frac12m\ell^2\lVert\dot\gamma\rVert^2\leq E_0+mg_0\ell.
\]
The states satisfying this bound form a closed bounded subset of
\(TS^1\subseteq\R^4\), hence a compact set. Near a finite endpoint of
a maximal time interval, time is bounded as well. The time--state history
would therefore remain in a compact subset of \(\R\times TS^1\),
contrary to Proposition~\ref{prop:continuation}. Neither endpoint is finite.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Vertical rest motions (simple pendulum)]
\label{ex:pendulum-equilibria}
Let \(\mathcal M_F\) be a simple pendulum model and \(I\subseteq\R\)
a nonempty open interval. Then
\[
\forall q\in\{-e_2,e_2\},\qquad
[t\mapsto q]\in\operatorname{Mot}_{\mathcal M_F}(I).
\]
\end{proposition}
\begin{proof}
For \(q\in\{-e_2,e_2\}\), the constant history has zero covariant
acceleration and \(P_qe_2=0\). Apply Proposition~\ref{prop:pendulum}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Potential-energy extrema (simple pendulum)]
\label{prop:pendulum-extrema}
Let \(\mathcal M_F\) be a simple pendulum model with parameters
\((m,\ell,g_0)\) and potential \(U\). Put \(q_-:=-e_2\), \(q_+:=e_2\).
Then
\[
U(q)>U(q_-)\quad(q\ne q_-),\qquad
U(q)<U(q_+)\quad(q\ne q_+),
\qquad q\in S^1.
\]
\end{proposition}
\begin{proof}
For \(q\in S^1\), \(-1\leq\langle q,e_2\rangle\leq1\).
Equality at either endpoint forces \(q=-e_2\) or \(q=e_2\), respectively.
Multiply by \(mg_0\ell>0\).
\end{proof}
\end{statementproof}

\subsection{Quadratic-drag pendulum}

\begin{statementproof}
\begin{definition}[Quadratic-drag pendulum (Newtonian model)]
\label{ex:quadratic-drag-pendulum}
Let \(g_0,c>0\), let \(h\) be the induced metric on \(S^1\), and put
\(e_2=(0,1)\). For \(z=(t,(q,v_q))\in\R\times TS^1\), set
\[
u_q:=(-q_2,q_1),\qquad \omega(z):=\langle u_q,v_q\rangle.
\]
The \emph{quadratic-drag pendulum model} with parameters \((g_0,c)\)
is the Newtonian model
\[
\mathcal M_{F,c}:=(S^1,\R\times TS^1,h,\nabla^h,F_c),
\]
where
\[
F_c(z)[w_q]:=-g_0\langle e_2,w_q\rangle
 -c\,\omega(z)|\omega(z)|\langle u_q,w_q\rangle
 \qquad(w_q\in T_qS^1).
\]
\end{definition}
\begin{proof}
The function \(r\mapsto r|r|\) is \(C^1\), with derivative
\(2|r|\). Thus \(F_c\) is a \(C^1\) force law, as required for a
Newtonian model.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:quadratic-drag-power}
This model adds drag to the simple pendulum with \(m=\ell=1\).
The fixed ideal rod contributes no power; the loss is entirely due
to the prescribed tangential drag.
\end{remark}

\begin{statementproof}
\begin{proposition}[Mechanical-energy dissipation (quadratic-drag pendulum)]
\label{prop:quadratic-drag-energy}
Let \(\mathcal M_{F,c}\) be a quadratic-drag pendulum model with
parameters \(g_0,c>0\) and associated field \(\Gamma\). Put
\[
E:\R\times TS^1\to\R,\qquad
E((t,(q,v_q))):=\tfrac12\|v_q\|^2+g_0\langle q,e_2\rangle.
\]
Then
\[
(\Gamma E)(z)=-c|\omega(z)|^3
\qquad(z\in\R\times TS^1).
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:mechanical-energy} gives
\((\Gamma E)(z)=-c\omega(z)^2|\omega(z)|\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Strict energy loss (quadratic-drag pendulum)]
\label{cor:quadratic-drag-strict-loss}
Let \(\mathcal M_{F,c}\) be a quadratic-drag pendulum model with
parameters \((g_0,c)\),
\(\Gamma\) its associated field, and
\(E((t,(q,v_q))):=\tfrac12\|v_q\|^2+g_0\langle q,e_2\rangle\).
For every \(z=(t,(q,v_q))\in\R\times TS^1\),
\[
(\Gamma E)(z)<0\quad\Longleftrightarrow\quad v_q\ne0.
\]
\end{proposition}
\begin{proof}
The unit vector \(u_q=(-q_2,q_1)\) spans \(T_qS^1\), so
\(v_q=\omega(z)u_q\). Apply Proposition~\ref{prop:quadratic-drag-energy}
and \(c>0\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Absence of nonconstant periodic motion (quadratic-drag pendulum)]
\label{prop:quadratic-drag-obstruction}
Let \(\mathcal M_{F,c}\) be a quadratic-drag pendulum model and
\(\gamma\in\operatorname{Mot}_{\mathcal M_{F,c}}(\R)\). Then
\[
\begin{gathered}
\bigl[\exists T>0\ \forall t\in\R,\quad
(\gamma(t+T),\dot\gamma(t+T))=(\gamma(t),\dot\gamma(t))\bigr]
\\
\Longrightarrow\quad
\exists q\in S^1\ \forall t\in\R,\quad \gamma(t)=q.
\end{gathered}
\]
\end{proposition}
\begin{proof}
Proposition~\ref{cor:quadratic-drag-strict-loss} gives strict loss
away from zero velocity for the time-independent energy. Apply
Theorem~\ref{cor:no-periodic-dissipation}.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:quadratic-drag-zero-limit}
For \(c=0\), the strictness condition fails and the conservative
pendulum is outside this exclusion of nonconstant periodic motion.
\end{remark}

\subsection{Planar isotropic oscillator}

\begin{definition}[Planar isotropic oscillator (Lagrangian model)]
\label{def:noether-oscillator}
Let \(m,k>0\), \(Q=\R^2\), and \(D=\R\times TQ\).
The \emph{planar isotropic oscillator model} with parameters \((m,k)\) is
\[
\mathcal M_{L,m,k}:=(Q,D,L),\qquad
L((t,(q,v_q)))
 :=\frac m2\bigl((v_q^1)^2+(v_q^2)^2\bigr)
   -\frac k2\bigl((q^1)^2+(q^2)^2\bigr),
\]
using the Cartesian identification \(TQ\cong\R^2\times\R^2\).
\end{definition}

\begin{statementproof}
\begin{proposition}[Angular momentum (planar oscillator): Noether conservation]
\label{prop:noether-oscillator}
Let \(m,k>0\), let \(\mathcal M_{L,m,k}\) be the planar isotropic
oscillator model, and let \(I\subseteq\R\) be a nonempty open interval.
For every \(\gamma\in\operatorname{Mot}_{\mathcal M_{L,m,k}}(I)\),
\[
\forall s,t\in I,\qquad
m\bigl(\gamma^1(s)\dot\gamma^2(s)-\gamma^2(s)\dot\gamma^1(s)\bigr)
=m\bigl(\gamma^1(t)\dot\gamma^2(t)-\gamma^2(t)\dot\gamma^1(t)\bigr).
\]
\end{proposition}
\begin{proof}
In the global Cartesian chart, put
\(Y(q):=(-q^2,q^1)\). Then \(DY_q[v_q]=(-v_q^2,v_q^1)\), and
\[
dL_{(t,(q,v_q))}[(0,(Y(q),DY_q[v_q]))]
 =-k\bigl(-q^1q^2+q^2q^1\bigr)
   +m\bigl(-v_q^1v_q^2+v_q^2v_q^1\bigr)=0.
\]
The product-rule identity in Theorem~\ref{thm:noether} therefore gives
\(\frac{d}{dt}(J_{L,Y}\circ\ell_\gamma)=0\).
Since \(p_L(z)[w_q]=m\langle v_q,w_q\rangle\), this is the stated
angular momentum. No solution formula is required.
\end{proof}
\end{statementproof}

\subsection{Motion in a prescribed gravitational field}

\begin{statementproof}
\begin{definition}[Prescribed gravitational field (Newtonian model)]
\label{ex:gravitational-mass}
Let \((Q,h)\) be a Riemannian configuration manifold,
\(\Phi\in C^2(Q,\R)\), and \(m,\mu>0\).
The \emph{Newtonian model in the prescribed gravitational field}
\(\Phi\), with inertial mass \(m\) and passive gravitational mass
\(\mu\), is
\[
\mathcal M_F:=(Q,\R\times TQ,mh,\nabla^h,F),\qquad
F((t,(q,v_q))):=-\mu\,d\Phi_q.
\]
\end{definition}
\begin{proof}
The positive constant scaling of \(h\) is a Riemannian metric, and
\(\Phi\in C^2\) makes \(F\) a \(C^1\) force law.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:gravitational-source-mass}
Here \(\mu\) governs response to the prescribed field. A mass
governing the field's production would enter a separate source law
\cite[p.~423]{bondi1957}. The prescribed-field model does not supply
such a law.
\end{remark}

\begin{notation}[Metric gradient]
For a Riemannian metric \(h\) on a smooth manifold \(Q\) and a differentiable function
\(\Phi:Q\to\R\), write
\(\operatorname{grad}_h\Phi(q):=h_q^\sharp(d\Phi_q)\).
\end{notation}

\begin{statementproof}
\begin{proposition}[Gravitational acceleration: passive-to-inertial mass ratio]
\label{prop:gravitational-motion}
Let \(\mathcal M_F\) be a \hyperref[ex:gravitational-mass]{prescribed-field model}
on \((Q,h)\), with potential \(\Phi\), inertial mass \(m\), and passive
gravitational mass \(\mu\). Let \(I\subseteq\R\) be a nonempty open interval.
For every \(\gamma\in C^2(I,Q)\),
\[
\begin{gathered}
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)
\\[2pt]
\Longleftrightarrow\quad
A_{\nabla^h,\gamma}(t)
 =-\frac{\mu}{m}\operatorname{grad}_h\Phi(\gamma(t))\quad(t\in I).
\end{gathered}
\]
\end{proposition}
\begin{proof}
The inverse of \(g^\flat=mh^\flat\) is \(g^\sharp=m^{-1}h^\sharp\).
Apply the force equation in Proposition~\ref{prop:force-motion}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Universality of free fall: mass-ratio criterion]
Let
\[
\mathcal M_{F,i}=(Q,D,m_i h,\nabla^h,F_i),\qquad i\in\{1,2\},
\]
be models of the \hyperref[ex:gravitational-mass]{prescribed-field definition}
with the same \(h,\Phi\) and parameters \(m_i,\mu_i>0\).
Put \(\Gamma_i:=\Gamma_{m_i h,\nabla^h,F_i}\).
For every \((t,(q,v_q))\in D\) with
\(\operatorname{grad}_h\Phi(q)\ne0\),
\[
A_{\nabla^h}^{\Gamma_1}\bigl((t,(q,v_q))\bigr)
 =A_{\nabla^h}^{\Gamma_2}\bigl((t,(q,v_q))\bigr)
\quad\Longleftrightarrow\quad
\frac{\mu_1}{m_1}=\frac{\mu_2}{m_2}.
\]
\end{proposition}
\begin{proof}
Cancel the same nonzero gradient vector in the two acceleration
formulas of Proposition~\ref{prop:gravitational-motion}.
\end{proof}
\end{statementproof}

\begin{remark}
Where \(d\Phi\ne0\), equality of acceleration fixes only a common
ratio \(\mu/m\); assigning it the value \(1\) also uses a normalization
of \(\Phi\). Equal response across bodies is an empirical restriction,
tested, for example, by the MICROSCOPE comparison \cite{touboul2022microscope}.
\end{remark}

\subsection{Newtonian two-body gravitation}

\begin{statementproof}
\begin{definition}[Two-body gravitation (Newtonian model)]
\label{ex:two-body-gravity}
Let \(G,m_1,m_2>0\), \(Q=(\R^3)^2\), and \(\kappa:=Gm_1m_2\).
Put
\[
r(q):=q_1-q_2,\qquad
B:=\{(t,q)\in\R\times Q:r(q)\ne0\},\qquad
U((t,q)):=-\frac{\kappa}{\|r(q)\|}.
\]
The \emph{Newtonian two-body model} with parameters \((G,m_1,m_2)\) is
\[
\begin{aligned}
\mathcal M_F&:=(Q,D_B,g,\nabla^0,F),\\
g_q(v_q,w_q)&:=m_1\langle v_1,w_1\rangle+m_2\langle v_2,w_2\rangle,\\
F((t,(q,v_q)))&:=-d_QU((t,q)),
\end{aligned}
\]
where \(D_B:=\{(t,(q,v_q))\in\R\times TQ:(t,q)\in B\}\)
and \(\nabla^0\) is the flat connection.
\end{definition}
\begin{proof}
The collision-free base \(B\) is nonempty and open. The potential is
smooth there, so the positive particle metric and its conservative
force define a Newtonian model.
\end{proof}
\end{statementproof}

\begin{remark}
This model uses the same two mass parameters for inertia and gravitational
coupling; compare the independent response parameters in
Definition~\ref{ex:gravitational-mass}. Its interaction is the standard
Newtonian two-body potential \cite[Section~1.3.3]{tongdynamics}.
\end{remark}

\begin{statementproof}
\begin{proposition}[Newton's equations (two-body gravity)]
\label{prop:two-body-equations}
Let \(\mathcal M_F\) be a Newtonian two-body model with parameters
\((G,m_1,m_2)\), and put \(\kappa:=Gm_1m_2\). Let
\(\gamma\in\operatorname{Adm}_{D_B}(I)\), where \(I\subseteq\R\)
is a nonempty open interval and \(D_B\) is the model's domain. Then
\[
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)
\quad\Longleftrightarrow\quad
\begin{cases}
m_1\ddot\gamma_1(t)=-\kappa\dfrac{\gamma_1(t)-\gamma_2(t)}
 {\|\gamma_1(t)-\gamma_2(t)\|^3},\\[6pt]
m_2\ddot\gamma_2(t)=\kappa\dfrac{\gamma_1(t)-\gamma_2(t)}
 {\|\gamma_1(t)-\gamma_2(t)\|^3}
\end{cases}
\quad(t\in I).
\]
\end{proposition}
\begin{proof}
For \(w_q\leftrightarrow(w_1,w_2)\), differentiation gives
\[
d_QU((t,q))[w_q]=
\frac{\kappa\langle r(q),w_1-w_2\rangle}{\|r(q)\|^3}.
\]
The particle Newton equation of Proposition~\ref{prop:force-motion}
with \(F=-d_QU\) yields the two components.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Legendre transform (two-body gravity)]
\label{prop:two-body-legendre}
Let \(\mathcal M_F\) be a Newtonian two-body model with parameters
\((G,m_1,m_2)\), and put \(\kappa:=Gm_1m_2\) and \(r(q):=q_1-q_2\).
Let \(L:D_B\to\R\) be its natural Lagrangian,
\[
L((t,(q,v_q)))
 =\tfrac12m_1\|v_1\|^2+\tfrac12m_2\|v_2\|^2
   +\frac{\kappa}{\|r(q)\|}.
\]
In Euclidean momentum representatives, its Legendre map is
\[
\mathbb F L((t,(q,v_q)))=(t,(q,p_q)),\qquad
p_i=m_iv_i\quad(i=1,2).
\]
\end{proposition}
\begin{proof}
Differentiate \(L\) in each velocity component.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Hamiltonian (two-body gravity)]
\label{cor:two-body-hamiltonian}
Let \(\mathcal M_F\) be a Newtonian two-body model with parameters
\(G,m_1,m_2>0\), and let \(H:\Omega_B\to\R\) be the Legendre
Hamiltonian of its natural Lagrangian, where
\[
\Omega_B:=\{(t,(q,p_q))\in\R\times T^*((\R^3)^2):q_1\ne q_2\}.
\]
In Euclidean momentum representatives,
\[
H((t,(q,p_q)))
 =\frac{\|p_1\|^2}{2m_1}+\frac{\|p_2\|^2}{2m_2}
   -\frac{Gm_1m_2}{\|q_1-q_2\|}.
\]
\end{proposition}
\begin{proof}
Substitute \(v_i=p_i/m_i\), from Proposition~\ref{prop:two-body-legendre},
into \(p_q[v_q]-L((t,(q,v_q)))\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Motion correspondence (two-body gravity)]
\label{prop:two-body-correspondence}
Let \(\mathcal M_F=(Q,D_B,g,\nabla^0,F)\) be a
\hyperref[ex:two-body-gravity]{Newtonian two-body model}, with
natural Lagrangian \(L\) and Hamiltonian \(H\). Put
\(\mathcal M_L:=(Q,D_B,L)\) and \(\mathcal M_H:=(Q,\Omega_B,H)\).
For every nonempty open interval \(I\subseteq\R\),
\(\operatorname{Mot}_{\mathcal M_F}(I)=\operatorname{Mot}_{\mathcal M_L}(I)\).
The phase lift
\[
\gamma\longmapsto\sigma_\gamma,\qquad
\sigma_\gamma(t):=
\bigl(\gamma(t),g_{\gamma(t)}^\flat(\dot\gamma(t))\bigr),
\]
is a bijection from this common family to
\(\operatorname{Mot}_{\mathcal M_H}(I)\).
Its inverse is \(\sigma\mapsto\rho_Q\circ\sigma\).
\end{proposition}
\begin{proof}
The constant particle metric has Levi--Civita connection \(\nabla^0\).
The smooth potential and the domains \(D_B,\Omega_B\) meet
Theorem~\ref{cor:three-formulations}, which supplies the equality
of configuration-motion sets and the stated phase correspondence.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Mechanical-energy conservation (two-body gravity)]
\label{prop:two-body-energy}
Fix \(G,m_1,m_2>0\), and let \(\mathcal M_F\) be the corresponding
\hyperref[ex:two-body-gravity]{Newtonian two-body model}.
Its mechanical energy \(E:D_B\to\R\),
\[
E((t,(q,v_q)))=\tfrac12m_1\|v_1\|^2+\tfrac12m_2\|v_2\|^2
 -\frac{Gm_1m_2}{\|q_1-q_2\|},
\]
is a first integral of \(\mathscr E_{\mathcal M_F}\).
\end{proposition}
\begin{proof}
The constant mass metric is compatible with \(\nabla^0\), the potential
is independent of time, and \(F=-d_QU\). Apply
Theorem~\ref{cor:energy-conservation} with zero residual force.
\end{proof}
\end{statementproof}

\begin{remark}
The domain excludes collisions. The correspondence holds on that
domain and supplies neither a collision rule nor completeness of motion.
\end{remark}

\subsection{Rod forests}
\label{sec:rod-forests}

\subsubsection{Constraint geometry}

\begin{definition}[Rooted rail--rod geometry]
\label{def:forest-geometry}
A tuple \(\mathfrak T=(r,e,\mathsf p,\ell,a)\) is a
\emph{rooted rail--rod geometry} if and only if
\[
\begin{gathered}
r\in\mathbb N_{>0},\qquad e\in\mathbb N,\\
\mathsf p=(\mathsf p_j)_{0\leq j<e},\qquad
 \mathsf p_j\in\{0,\ldots,r+j-1\}\quad(0\leq j<e),\\
\ell=(\ell_j)_{0\leq j<e}\in(0,\infty)^e,\qquad
 a=(a_i)_{0\leq i<r}\in(\R^2)^r.
\end{gathered}
\]
\end{definition}

\begin{remark}
Write \(a_i=(a_i^Y,a_i^Z)\). Particle \(i<r\) lies on the fixed rail
\(\{(s,a_i^Y,a_i^Z):s\in\R\}\).
Rod \(j\), of length \(\ell_j\), joins particle \(\mathsf p_j\)
to particle \(r+j\). The rods are massless and rigid, their joints
permit all directions, and no other positional constraint is imposed.
The parent always precedes its child. Hence the rods form rooted trees,
one rail-supported root per tree; branches are allowed. For example,
several rods may share the same parent. Closed rod loops and an additional
rail attached to a child require a different rank argument.
\end{remark}

\begin{definition}[Rail--rod constraint map]
\label{def:forest-equations}
Let \(\mathfrak T=(r,e,\mathsf p,\ell,a)\) be a rooted rail--rod
geometry. Put \(n:=r+e\), \(M:=(\R^3)^n\), and
\(a_i=(a_i^Y,a_i^Z)\). For \(x=(x_i)_{i=0}^{n-1}\in M\), write
\(x_i=(X_i,Y_i,Z_i)\) and set
\[
d_j(x):=x_{r+j}-x_{\mathsf p_j},\qquad k:=2r+e.
\]
Its \emph{rail--rod constraint map} \(c:M\to\R^k\) is
\[
c(x):=\left(
 (Y_i-a_i^Y,Z_i-a_i^Z)_{i<r},
 \left(\frac{\|d_j(x)\|^2-\ell_j^2}{2}\right)_{j<e}
 \right).
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:forest-cartesian-identifications}
Ambient Cartesian coordinates keep the rail and rod equations in one
constraint map. Its derivative tests whether an instantaneous particle
velocity respects those constraints. The tangent and dual
representations use the
\hyperref[sec:differentiation]{canonical vector-space identifications}.
\end{remark}

\begin{statementproof}
\begin{proposition}[Rod-forest constraint regularity]
\label{prop:forest-regularity}
Let \(\mathfrak T=(r,e,\mathsf p,\ell,a)\) be a rooted rail--rod
geometry, and let \(c:(\R^3)^{r+e}\to\R^{2r+e}\) be its constraint map.
Then \(0\) is a regular value of the smooth map \(c\):
\[
\forall x\in c^{-1}(\{0\}),\qquad
\operatorname{rank}Dc_x=2r+e.
\]
\end{proposition}
\begin{proof}
The components of \(c\) are polynomials. For
\(y=((b_i^Y,b_i^Z)_{i<r},(s_j)_{j<e})\), define recursively
\[
w_i:=(0,b_i^Y,b_i^Z)\quad(i<r),\qquad
w_{r+j}:=w_{\mathsf p_j}+\frac{s_j}{\|d_j(x)\|^2}d_j(x)\quad(j<e).
\]
The parent order and \(\|d_j(x)\|=\ell_j>0\) make this well defined.
The rail and rod components of \(Dc_x[w]\) are respectively
\((b_i^Y,b_i^Z)\) and
\(\langle d_j(x),w_{r+j}-w_{\mathsf p_j}\rangle=s_j\).
Thus \(Dc_x[w]=y\).
\end{proof}
\end{statementproof}

\begin{definition}[Rod-forest configuration manifold]
\label{def:forest-configuration}
Let \(\mathfrak T=(r,e,\mathsf p,\ell,a)\) be a rooted rail--rod
geometry with constraint map \(c:M\to\R^{2r+e}\), where
\(M=(\R^3)^{r+e}\), and assume \(c^{-1}(\{0\})\ne\varnothing\).
Its \emph{rod-forest configuration manifold} is
\[
Q:=c^{-1}(\{0\})
\]
with the regular-level smooth structure and inclusion \(i:Q\hookrightarrow M\).
\end{definition}

\begin{statementproof}
\begin{proposition}[Rod-forest tangent spaces]
\label{prop:forest-tangent}
Let \(Q\) be a rod-forest configuration manifold with constraint
map \(c:M\to\R^{2r+e}\) and inclusion \(i:Q\hookrightarrow M\).
Then
\[
T_qi(T_qQ)=\ker Dc_{i(q)}\qquad(q\in Q).
\]
\end{proposition}
\begin{proof}
Apply the regular-level theorem to
Proposition~\ref{prop:forest-regularity}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest degrees of freedom]
\label{cor:forest-dimension}
For a rod-forest configuration manifold \(Q\) with \(r\) roots and
\(e\) rods,
\[
\dim Q=r+2e.
\]
\end{proposition}
\begin{proof}
The regular-level dimension is \(3(r+e)-(2r+e)=r+2e\).
\end{proof}
\end{statementproof}

\subsubsection{Mechanical data and model}

\begin{definition}[Rod-forest mechanical data]
\label{def:forest-specification}
Let \(\mathfrak T=(r,e,\mathsf p,\ell,a)\) be a rooted rail--rod
geometry, with \(n=r+e\), ambient vector space \(M=(\R^3)^n\), and
constraint map \(c\). For an open \(B\subseteq\R\times M\), put
\[
A_B:=\{(t,(x,u))\in\R\times TM:(t,x)\in B\}.
\]
A tuple \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) is a choice of
\emph{rod-forest mechanical data} if and only if
\[
\begin{gathered}
m=(m_i)_{i<n}\in(0,\infty)^n,\qquad
\eta=(\eta_i)_{i<n}\in[0,\infty)^n,\\
U\in C^\infty(B,\R),\qquad W\in C^\infty(A_B,M^*),\\
(t_*,x_*)\in B,\qquad c(x_*)=0.
\end{gathered}
\]
The covectors in \(M^*\) are identified with the cotangent fibers
of \(M\) by its Cartesian trivialization.
\end{definition}

\begin{remark}
\phantomsection\label{rem:forest-interaction-assumptions}
The rod forest specifies geometric constraints, whereas \(U\), \(W\)
and \(\eta\) specify applied interactions. Interactions between
particles in different trees are allowed; they add forces, not rod
constraints. Ideal reactions will be derived from the holonomic
Newtonian principle.
\end{remark}

\begin{remark}
\phantomsection\label{rem:forest-interaction-domain}
The witness \((t_*,x_*)\) ensures that the admitted base domain meets
the constraint manifold. Separate nonemptiness of these sets would
not ensure this. The witness is an admitted configuration, not a
prescribed motion or an equilibrium.
\end{remark}

\begin{statementproof}
\begin{definition}[Rod-forest evolution domain]
\label{def:forest-domain}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with geometry \(\mathfrak T=(r,e,\mathsf p,\ell,a)\)
and constraint map \(c:M\to\R^{2r+e}\), \(M=(\R^3)^{r+e}\).
Let \(Q=c^{-1}(\{0\})\) and \(i:Q\hookrightarrow M\) be its
regular-level manifold and inclusion.
Its \emph{rod-forest evolution domain} is
\[
D_\vartheta:=\{(t,(q,v_q))\in\R\times TQ:(t,i(q))\in B\}.
\]
\end{definition}
\begin{proof}
The witness lies on the zero level, so \(Q\) is nonempty.
The map \((t,(q,v_q))\mapsto(t,i(q))\) is smooth; its inverse image
of \(B\) is open. If \(i(q_*)=x_*\), then
\((t_*,(q_*,0_{q_*}))\in D_\vartheta\). Thus \(D_\vartheta\) is an
evolution domain.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{definition}[Rod forest (holonomic Newtonian model)]
\label{def:forest-presentation}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(n\) particles, and let \(i:Q\hookrightarrow M=(\R^3)^n\)
be its regular-level inclusion.
Its \emph{rod-forest model} is the holonomic Newtonian model
\[
\mathcal M_{C,\vartheta}:=(M,h,Q,i,D_\vartheta,\widetilde F),\qquad
h_x(u,w):=\sum_{i<n}m_i\langle u_i,w_i\rangle,
\]
where, for \(z=(t,(q,v_q))\in D_\vartheta\), \(x=i(q)\) and
\(u=T_qi[v_q]\),
\[
\widetilde F(z)[w]
 :=-d_MU((t,x))[w]-\sum_{i<n}\eta_i\langle u_i,w_i\rangle
       +W((t,(x,u)))[w].
\]
Here \(w\in T_xM\cong M\), and \(d_MU\) is the time-slice
differential from the
\hyperref[conv:time-slice-derivatives]{time-slice notation}.
\end{definition}
\begin{proof}
The positive masses make \(h\) smooth and positive definite.
The regular-level inclusion is an embedding. The potential derivative,
drag, driving covector and tangent map are smooth on the declared
domains; hence the displayed tuple is a holonomic Newtonian
model.
\end{proof}
\end{statementproof}

\subsubsection{Motion, reactions, and energy}

\begin{statementproof}
\begin{proposition}[Rod-forest initial-state representation]
\label{prop:forest-initial-state}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(r\) roots, \(e\) rods, inclusion \(i:Q\hookrightarrow M\),
and constraint map \(c:M\to\R^{2r+e}\). For \(t_0\in\R\), \(x_0,u_0\in M\), assume
\[
(t_0,x_0)\in B,\qquad c(x_0)=0,\qquad Dc_{x_0}[u_0]=0.
\]
Then
\[
\exists!\,(q_0,v_{q_0})\in TQ,\qquad
(t_0,(q_0,v_{q_0}))\in D_\vartheta,\quad
i(q_0)=x_0,\quad T_{q_0}i[v_{q_0}]=u_0.
\]
\end{proposition}
\begin{proof}
The inclusion is injective with image \(c^{-1}(\{0\})\).
Its tangent map is injective with image \(\ker Dc_{x_0}\), by
Proposition~\ref{prop:forest-tangent}. Base-domain membership gives
the asserted admitted state.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{theorem}[Rod-forest initial-value problem]
\label{prop:forest-initial}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(r\) roots and \(e\) rods. Let
\(\mathcal M_{C,\vartheta}\) be its holonomic
Newtonian model, with inclusion \(i:Q\hookrightarrow M\) and
constraint map \(c:M\to\R^{2r+e}\).
For \(t_0\in\R\), \(x_0,u_0\in M\), assume
\[
(t_0,x_0)\in B,\qquad c(x_0)=0,\qquad Dc_{x_0}[u_0]=0.
\]
There is a unique maximal motion
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\),
\(t_0\in I\), satisfying
\[
(i\circ\gamma)(t_0)=x_0,\qquad
\frac{d}{dt}(i\circ\gamma)(t_0)=u_0.
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:forest-initial-state} supplies the unique intrinsic
initial state. Apply Theorem~\ref{cor:holonomic-determinism}.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest constraint Hessian]
\label{prop:forest-constraint-hessian}
Let \(\vartheta\) be rod-forest mechanical data with geometry
\(\mathfrak T=(r,e,\mathsf p,\ell,a)\) and constraint map \(c:M\to\R^{2r+e}\),
\(M=(\R^3)^{r+e}\). For every \(x,u\in M\),
\[
D^2c_x[u,u]=
\bigl((0,0)_{i<r},(\|u_{r+j}-u_{\mathsf p_j}\|^2)_{j<e}\bigr).
\]
\end{proposition}
\begin{proof}
Differentiate the linear rail components and the quadratic rod
components twice.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest constraint Gram matrix]
\label{prop:forest-gram-positive}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(r\) roots, \(e\) rods, \(n=r+e\),
\(M=(\R^3)^n\), constraint map \(c:M\to\R^{2r+e}\),
and \(\mathsf M:=\operatorname{diag}(m_0I_3,\ldots,m_{n-1}I_3)\).
For \(x\in c^{-1}(\{0\})\), set
\(J_x:=Dc_x\), \(S_x:=J_x\mathsf M^{-1}J_x^{\mathsf T}\). Then
\[
\zeta^{\mathsf T}S_x\zeta>0
\qquad(\zeta\in\R^{2r+e}\setminus\{0\}).
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:forest-regularity} makes \(J_x^{\mathsf T}\)
injective. The mass matrix is positive definite, so
\(\zeta^{\mathsf T}S_x\zeta
=(J_x^{\mathsf T}\zeta)^{\mathsf T}\mathsf M^{-1}(J_x^{\mathsf T}\zeta)>0\).
\end{proof}
\end{statementproof}

\begin{definition}[Rod-forest reaction multipliers]
\label{def:forest-multipliers}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data, \(\mathfrak T=(r,e,\mathsf p,\ell,a)\), with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\)
and constraint map \(c:M\to\R^{2r+e}\).
Put \(n=r+e\) and
\(\mathsf M:=\operatorname{diag}(m_0I_3,\ldots,m_{n-1}I_3)\).
Its \emph{rod-forest reaction multipliers} form the map
\[
\lambda:D_\vartheta\to\R^{2r+e},\qquad
\lambda(z):=-(J_x\mathsf M^{-1}J_x^{\mathsf T})^{-1}
 \bigl(J_x\mathsf M^{-1}f_z+D^2c_x[u,u]\bigr),
\]
where \(z=(t,(q,v_q))\), \(x=i(q)\), \(u=T_qi[v_q]\),
\(J_x=Dc_x\), and \(f_z\in M\) is determined by
\(\widetilde F(z)[w]=\langle f_z,w\rangle\) for every \(w\in M\).
\end{definition}

\begin{statementproof}
\begin{proposition}[Rod-forest reaction reconstruction]
\label{prop:forest-reactions}
Let \(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\)
be a rod-forest model with \(r\) roots, \(e\) rods, constraint map \(c:M\to\R^{2r+e}\)
and reaction multipliers \(\lambda:D_\vartheta\to\R^{2r+e}\).
Let \(I\subseteq\R\) be a nonempty open interval.
For an ideal motion \(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\),
its reaction \(R_\gamma(t)\in T^*_{i(\gamma(t))}M\) satisfies
\[
R_\gamma(t)[w]=
\langle\lambda(\ell_\gamma(t)),Dc_{i(\gamma(t))}[w]\rangle
\qquad(t\in I,\ w\in M).
\]
\end{proposition}
\begin{proof}
Theorem~\ref{thm:constraint-multipliers} gives the ambient Newton
equation with the reaction reconstructed from
Definition~\ref{def:forest-multipliers}.
Proposition~\ref{cor:holonomic-reaction-unique} identifies this reaction
with \(R_\gamma\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest equations of motion]
\label{cor:forest-motion-equations}
Let \(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\)
be a rod-forest model with \(r\) roots, \(e\) rods, \(n=r+e\),
masses \((m_j)_{j<n}\), constraint map \(c:M\to\R^{2r+e}\),
and multipliers \(\lambda:D_\vartheta\to\R^{2r+e}\).
Put \(\mathsf M:=\operatorname{diag}(m_0I_3,\ldots,m_{n-1}I_3)\),
and, for \(z\in D_\vartheta\), define \(f_z\in M\) by
\(\widetilde F(z)[w]=\langle f_z,w\rangle\) for every \(w\in M\).
For a nonempty open interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Adm}_{D_\vartheta}(I)\), put \(\beta=i\circ\gamma\).
Then
\[
\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)
\quad\Longleftrightarrow\quad
\forall t\in I,\quad \ddot\beta(t)=\mathsf M^{-1}
 \bigl(f_{\ell_\gamma(t)}+Dc_{\beta(t)}^{\mathsf T}\lambda(\ell_\gamma(t))\bigr).
\]
\end{proposition}
\begin{proof}
For an ideal motion, substitute Proposition~\ref{prop:forest-reactions}
into the ambient Newton equation. Conversely, the displayed equation
gives that law with reaction
\(w\mapsto\langle\lambda(\ell_\gamma(t)),Dc_{\beta(t)}[w]\rangle\),
which annihilates the tangent space by Proposition~\ref{prop:forest-tangent}.
\end{proof}
\end{statementproof}

\begin{definition}[Rod-forest mechanical energy]
\label{def:forest-energy}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(n\) particles and inclusion \(i:Q\hookrightarrow M=(\R^3)^n\).
Its \emph{rod-forest mechanical energy} is
\[
E:D_\vartheta\to\R,\qquad
E((t,(q,v_q))):=\tfrac12\sum_{j<n}m_j\|(T_qi[v_q])_j\|^2+U((t,i(q))).
\]
\end{definition}

\begin{statementproof}
\begin{proposition}[Rod-forest energy balance]
\label{prop:forest-energy}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(n\) particles and model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\).
Let \(E:D_\vartheta\to\R\) be its mechanical energy.
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\), put
\(\beta:=i\circ\gamma\). Then, for every \(t\in I\),
\[
\frac{d}{dt}(E\circ\ell_\gamma)(t)
 =\partial_tU((t,\beta(t)))
  +W((t,(\beta(t),\dot\beta(t))))[\dot\beta(t)]
  -\sum_{i<n}\eta_i\|\dot\beta_i(t)\|^2.
\]
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:mechanical-energy} to the induced metric
and potential \((t,q)\mapsto U((t,i(q)))\).
The chain rule gives the conservative-force decomposition; evaluation
of the residual covector on velocity gives the displayed power.
Ideal reactions have zero power because
\(Dc_{\beta(t)}[\dot\beta(t)]=0\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest work balance]
\label{prop:forest-integrated-work}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with \(n\) particles, model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\),
and mechanical energy \(E:D_\vartheta\to\R\).
Put \(A_B:=\{(t,(x,u))\in\R\times TM:(t,x)\in B\}\).
Let \(W_{\mathrm{in}},W_{\mathrm{out}}\in C^1(A_B,M^*)\) satisfy
\(W=W_{\mathrm{in}}-W_{\mathrm{out}}\).
For \(z=(t,(q,v_q))\in D_\vartheta\), put \(x:=i(q)\),
\(u:=T_qi[v_q]\), and
\[
\begin{aligned}
P_{\mathrm{in}}(z)&:=W_{\mathrm{in}}((t,(x,u)))[u],&
P_{\mathrm{out}}(z)&:=W_{\mathrm{out}}((t,(x,u)))[u],\\
P_U(z)&:=\partial_tU((t,x)),&
\delta(z)&:=\sum_{j<n}\eta_j\|u_j\|^2.
\end{aligned}
\]
For every nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\), and
\(a,b\in I\) with \(a<b\),
\[
\begin{aligned}
\mathcal W_{P_{\mathrm{out}}}[\ell_\gamma;a,b]
={}&\mathcal W_{P_{\mathrm{in}}}[\ell_\gamma;a,b]
   +\mathcal W_{P_U}[\ell_\gamma;a,b]\\
 &+E(\ell_\gamma(a))-E(\ell_\gamma(b))
   -\mathcal W_\delta[\ell_\gamma;a,b].
\end{aligned}
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:forest-energy} and the drive decomposition give
the energy derivative \((P_U+P_{\mathrm{in}}-P_{\mathrm{out}}-\delta)
\circ\ell_\gamma\). The power functions are continuous by the
supplied regularity. Integrate on \([a,b]\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest passive cyclic work bound]
\label{prop:forest-cyclic-work}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\)
and mechanical energy \(E:D_\vartheta\to\R\).
Put \(A_B:=\{(t,(x,u))\in\R\times TM:(t,x)\in B\}\).
Let \(W_{\mathrm{in}},W_{\mathrm{out}}\in C^1(A_B,M^*)\) satisfy
\(W=W_{\mathrm{in}}-W_{\mathrm{out}}\).
For a nonempty open interval \(I\subseteq\R\),
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\), and
\(a,b\in I\) with \(a<b\), put \(\beta:=i\circ\gamma\).
If \(E(\ell_\gamma(a))=E(\ell_\gamma(b))\), then
\[
\int_a^b (W_{\mathrm{out}}-W_{\mathrm{in}})
 ((t,(\beta(t),\dot\beta(t))))[\dot\beta(t)]\,dt
 \leq\int_a^b\partial_tU((t,\beta(t)))\,dt.
\]
\end{proposition}
\begin{proof}
The drag coefficients satisfy \(\eta_j\geq0\), so
\(\sum_j\eta_j\|\dot\beta_j(t)\|^2\geq0\).
Apply Proposition~\ref{prop:forest-integrated-work} and discard the
nonnegative integrated loss.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Rod-forest rest criterion]
\label{prop:forest-rest}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\).
Let \(I\subseteq\R\) be a nonempty open interval and \(q\in Q\) satisfy
\((t,i(q))\in B\) for every \(t\in I\).
Assume
\[
W((t,(i(q),0)))\circ T_qi=0\qquad(t\in I).
\]
For the constant history \(\gamma_q:I\to Q\), \(\gamma_q(t):=q\),
\[
\gamma_q\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)
\quad\Longleftrightarrow\quad
d_MU((t,i(q)))\circ T_qi=0\quad(t\in I).
\]
\end{proposition}
\begin{proof}
The history is admitted and has zero velocity and covariant
acceleration. Drag and the induced drive vanish there.
The intrinsic Newton equation is therefore exactly the stated
vanishing of the restricted potential differential.
\end{proof}
\end{statementproof}

\subsubsection{Forced Lagrangian and Hamiltonian correspondence}

\begin{definition}[Rod-forest residual force]
\label{def:forest-residual}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data, with regular-level inclusion
\(i:Q\hookrightarrow M=(\R^3)^n\).
Its \emph{rod-forest residual force} is the covector family
\(F_{\rm res}(z)\in T_q^*Q\), for \(z=(t,(q,v_q))\in D_\vartheta\),
defined by
\[
F_{\rm res}(z)[w_q]
 :=-\sum_{j<n}\eta_j\langle u_j,(T_qi[w_q])_j\rangle
       +W((t,(i(q),u)))[T_qi[w_q]],
\qquad u:=T_qi[v_q],\quad w_q\in T_qQ.
\]
\end{definition}

\begin{definition}[Rod-forest natural Lagrangian]
\label{def:forest-lagrangian}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\).
Put \(g:=i^*h\). Its \emph{rod-forest natural Lagrangian}
\(L:D_\vartheta\to\R\) is defined by
\[
L((t,(q,v_q))):=\tfrac12g_q(v_q,v_q)-U((t,i(q)))
 \qquad((t,(q,v_q))\in D_\vartheta).
\]
\end{definition}

\begin{definition}[Rod-forest natural Hamiltonian]
\label{def:forest-hamiltonian}
Let \(\vartheta=(\mathfrak T,m,B,U,\eta,W,t_*,x_*)\) be rod-forest
mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\).
Put \(g:=i^*h\) and
\(\Omega_\vartheta:=\{(t,(q,p_q)):(t,i(q))\in B\}\subseteq\R\times T^*Q\).
Its \emph{rod-forest natural Hamiltonian}
\(H:\Omega_\vartheta\to\R\) is defined by
\[
H((t,(q,p_q)))
 :=\tfrac12p_q[g_q^\sharp(p_q)]+U((t,i(q)))
 \qquad((t,(q,p_q))\in\Omega_\vartheta).
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:forest-forced-correspondence-scope}
The natural functions \(L\) and \(H\) are accompanied by the
same transported residual force. Setting that force to zero recovers
the ordinary stationary-action and Hamiltonian notions; omitting it
for damped or driven data would change the mechanical
problem. The associated model \(\mathscr E_{\mathcal M_{C,\vartheta}}\) retains both terms.
The virtual-work identity and its Legendre transport agree with the
forced formulations in \cite[Sections~3.1.1--3.1.3]{marsdenwest2001}.
\end{remark}

\begin{definition}[Forced Hamiltonian motion (rod forests)]
\label{def:forest-forced-phase-motion}
Let \(\vartheta\) be rod-forest mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\),
induced metric \(g:=i^*h\), natural Hamiltonian
\(H:\Omega_\vartheta\to\R\), and residual force
\(F_{\rm res}(z)\in T_{\pi_{D_\vartheta}(z)}^*Q\), \(z\in D_\vartheta\).
Let \(I\subseteq\R\) be a nonempty open interval.
An admissible phase history
\(\sigma\in\operatorname{Adm}^{\mathrm{ph}}_{\Omega_\vartheta}(I)\),
written \(\sigma(t)=(q_t,p_t)\), is a \emph{forced Hamiltonian motion
of \(\vartheta\)} if and only if
\[
\begin{gathered}
\forall t\in I,\qquad
\omega_Q|_{\sigma(t)}(\dot\sigma(t),\cdot)
=d_{\mathcal P_Q}H((t,\sigma(t)))
 -F_{\rm res}((t,(q_t,g_{q_t}^\sharp(p_t))))\circ T_{\sigma(t)}\rho_Q.
\end{gathered}
\]
These histories form \(\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I)\).
\end{definition}

\begin{theorem}[Newtonian--Lagrangian--Hamiltonian correspondence (forced rod forests)]
\label{thm:forest-forced-correspondence}
Let \(\vartheta\) be rod-forest mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\).
Fix a nonempty open
interval \(I\subseteq\R\) and
\(\gamma\in\operatorname{Adm}_{D_\vartheta}(I)\). Let
\(L:D_\vartheta\to\R\), \(H:\Omega_\vartheta\to\R\), and
\(F_{\rm res}\in\operatorname{Force}^1(D_\vartheta)\) be its natural
Lagrangian, natural Hamiltonian, and residual force. Put \(g:=i^*h\),
\(p(t):=g_{\gamma(t)}^\flat(\dot\gamma(t))\in T_{\gamma(t)}^*Q\) and
\(\sigma(t):=(\gamma(t),p(t))\).
For a configuration chart \(\varphi:\mathcal U\to\mathcal V\subseteq\R^d\),
\(d=\dim Q\), with \((D_\vartheta)_{\mathcal U}\ne\varnothing\), put
\[
\begin{aligned}
L_\varphi&:=L\circ\widehat\varphi^{-1}:\widehat{(D_\vartheta)}_\varphi\to\R,\\
(F_{\rm res})_{\varphi,a}(z)
 &:=F_{\rm res}(z)[\partial_{x^a}|_q],\qquad q:=\pi_{D_\vartheta}(z),
\end{aligned}
\]
for \(z\in(D_\vartheta)_{\mathcal U}\) and \(a=1,\ldots,d\).
The following conditions are equivalent:

(i) \(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)\).

(ii) For every configuration chart \(\varphi:\mathcal U\to\mathcal V\)
and every nonempty open chart interval \(J\subseteq I\) with
\(\gamma(J)\subseteq\mathcal U\), put
\(\xi:=\varphi\circ(\gamma|_J)\). Then, for \(t\in J\) and
\(a=1,\ldots,\dim Q\), the forced Euler--Lagrange equations hold:
\[
\frac{d}{dt}L_{\varphi,u^a}((t,(\xi(t),\dot\xi(t))))
 -L_{\varphi,x^a}((t,(\xi(t),\dot\xi(t))))
 =(F_{\rm res})_{\varphi,a}(\ell_\gamma(t)).
\]

(iii) For every \([a,b]\subset I\), \(a<b\), and every admissible
fixed-endpoint variation \(V\) of \(\gamma\) on \([a,b]\), the
Lagrange--d'Alembert identity holds:
\[
\left.\frac{d}{d\varepsilon}\right|_0
 \mathcal A_{L,[a,b]}[t\mapsto V((\varepsilon,t))]
 +\int_a^b F_{\rm res}(\ell_\gamma(t))
     [\partial_\varepsilon V((0,t))]\,dt=0.
\]

(iv) \(\sigma\in\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I)\).

\end{theorem}
\begin{proof}
The intrinsic force is the sum of the negative differential of the
restricted potential and \(F_{\rm res}\). In the coordinate expansion
used in Theorem~\ref{thm:newton-lagrange}, retaining this residual on
the right gives (i)\(\Longleftrightarrow\)(ii).
The first-variation computation in Theorem~\ref{thm:euler-lagrange},
with the displayed virtual-work integral added, gives
(ii)\(\Longleftrightarrow\)(iii); compactly supported chart variations
and the fundamental lemma give the reverse implication.
The velocity Hessian of \(L\) is \(g\). The Legendre map is therefore
\((t,(q,v_q))\mapsto(t,(q,g_q^\flat(v_q)))\), with inverse using
\(g_q^\sharp\). In the cotangent chart \(\varphi_{\mathrm{cot}}\), put
\[
H_\varphi((t,(x,p))):=
H\bigl((t,\varphi_{\mathrm{cot}}^{-1}((x,p)))\bigr).
\]
Definition~\ref{def:forest-forced-phase-motion}
is \(\dot\xi^a=H_{\varphi,p_a}\),
\(\dot\varpi_a=-H_{\varphi,x^a}+(F_{\rm res})_{\varphi,a}\).
The Legendre identities from Theorem~\ref{thm:legendre-correspondence}
therefore give (ii)\(\Longleftrightarrow\)(iv).
\end{proof}

\begin{statementproof}
\begin{proposition}[Forced phase-motion correspondence (rod forests)]
\label{cor:forest-forced-phase-correspondence}
Let \(\vartheta\) be rod-forest mechanical data with model
\(\mathcal M_{C,\vartheta}=(M,h,Q,i,D_\vartheta,\widetilde F)\),
and put \(g:=i^*h\). For every nonempty open interval \(I\subseteq\R\),
the maps
\[
\begin{aligned}
\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I)
 &\longrightarrow\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I),
&\gamma&\longmapsto[t\mapsto(\gamma(t),g_{\gamma(t)}^\flat(\dot\gamma(t)))],\\
\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I)
 &\longrightarrow\operatorname{Mot}_{\mathcal M_{C,\vartheta}}(I),
&\sigma&\longmapsto\rho_Q\circ\sigma
\end{aligned}
\]
are inverse bijections.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:forest-forced-correspondence} gives the forward map.
For \(\sigma\in\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I)\), write
\(\sigma(t)=(\gamma(t),p(t))\).
The cotangent-coordinate form of its law gives
\(\dot\gamma=g^\sharp p\). The right-hand side is \(C^1\), so
\(\gamma\in C^2(I,Q)\). Phase admissibility gives
\(\ell_\gamma(I)\subseteq D_\vartheta\). The momentum equation and that theorem give
the ideal motion law. The maps are inverse because \(g^\flat\) and
\(g^\sharp\) are inverse.
\end{proof}
\end{statementproof}

\subsection{Cart--pendulum}
\label{sec:cart-pendulum}

\subsubsection{Geometry and mechanical model}

\begin{definition}[Cart--pendulum parameter tuple]
\label{def:cart-parameters}
A tuple
\(\chi=(b,\ell,m,g_0,G,k,s,k_s,\ell_s,\eta,A,\omega)\)
is a \emph{cart--pendulum parameter tuple} if and only if
\[
\begin{gathered}
(b,G,k_s,\ell_s,\omega)\in(0,\infty)^5,\qquad
g_0\in[0,\infty),\quad A\in\R,\\
\ell=(\ell_j)_{j=0}^2\in(0,\infty)^3,\qquad
m=(m_i)_{i=0}^4\in(0,\infty)^5,\\
k=(k_i)_{i=0}^1\in(0,\infty)^2,\qquad
s=(s_i)_{i=0}^1\in\R^2,\qquad
\eta=(\eta_i)_{i=0}^4\in[0,\infty)^5.
\end{gathered}
\]
\end{definition}

\begin{remark}
Particles \(0,1\) are carts on horizontal rails separated by \(b\).
Three rigid rods join particles in the order
\(0\)--\(2\)--\(3\)--\(4\). Each cart has a ground spring
with stiffness \(k_i\) and center \(s_i\); another spring joins
particles \(1,4\). Uniform gravity, pair gravitation, viscous drag
and the horizontal drive \(A\cos(\omega t)\) complete the applied
interactions. The masses below serve both inertia and gravitation.
The model omits cart rotation, wheel inertia, rod mass and contact;
rail and joint reactions are ideal.
\end{remark}

\begin{definition}[Cart--pendulum geometry]
\label{def:cart-geometry}
Let \(\chi\) be a cart--pendulum parameter tuple with rail separation
\(b\) and rod lengths \(\ell=(\ell_0,\ell_1,\ell_2)\).
Its \emph{cart--pendulum geometry} is the rooted rail--rod geometry
\[
\mathfrak T_\chi:=(2,3,(0,2,3),\ell,((0,0),(b,0))).
\]
\end{definition}

\begin{statementproof}
\begin{definition}[Cart--pendulum configuration manifold]
\label{ex:cart-configuration}
Let \(\chi\) be a cart--pendulum parameter tuple and
\(c:(\R^3)^5\to\R^7\) the constraint map of \(\mathfrak T_\chi\).
Its \emph{cart--pendulum configuration manifold} is
\[
Q:=c^{-1}(\{0\}),
\]
with the regular-level smooth structure and inclusion
\(i:Q\hookrightarrow(\R^3)^5\).
\end{definition}
\begin{proof}
Let \(b>0\) and \(\ell_0,\ell_1,\ell_2>0\) be the rail separation
and rod lengths in \(\chi\). The configuration
\[
\bigl(0,be_2,-\ell_0e_3,-(\ell_0+\ell_1)e_3,
 -(\ell_0+\ell_1+\ell_2)e_3\bigr)
\]
belongs to \(c^{-1}(\{0\})\). Proposition~\ref{prop:forest-regularity}
supplies the regular-level smooth structure.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Cart--pendulum degrees of freedom]
\label{prop:cart-dimension}
For every cart--pendulum configuration manifold \(Q\),
\[
\dim Q=8.
\]
\end{proposition}
\begin{proof}
Proposition~\ref{cor:forest-dimension} gives \(r+2e=2+2\cdot3=8\).
\end{proof}
\end{statementproof}

\begin{definition}[Cart--pendulum potential]
\label{def:cart-potential}
Let \(\chi=(b,\ell,m,g_0,G,k,s,k_s,\ell_s,\eta,A,\omega)\)
be a cart--pendulum parameter tuple. Put \(M:=(\R^3)^5\), write
\(x_i=(X_i,Y_i,Z_i)\) for \(x=(x_0,\ldots,x_4)\in M\), and set
\[
O:=\{x\in M:x_i\ne x_j\text{ whenever }i\ne j\}.
\]
The \emph{cart--pendulum potential} is the function
\(V:O\to\R\) defined by
\[
\begin{aligned}
V(x):={}&g_0\sum_{i=0}^4m_iZ_i
 +\frac12\sum_{i=0}^1k_i(X_i-s_i)^2\\
&+\frac{k_s}{2}(\|x_4-x_1\|-\ell_s)^2
 -\sum_{0\leq i<j\leq4}\frac{Gm_im_j}{\|x_i-x_j\|}.
\end{aligned}
\]
\end{definition}

\begin{statementproof}
\begin{definition}[Cart--pendulum mechanical data]
\label{ex:cart-model}
Let \(\chi=(b,\ell,m,g_0,G,k,s,k_s,\ell_s,\eta,A,\omega)\)
be a cart--pendulum parameter tuple, with geometry \(\mathfrak T_\chi\)
and potential \(V:O\to\R\).
Its \emph{cart--pendulum mechanical data} is
\[
\vartheta_\chi:=(\mathfrak T_\chi,m,\R\times O,U,\eta,W,0,x_*),
\]
where
\[
\begin{aligned}
U((t,x))&:=V(x),\\
W((t,(x,u)))[w]&:=A\cos(\omega t)\langle e_1,w_0\rangle,\\
x_*&:=\bigl(0,be_2,-\ell_0e_3,-(\ell_0+\ell_1)e_3,
 -(\ell_0+\ell_1+\ell_2)e_3\bigr).
\end{aligned}
\]
Here \((t,(x,u))\in A_{\R\times O}\), \(w\in(\R^3)^5\), and
\(e_1,e_2,e_3\) are the standard basis of \(\R^3\).
\end{definition}
\begin{proof}
Let \(c:(\R^3)^5\to\R^7\) be the constraint map of \(\mathfrak T_\chi\).
The collision-free set \(O\) is open. Every pair difference is nonzero
there, so its norm and reciprocal norm are smooth. Thus \(V\), \(U\)
and \(W\) have the regularity required in
Definition~\ref{def:forest-specification}.
The entries of \(x_*\) are distinct because \(b,\ell_0,\ell_1,\ell_2>0\);
moreover \(c(x_*)=0\). Hence \((0,x_*)\in\R\times O\) is an admitted
witness, and the tuple is rod-forest mechanical data.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{definition}[Cart--pendulum (holonomic Newtonian model)]
\label{def:cart-pendulum-model}
Let \(\chi\) be a cart--pendulum parameter tuple, with masses \(m\),
drag coefficients \(\eta\), and drive parameters \((A,\omega)\).
Let \(i:Q\hookrightarrow M=(\R^3)^5\) and \(V:O\to\R\) be its
configuration inclusion and potential.
Its \emph{cart--pendulum model} is the rod-forest model
\[
\mathcal M_{C,\vartheta_\chi}
=(M,h,Q,i,D_{\vartheta_\chi},\widetilde F),
\]
whose components are
\[
\begin{aligned}
D_{\vartheta_\chi}&=\{(t,(q,v_q))\in\R\times TQ:i(q)\in O\},\\
h_x(u,w)&=\sum_{j=0}^4m_j\langle u_j,w_j\rangle
\qquad(x,u,w\in M),
\end{aligned}
\]
\[
\begin{aligned}
\widetilde F((t,(q,v_q)))[w]
={}&-dV_{i(q)}[w]-\sum_{j=0}^4\eta_j
 \langle(T_qi[v_q])_j,w_j\rangle\\
&+A\cos(\omega t)\langle e_1,w_0\rangle
\qquad((t,(q,v_q))\in D_{\vartheta_\chi},\ w\in M).
\end{aligned}
\]
Here tangent vectors to \(M\) are identified with Cartesian vectors,
and \(e_1=(1,0,0)\).
\end{definition}
\begin{proof}
Apply Definition~\ref{def:forest-presentation} to the mechanical data
of Definition~\ref{ex:cart-model}. Substitution of \(U((t,x))=V(x)\)
and the supplied drive gives the displayed force.
\end{proof}
\end{statementproof}

\subsubsection{Motion and reactions}

\begin{statementproof}
\begin{proposition}[Motion correspondence (cart--pendulum)]
\label{prop:cart-motion-correspondence}
Let \(\mathcal M_C\) be a cart--pendulum model, with
\[
\mathcal M_C=\mathcal M_{C,\vartheta_\chi}
=(M,h,Q,i,D_{\vartheta_\chi},\widetilde F).
\]
Put \(g:=i^*h\), and let \(\mathcal M_F:=\mathcal M_{F,\mathcal M_C}\) be
its induced Newtonian model. For a nonempty open interval \(I\subseteq\R\)
and \(\gamma\in\operatorname{Adm}_{D_{\vartheta_\chi}}(I)\), put
\[
\sigma_\gamma:I\to T^*Q,\qquad
\sigma_\gamma(t):=
\bigl(\gamma(t),g_{\gamma(t)}^\flat(\dot\gamma(t))\bigr).
\]
Then
\[
\begin{aligned}
\gamma\in\operatorname{Mot}_{\mathcal M_C}(I)
&\quad\Longleftrightarrow\quad
\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\\
&\quad\Longleftrightarrow\quad
\ell_\gamma\in\operatorname{Mot}_{\mathscr E_{\mathcal M_C}}(I)\\
&\quad\Longleftrightarrow\quad
\sigma_\gamma\in\operatorname{Mot}^{\mathrm{fH}}_{\vartheta_\chi}(I).
\end{aligned}
\]
\end{proposition}
\begin{proof}
Theorem~\ref{thm:holonomic-correspondence} identifies the holonomic and
intrinsic Newtonian motions. Proposition~\ref{prop:holonomic-motion-correspondence}
identifies their time--state lifts with evolution motions.
Theorem~\ref{thm:forest-forced-correspondence}, applied to
\(\vartheta_\chi\), gives the forced Hamiltonian criterion through
\(\sigma_\gamma\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Cart--pendulum initial-value problem]
\label{cor:cart-initial}
Let \(\mathcal M_{C,\vartheta_\chi}\) be a cart--pendulum model with
inclusion \(i:Q\hookrightarrow(\R^3)^5\), constraint map
\(c:(\R^3)^5\to\R^7\), and collision-free domain \(O\).
Let \(t_0\in\R\) and \(x_0,u_0\in(\R^3)^5\) satisfy
\[
x_0\in O,\qquad c(x_0)=0,\qquad Dc_{x_0}[u_0]=0.
\]
There is a unique maximal motion
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta_\chi}}(I)\),
where \(I\subseteq\R\) is a nonempty open interval containing \(t_0\), with
\[
(i\circ\gamma)(t_0)=x_0,\qquad
\frac{d}{dt}(i\circ\gamma)(t_0)=u_0.
\]
\end{proposition}
\begin{proof}
Definition~\ref{ex:cart-model} supplies rod-forest mechanical data
with \(B=\R\times O\). Apply Theorem~\ref{prop:forest-initial}
and the holonomic motion correspondence.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Cart--pendulum reaction forces]
\label{ex:cart-supports}
Let \(\mathcal M_{C,\vartheta_\chi}=(M,h,Q,i,D_{\vartheta_\chi},\widetilde F)\)
be a cart--pendulum model, with \(M=(\R^3)^5\), constraint map
\(c:M\to\R^7\), and reaction multipliers
\(\lambda:D_{\vartheta_\chi}\to\R^7\).
For \(z=(t,(q,v_q))\in D_{\vartheta_\chi}\), put
\[
x:=i(q),\qquad \mu:=\lambda(z),\qquad
d_0:=x_2-x_0,\quad d_1:=x_3-x_2,\quad d_2:=x_4-x_3.
\]
The Euclidean Cartesian representative \(f^{\mathrm{reac}}(z):=(Dc_x)^{\mathsf T}\lambda(z)\)
of the reconstructed reaction is
\[
f^{\mathrm{reac}}(z)=
\begin{pmatrix}
\mu_0e_2+\mu_1e_3-\mu_4d_0\\
\mu_2e_2+\mu_3e_3\\
\mu_4d_0-\mu_5d_1\\
\mu_5d_1-\mu_6d_2\\
\mu_6d_2
\end{pmatrix}.
\]
\end{proposition}
\begin{proof}
For \(w=(w_0,\ldots,w_4)\in M\),
\[
\begin{aligned}
\langle\lambda(z),Dc_x[w]\rangle
={}&\langle\mu_0e_2+\mu_1e_3,w_0\rangle
+\langle\mu_2e_2+\mu_3e_3,w_1\rangle\\
&+\mu_4\langle d_0,w_2-w_0\rangle
+\mu_5\langle d_1,w_3-w_2\rangle
+\mu_6\langle d_2,w_4-w_3\rangle.
\end{aligned}
\]
Collect the coefficients of each \(w_i\).
\end{proof}
\end{statementproof}

\begin{definition}[Cart--pendulum rod tension]
\label{def:cart-rod-tension}
Let \(\mathcal M_{C,\vartheta_\chi}\) be a cart--pendulum model,
with rod lengths \((\ell_j)_{j=0}^2\) and reaction multipliers
\(\lambda:D_{\vartheta_\chi}\to\R^7\).
The \emph{tension in rod \(j\)} is
\[
T_j:D_{\vartheta_\chi}\to\R,\qquad
T_j(z):=-\lambda_{4+j}(z)\ell_j\qquad(j=0,1,2).
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:cart-rod-force-sign}
The scalar \(T_j>0\) denotes tension and \(T_j<0\) compression.
Both are allowed for the rigid rods; there is no slack--taut switch.
\end{remark}

\begin{remark}
\phantomsection\label{rem:cart-support-momentum}
Rail forces are external to the particle system. Their zero power on
admitted velocities does not imply a zero resultant, so opposite rod-force pairs alone do not imply
conservation of total momentum.
\end{remark}

\subsubsection{Energy}

\begin{statementproof}
\begin{proposition}[Cart--pendulum energy balance]
\label{prop:cart-energy}
Let \(\mathcal M_{C,\vartheta_\chi}\) be the holonomic Newtonian model
of a cart--pendulum parameter tuple \(\chi\), with driving amplitude
\(A\), frequency \(\omega\), drag coefficients
\(\eta=(\eta_i)_{i=0}^4\), inclusion \(i:Q\hookrightarrow(\R^3)^5\),
and mechanical energy \(E:D_{\vartheta_\chi}\to\R\).
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta_\chi}}(I)\), put
\(\beta=i\circ\gamma=(\beta_0,\ldots,\beta_4)\). Then
\[
\frac{d}{dt}(E\circ\ell_\gamma)(t)
 =A\cos(\omega t)\langle e_1,\dot\beta_0(t)\rangle
     -\sum_{i=0}^4\eta_i\|\dot\beta_i(t)\|^2
     \qquad(t\in I).
\]
\end{proposition}
\begin{proof}
In Proposition~\ref{prop:forest-energy}, \(\partial_tU=0\), and
the driving covector evaluated on velocity is
\(A\cos(\omega t)\langle e_1,\dot\beta_0(t)\rangle\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Cart--pendulum dissipation]
\label{cor:cart-dissipation}
Let \(\mathcal M_{C,\vartheta_\chi}\) be the holonomic Newtonian model
of a cart--pendulum parameter tuple \(\chi\) with driving amplitude
\(A=0\), inclusion \(i:Q\hookrightarrow(\R^3)^5\), and drag
coefficients \(\eta=(\eta_i)_{i=0}^4\). Let
\(E:D_{\vartheta_\chi}\to\R\) be its mechanical energy.
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta_\chi}}(I)\),
\[
\frac{d}{dt}(E\circ\ell_\gamma)(t)\leq0\qquad(t\in I).
\]
\end{proposition}
\begin{proof}
Put \(\beta=i\circ\gamma\). The drive term vanishes, and each
\(\eta_i\|\dot\beta_i(t)\|^2\) is nonnegative.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Cart--pendulum energy conservation]
\label{cor:cart-conservation}
Let \(\mathcal M_{C,\vartheta_\chi}\) be the holonomic Newtonian model
of a cart--pendulum parameter tuple \(\chi\) with driving amplitude
\(A=0\) and drag coefficients \(\eta=(0,0,0,0,0)\). Let \(E:D_{\vartheta_\chi}\to\R\) be its mechanical energy.
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathcal M_{C,\vartheta_\chi}}(I)\),
\(E\circ\ell_\gamma\) is constant on \(I\).
\end{proposition}
\begin{proof}
The energy balance has zero right-hand side. A differentiable function
with zero derivative is constant on the interval \(I\).
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:cart-energy-scope}
These results hold on the collision-free domain. In particular, the
initial-value result guarantees maximal motion within that domain;
it does not continue a motion through a particle collision.
\end{remark}

\clearpage
\section*{Conclusion and outlook}
\phantomsection\label{sec:conclusion}
\addcontentsline{toc}{section}{Conclusion and outlook}

AOCM separates mechanical data, principles selecting motions, and
evolution realizations within a common mathematical framework.
Under the stated hypotheses, realization and correspondence theorems
relate the motions of the treated mechanical models to evolution
motions and to one another. Identification results distinguish
recovering dynamics from recovering mechanical data. Balance and
preservation laws, a Noether theorem for fixed-time configuration
symmetries, equilibrium criteria, and applications from pendula
and gravitation to driven and damped constrained systems develop
consequences of this organization. The accompanying Lean library
provides checked versions of the mapped definitions and results.

\leavevmode\phantomsection\label{sec:future-work}\label{future:verification}%
Further work will extend the axiomatization and formalization to
important mechanical topics recorded in the project's coverage
inventory. Priorities include broader variational symmetries and symmetry reduction,
central-force orbit theory and Kepler's laws, rigid-body dynamics,
and dynamical stability. More general constraints and singular
Lagrangian systems require additional realization theorems.
Each extension should state its mechanical assumptions, establish its
connections with the existing formulations, and support further
applications.

\clearpage
\appendix
\section{Supporting Geometry and Analysis}
\label{sec:technical-support}

\subsection{Coordinate laws}

\begin{statementproof}
\begin{proposition}[Coordinate covariance: transformation of acceleration]
\label{prop:chart-change}
Let \(Q\) be a configuration manifold of dimension \(n\),
\(D\subseteq\mathcal E_Q\) an evolution domain, and
\(\Gamma\in\operatorname{SODE}^1(D)\). Let
\(\varphi:\mathcal U\to\mathcal V\subseteq\R^n\) and
\(\psi:\mathcal U'\to\mathcal V'\subseteq\R^n\) be charts of \(Q\), and put
\[
f:=\psi\circ\varphi^{-1}:
\varphi(\mathcal U\cap\mathcal U')\longrightarrow
\psi(\mathcal U\cap\mathcal U').
\]
For every \(z\in D\) with \(\pi_D(z)\in\mathcal U\cap\mathcal U'\),
put \((t,(x,u)):=\widehat\varphi(z)\). Let
\(a_\varphi\in C^1(\widehat D_\varphi,\R^n)\) and
\(a_\psi\in C^1(\widehat D_\psi,\R^n)\) be the coordinate acceleration
maps of \(\Gamma\).
Then
\[
 a_\psi\bigl((t,(f(x),Df_xu))\bigr)
 =Df_xa_\varphi\bigl((t,(x,u))\bigr)+D^2f_x[u,u].
\]
\end{proposition}
\begin{proof}
The state transition is
\(\widehat f\bigl((t,(x,u))\bigr)=(t,(f(x),Df_xu))\).
For \(a:=a_\varphi\bigl((t,(x,u))\bigr)\), its differential satisfies
\[
 D\widehat f_{(t,(x,u))}\bigl((1,(u,a))\bigr)
 =(1,(Df_xu,Df_xa+D^2f_x[u,u])).
\]
Thus the displayed transformation rule is exactly the condition that the local fields
represent the same tangent vector.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Gluing second-order fields]
\label{prop:gluing-laws}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, and \(\mathcal A\) a smooth atlas of \(Q\).
For each chart \(\varphi:\mathcal U\to\mathcal V\) in \(\mathcal A\)
with \(D_{\mathcal U}\ne\varnothing\), let
\(a_\varphi\in C^1(\widehat D_\varphi,\R^{\dim Q})\).
For every pair of charts
\(\varphi:\mathcal U\to\mathcal V\),
\(\psi:\mathcal U'\to\mathcal V'\) in \(\mathcal A\) with
\(D_{\mathcal U\cap\mathcal U'}\ne\varnothing\), put
\(f:=\psi\circ\varphi^{-1}\) on their overlap and assume
\[
a_\psi((t,(f(x),Df_xu)))
 =Df_xa_\varphi((t,(x,u)))+D^2f_x[u,u]
\]
whenever \((t,(x,u))\in\widehat\varphi(D_{\mathcal U\cap\mathcal U'})\).
Then there is a unique
\(\Gamma\in\operatorname{SODE}^1(D)\) whose acceleration map in each
such chart \(\varphi\) is the prescribed \(a_\varphi\).
\end{proposition}
\begin{proof}
Form each local field using the expression in Proposition~\ref{prop:coordinate-law}. The transition
calculation in Proposition~\ref{prop:chart-change} makes these fields
agree on overlaps. They therefore glue uniquely on the open cover of
\(D\), and satisfy the defining conditions in Definition~\ref{def:law}.
\end{proof}
\end{statementproof}

\subsection{Covariant acceleration}

\begin{statementproof}
\begin{proposition}[Local formula for covariant acceleration]
\label{prop:covariant-law}
Let \(Q\) be a configuration manifold, \(D\subseteq\mathcal E_Q\)
an evolution domain, \(\nabla\) a reference connection on \(Q\),
and \(\Gamma\in\operatorname{SODE}^1(D)\).
For a chart \(\varphi:\mathcal U\to\mathcal V\) of \(Q\) with
\(D_{\mathcal U}\ne\varnothing\), let
\(a_\varphi\in C^1(\widehat D_\varphi,\R^{\dim Q})\) be the coordinate
acceleration of \(\Gamma\), and \(C^k_{ij}\) the coefficients
of \(\nabla\) in that chart. For \(\widehat z\in\widehat D_\varphi\), put
\(\widehat A_\varphi(\widehat z):=d\varphi_q[A_\nabla^\Gamma(z)]\in\R^{\dim Q}\),
where \(z:=\widehat\varphi^{-1}(\widehat z)\) and \(q:=\pi_D(z)\).
For every \((t,(x,u))\in\widehat D_\varphi\) and
\(k\in\{1,\ldots,\dim Q\}\), its components satisfy
\[
\widehat A_\varphi^k\bigl((t,(x,u))\bigr)
 =a_\varphi^k\bigl((t,(x,u))\bigr)+\sum_{i,j}C^k_{ij}(x)u^iu^j.
\]

\end{proposition}
\begin{proof}
Fix \(z=(t,(q,v_q))\in D_{\mathcal U}\), and let \(\gamma_z\)
be the maximal configuration motion used in
Definition~\ref{def:law-acceleration}. Restrict it to a chart segment
around \(t\). Proposition~\ref{prop:coordinate-motion} gives its
coordinate second derivative as \(a_\varphi(\widehat\varphi(z))\).
Substitution into Proposition~\ref{prop:history-acceleration} gives the formula.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Regularity of covariant field acceleration]
\label{cor:covariant-law-regularity}
Let \(Q\) be a configuration manifold, \(D\subseteq\R\times TQ\)
an evolution domain, \(\nabla\) a reference connection on \(Q\),
and \(\Gamma\in\operatorname{SODE}^1(D)\). Then
\[
\bigl[z\mapsto(\pi_D(z),A_\nabla^\Gamma(z))\bigr]\in C^1(D,TQ).
\]
\end{proposition}
\begin{proof}
Each term of the coordinate formula in
Proposition~\ref{prop:covariant-law} is \(C^1\).
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Covariant acceleration along a motion]
\label{cor:acceleration-on-motion}
Let \(Q\) be a configuration manifold, \(\mathscr E=(TQ,D,\Gamma)\)
an evolution model with \(\Gamma\in\operatorname{SODE}^1(D)\), and
\(\nabla\) a reference connection on \(Q\).
For every nonempty open interval \(I\subseteq\R\) and every
\(\gamma\in\operatorname{Mot}_{\mathscr E,Q}(I)\),
\[
A_\nabla^\Gamma(\ell_\gamma(t))=A_{\nabla,\gamma}(t)\qquad(t\in I).
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{cor:maximal-configuration-motion}, \(\gamma\) is
a restriction of the maximal configuration motion through
\(\ell_\gamma(t)\). Their covariant accelerations therefore agree
at \(t\).
\end{proof}
\end{statementproof}

\subsection{Continuation at finite endpoints}

\begin{definition}[Uniform local existence]
\label{def:uniform-local-existence}
An evolution model \(\mathscr E=(S,D,\Gamma)\) has
\emph{uniform local existence} if and only if
\[
\begin{gathered}
\forall z_0\in D\ \exists V\subseteq D\text{ open}\ \exists\varepsilon>0,
\quad z_0\in V,\\
\forall z=(t,s)\in V\ \exists\eta\in\operatorname{Mot}_{\mathscr E}
 ((t-\varepsilon,t+\varepsilon)),\quad \eta(t)=z.
\end{gathered}
\]
\end{definition}

\begin{remark}
\phantomsection\label{rem:uniform-existence-neighborhoods}
Uniform local existence uses one interval radius for all initial states
in a neighborhood \(V\); the radius may depend on its center \(z_0\).
Local existence concerns each state separately.
\end{remark}

\begin{statementproof}
\begin{proposition}[Uniform local existence (\(C^1\) fields)]
\label{prop:c1-uniform-local-existence}
An evolution model \(\mathscr E=(S,D,\Gamma)\) with
\(\Gamma\in\mathfrak X^1(D)\) has uniform local existence.
\end{proposition}
\begin{proof}
Choose a coordinate neighborhood with compact closure around an
initial state. The coordinate field and its derivative are bounded
on a smaller closed ball. The local existence estimate therefore
gives a common positive lifetime for initial points in a still
smaller ball. Applying the estimate in both time directions and
using Proposition~\ref{prop:evolution-clock} gives the required
normalized motions.
\end{proof}
\end{statementproof}

\begin{statementproof}
\begin{proposition}[Continuation criterion: escape from compact subsets]
\label{prop:continuation}
Let \(\mathscr E=(S,D,\Gamma)\) be an evolution model with
uniform local existence, \(I\subseteq\R\) a nonempty open interval,
and \(\eta\in\operatorname{Mot}_{\mathscr E}(I)\) a maximal motion.
For every \(b\in\partial I\subseteq\R\) and every compact \(K\subseteq D\),
\[
\exists\delta>0\ \forall t\in I,\qquad
|t-b|<\delta\ \Longrightarrow\ \eta(t)\notin K.
\]
\end{proposition}
\begin{proof}
The claim is immediate if \(K=\varnothing\). Otherwise, uniform local
existence and a finite cover of \(K\) supply \(\varepsilon>0\) for which
every initial state \((t,s)\in K\) has a motion on
\((t-\varepsilon,t+\varepsilon)\).
Suppose \(b\) is the upper endpoint. If \(t\in I\),
\(b-\varepsilon<t\), and \(\eta(t)\in K\), start such
a motion at \(\eta(t)\). The overlap argument in
Theorem~\ref{thm:local} joins it to \(\eta\) and extends the motion
past \(b\), contradicting maximality. Take \(\delta=\varepsilon\).
The backward local existence interval gives the same conclusion
when \(b\) is the lower endpoint.
\end{proof}
\end{statementproof}

\begin{remark}
\phantomsection\label{rem:uniform-existence-regularity}
The \(C^1\) criterion above supplies the hypothesis for all mechanical
models constructed here. Local Lipschitz bounds in the charts
of Definition~\ref{def:local-lipschitz-field} also supply a uniform
local lifetime by the same bounded-ball construction.
For continuous finite-dimensional fields, the Peano local-existence
estimate also gives uniform short lifetimes \cite[Theorem~2.19]{teschl2012ode}.
Uniform local existence is not a defining condition of an evolution
model; the continuation criterion assumes it explicitly.
\end{remark}

\subsection{Kinetic-energy balance without metric compatibility}

\begin{statementproof}
\begin{proposition}[Kinetic-energy balance (general connection)]
\label{prop:general-kinetic-balance}
Let \(\mathcal M_F=(Q,D,g,\nabla,F)\) be a Newtonian model, and set
\(\Gamma:=\Gamma_{g,\nabla,F}\).
Then, for every \(z=(t,(q,v_q))\in D\),
\[
 (\Gamma K_g)(z)
 =P_F(z)+\tfrac12(\nabla_{v_q}g)_q(v_q,v_q).
\]
\end{proposition}
\begin{proof}
Fix \(z_0=(t_0,(q_0,v_{q_0}))\in D\). Local existence for
\(\mathscr E_{\mathcal M_F}\) and
Proposition~\ref{prop:newtonian-motion-correspondence} supply a native
motion \(\gamma\in\operatorname{Mot}_{\mathcal M_F}(I)\) with
\(\ell_\gamma(t_0)=z_0\). For \(t\in I\), put
\(q:=\gamma(t)\) and \(v_q:=\dot\gamma(t)\).
The covariant product rule \cite[Chapter~4]{lee2018riemannian} and
the native Newtonian law give
\[
\begin{aligned}
\frac{d}{dt}(K_g\circ\ell_\gamma)(t)
 &=g_q(A_{\nabla,\gamma}(t),v_q)
   +\tfrac12(\nabla_{v_q}g)_q(v_q,v_q)\\
 &=F(\ell_\gamma(t))[v_q]
   +\tfrac12(\nabla_{v_q}g)_q(v_q,v_q).
\end{aligned}
\]
By the motion correspondence, \(\dot\ell_\gamma=\Gamma\circ\ell_\gamma\),
so the left side is \((\Gamma K_g)(\ell_\gamma(t))\).
Evaluating at \(t_0\) proves the identity at the arbitrary state \(z_0\).
\end{proof}
\end{statementproof}

\clearpage
\section{Notation Index}
\phantomsection\label{sec:notation}

Recurring notation is listed below. Symbols used only within one
construction remain local to that construction. Standard geometric notation
is introduced beside its first use.

\begingroup\small
\renewcommand{\arraystretch}{1.15}
\setlength{\LTleft}{0pt}
\setlength{\LTright}{\fill}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Symbol & Meaning or type & Reference\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning or type & Reference\\
\midrule
\endhead
\bottomrule
\endlastfoot
\multicolumn{3}{@{}l}{\textit{Evolution}}\\[3pt]
\(S\); \(s\in S\) & State manifold and state & \ref{def:state-manifold}\\
\(D\subseteq\R\times S\), \(\tau_D\) & Evolution domain; time projection \(D\to\R\) & \ref{def:domain}, \ref{def:time-projection}\\
\(\Gamma\), \(\mathscr E=(S,D,\Gamma)\) & Clock-normalized field; model with local existence and uniqueness & \ref{def:evolution-field}, \ref{def:evolution-model}\\
\(\eta\), \(\operatorname{Mot}_{\mathscr E}(I)\) & Evolution motion; family of such motions on \(I\) & \ref{def:evolution-motion}\\
\(z_0=(t_0,s_0)\) & Initial time--state pair & \ref{def:initial-state}\\
\(\eta_{z_0},\ I_{z_0}\) & Unique maximal motion and interval & Theorem~\ref{thm:local}\\
\(M=(M_I)_I\), \(\ell=(\ell_I)_I\) & Native motion families; prescribed injective lifts & \ref{def:evolution-realization}\\
\(\mathscr E\realizes_\ell M\) & Exact realization through the lifts \(\ell_I\) & \ref{def:evolution-realization}\\
\(H\), \(\Gamma H\) & Scalar observable; derivative along \(\Gamma\) & \hyperref[not:field-derivative]{Field derivative}\\
\(\mathcal W_P[\eta;a,b]\) & Integrated power along a motion & \ref{def:work}\\[6pt]
\multicolumn{3}{@{}l}{\textit{Configurations and histories}}\\[3pt]
\(T_xf,\ Tf,\ df_x,\ Dg_y\) & Tangent maps and coordinate differentials & \hyperref[sec:differentiation]{Differential notation}\\
\(\mathbf1_t,\ \dot\gamma(t)\) & Unit time tangent; velocity along a curve & \hyperref[not:curve-derivatives]{Curve notation}\\
\(Q\); \(q\in Q\) & Configuration manifold and configuration & \ref{def:configuration}\\
\(v_q\in T_qQ\), \((q,v_q)\in TQ\) & Velocity at \(q\); kinematic state & \ref{def:velocity}, \ref{def:state}\\
\(\mathcal E_Q=\mathbb R\times TQ\) & Kinematic evolution space & \ref{def:evolution}\\
\(z=(t,(q,v_q)),\ \pi_D\) & Kinematic evolution state; configuration projection & \ref{def:kinematic-evolution-state}, \ref{def:configuration-projection}\\
\(\gamma,\ \operatorname{Adm}_D(I)\) & Configuration history; admissible histories & \ref{def:configuration-history}, \ref{def:history}\\
\(\ell_\gamma\) & Time--state lift of \(\gamma\) & \ref{def:state-history}\\
\(\operatorname{SODE}^1(D)\) & \(C^1\) second-order fields on \(D\) & \ref{def:law}\\
\(\operatorname{Mot}_{\mathscr E,Q}(I)\) & Configuration motions of \(\mathscr E\) relative to \(Q\) & \ref{def:motion}\\
\(\gamma_{z_0}\) & Maximal configuration motion with initial state \(z_0=(t_0,(q_0,v_{q_0}))\) & \ref{def:configuration-initial-state}, Theorem~\ref{cor:maximal-configuration-motion}\\[6pt]
\multicolumn{3}{@{}l}{\textit{Mechanical models}}\\[3pt]
\(\mathcal M_F=(Q,D,g,\nabla,F)\) & Newtonian model & \ref{def:force-presentation}\\
\(\mathcal M_L=(Q,D,L)\) & Lagrangian model & \ref{def:lagrangian-presentation}\\
\(\mathcal M_H=(Q,\Omega,H)\) & Cotangent Hamiltonian model & \ref{def:cotangent-hamiltonian-presentation}\\
\(\mathcal M_C=(M,h,Q,i,D,\widetilde F)\) & Holonomic Newtonian model & \ref{def:holonomic-presentation}\\
\(\operatorname{Mot}_{\mathcal M_F}(I),\ \operatorname{Mot}_{\mathcal M_L}(I)\),
\(\operatorname{Mot}_{\mathcal M_H}(I),\ \operatorname{Mot}_{\mathcal M_C}(I)\) & Native motions selected by the corresponding principle & \ref{def:newtonian-motion}, \ref{def:lagrangian-motion}, \ref{def:hamiltonian-motion}, \ref{def:ideal-motion}\\
\(\mathscr E\realizes\mathcal M_F\) & Realization of a model; likewise for \(\mathcal M_L,\mathcal M_H,\mathcal M_C\) & \hyperref[not:newtonian-realization]{Newtonian}, \hyperref[not:lagrangian-realization]{Lagrangian}, \hyperref[not:hamiltonian-realization]{Hamiltonian}, \hyperref[not:holonomic-realization]{holonomic notation}\\
\(\mathscr E_{\mathcal M_F},\ \mathscr E_{\mathcal M_L}\),
\(\mathscr E_{\mathcal M_H},\ \mathscr E_{\mathcal M_C}\) & Associated evolution models; \(L\) regular in the Lagrangian case & \ref{def:force-evolution-model}, \ref{def:lagrangian-evolution-model}, \ref{def:hamiltonian-evolution-model}, \ref{def:holonomic-evolution-model}\\[6pt]
\end{longtable}
\clearpage
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Symbol & Meaning or type & Reference\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning or type & Reference\\
\midrule
\endhead
\bottomrule
\endlastfoot
\multicolumn{3}{@{}l}{\textit{Newtonian mechanics and constraints}}\\[3pt]
\(g,\ \nabla,\ \nabla^g\) & Mass metric; reference and Levi--Civita connections & \ref{def:mass-metric}, \ref{def:connection}; \hyperref[prereq:metric-operations]{Metric notation}\\
\(g_q^\flat,\ g_q^\sharp\) & Metric map and its inverse & \hyperref[prereq:metric-operations]{Metric notation}\\
\(A_{\nabla,\gamma},\ A_\nabla^\Gamma\) & Covariant acceleration of a history or field & \ref{def:covariant-acceleration}, \ref{def:law-acceleration}\\
\(F\in\operatorname{Force}^1(D)\) & Generalized force law & \ref{def:force}\\
\(\Gamma_{g,\nabla,F},\ F_{g,\nabla}^{\Gamma}\) & Field determined by force; force determined by a second-order field & \ref{def:newtonian-field}, Theorem~\ref{thm:force-correspondence}\\
\(G\) & Force history along \(\gamma\) & \ref{def:force-history}\\
\(K_g,\ P_F,\ U,\ E\) & Kinetic energy, power, potential, mechanical energy & \ref{def:kinetic}, \ref{def:power}, \ref{def:potential-decomposition}, \ref{def:energy}\\
\(p_{\mathrm{tot}},\ c,\ L_{\mathrm{tot}}\) & Total momentum, center of mass, total angular momentum & Section~\ref{sec:particles}\\
\(i,\ F_Q\) & Constraint embedding; induced force & \ref{def:holonomic-constraint}, \ref{def:induced-force}\\
\(\mathcal R_{i,q},\ \rho\) & Ideal reaction covectors at \(i(q)\); reaction history & \ref{def:ideal-reaction}, \ref{def:holonomic-principle}\\
\(G,\ b\) & Constraint Gram matrix; acceleration residual & \ref{def:constraint-gram}, \ref{def:constraint-acceleration-residual}\\
\(\lambda,\ R\) & State-dependent constraint multipliers and reaction covectors & \ref{def:constraint-multiplier-field}, \ref{def:constraint-reaction-field}\\[6pt]
\multicolumn{3}{@{}l}{\textit{Lagrangian and Hamiltonian mechanics}}\\[3pt]
\(\mathcal A_{L,[a,b]}\) & Action functional on \([a,b]\) & \ref{def:action}\\
\(J_{L,Y}\) & Canonical momentum paired with a configuration field \(Y\) & \ref{def:noether-momentum}\\
\(L,\ p_{L},\ W_{L},\ E_{L}\) & Lagrangian, canonical momentum, velocity Hessian, Lagrangian energy & \ref{def:lagrangian}, \ref{def:canonical-momentum}, \ref{def:velocity-hessian}, \ref{def:lagrangian-energy}\\
\(\mathcal P_Q=T^*Q,\ \rho_Q\) & Cotangent phase space; projection to \(Q\) & \ref{def:phase-space}, \ref{def:cotangent-projection}\\
\(\zeta=(q,p_q),\ \sigma\) & Phase point; phase history & \ref{def:phase-space}, \ref{def:admissible-phase-history}\\
\(\operatorname{Adm}_{\Omega}^{\mathrm{ph}}(I),\ \eta_\sigma\) & Admissible phase histories; time--phase lift & \ref{def:admissible-phase-history}, \ref{def:phase-history-lift}\\
\(\theta_Q,\ \omega_Q\) & Liouville one-form; canonical symplectic form & \ref{def:liouville-form}, \ref{def:canonical-form}\\
\(\Omega\subseteq\mathbb R\times T^*Q\), \(H\) & Hamiltonian domain; Hamiltonian & \ref{def:hamiltonian}\\
\(\Gamma_{L},\ \widehat X_{H}\) & Field of a regular Lagrangian; extended Hamiltonian field & Proposition~\ref{prop:lagrangian-dynamics}, \ref{def:extended-hamiltonian-field}\\
\(\mathbb F L,\ H_{L,V}\) & Legendre map; Hamiltonian on an inverse branch & \ref{def:legendre-map}, \ref{def:legendre-hamiltonian}\\
\(\{f,h\}\) & Canonical Poisson bracket & \ref{def:poisson}\\
\(\Phi_{t,s},\ \mu_Q\) & Local Hamiltonian evolution maps; symplectic volume form & \ref{def:hamiltonian-evolution}, Theorem~\ref{cor:liouville}\\[6pt]
\multicolumn{3}{@{}l}{\textit{Rod-forest applications}}\\[3pt]
\(\mathfrak T,\ \vartheta\) & Rail--rod geometry; rod-forest mechanical data & \ref{def:forest-geometry}, \ref{def:forest-specification}\\
\(c:M\to\R^k\), \(Q=c^{-1}(\{0\})\) & Constraint map; configuration manifold & \ref{def:forest-equations}, Proposition~\ref{prop:forest-regularity}\\
\(D_\vartheta,\ \mathcal M_{C,\vartheta}\) & Admitted evolution domain; holonomic Newtonian model & \ref{def:forest-domain}, \ref{def:forest-presentation}\\
\(F_{\rm res}\) & Residual force after removal of the potential force & \ref{def:forest-residual}\\
\(\operatorname{Mot}^{\mathrm{fH}}_\vartheta(I)\) & Forced Hamiltonian motions of the rod forest & \ref{def:forest-forced-phase-motion}\\
\(\chi,\ \mathfrak T_\chi\) & Cart--pendulum parameters and geometry & \ref{def:cart-parameters}, \ref{def:cart-geometry}\\
\(\vartheta_\chi,\ \mathcal M_{C,\vartheta_\chi}\) & Cart--pendulum data and holonomic Newtonian model & \ref{ex:cart-model}, \ref{def:cart-pendulum-model}\\
\end{longtable}
\endgroup

\Needspace{18\baselineskip}
\section*{Acknowledgements}
\phantomsection\addcontentsline{toc}{section}{Acknowledgements}
I thank my family for their encouragement and support, especially my
mother and father. I also thank my girlfriend for her support
throughout this project.

I am grateful to the scholars cited in this work, the Lean and mathlib
communities, and the maintainers of Verso Blueprint and doc-gen4.

I thank the Institute for Computer-Aided Reasoning in Mathematics
(ICARM) for hosting the \emph{Formalization for Physics} workshop
and the \emph{Summer School on Formalization of Mathematics}.
Discussions with physicists at the workshop broadened my perspective
on axiomatizing physics. ICARM is supported by NSF Grant DMS~2425401.

AI tools (OpenAI's ChatGPT and Codex) assisted with mathematical
discussion, literature searches and source checks, writing,
Lean development, and project tooling. I retain responsibility for
the manuscript, its sources, and the accuracy and interpretation of
the formal results.

I am grateful to be human and to live in an era that offers such
opportunities for learning and discovery.

\clearpage
{\small
\apptocmd{\thebibliography}{\setlength{\itemsep}{0pt}}{}{}
\phantomsection\addcontentsline{toc}{section}{References}
\bibliographystyle{plainurl}
\bibliography{sections/references}

@article{xia1992noncollision,
  author  = {Xia, Zhihong},
  title   = {The Existence of Noncollision Singularities in {Newtonian} Systems},
  journal = {Annals of Mathematics},
  volume  = {135},
  number  = {3},
  pages   = {411--468},
  year    = {1992},
  doi     = {10.2307/2946572},
  url     = {https://annals.math.princeton.edu/1992/135-3/p01}
}

@article{norton2003causation,
  author  = {Norton, John D.},
  title   = {Causation as Folk Science},
  journal = {Philosophers' Imprint},
  year    = {2003},
  volume  = {3},
  number  = {4},
  pages   = {1--22},
  url     = {https://sites.pitt.edu/~jdnorton/papers/003004.pdf}
}

@book{newton1846,
  author     = {Newton, Isaac},
  title      = {The Mathematical Principles of Natural Philosophy},
  year       = {1846},
  publisher  = {Daniel Adee},
  address    = {New York},
  translator = {Motte, Andrew},
  note       = {Translated by Andrew Motte; revised and corrected by N. W. Chittenden. First published in Latin in 1687; English translation first published in 1729},
  url        = {https://en.wikisource.org/wiki/The_Mathematical_Principles_of_Natural_Philosophy_(1846)}
}

@misc{bernoulli1715,
  author       = {Bernoulli, Johann},
  title        = {Letter to {Pierre Varignon}, 26 {February} 1715},
  year         = {1715},
  howpublished = {Manuscript copy, Universit{\"a}tsbibliothek Basel, L Ia 750, ff. 353--360},
  doi          = {10.7891/e-manuscripta-77671},
  url          = {https://www.e-manuscripta.ch/bau/doi/10.7891/e-manuscripta-77671}
}

@book{lagrange1997,
  author     = {Lagrange, J. L.},
  title      = {Analytical Mechanics},
  year       = {1997},
  publisher  = {Kluwer Academic Publishers},
  address    = {Dordrecht},
  translator = {Boissonnade, Auguste and Vagliente, Victor N.},
  series     = {Boston Studies in the Philosophy of Science},
  volume     = {191},
  doi        = {10.1007/978-94-015-8903-1},
  note       = {Translated and edited by Auguste Boissonnade and Victor N. Vagliente. English translation of the second French edition (1811--1815); first edition published in 1788}
}

@article{hamilton1834,
  author  = {Hamilton, William Rowan},
  title   = {On a General Method in Dynamics},
  journal = {Philosophical Transactions of the Royal Society of London},
  year    = {1834},
  volume  = {124},
  pages   = {247--308},
  note    = {Electronic edition edited by David R. Wilkins},
  url     = {https://www.maths.tcd.ie/pub/HistMath/People/Hamilton/Dynamics/GenMeth.pdf}
}

@article{hamilton1835,
  author  = {Hamilton, William Rowan},
  title   = {Second Essay on a General Method in Dynamics},
  journal = {Philosophical Transactions of the Royal Society of London},
  year    = {1835},
  volume  = {125},
  pages   = {95--144},
  note    = {Electronic edition edited by David R. Wilkins},
  url     = {https://www.maths.tcd.ie/pub/HistMath/People/Hamilton/Dynamics/SecEssay.pdf}
}

@book{teschl2012ode,
  author    = {Teschl, Gerald},
  title     = {Ordinary Differential Equations and Dynamical Systems},
  series    = {Graduate Studies in Mathematics},
  volume    = {140},
  publisher = {American Mathematical Society},
  year      = {2012},
  url       = {https://www.mat.univie.ac.at/~gerald/ftp/book-ode/ode.pdf}
}

@book{feynman1963force,
  author    = {Feynman, Richard P. and Leighton, Robert B. and Sands, Matthew},
  title     = {The Feynman Lectures on Physics},
  volume    = {I},
  publisher = {Addison-Wesley},
  year      = {1963},
  note      = {Online New Millennium Edition},
  url       = {https://www.feynmanlectures.caltech.edu/I_12.html}
}

@book{feynman1964lectures,
  author    = {Feynman, Richard P. and Leighton, Robert B. and Sands, Matthew},
  title     = {The Feynman Lectures on Physics},
  volume    = {II},
  publisher = {Addison-Wesley},
  year      = {1964},
  note      = {Online New Millennium Edition},
  url       = {https://www.feynmanlectures.caltech.edu/II_toc.html}
}

@misc{wendl2022,
  author = {Wendl, Chris},
  title = {Differential Geometry {I} and {II}, 2021--2022},
  institution = {Humboldt-Universit{\"a}t zu Berlin},
  year = {2022},
  note = {Lecture notes; accessed 17 October 2026},
  url = {https://www2.mathematik.hu-berlin.de/~wendl/Sommer2022/Diffgeo2/lecturenotes.pdf}
}

@book{lee2013smooth,
  author    = {Lee, John M.},
  title     = {Introduction to Smooth Manifolds},
  edition   = {2nd},
  series    = {Graduate Texts in Mathematics},
  volume    = {218},
  publisher = {Springer},
  address   = {New York},
  year      = {2013},
  doi       = {10.1007/978-1-4419-9982-5}
}

@book{lee2018riemannian,
  author    = {Lee, John M.},
  title     = {Introduction to Riemannian Manifolds},
  edition   = {2nd},
  series    = {Graduate Texts in Mathematics},
  volume    = {176},
  publisher = {Springer},
  year      = {2018},
  doi       = {10.1007/978-3-319-91755-9}
}

@article{noether1918,
  author  = {Noether, Emmy},
  title   = {{Invariante Variationsprobleme}},
  journal = {Nachrichten von der Gesellschaft der Wissenschaften zu G{\"o}ttingen, Mathematisch-Physikalische Klasse},
  year    = {1918},
  pages   = {235--257},
  note    = {English translation by M. A. Tavel, Invariant Variation Problems, Transport Theory and Statistical Physics 1 (1971), 183--207},
  url     = {https://arxiv.org/abs/physics/0503066}
}

@article{kanai1948,
  author  = {Kanai, E.},
  title   = {On the Quantization of the Dissipative Systems},
  journal = {Progress of Theoretical Physics},
  volume  = {3},
  number  = {4},
  pages   = {440--442},
  year    = {1948},
  doi     = {10.1143/ptp/3.4.440},
  url     = {https://academic.oup.com/ptp/article-pdf/3/4/440/5250274/3-4-440.pdf}
}

@article{bucataruconstantinescu2010,
  author  = {Bucataru, Ioan and Constantinescu, Oana},
  title   = {{Helmholtz} conditions and symmetries for the time dependent case of the inverse problem of the calculus of variations},
  journal = {Journal of Geometry and Physics},
  volume  = {60},
  number  = {11},
  pages   = {1710--1725},
  year    = {2010},
  doi     = {10.1016/j.geomphys.2010.06.016},
  url     = {https://arxiv.org/abs/0908.1631v2},
  note    = {Section and theorem locators refer to the author preprint, version 2, 22 April 2010}
}

@inproceedings{fleuriotpaulson1998,
  author    = {Fleuriot, Jacques D. and Paulson, Lawrence C.},
  title     = {A Combination of Nonstandard Analysis and Geometry Theorem Proving, with Application to {Newton}'s {Principia}},
  editor    = {Kirchner, Claude and Kirchner, H{\'e}l{\`e}ne},
  booktitle = {Automated Deduction---CADE-15},
  series    = {Lecture Notes in Computer Science},
  volume    = {1421},
  pages     = {3--16},
  publisher = {Springer},
  year      = {1998},
  doi       = {10.1007/BFb0054241},
  url       = {https://www.cl.cam.ac.uk/~lp15/papers/Isabelle/fleuriot-princip-CADE.pdf}
}

@article{guan2021,
  author  = {Guan, Yong and Zhang, Jingzhi and Wang, Guohui and Li, Ximeng and Shi, Zhiping and Li, Yongdong},
  title   = {Formalization of {Euler--Lagrange} Equation Set Based on Variational Calculus in {HOL Light}},
  journal = {Journal of Automated Reasoning},
  volume  = {65},
  number  = {1},
  pages   = {1--29},
  year    = {2021},
  doi     = {10.1007/s10817-020-09549-w},
  url     = {https://link.springer.com/article/10.1007/s10817-020-09549-w}
}

@techreport{werne2022,
  author      = {Werne, Lars},
  title       = {Mechanising {Newtonian} Mechanics in {Isabelle}},
  institution = {School of Informatics, University of Edinburgh},
  type        = {Honours Project},
  year        = {2022},
  url         = {https://project-archive.inf.ed.ac.uk/ug4/20223088/ug4_proj.pdf}
}

@techreport{silkenat2022,
  author      = {Silkenat, Dawson},
  title       = {Mechanizing {Lagrangian} Mechanics in {Isabelle/HOL}},
  institution = {School of Informatics, University of Edinburgh},
  type        = {4th Year Project Report},
  year        = {2022},
  url         = {https://project-archive.inf.ed.ac.uk/ug4/20223079/ug4_proj.pdf}
}

@misc{physlib2026,
  author       = {{The Physlib community}},
  title        = {{Physlib}: The {Lean} Physics Library},
  year         = {2026},
  howpublished = {Software repository},
  url          = {https://github.com/leanprover-community/physlib/tree/ef0190f1b59a6504b8e4f7815a24fecbcce7f90c},
  note         = {Source snapshot, 29 November 2026}
}

@inproceedings{mathlib2020,
  author    = {{The mathlib Community}},
  title     = {The {Lean} Mathematical Library},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
  year      = {2020},
  pages     = {367--381},
  publisher = {Association for Computing Machinery},
  doi       = {10.1145/3372885.3373824},
  url       = {https://arxiv.org/abs/1910.09336v2}
}

@misc{leanreference2026,
  author       = {{The Lean Developers}},
  title        = {The {Lean} Language Reference},
  year         = {2026},
  howpublished = {Online documentation, version 4.32.0-rc1},
  url          = {https://lean-lang.org/doc/reference/4.32.0-rc1/},
  note         = {Accessed 25 November 2026}
}

@book{poincare1905,
  author    = {Poincar{\'e}, Henri},
  title     = {Science and Hypothesis},
  year      = {1905},
  publisher = {Walter Scott Publishing},
  address   = {London},
  translator = {Greenstreet, W. J.},
  series    = {The Contemporary Science Series},
  note      = {French original first published in 1902},
  url       = {https://www.gutenberg.org/files/37157/37157-pdf.pdf}
}

@book{kirchhoff1876,
  author    = {Kirchhoff, Gustav},
  title     = {Vorlesungen {\"u}ber mathematische Physik: Mechanik},
  year      = {1876},
  publisher = {B. G. Teubner},
  address   = {Leipzig},
  url       = {https://rcin.org.pl/Content/77882/PDF/WA35_3306_6674_Vorlesungen.pdf}
}

@book{mach1907,
  author     = {Mach, Ernst},
  title      = {The Science of Mechanics: A Critical and Historical Account of Its Development},
  year       = {1907},
  publisher  = {Open Court Publishing Company},
  address    = {Chicago},
  translator = {McCormack, Thomas J.},
  edition    = {3rd, revised and enlarged},
  note       = {German first edition 1883; first English edition 1893}
}

@book{hertz1899,
  author    = {Hertz, Heinrich},
  title     = {The Principles of Mechanics Presented in a New Form},
  year      = {1899},
  publisher = {Macmillan},
  address   = {London},
  translator = {Jones, D. E. and Walley, J. T.},
  note       = {German original published posthumously in 1894},
  url        = {https://en.wikisource.org/wiki/The_Principles_of_Mechanics_Presented_in_a_New_Form}
}

@book{holm2009geometric,
  author    = {Holm, Darryl D. and Schmah, Tanya and Stoica, Cristina},
  title     = {Geometric Mechanics and Symmetry: From Finite to Infinite Dimensions},
  year      = {2009},
  publisher = {Oxford University Press},
  address   = {Oxford},
  series    = {Oxford Texts in Applied and Engineering Mathematics},
  volume    = {12},
  isbn      = {978-0-19-921290-3},
  url       = {https://academic.oup.com/book/53910}
}

@book{marsden1999introduction,
  author    = {Marsden, Jerrold E. and Ratiu, Tudor S.},
  title     = {Introduction to Mechanics and Symmetry: A Basic Exposition of Classical Mechanical Systems},
  edition   = {2nd},
  year      = {1999},
  publisher = {Springer},
  address   = {New York},
  series    = {Texts in Applied Mathematics},
  volume    = {17},
  doi       = {10.1007/978-0-387-21792-5}
}

@book{arnold1989mathematical,
  author    = {Arnold, V. I.},
  title     = {Mathematical Methods of Classical Mechanics},
  edition   = {Second},
  year      = {1989},
  publisher = {Springer},
  address   = {New York},
  doi       = {10.1007/978-1-4757-2063-1}
}

@book{landau1976mechanics,
  author    = {Landau, L. D. and Lifshitz, E. M.},
  title     = {Mechanics},
  series    = {Course of Theoretical Physics},
  volume    = {1},
  edition   = {Third},
  year      = {1976},
  publisher = {Pergamon Press},
  address   = {Oxford, New York},
  url       = {https://www.sciencedirect.com/book/9780750628969/mechanics}
}

@article{norton2008dome,
  author  = {Norton, John D.},
  title   = {The Dome: An Unexpectedly Simple Failure of Determinism},
  journal = {Philosophy of Science},
  year    = {2008},
  volume  = {75},
  number  = {5},
  pages   = {786--798},
  url     = {https://sites.pitt.edu/~jdnorton/papers/DomePSA2006_final.pdf}
}

@article{hilbert1902,
  author  = {Hilbert, David},
  title   = {Mathematical Problems},
  journal = {Bulletin of the American Mathematical Society},
  year    = {1902},
  volume  = {8},
  number  = {10},
  pages   = {437--479},
  doi     = {10.1090/S0002-9904-1902-00923-3},
  note    = {Translated by Mary Winston Newson from the address presented in 1900}
}

@incollection{hamel1927,
  author    = {Hamel, Georg},
  title     = {{Die Axiome der Mechanik}},
  booktitle = {Handbuch der Physik, Band 5: Grundlagen der Mechanik. Mechanik der Punkte und starren K{\"o}rper},
  editor    = {Grammel, Richard},
  publisher = {Springer},
  address   = {Berlin},
  year      = {1927},
  pages     = {1--42},
  note      = {English translation by D. H. Delphenich: \emph{The Axioms of Mechanics}},
  url       = {https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/hamel_-_axioms_of_mechanics.pdf}
}

@article{simon1947,
  author  = {Simon, Herbert A.},
  title   = {The Axioms of {Newtonian} Mechanics},
  journal = {The London, Edinburgh, and Dublin Philosophical Magazine and Journal of Science, Series 7},
  year    = {1947},
  volume  = {38},
  number  = {287},
  pages   = {888--905},
  doi     = {10.1080/14786444708561148}
}

@article{mckinsey1953,
  author  = {McKinsey, J. C. C. and Sugar, A. C. and Suppes, Patrick},
  title   = {Axiomatic Foundations of Classical Particle Mechanics},
  journal = {Journal of Rational Mechanics and Analysis},
  year    = {1953},
  volume  = {2},
  number  = {2},
  pages   = {253--272},
  doi     = {10.1512/iumj.1953.2.52012}
}

@article{zwanzig1973,
  author  = {Zwanzig, Robert},
  title   = {Nonlinear Generalized {Langevin} Equations},
  journal = {Journal of Statistical Physics},
  year    = {1973},
  volume  = {9},
  number  = {3},
  pages   = {215--220},
  url     = {https://courses.physics.ucsd.edu/2020/Fall/physics210b/Zwanzig1973_NonlinearGeneralizedLangevinEq.pdf}
}

@article{simon1954,
  author  = {Simon, Herbert A.},
  title   = {The Axiomatization of Classical Mechanics},
  journal = {Philosophy of Science},
  year    = {1954},
  volume  = {21},
  number  = {4},
  pages   = {340--343},
  doi     = {10.1086/287371}
}

@book{malament2012,
  author    = {Malament, David B.},
  title     = {Topics in the Foundations of General Relativity and {Newtonian} Gravitation Theory},
  publisher = {University of Chicago Press},
  address   = {Chicago},
  year      = {2012},
  url       = {https://sites.socsci.uci.edu/~dmalamen/bio/GR.pdf}
}

@article{nollseguin2010,
  author  = {Noll, Walter and Seguin, Brian},
  title   = {Basic Concepts of Thermomechanics},
  journal = {Journal of Elasticity},
  year    = {2010},
  volume  = {101},
  number  = {2},
  pages   = {121--151},
  doi     = {10.1007/s10659-010-9253-x}
}

@article{levyleblond1969,
  author  = {L{\'e}vy-Leblond, Jean-Marc},
  title   = {Group-Theoretical Foundations of Classical Mechanics: The {Lagrangian} Gauge Problem},
  journal = {Communications in Mathematical Physics},
  year    = {1969},
  volume  = {12},
  number  = {1},
  pages   = {64--79},
  doi     = {10.1007/BF01646436}
}

@misc{munozdiaz2008,
  author       = {Mu{\~n}oz D{\'i}az, Jes{\'u}s},
  title        = {The Structure of Time and Inertial Forces in {Lagrangian} Mechanics},
  year         = {2008},
  howpublished = {arXiv:0801.4151v1},
  url          = {https://arxiv.org/abs/0801.4151v1}
}

@misc{alonsomunoz2018,
  author       = {Alonso-Blanco, Ricardo J. and Mu{\~n}oz-D{\'i}az, Jes{\'u}s},
  title        = {{Newton}'s Second Law in Field Theory},
  year         = {2018},
  howpublished = {arXiv:1811.05195v1},
  url          = {https://arxiv.org/abs/1811.05195v1}
}

@misc{munozlecanda2021,
  author       = {Mu{\~n}oz-Lecanda, Miguel C.},
  title        = {Newtonian Mechanics in a {Riemannian} Manifold},
  year         = {2021},
  howpublished = {arXiv:2112.10171v1},
  note         = {Journal reference: RAC Ciencias 32 (2020), 1--27},
  url          = {https://arxiv.org/abs/2112.10171v1}
}

@article{lewis2017foundations,
  author  = {Lewis, Andrew D.},
  title   = {The Physical Foundations of Geometric Mechanics},
  journal = {Journal of Geometric Mechanics},
  year    = {2017},
  volume  = {9},
  number  = {4},
  pages   = {487--574},
  doi     = {10.3934/jgm.2017019},
  url     = {https://www.aimsciences.org/article/doi/10.3934/jgm.2017019}
}

@book{sussmanwisdom2015,
  author    = {Sussman, Gerald Jay and Wisdom, Jack},
  title     = {Structure and Interpretation of Classical Mechanics},
  edition   = {Second},
  publisher = {MIT Press},
  address   = {Cambridge, MA},
  year      = {2015},
  isbn      = {9780262028967},
  url       = {https://mitpress.mit.edu/9780262028967/structure-and-interpretation-of-classical-mechanics/}
}

@article{touboul2022microscope,
  author  = {Touboul, Pierre and M{\'e}tris, Gilles and Rodrigues, Manuel and others},
  title   = {{MICROSCOPE} Mission: Final Results of the Test of the Equivalence Principle},
  journal = {Physical Review Letters},
  volume  = {129},
  number  = {12},
  pages   = {121102},
  year    = {2022},
  doi     = {10.1103/PhysRevLett.129.121102},
  url     = {https://arxiv.org/abs/2209.15487}
}

@article{bondi1957,
  author  = {Bondi, Hermann},
  title   = {Negative Mass in General Relativity},
  journal = {Reviews of Modern Physics},
  volume  = {29},
  number  = {3},
  pages   = {423--428},
  year    = {1957},
  doi     = {10.1103/RevModPhys.29.423},
  url     = {https://lweb.cfa.harvard.edu/~loeb/Bondi.pdf}
}

@misc{tongdynamics,
  author       = {Tong, David},
  title        = {Classical Dynamics},
  howpublished = {University of Cambridge lecture notes},
  url          = {https://www.damtp.cam.ac.uk/user/tong/dynamics.html},
  note         = {Accessed 10 November 2026}
}

@article{bunge1987sprays,
  author  = {Bunge, Marta},
  title   = {On a synthetic proof of the {Ambrose--Palais--Singer} theorem for infinitesimally linear spaces},
  journal = {Cahiers de Topologie et G{\'e}om{\'e}trie Diff{\'e}rentielle Cat{\'e}goriques},
  volume  = {28},
  number  = {2},
  pages   = {127--142},
  year    = {1987},
  url     = {https://www.numdam.org/item/CTGDC_1987__28_2_127_0/}
}

@article{pellegrino1986,
  author = {Pellegrino, Sergio and Calladine, C. R.},
  title = {Matrix Analysis of Statically and Kinematically Indeterminate Frameworks},
  journal = {International Journal of Solids and Structures},
  volume = {22},
  number = {4},
  pages = {409--428},
  year = {1986},
  doi = {10.1016/0020-7683(86)90014-4},
  url = {https://www.pellegrino.caltech.edu/s/matrixanalysis.pdf}
}

@misc{vandiver2011,
  author = {Vandiver, J. Kim},
  title = {Impulse, Torque, and Angular Momentum for a System of Particles},
  year = {2011},
  howpublished = {Lecture 5, 2.003SC Engineering Dynamics, MIT OpenCourseWare},
  note = {Transcript},
  url = {https://ocw.mit.edu/courses/2-003sc-engineering-dynamics-fall-2011/resources/lecture-5-impulse-torque-and-angular-momentum-for-a-system-of-particles/}
}

@misc{tatumclassical,
  author = {Tatum, Jeremy B.},
  title = {Classical Mechanics},
  howpublished = {University of Victoria, online notes},
  note = {Chapter 3; accessed 17 October 2026},
  url = {https://www.astro.uvic.ca/~tatum/classmechs/class3.pdf}
}

@article{wilczek2004,
  author = {Wilczek, Frank},
  title = {Whence the Force of {F = ma}? {I}: Culture Shock},
  journal = {Physics Today},
  year = {2004}, volume = {57}, number = {10}, pages = {11--12},
  doi = {10.1063/1.1825251},
  url = {https://physicstoday.aip.org/opinion/whence-the-force-of-f-ma-i-culture-shock}
}

@incollection{sneed1971,
  author = {Sneed, Joseph D.},
  title = {Classical Particle Mechanics},
  booktitle = {The Logical Structure of Mathematical Physics},
  publisher = {D. Reidel}, address = {Dordrecht},
  year = {1971}, pages = {110--153},
  doi = {10.1007/978-94-010-3066-3_6}
}

@article{martens2018,
  author = {Martens, Niels C. M.},
  title = {Against {Laplacian} Reduction of {Newtonian} Mass to Spatiotemporal Quantities},
  journal = {Foundations of Physics},
  year = {2018}, volume = {48}, number = {5}, pages = {591--609},
  doi = {10.1007/s10701-018-0149-0}
}

@article{gauss1829,
  author = {Gauss, Carl Friedrich},
  title = {{{\"U}ber ein neues allgemeines Grundgesetz der Mechanik}},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  year = {1829}, volume = {4}, pages = {232--235},
  doi = {10.1515/crll.1829.4.232},
  note = {English translation by D. H. Delphenich, in Selected Papers on Gauss's Principle of Least Constraint, pp. 89--91},
  url = {https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/selecta_on_least_constraint.pdf}
}

@incollection{earman2007,
  author = {Earman, John},
  title = {Aspects of Determinism in Modern Physics},
  editor = {Butterfield, Jeremy and Earman, John},
  booktitle = {Philosophy of Physics},
  series = {Handbook of the Philosophy of Science}, volume = {2},
  publisher = {North-Holland}, address = {Amsterdam},
  year = {2007}, pages = {1369--1434},
  url = {https://sites.pitt.edu/~jearman/Earman2007a.pdf}
}

@article{pulte2012,
  author = {Pulte, Helmut},
  title = {Rational Mechanics in the Eighteenth Century: On Structural Developments of a Mathematical Science},
  journal = {Berichte zur Wissenschaftsgeschichte},
  year = {2012}, volume = {35}, number = {3}, pages = {183--199},
  doi = {10.1002/bewi.201201550},
  url = {https://www.pe.ruhr-uni-bochum.de/mam/wtundwg/content/team/pulte/rational_mechanics_in_the_eighteenth_century.pdf}
}

@book{cannas2006symplectic,
  author = {Cannas da Silva, Ana},
  title = {Lectures on Symplectic Geometry},
  publisher = {Springer},
  series = {Lecture Notes in Mathematics},
  volume = {1764},
  year = {2001},
  note = {Author's version revised January 2006},
  url = {https://www.math.ist.utl.pt/~acannas/Books/symplectic.pdf}
}

@inproceedings{demouraullrich2021,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {Lean} 4 Theorem Prover and Programming Language},
  booktitle = {Automated Deduction---CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  pages     = {625--635},
  publisher = {Springer},
  year      = {2021},
  doi       = {10.1007/978-3-030-79876-5_37},
  url       = {https://lean-lang.org/papers/lean4.pdf}
}

@article{marsdenwest2001,
  author  = {Marsden, Jerrold E. and West, Matthew},
  title   = {Discrete Mechanics and Variational Integrators},
  journal = {Acta Numerica},
  volume  = {10},
  pages   = {357--514},
  year    = {2001},
  doi     = {10.1017/S096249290100006X},
  url     = {https://www.cds.caltech.edu/~marsden/bib/2001/09-MaWe2001/MaWe2001.pdf}
}

@book{euler1744,
  author    = {Euler, Leonhard},
  title     = {Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes, sive solutio problematis isoperimetrici latissimo sensu accepti},
  publisher = {Marc-Michel Bousquet},
  address   = {Lausanne and Geneva},
  year      = {1744},
  url       = {https://archive.org/details/methodusinvenie00eule}
}

@inproceedings{mckinseysuppes1953,
  author    = {McKinsey, J. C. C. and Suppes, Patrick},
  title     = {Philosophy and the Axiomatic Foundations of Physics},
  booktitle = {Proceedings of the Eleventh International Congress of Philosophy},
  volume    = {6},
  pages     = {49--54},
  year      = {1953},
  url       = {https://suppescorpus.stanford.edu/sites/g/files/sbiybj32751/files/media/file/philosophy_and_the_axiomatic_foundations_of_physics_4_0.pdf}
}

@article{mckinseysuppes1955,
  author  = {McKinsey, J. C. C. and Suppes, Patrick},
  title   = {On the Notion of Invariance in Classical Mechanics},
  journal = {The British Journal for the Philosophy of Science},
  volume  = {5},
  number  = {20},
  pages   = {290--302},
  year    = {1955},
  doi     = {10.1093/bjps/V.20.290},
  url     = {https://suppescorpus.stanford.edu/sites/g/files/sbiybj32751/files/media/file/notion_of_invariance_in_classical_mechanics_9.pdf}
}

@book{cartan1922,
  author    = {Cartan, {\'E}lie},
  title     = {Le{\c c}ons sur les invariants int{\'e}graux},
  publisher = {A. Hermann},
  address   = {Paris},
  year      = {1922},
  url       = {https://archive.org/details/leonssurlesinv00cartuoft}
}

@article{klein1962,
  author  = {Klein, Joseph},
  title   = {Espaces variationnels et m{\'e}canique},
  journal = {Annales de l'Institut Fourier},
  volume  = {12},
  pages   = {1--124},
  year    = {1962},
  doi     = {10.5802/aif.120},
  url     = {https://www.numdam.org/item/10.5802/aif.120.pdf}
}

@book{abrahammarsden1978,
  author    = {Abraham, Ralph and Marsden, Jerrold E.},
  title     = {Foundations of Mechanics},
  edition   = {2nd},
  publisher = {Benjamin/Cummings},
  address   = {Reading, MA},
  year      = {1978},
  url       = {https://authors.library.caltech.edu/records/2y9mc-bgv54}
}

@book{souriau1997,
  author     = {Souriau, Jean-Marie},
  title      = {Structure of Dynamical Systems: A Symplectic View of Physics},
  translator = {Cushman-de Vries, C. H.},
  series     = {Progress in Mathematics},
  volume     = {149},
  publisher  = {Birkh{\"a}user},
  address    = {Boston},
  year       = {1997},
  doi        = {10.1007/978-1-4612-0281-3},
  note       = {Translated by C. H. Cushman-de Vries; translation edited by R. H. Cushman and G. M. Tuynman. French original, Structure des syst{\`e}mes dynamiques, published in 1970},
  url        = {https://empg.maths.ed.ac.uk/Activities/Souriau/Souriau.pdf}
}

@article{smale1970,
  author  = {Smale, Stephen},
  title   = {Topology and Mechanics. {I}},
  journal = {Inventiones Mathematicae},
  volume  = {10},
  number  = {4},
  pages   = {305--331},
  year    = {1970},
  doi     = {10.1007/BF01418778},
  url     = {https://link.springer.com/article/10.1007/BF01418778}
}

@article{marsdenweinstein1974,
  author  = {Marsden, Jerrold and Weinstein, Alan},
  title   = {Reduction of Symplectic Manifolds with Symmetry},
  journal = {Reports on Mathematical Physics},
  volume  = {5},
  number  = {1},
  pages   = {121--130},
  year    = {1974},
  doi     = {10.1016/0034-4877(74)90021-4},
  url     = {https://www.cds.caltech.edu/~marsden/bib/1974/01-MaWe1974/MaWe1974.pdf}
}

@article{dirac1950,
  author  = {Dirac, P. A. M.},
  title   = {Generalized {Hamiltonian} Dynamics},
  journal = {Canadian Journal of Mathematics},
  volume  = {2},
  pages   = {129--148},
  year    = {1950},
  doi     = {10.4153/CJM-1950-012-1},
  url     = {https://www.cambridge.org/core/journals/canadian-journal-of-mathematics/article/generalized-hamiltonian-dynamics/F4C30A59B59BEE09E9CB6F07377B8BD3}
}

@article{gotaynester1979,
  author  = {Gotay, Mark J. and Nester, James M.},
  title   = {Presymplectic {Lagrangian} Systems. {I}: The Constraint Algorithm and the Equivalence Theorem},
  journal = {Annales de l'Institut Henri Poincar{\'e}, Section A: Physique Th{\'e}orique},
  volume  = {30},
  number  = {2},
  pages   = {129--142},
  year    = {1979},
  url     = {https://www.numdam.org/item/AIHPA_1979__30_2_129_0.pdf}
}

@article{barrett2019,
  author  = {Barrett, Thomas William},
  title   = {Equivalent and Inequivalent Formulations of Classical Mechanics},
  journal = {The British Journal for the Philosophy of Science},
  volume  = {70},
  number  = {4},
  pages   = {1167--1199},
  year    = {2019},
  doi     = {10.1093/bjps/axy017},
  url     = {https://philsci-archive.pitt.edu/13092/1/eaifocm.pdf}
}
}
\end{document}